\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=9.02in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,needspace,booktabs,tabularx}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark,xcolor}
\definecolor{projectblue}{HTML}{1E5276}
\bookmarksetup{depth=3}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\repositoryurl}{https://github.com/lixingying/Morrison-Kawamata-cone-conjecture}
\hypersetup{pdftitle={The Morrison--Kawamata cone conjecture in dimension three},pdfauthor={Xingying Li},pdflang=en,
  pdfsubject={Fundamental domains for projective Q-factorial klt Calabi--Yau threefold pairs},pdfkeywords={cone conjecture, birational geometry, Ricci-flat metrics, degeneration}}
\title[The Morrison--Kawamata cone conjecture in dimension three]{\Large The Morrison--Kawamata cone conjecture in dimension three}
\author{Xingying Li}
\address{Department of Artificial Intelligence, Westlake University, Hangzhou 310030, China}
\email{\href{mailto:xingyinglimath@gmail.com}{xingyinglimath@gmail.com}, \href{mailto:lixingying@westlake.edu.cn}{lixingying@westlake.edu.cn}}

\date{}
\allowdisplaybreaks[2]
\makeatletter
\let\amssettitle\@settitle
\renewcommand{\@settitle}{\global\topskip18pt\relax\amssettitle}
\g@addto@macro\@maketitle{\vskip-10pt}
\renewcommand{\@setauthors}{\begin{center}
  \normalfont\normalsize\authors\par
\end{center}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {.5\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {-.5em}{\normalfont\bfseries\boldmath}}
\renewcommand{\subsection}{\Needspace{7\baselineskip}%
  \@startsection{subsection}{2}{\z@}%
  {.72\baselineskip plus .3\baselineskip minus .1\baselineskip}%
  {.24\baselineskip}{\normalfont\bfseries}}
\newcommand{\roomforstatement}{\if@nobreak\else\Needspace{6\baselineskip}\fi}
\renewcommand{\thepart}{\Roman{part}}
\renewcommand{\part}[1]{\Needspace{14\baselineskip}%
  \@startsection{part}{0}{\z@}{1.8\baselineskip plus .4\baselineskip}%
  {.65\baselineskip}{\normalfont\Large\bfseries\centering}{#1}%
  \markboth{\shorttitle}{Part \thepart.\enspace #1}}
\def\l@part{\@tocline{-1}{6pt}{0pt}{0pt}{\bfseries}}

\def\l@section{\@tocline{1}{.6pt}{1.1em}{}{}}
\AddToHook{cmd/part/before}{\clearpage\thispagestyle{plain}}
\AddToHook{env/thebibliography/begin}{\thispagestyle{plain}}
\renewcommand{\contentsnamefont}{\normalfont\Large\bfseries}
\renewcommand{\@secnumfont}{\ifnum\@toclevel<3 \bfseries\else\mdseries\fi}
\renewcommand{\section}{\@ifstar
  {\@startsection{section}{1}{\z@}{1.1\linespacing plus .3\linespacing}%
    {.55\linespacing}{\centering\contentsnamefont}*}%
  {\if@nobreak\else\Needspace{8\baselineskip}\fi
   \@startsection{section}{1}{\z@}{1.1\linespacing plus .3\linespacing}%
    {.5\linespacing}{\normalfont\large\bfseries\centering}}}

\newcommand{\papertitle}{%
  \begingroup\let\uppercasenonmath\@gobble
  \maketitle\markboth{\shorttitle}{\shorttitle}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\AddToHook{env/theorem/before}{\roomforstatement}
\AddToHook{env/lemma/before}{\roomforstatement}
\AddToHook{env/proposition/before}{\roomforstatement}
\AddToHook{env/corollary/before}{\roomforstatement}
\newcounter{proofnumber}
\NewCommandCopy{\amsproof}{\proof}
\renewcommand{\proof}[1][\proofname]{%
  \stepcounter{proofnumber}%
  \amsproof[\hypertarget{proof.\arabic{proofnumber}}{}#1]}
\AddToHook{env/thebibliography/before}{%
  \bookmarksetup{startatroot}%
  \section*{AI disclosure and author note}
  \begingroup\bibliofont\hyphenpenalty=10000\relax
  The author used OpenAI Codex (GPT-6.3 Astra) to develop the proofs and write the paper. Independent AI reviewers (GPT-6.3 Astra and Claude Opus 5.5) examined the proofs in several rounds, checking the hypotheses of cited results and seeking counterexamples to intermediate claims. In three separate rounds, Codex (GPT-6.3 Astra) used a directed acyclic graph (DAG) to trace dependencies and recheck arguments affected by revisions. The \href{\repositoryurl}{\textcolor{projectblue}{GitHub~repository}} contains the source files, the full DAG, the review records and an interactive map (Proof.html) of the dependencies among the numbered results.\par\smallskip
  Jihao Liu \cite[Theorem~1.3]{Liu26} and the author independently developed arguments for the nef and movable cone conjectures in dimension three. All times below are given in Beijing time (UTC+8). The \href{https://github.com/lixingying/Morrison-Kawamata-cone-conjecture/commit/74ab1beb77ff49fdf44b76170e758382d2d9a36d}{\textcolor{projectblue}{Git commit}} (not public at the time) containing the original manuscript is dated 14 December 2026 at 03:39:09. Liu's preprint was posted on \href{https://jihaoliu.org/abs/2612.0044/}{\textcolor{projectblue}{LiuXiv}} on 15 December 2026 at 10:14:51. The first version of this paper appeared on \href{https://hexagonmath.org/2612.03531v1}{\textcolor{projectblue}{Hexagon}} on 18 December 2026 at 01:30:27. According to the author's GitHub security log, the repository was made public at 01:53:48 on the same day.\par\endgroup}
\renewcommand{\bibliofont}{\small}
\begin{document}
\begin{abstract}
We study the Morrison--Kawamata cone conjecture for complex projective $\mathbb Q$-factorial klt Calabi--Yau threefold pairs. We give an argument for the existence of rational polyhedral fundamental domains on the effective nef, effective movable and effective cones. For a smooth simply connected projective threefold $Y$ with $K_Y\sim 0$, we bound the least degree of a nonzero integral pseudo-effective divisor class uniformly over all marked minimal models of $Y$ and all ample classes $P$ with $P^3=1$. A gap between successive length scales of the collapsing Ricci-flat K\"ahler metrics yields an integral linear form compatible with flops. We treat the general case of klt Calabi--Yau threefold pairs by specialization of prime divisors, descent under finite quotients, and the minimal model program.
\end{abstract}
\papertitle

\begingroup
\renewcommand{\thetheorem}{A}
\renewcommand{\theHtheorem}{A}
\section*{Introduction}\label{ch:route}
A flop identifies the numerical divisor spaces of two minimal models by strict transform. A class that is ample on one model can fail to be nef on the other. The resulting nef chambers lie in the closed movable cone. For a Calabi--Yau threefold the Morrison--Kawamata cone conjecture predicts rational polyhedral fundamental domains on the effective parts of the nef and movable cones.

Morrison formulated the conjecture for the K\"ahler cone and its birational extension in connection with mirror symmetry \cite{Morrison93,Morrison94}. Kawamata studied the relative cones of Calabi--Yau fiber spaces \cite{arXiv-alg-geom-9701006}. Totaro proved the conjecture for klt Calabi--Yau surface pairs \cite{Totaro}. We consider the absolute case in dimension three.

In $N^1(X)_{\mathbb R}$ let $\operatorname{Eff}(X)$ denote the cone of finite nonnegative real combinations of effective divisor classes and $\overline{\operatorname{Mov}}(X)$ the closed movable cone. A pseudo-automorphism is a birational self-map that is an isomorphism in codimension one. The groups below preserve the boundary with its coefficients.

\begin{theorem}\label{main:theorem}
Let $(X,\Delta)$ be a projective $\mathbb Q$-factorial klt threefold pair over $\mathbb C$. Suppose that $\Delta$ is an effective $\mathbb R$-divisor and $K_X+\Delta\equiv 0$. Each of the following actions admits a rational polyhedral fundamental domain.
\[
\begin{aligned}
\operatorname{Aut}(X,\Delta)&\quad\text{on }\operatorname{Nef}(X)\cap\operatorname{Eff}(X),\\
\operatorname{PsAut}(X,\Delta)&\quad\text{on }\overline{\operatorname{Mov}}(X)\cap\operatorname{Eff}(X),\\
\operatorname{PsAut}(X,\Delta)&\quad\text{on }\operatorname{Eff}(X).
\end{aligned}
\]
The translates cover the indicated cone. Translates by distinct elements of the numerical image of the group have disjoint interiors.
\end{theorem}

The distinction between the effective cone and its closure is essential here. By the results of Gachet, Lin, Stenger and Wang \cite[Theorems~1.4 and~6.1]{arXiv-2406.07307}, in dimension three the effective and effective movable assertions are equivalent and imply the effective nef assertion on the minimal models. We use this equivalence both in the smooth case and in the reduction to pairs.

\paragraph{A minimum on the divisor lattice.}
Fix a smooth simply connected projective threefold $Y$ with $K_Y\sim 0$. Identify the divisor lattices of its marked flop models by strict transform. For an ample real class $P$ of cube one on any such model set
\[
 b(P)=\min\{P^2E\mid 0\ne E\in N^1(Y)_{\mathbb Z}\cap\overline{\operatorname{Eff}(Y)}\}.
\]
We compute the intersection on the model carrying $P$. Theorem~\ref{dominant:th:threefold} bounds $b(P)$ by a constant depending only on $Y$, uniformly in the model and the choice of $P$.

To see the role of the bound, consider the first point where a big ray meets the closed convex hull of the nonzero lattice points of the pseudo-effective cone. Under the bound on $b$, the point is a convex combination of at most $\dim N^1(Y)_{\mathbb R}$ lattice points of minimal height for a supporting functional. The supporting functional is a positive multiple of $P^2$ for a nef class $P$ of cube one on a marked model. The sum of the lattice points is big and has bounded degree with respect to $P$. Proposition~\ref{core:pr:compact} gives compactness modulo pseudo-automorphisms for these normalized classes $P$. After translation the lattice points on the supporting faces belong to a finite set. The cone they generate has translates covering the big cone. Effectivity of the lattice points identifies the rational hull of the pseudo-effective cone with the effective cone.

Theorem~\ref{core:th:main} reduces the problem to three assertions. Part~\ref{part:I} treats effectivity and bounds the norm of a prime divisor in terms of its degree when $b$ is large. The third assertion requires a locally constant integral linear form $\alpha$ on the region where $b$ is large. At ample points its value on $P$ must be positive, and a positive lower bound for that value must yield a big integral class of bounded degree.

Suppose that $b(P_i)\to\infty$. In Section~\ref{core:sec:drray} we perturb the starting classes slightly and move each degree functional $P_i^2$ in the direction $-\alpha(P_i)$ until the value of the integral form on the corresponding normalized class reaches a fixed small positive level. Integrality and the prime divisor estimate prevent an earlier exit from the region. After translation and passage to a subsequence, a single integral form cuts out a nonzero face of the pseudo-effective cone containing no nonzero lattice point. In Section~\ref{core:sec:drgroup} this face gives a nonempty compact set on which a continuous ratio can be increased at every point, a contradiction.

\paragraph{An integral functional from the Ricci-flat metric.}
Let $L$ be the diameter of the Ricci-flat K\"ahler metric in the class $P$. Its volume is $1/6$. Part~\ref{part:II} gives a rational approximation of bounded denominator when $L$ is bounded and $b(P)$ is large. This supplies a big integral class of bounded degree. Thus a sequence of ample classes with $b(P_i)\to\infty$ must have $L_i\to\infty$.

In Part~\ref{part:III} we associate six lengths to the volumes of metric balls. Part~\ref{part:IV} treats limits of real dimensions five and four. In dimension three, Part~\ref{part:V} uses the heat kernel to study the vertical directions. Part~\ref{part:VI} combines the angular period estimates with these results to separate the fourth and fifth lengths. By Theorem~\ref{gap4:th:gap} there are scales $s_i$ with
\[
 \ell_{i,5}/s_i\longrightarrow 0,\qquad s_i/\ell_{i,4}\longrightarrow 0
\]
at which the rescaled geometry near a typical center approaches Euclidean four-space. In Part~\ref{part:VII} we pull back a compactly supported integral four-class in these coordinates and pair it with divisors. Write $\tau_i$ for the absolute value of its pairing with $P_i$. By Proposition~\ref{dominant:pr:dual},
\[
 0<\tau_i,\qquad \tau_i^5 L_i^2\le C .
\]
A positive lower bound for $\tau_i$ therefore reduces the problem to the bounded diameter case. Theorem~\ref{dominant:th:common} identifies the classes up to sign at centers in a common component of large measure. Positivity fixes the sign, and Lemma~\ref{dominant:le:transport} identifies the linear forms across a flop.

\paragraph{Specialization.}
In Part~\ref{part:VIII} we replace lattice points by prime divisors. Let $X$ be a projective $\mathbb Q$-factorial terminal threefold with $K_X\sim 0$ and $H^1(X,\mathcal O_X)=0$. Fix one projective smoothing of $X$. A prime divisor on the geometric generic fiber specializes to an effective cycle, and at least one of its prime components has degree at most the total degree. Theorem~\ref{R:smooth:special} compares the least prime degrees on all marked small modifications of $X$ for normalized ample classes on rational rays, using the same smoothing. The degree criterion and descent under finite quotients yield Theorem~\ref{R:smooth:main}, which reduces Theorem~\ref{main:theorem} to the smooth simply connected case.
\endgroup

\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage
\bookmarksetup{startatroot}

\begingroup
\newcommand{\Ang}{\mathcal A}
\newcommand{\C}{\mathbb C}
\newcommand{\cR}{\mathcal R}
\newcommand{\db}{\bar\partial}
\newcommand{\dd}{\mathrm d}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\dm}{\dd\mathfrak m}
\newcommand{\dstar}{\mathrm d^*}
\newcommand{\dvol}{\dd\mathrm{vol}}
\newcommand{\EE}{\mathcal E}
\newcommand{\Ent}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\fint}{\mathop{\rlap{\raise.20ex\hbox{\scriptsize$-$}}\!\int}\nolimits}
\newcommand{\grad}{\nabla}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\HHH}{\mathcal H}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\LL}{\mathcal L}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\m}{\mathfrak m}
\newcommand{\M}{\mathcal M}
\newcommand{\mm}{\mathcal W}
\newcommand{\OO}{\mathcal O}
\newcommand{\ov}{\overline}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\RCD}{\mathrm{RCD}}
\newcommand{\RR}{\mathcal R}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\U}{\mathcal U}
\newcommand{\Ver}{\mathcal V}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\VV}{\mathcal V}
\newcommand{\WW}{\mathcal W}
\newcommand{\Z}{\mathbb Z}

\section{The smooth case and three geometric inputs}\label{ch:intro}

\begingroup
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Eff}{\operatorname{Eff}}
\newcommand{\Mov}{\overline{\operatorname{Mov}}}
\newcommand{\Nef}{\operatorname{Nef}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\PsAut}{\operatorname{PsAut}}
\newcommand{\D}{\mathcal D}
\newcommand{\Hi}{\mathcal H}
\newcommand{\diff}{\mathrm d}
\newcommand{\inp}[1]{\textbf{#1}}

The conditional implication in Theorem~\ref{core:th:main} separates the convex argument from the geometry of the threefold. We establish the implication in Sections~\ref{core:sec:inputs}--\ref{core:sec:hull} and apply it in Theorem~\ref{dominant:th:threefold}.

\subsection{The normalized minimum and the three hypotheses}\label{core:sec:inputs}

Let $X$ be a smooth simply connected complex projective threefold with $K_X\sim0$. Identify its projective flop models by strict transform. Write
\[
  V=N^1(X)_\R,\quad \Lambda=N^1(X)_\Z,\quad
  C=\overline{\Eff(X)},\quad \U=\operatorname{int}\Mov(X),\quad
  u=\vol^{1/3}.
\]
Here $\Eff(X)$ consists of finite nonnegative sums of effective classes, $\Mov(X)$ is the closed movable cone and $\Gamma\subset\GL(\Lambda)$ is the image of $\PsAut(X)$, the group of birational self-maps that are isomorphisms in codimension one. The group preserves $C,\U$ and $u$. Put
\[
  \M=\{P\in\U:u(P)=1\},\qquad
  y_P=\diff u_P,\qquad
  \D=(C\cap\Lambda)\setminus\{0\}.
\]
At $P\in\M$ compute intersections on a model where $P$ is nef. Set
\[
  b(P)=\min_{E\in\D}y_P(E),\qquad
  y_P(E)=P^2E,\qquad
  G_P(E,F)=2y_P(E)y_P(F)-PEF .
\]
Write $|E|_P^2=G_P(E,E)$ and use a star for the dual norm when $G_P>0$. Wall values are justified in Lemma~\ref{core:le:envelope}. The constants in the inputs may depend on $X$. They must work on all the marked models. Write $\Hi=\{P\in\M:b(P)>B_0\}$ for some $B_0>0$.

\paragraph{\inp{A}\quad Effectivity.}
Every element of $\D$ belongs to $\Eff(X)$.

\paragraph{\inp{B}\quad A prime divisor estimate.}
There is $K\ge1$ such that at each ample $P\in\Hi$ on every marked model,
\begin{equation}\label{core:outer}
       |E|_P\le K y_P(E)\qquad\text{for every prime divisor }E .
\end{equation}

\paragraph{\inp{C}\quad An integral functional.}
There is a locally constant map $\alpha:\Hi\to\Lambda^\vee\setminus\{0\}$. On the ample points of $\Hi$ its value $\tau(P)=\alpha(P)(P)$ satisfies $\tau(P)>0$. For each $B>B_0$ and $\eta>0$ there is a number $T(B,\eta)$ such that every ample $P$ with
\[
                 b(P)\ge B,\qquad \tau(P)\ge\eta
\]
admits a big integral class $D$ with $y_P(D)\le T(B,\eta)$. The functional can vary between connected components. We require no equivariance.

\begin{theorem}\label{core:th:main}
Inputs \inp{B} and \inp{C} imply $\sup_\M b<\infty$ and a rational polyhedral fundamental domain for $\Gamma$ on the cone generated by $C\cap\Lambda$. With \inp{A} as well, the effective, effective movable and effective nef cone conjectures hold for $X$. In particular there are only finitely many projective $\Q$-factorial terminal minimal models up to isomorphism.
\end{theorem}

The actions for the first two effective cones are those of $\PsAut(X)$ on $\Eff(X)$ and $\Mov(X)\cap\Eff(X)$. For the nef assertion one uses $\Aut(X)$ on $\Nef(X)\cap\Eff(X)$. We use the respective images on $V$. A fundamental domain has translates covering the indicated cone and its interior is disjoint from every translate of its interior by a nonidentity element of the numerical group.

\subsubsection{Basic facts at a wall}

The cone $C$ is closed, pointed and full. For an ample class $A$, the functional $A^2$ is strictly positive on $C\setminus0$. Indeed the nef products $A(A\pm tF)$ are nonnegative there for small $t$ and any fixed $F$. If $A^2 E=0$, the Hodge index theorem gives $E=0$.

The marked nef chambers cover $\U$ and are locally finite and rational polyhedral there. They are related by small flops and the models are smooth \cite{arXiv-alg-geom-9701006,BCHM,Kollar,arXiv-0704.1013}. The volume on each chamber is its cubic. Across a facet the difference of the two cubics is a multiple of the cube of a defining linear form \cite[Proposition~2.1]{arXiv-alg-geom-9707008}. Thus $\vol$ is $C^2$ on $\U$, including higher intersections by connecting incident chambers. On $\M$ we obtain
\[
  \diff^2\vol_P(E,F)=6PEF,\qquad
  \diff^2u_P(E,F)=2\big(PEF-y_P(E)y_P(F)\big).
\]

For $P\in\M$ write $P=tA+M$ on a nef model, with $A$ ample, $t>0$ and $M$ movable in the closed sense. Then $P^2\ge t^2 A^2$ on $C$, by intersecting first with a prime divisor and using $PME,AME\ge0$ by movability. Thus the minimum defining $b$ is positive and locally taken over finitely many lattice points.

A big class of volume one on the boundary of $\Mov(X)$ has zero derivative of $u$ on a prime. Indeed it has a nef model by big chamber theory. On a rational ray its semiample contraction must contract a divisor. For a small morphism a large twist of the direct image of either sign of a basis divisor by the ample class downstairs is generated, giving movable perturbations upstairs. For a real point use the relative interior of its local rational face, whose rational points define the same contraction. The derivative varies continuously on the big cone \cite{BFJ}. In particular a sequence with $b$ bounded away from zero cannot tend to such a boundary point.

\begin{lemma}[Intersection forms across all chambers]\label{core:le:envelope}
Write $P_Y,E_Y$ for the marked classes on a projective flop model $Y$. For every $P\in\U$ and $E\in V$,
\[
 \vol(P)=\max_Y P_Y^3,\qquad
 \tfrac16\diff^2\vol_P(E,E)=\max_Y P_Y E_Y^2 .
\]
Both maxima are attained on any nef model of $P$. Put $k_Y(E)=c_2(Y)E_Y$. Every $k_Y$ is nonnegative on $\Mov(X)$, and on $\U$ the minimum over $Y$ is attained on every nef model of the argument. In particular $P\mapsto\diff^2\vol_P(E,E)$ is convex. On $\M$ the form $G_P$ is positive definite, including at irrational walls.
\end{lemma}
\begin{proof}
Fix any starting model $Y$. Follow a segment from an ample point of $Y$ to $P$. Choose the start general so that all crossings before the endpoint are through facets. At a crossing let $\beta$ run through the departing curve classes with multiplicity in Wilson's formula \cite[Proposition~2.1]{arXiv-alg-geom-9707008}. Each satisfies $\beta(P)<0$. The changes in the two indicated intersections, always evaluated at the \emph{destination} $P$, are
\[
          -\sum_\beta\beta(P)^3\ge0,\qquad
          -\sum_\beta\beta(P)\beta(E)^2\ge0 .
\]
The second formula follows by polarization. Local finiteness gives a final chamber containing $P$ in its closure. This proves both maxima. By the same formula of Wilson, the Chern degree of the destination changes by $2\sum_\beta\beta(P)\le0$. The final value is nonnegative by Chern--Weil for Ricci-flat metrics and nef approximation \cite{Yau}. This proves the minimum assertion and nonnegativity extends by closure.

The list of labels at a genuine facet crossing is nonempty. Indeed, on the normalization of the graph write $p,q$ for the projections to the departing and arriving models. Take a general very ample divisor $H$ on the departing model. Its transform $H'$ has negative degree on each flopped curve, so every member contains that curve, whereas the moving system is free wherever the inverse map is regular. Thus over the generic point of such a curve the graph has positive-dimensional fiber by normality and Zariski's main theorem. Each exceptional surface maps finitely onto a product of contracted curves. Hence $F=q^*H'-p^*H$ is effective and nonzero because $H$ contains no exceptional curve and $H'$ contains all the flopped curves. The projection formula gives
\[
            (H')^3-H^3=F\cdot p^*H\cdot q^*H'<0,
\]
since the two pure square terms vanish. Wilson's cubic formula therefore has at least one positive count. In particular the Chern degree drops by at least two for an integral destination strictly negative on the departing ray.

On $\M$ the form is positive semidefinite by ample approximation. A null vector $w$ satisfies $P^2w=Pw^2=0$ since $G_P(P,\cdot)=y_P$. Fix one nef model $Y$ of $P$. For both signs of sufficiently small $t$, concavity of $u$ and the first maximum give
\[
           1\ge\vol(P+tw)\ge 1+t^3 w_Y^3 .
\]
Thus $w_Y^3=0$ and the volume is identically one on this segment. A short one-sided subsegment starting at $P$ lies in a single nef chamber. Strict concavity of the cube root of volume on big nef classes of distinct rays \cite[Corollary~E]{BFJ} forces $w=0$.
\end{proof}

\subsection{A bounded big class gives compactness}\label{core:sec:compact}

The compactness criterion below uses boundedness of polarized models and is independent of hypotheses \inp{A}--\inp{C}.

\paragraph{The third Hodge lattice.}\label{core:hodge}
A smooth flop preserves the polarized integral Hodge structure on $H^3$ modulo torsion. Indeed, restriction to the common open set is injective in degree three by duality with supports, since the omitted curves and points have zero third homology. For the two projections $p,q$ of a smooth graph resolution the correspondences $q_*p^*$ and $p_*q^*$ restrict to the identity there. They are inverse, preserve Hodge types and are adjoint for cup product. Since $H^1=0$, all of $H^3$ is primitive, so this also fixes its Hodge norm independently of the polarization.

\begin{proposition}\label{core:pr:compact}
For any $T<\infty$ and $d>0$ the points $P\in\M$ with $b(P)\ge d$ and $y_P(D)\le T$ for some big integral $D$ lie in $\Gamma K_{T,d}$ for a compact $K_{T,d}\subset\M$.
\end{proposition}
\begin{proof}
By \cite[Corollary~1.4]{arXiv-2006.11238} a fixed integer $m$ makes $|mD|$ birational. In particular $u(D)\ge1/m$. Remove its fixed components and take a general member $L$ of the moving system. It is reduced by Bertini off the base locus of codimension at least two. Concavity and homogeneity give
\[
                u(L)\le y_P(L)\le mT .
\]
Run the program for $(X,\epsilon L)$ with small positive rational $\epsilon$ \cite{BCHM}. No divisorial step occurs because a negative family of curves covering a prime contradicts movability. The resulting $L_Y$ is nef, big, integral and reduced on a smooth flop model $Y$.

By \cite[Corollary~1.6]{arXiv-2006.11238}, the pairs $(Y,\operatorname{Supp} L_Y)$ are bounded. Taking relatively very ample line bundles on a finite stratification gives very ample $A_Y$ with both $A_Y^3$ and $A_Y^2L_Y$ bounded. Here reducedness accounts for the second degree. By \cite[Theorem~4.2 and Corollaries~4.4--4.5]{Sz} the polarized models $(Y,A_Y)$ form a finite list up to isomorphism. Here $h^1(\mathcal O)=h^2(\mathcal O)=0$ on $X$ by simple connectivity and duality, hence on $Y$ by birational invariance, and the period is fixed as above. On each fixed polarized model strict positivity of $A_Y^2$ on $C\setminus0$ leaves only finitely many possible classes $[L_Y]$. Composing two markings with an isomorphism gives a pseudo-automorphism of $X$. We can therefore translate so that $L$ belongs to a fixed finite list numerically.

For each representative choose $v>0$ with $L-vA$ big for a fixed very ample $A$ on $X$. For any $U\in\Mov(X)$,
\begin{equation}\label{core:free}
  \vol(U+vA)\ge3v^2 A^2 U .
\end{equation}
For a movable system resolve its base ideal, keep the free part and the pullback of $vA$, and expand the cube. The discarded fixed part is exceptional. Approximation proves the real assertion. Hence
\[
  3v^2 A^2P\le\vol(P+vA)\le\vol(P+L)\le(1+mT)^3 .
\]
Strict positivity of $A^2$ bounds these translated points in $V$. Limits are movable of volume one and stay in $\M$ by $b\ge d$ and the wall observation. This proves compactness.
\end{proof}

The conditions on $\tau$ in \inp{C} extend to all of $\Hi$. For the sign, a nonzero linear functional nonnegative on a neighborhood of rays is strictly positive at its center. For the big class bound at a wall take ample approximations with thresholds $(B+B_0)/2,\eta/2$. The bounded-degree classes in $C\cap\Lambda$ near that fixed point form a finite set. One can therefore take the limit with a single big class. In particular
\begin{equation}\label{core:compact}
      b(P)\ge B>B_0,\quad \tau(P)\ge\eta>0
          \quad\Longrightarrow\quad P\in\Gamma K_{B,\eta}'
\end{equation}
for a compact subset of $\M$ by Proposition~\ref{core:pr:compact}.

As $b$ is continuous and invariant, this implies $\tau(P)\to0$ when $b(P)\to\infty$.

\subsection{A neighborhood from the prime estimate}\label{core:sec:ball}

Here we need only \inp{B}. By continuity, the triangle inequality and closure, \eqref{core:outer} holds on $C$ at every point of $\Hi$.

\begin{lemma}\label{core:le:short}
There are $\epsilon>0$ and $B_1>B_0$ such that whenever $b(P)>B_1$,
\begin{equation}\label{core:ball}
   |E|_P<\epsilon\quad\Longrightarrow\quad
   P+E\in\U,\quad \frac{P+E}{u(P+E)}
       \text{ is in the component of $P$ in }\Hi .
\end{equation}
All intersection cubics incident at $P$ have bounded trilinear norm for $G_P$.
\end{lemma}
\begin{proof}
Fix an incident model $Y$. Choose $y_P(w)=0$, $|w|_P=1$, put $A=w_Y^3$ and follow $x=P+tw$ for $t\ge0$ while $v=x/u(x)\in\Hi$. For $f(t)=\vol(x)$, Lemma~\ref{core:le:envelope} and concavity of $u$ give
\begin{equation}\label{core:eq:short}
      1\ge f(t)\ge 1-3t^2+At^3,\qquad
          f''(t)\ge -6+6At,\qquad f'(t)\le0 .
\end{equation}
In particular $f'(t)\ge -6t+3At^2$. Direct differentiation gives
\[
     |\dot v|_v^2=\left(\frac{f'}{3f}\right)^2-\frac{f''}{6f},
      \qquad
     \left|\frac{\diff}{\diff t}\log y_v(D)\right|
        =\frac{2|G_v(\dot v,D)|}{y_v(D)}\le 2K|\dot v|_v
         \quad(0\ne D\in C).
\]
The integrated bound holds for $\log b$ as well by taking minima.

First choose the sign with $A\ge0$. Until $t=1/10$ these inequalities give $f\ge0.97$, $|f'|\le0.6$, $|\dot v|_v\le2$. If $b(P)>B_1=e^{K}B_0$ the entire interval is available. Indeed the bounds keep $b>B_0$ with a fixed margin and the limit at a first exit is big, so the wall observation excludes exit from $\U$. Hence $A\le30$ by \eqref{core:eq:short} at $t=1/10$. This gives $|w_Y^3|\le30$ for either sign. Decomposition along $P$ and polarization bound the trilinear norm.

Now take either sign. Up to $t=1/20$ we have $f\ge0.98$, $|f'|\le0.525$, $f''\ge-15$ and again $|\dot v|_v\le2$. The same argument continues the segment throughout. Decomposing a displacement into its radial and tangent parts gives \eqref{core:ball}, for instance with $\epsilon=1/25$.
\end{proof}

With \inp{C}, write $\alpha_P=\alpha(P)$. After increasing $B_0$ to $B_1$, the assignment satisfies
\begin{equation}\label{core:eq:drdom}
       \alpha_P(E)\le K'\tau(P)y_P(E)\qquad(E\in C)
\end{equation}
with $K'=2K/\epsilon$. Indeed for $y_P(E)=1$ we have $|E|_P\le K$, so the same functional is positive on $P-E/K'$ by \eqref{core:ball}. Also if $gP$ belongs to a compact subset of $\M$ at fixed $\tau(P)=\eta$, there are only finitely many transported integral covectors $\alpha_P g^{-1}$. For each vector $e$ of a lattice basis use $gP\pm d e\in C$ for one uniform $d>0$ and apply \eqref{core:eq:drdom} to the inverse images to bound both signs of $\alpha_P g^{-1}(e)$.
\subsection{A ray in the dual cone}\label{core:sec:drray}
Write $r=\dim V$ and $C^\circ$ for the big cone. For $z\in(C^\vee)^\circ$ put
\[
                 m(z)=\min_{u(P)=1}z(P)
\]
and denote a minimizer by $P(z)$. Existence follows from compactness of bounded sections of $C$ by $z$.

Here is the fixed-component argument we need. For $R\in C\setminus\Mov(X)$ choose a big rational divisor $L$ outside $\Mov(X)$ with $L-R$ ample. Some prime $E$ occurs in every effective rational representative of $L$ up to rational linear equivalence. Otherwise start with one such representative and for each of its finitely many primes take another representative avoiding that prime. Clearing all denominators then gives a system without fixed divisors. Choose rational $\delta>0$ so small that $L-R'+aE$ is ample for $R'$ near $R$ and $0\le a\le\delta$. Every effective rational divisor $M$ of class $R'$ has coefficient at least $\delta$ on $E$. Indeed, if the coefficient is $a<\delta$, add to $M-aE$ a general effective rational representative of the ample divisor $L-M+aE$, avoiding $E$.

In particular $R-\delta E\in C$ by approximation. For big $R$ we also have $\vol(R-\delta E)=\vol(R)$. For nearby big rational classes the fixed multiplicity just proved gives equality of section spaces after multiplication by the fixed section of $k\delta E$ for sufficiently divisible $k$. Pass to the limit by continuity. Thus a minimizer must be movable, since otherwise subtraction strictly decreases $z$ at the same volume. Differentiation along the level of $u$ gives the first assertion below and the wall observation gives the second.
\[
               z=m(z)y_{P(z)},\qquad P(z)\in\M.
\]
Two distinct minimizers would give a segment of classes of volume one between them by concavity, since a larger volume would lower the minimum by rescaling. This contradicts the negative definite tangent Hessian of $u$ at either minimizer by Lemma~\ref{core:le:envelope}. The minimizer is continuous by the same compactness and uniqueness. Conversely $m(y_P)=1$ and $P(y_P)=P$ for $P\in\M$.

Suppose $b(P_i)\to\infty$. Rank one is immediate, so $r\ge2$. Fix $B>B_0$ and choose
\begin{equation}\label{core:eq:drsmall}
                        0<\eta<1/(K'B).
\end{equation}
We may assume $b(P_i)>B$ and $0<\tau(P_i)<\eta$. Set $y_i=y_{P_i}$ and $\alpha_i=\alpha_{P_i}$. Take $y_i,\alpha_i$ linearly independent after a small perturbation. Indeed perturb $y_i$ to an interior dual vector $z$ and replace $P_i$ by $P(z)$. The assignment stays fixed and the derivative has the ray of $z$.

\paragraph{Reaching a fixed level.}
Starting at $y_i$, follow
\[
        z(t)=y_i-t\alpha_i,\qquad
        P_t=P(z(t)),\qquad m_t=m(z(t)).
\]
There is a finite first time $t_*>0$ on the boundary of $C^\vee$, since $\alpha_i(P_i)>0$. Also $z_*=z(t_*)\ne0$ by independence. Before that time
\[
       0<m_t\le z(t)(P_i)=1-t\tau(P_i)\le1 .
\]
We claim that $\alpha_i(P_t)$ reaches $\eta$ while $b(P_t)>B$ and the assignment is still $\alpha_i$.

Indeed, before or at that level there can be no first contact with $b=B$. Up to and including such a contact the assignment stays $\alpha_i$ by local constancy. At a minimizing $E\in\D$ we would have $\alpha_i(E)\le K'\eta B<1$, so $\alpha_i(E)\le0$ by integrality. But then
\[
        B=y_{P_t}(E)=\frac{y_i(E)-t\alpha_i(E)}{m_t}
                              \ge b(P_i)>B .
\]

If the level is never reached, take $0\ne D\in C$ with $z_*(D)=0$. Since $\alpha_i(D)=y_i(D)/t_*>0$, inequality \eqref{core:eq:drdom} on $D$ gives
\[
 m_t\le K'\eta(t_*-t),\qquad
             y_i(P_t)=m_t+t\alpha_i(P_t)\le 1+t_*\eta .
\]
Thus for this fixed $i$ the $P_t$ stay in a compact section of $\{u=1\}$. As $t\uparrow t_*$ a limit point would be killed by the nonzero dual vector $z_*$, impossible since $u$ is zero on the boundary. This proves the claim.

\paragraph{Fixing the functional.}
Write $Q_i$ for the points reached, $t_i$ for their times and $m_i=m_{t_i}$. By \eqref{core:compact}, translate the entire configuration for each $i$ to put $Q_i$ in one compact subset of $\M$. Covectors are transported by the inverse. By the finiteness observation we can pass to a subsequence with one transported covector $\alpha$. Each transported assignment is defined by transporting the map itself, so no equivariance is used. Keeping the notation for the transported points gives
\begin{equation}\label{core:eq:drfix}
             y_{P_i}=m_i y_{Q_i}+t_i\alpha,\qquad
             0<m_i\le1,\quad t_i>0,\quad \alpha(Q_i)=\eta .
\end{equation}
For any fixed $E\in\D$ the left hand side applied to $E$ tends to infinity, while $m_i y_{Q_i}(E)$ is bounded. Thus $\alpha(E)>0$ for every $E\in\D$. Also $t_i\to\infty$. By density of rational rays $\alpha\in C^\vee$. Evaluating at $P_i$ gives $0<\alpha(P_i)\le1/t_i$, so $\alpha$ is on the boundary since $u(P_i)=1$. Hence
\begin{equation}\label{core:eq:drF}
  F=C\cap\ker\alpha\ne\{0\},\qquad F\cap\Lambda=\{0\},\qquad
                         \dim F\le r-2 .
\end{equation}
Here $\dim F$ denotes the dimension of its span. A full dimensional cone in the rational hyperplane $\ker\alpha$ would contain a nonzero lattice point. This already rules out rank two.

\subsection{Compactness and variation of a supporting functional}\label{core:sec:drgroup}

Fix one transported assignment $\widetilde\alpha_P$ and its point $Q=Q_i$ in \eqref{core:eq:drfix}. Let $p=y_Q$ and $W=\operatorname{span}F$. Keep the restriction of the derivative to $W$ fixed up to scale. Consider
\[
 S=\{P\in\M:b(P)>B,\ \widetilde\alpha_P=\alpha,\ \alpha(P)=\eta,\
                       y_P|_W\in\R_{>0}\,p|_W\}.
\]
This contains $Q$. It is closed in $\M$. Indeed each of its points satisfies $b(P)\ge1/(K'\eta)>B$ by \eqref{core:eq:drdom} and the strict positivity of the integral $\alpha$ on $\D$. Local constancy preserves the assignment at a limit, and both restrictions stay strictly positive on $F\setminus0$.

\paragraph{Compactness.}
Take a sequence $P_j\in S$. By \eqref{core:compact} and the finiteness observation for the transported assignment, choose $g_j\in\Gamma$ with $R_j=g_jP_j$ in a compact subset of $\M$ and, after extraction, $\alpha g_j^{-1}$ constant. There is $c\ge1$ with $y_{R_i}\le c y_{R_j}$ on $C$ for all $i,j$ by compactness. Write $y_{P_j}|_W=a_jp|_W$. Order each pair so $a_j\le a_i$. Then $h=g_i^{-1}g_j$ fixes $\alpha$, preserves $F$, and for $v\in F$
\[
 a_i p(hv)=y_{R_i}(g_jv)\le c y_{R_j}(g_jv)=c a_j p(v).
\]
Fix $l>c$ and an integer $q>l+1$. For this $h$ there is $M>0$ with
\[
             p(hv)\le l p(v)+M\alpha(v)\qquad (v\in C).
\]
On the compact section $p=1$ the inequality without the last term holds near $F$, and $\alpha$ is bounded below by a positive constant off that neighborhood.

If $g_i,g_j$ agree modulo $q$, then $N=(h-I)/q$ preserves $\Lambda$. Put $z=p+M\alpha/(l-1)$, so $z h\le l z$ on $C$. The symmetric convex hull of $\{v\in C:z(v)\le1\}$ is a compact unit ball for which $\|h\|\le l$. Thus $\|N\|<1$. Since $N^n$ is integral, $N$ is nilpotent. If $N\ne0$, choose $x\in C^\circ\cap\Lambda$ with $N^kx\ne0$ for the highest nonzero power $k\ge1$. Then $n^{-k}h^nx$ tends to $q^kN^kx/k!\in F$, contradicting \eqref{core:eq:drF}. Thus $g_i=g_j$. Only finitely many $g_j$ occur, proving compactness of $S$.

\paragraph{An extra direction.}
Choose $0\ne D\in F$ and $v\in\ker\alpha\setminus W$, possible by \eqref{core:eq:drF}. Maximize $y_P(v)/y_P(D)$ on $S$. At a maximizer write $y=y_P$ and choose $\lambda$ vanishing on $W$ with $\lambda(v)=1$. For
\[
                     z=y+s\alpha+t\lambda
\]
with $s,t$ small, $P(z)$ stays in the same open patch with $b>B$ and assignment $\alpha$. Also $y_{P(z)}=z/m(z)$ still restricts to a positive multiple of $p$ on $W$.

At $t=0$ the function $s\mapsto\alpha(P(y+s\alpha))$ is strictly decreasing near zero. Indeed the minimizers at two distinct parameters differ, since a common minimizer would make the dual vectors proportional, impossible by evaluation on $D$. Adding the two strict minimizing inequalities gives the assertion. Fix small opposite values of $s$ giving values on opposite sides of $\eta$. This persists for sufficiently small $t>0$. By continuity some intervening $s$ gives equality, so $P(z)\in S$. Yet
\[
     \frac{y_{P(z)}(v)}{y_{P(z)}(D)}=\frac{y(v)+t}{y(D)}>\frac{y(v)}{y(D)} .
\]
This contradiction proves boundedness of $b$ under \inp{B} and \inp{C}.
\subsection{From the minimum to a fundamental domain}\label{core:sec:hull}

Suppose $b(P)\le B$ on $\M$. We now use only the wall facts, Proposition~\ref{core:pr:compact} and the minimization formula for $m(z)$ at the start of Section~\ref{core:sec:drray}. In particular this implication from the bound on $b$ also applies when $K_X\sim0$ and $h^1(\mathcal O_X)=h^2(\mathcal O_X)=0$ on a smooth projective threefold with arbitrary fundamental group. The vanishings persist on all smooth flop models by birational invariance.

Every $y\in C^\vee$ satisfying $y(E)\ge1$ on $\D$ is strictly positive on $C\setminus0$. Otherwise take $0\ne R\in C\cap\ker y$. If $R$ were not movable, the fixed-component argument would give $R-\delta E\in C$ for a prime $E$ and $\delta>0$, contradicting $y(E)\ge1$. Fix $z\in\operatorname{int} C^\vee$ and put $y_\epsilon=y+\epsilon z=m(y_\epsilon)y_{P_\epsilon}$. By \eqref{core:free},
\[
   1\le m(y_\epsilon)b(P_\epsilon)
    \le Bm(y_\epsilon)
    \le B\,\frac{y_\epsilon(R+\epsilon A)}
                    {(3\epsilon^2 A^2R)^{1/3}}\longrightarrow0 ,
\]
a contradiction.

Let $K_0$ be the closed convex hull of $\D$. Its recession cone is $C$, since addition by any element of $\D$ preserves $K_0$ and the cone they generate is dense in $C$. It avoids zero by integral ample degree. Each big ray meets $K_0$, since a sufficiently large multiple of its generator belongs to $E+C$ for any fixed $E\in\D$. At the first point $x$ of contact choose a supporting linear functional $y$ minimized there. It is nonnegative on the recession cone and hence positive at $x$. Scale to $y(x)=1$. By the preceding paragraph it is strictly positive on $C\setminus0$.

Only finitely many $E\in\D$ have $y(E)=1$, and $x$ is in their convex hull. Indeed all larger heights are separated from one by discreteness and compactness of bounded sections. In convex combinations tending to $x$, the total height of terms of larger height therefore tends to zero, also bounding their contribution in norm. Write $x$ as a convex combination of $k\le r$ contacts $E_j$ in this hyperplane. The class $D=\sum_j E_j$ is big since $D-x\in C$. Writing $y=m(y)y_P$, we have
\[
         1/m\le u(D)\le y_P(D)=k b(P)\le rB
\]
with the uniform birationality integer $m$ of Proposition~\ref{core:pr:compact}. In particular $b(P)\ge1/(mr)$. The proposition puts the corresponding points $P$ in a fixed compact subset of $\M$ after translation. There the derivatives $y_P$ are uniformly strictly positive on a fixed unit section of $C$. Thus every translated contact $E_j$ has bounded norm since $y_P(E_j)\le B$ after the same translation.

The finite list of possible translated contacts spans a rational polyhedral cone whose translates cover the big cone. By Looijenga's open-cone criterion \cite[Propositions~3.1 and~3.3]{arXiv-2406.07307} this yields a rational polyhedral fundamental domain on the rational hull of $C$. This is precisely the cone generated by $C\cap\Lambda$. Under \inp{A} it equals $\Eff(X)$. The remaining assertions follow from \cite[Theorem~1.4]{arXiv-2406.07307}.

For clarity, the good-model hypothesis of \cite[Definition~2.4(4)]{arXiv-2406.07307} includes real boundaries. For an effective klt threefold adjoint start with a small projective $\Q$-factorialization if needed, taking the empty extraction set. Run the adjoint program \cite[Corollaries~1.4.3 and~1.4.1]{BCHM}. Effectivity persists and excludes a Mori fiber space. The initial map is crepant and small, and each contracted prime has strict discrepancy improvement. Termination follows by Picard number and \cite[Corollary~1.11(iii)]{BS}. On the final model intersect a small rational box of klt boundaries on the same support with the nef condition. This is a rational polytope \cite[Theorem~2.10.1(2)]{KawPoly}. Write the given adjoint as a convex combination of its rational vertices. Each has a free multiple by corrected log abundance \cite[Theorem~1.1]{KMM}. The product of the corresponding maps for the positive weights realizes the adjoint as the pullback of an ample real class on the image, up to real linear equivalence. \qed

\subsection{Geometric estimates for the three hypotheses}\label{intro:review}

\paragraph{Divisors.}
For \inp{A}, a jet determinant on a projective bundle over a product gives a single fiber monomial by scaling one summand. Thickening a section over the diagonal increases its vanishing order. Proposition~\ref{flat:prop:nef} and Lemma~\ref{flat:lem:eff} turn this into effectivity. For \inp{B}, cut a prime by a general high-degree surface. A very negative self-intersection would force excessive vanishing of the maximal minors of a map of polar forms (Proposition~\ref{flat:prop:surface}). The resulting estimate controls the size of a neighborhood in the movable cone and the trilinear norm of each incident cubic.

\paragraph{Two regimes for the metric.}
At an ample point of $\M$ take the Ricci-flat metric in $P$, of volume $1/6$ and diameter $L$. For bounded $L$, Sections~\ref{ch:pri}--\ref{ch:reallat} approximate $P$ by a rational class of bounded denominator. By \eqref{core:ball} this gives a big integral class of bounded degree. Thus $b(P)\to\infty$ forces $L\to\infty$.

At large diameter the key constraints are on the least harmonic norms $\lambda_2^0$ of nonzero integral two-classes of square zero and $\lambda_3$ of nonzero integral three-classes, always modulo torsion. Proposition~\ref{fc:square} and the Hodge formula give $\lambda_2^0\ge\sqrt{3/2}\,b(P)$. The third Hodge lattice is fixed by Section~\ref{core:sec:compact}. A closed integral $j$-form of bounded norm in length units $s$, supported in a ball of bounded radius in those units, has harmonic norm at most
\[
                    C\,s^{-j}\vol_g(B_s)^{1/2}.
\]
For $j=2$ this tends to zero uniformly in $s$ by Lemma~\ref{reallat:le:small}. For $j=3$ the same argument needs collapse at the test scale.

\paragraph{The fourth length.}
Section~\ref{ch:lengths} selects six lengths
\[
    L=\ell_1\ge\cdots\ge\ell_6>0,\qquad
    \vol_g B_s(x)\asymp\prod_{a=1}^6\min(s,\ell_a).
\]
The comparison holds at all radii simultaneously outside an arbitrarily small fixed volume fraction. Group comparable lengths after taking a subsequence. At a block preceded by $k$ longer lengths the typical limit splits as $\R^k$ times a compact space. Between separated blocks it is Euclidean. For successive blocks $\ell_a\gg\ell_{a+1}$ means $\ell_a/\ell_{a+1}\to\infty$.

The block containing $\ell_3$ has at most two preceding lengths. With two, Section~\ref{ch:frame} gives a translation quotient. With fewer, the period tests in Sections~\ref{ch:five}--\ref{ch:sweep} handle dimensions five and four. In dimension three a horizontal complex line leaves one real direction whose rotation is vertical. Section~\ref{ch:nil} detects the lattice at the next scale through heat integrals. Sections~\ref{ch:cyl3}--\ref{ch:flux3} use periods on polygons to constrain this lattice. Theorem~\ref{gap4:th:gap} assembles the cases and gives
\[
    \ell_4\gg\ell_5,\qquad \ell_5\ell_6\to0 ,
\]
with a $J$-invariant real four-plane at intermediate scales.

\paragraph{The functional.}
A compactly supported bump in four coordinates pairs with divisors to give an integral covector. Section~\ref{ch:dominant} chooses a scale continuously from ball volumes, compares the covectors at different centers along segments and fixes their sign by positivity. At a rational wall both small resolutions use the same class on the metric completion of the contraction. Local finiteness extends the comparison to all internal walls. The resulting evaluation $\tau$ is comparable to $\ell_5\ell_6$ and controls the diameter, as required in \inp{C}.
\par\endgroup

\part{Divisor degrees and harmonic norms}\label{part:I}

\section{Prime divisors and nonvanishing}\label{ch:flat}

\begingroup
\newcommand{\PP}{\mathbb P}
\newcommand{\OOm}{\Omega^1}
\newcommand{\cI}{\mathcal I}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\HH}{\mathrm H}

\subsection{Symmetric differentials of small degree}\label{flat:sec:high}\label{flat:S2}

Let $X$ be a smooth simply connected complex projective threefold with $K_X\sim0$. Our first goal is the prime divisor estimate stated as hypothesis~\textbf{B} in Section~\ref{core:sec:inputs}. In proving it we allow $X$ to vary. For effectivity we adapt the projective bundle construction of \cite{OAI} to a jet determinant in characteristic zero. The bundle $\PP(E)$ parametrizes one-dimensional quotients, and $\xi_E$ denotes the tautological class.

Fix an ample $P$ with $P^3=1$, and write $b=b(P)$ as in Section~\ref{ch:intro}. Until the prime estimate is proved, take $P$ on a rational ray. This is sufficient by continuity of $b$ and the strict inequalities for any proposed violation, tested on its given prime. All tensor exponents clear the relevant denominators. Write
\[
 E=\OOm_X,\qquad
 \tau_E=\inf\{t/m:\ m\ge1,\ t>0,\ tP\text{ Cartier},\
                      \HH^0(X,\Sym^m E(tP))\ne0\}.
\]

\begin{lemma}\label{flat:T2}\label{flat:lem:coeff}
For $E=\OOm_X$ or its dual, if a nonzero section of \(\Sym^d E\otimes B\) exists for \(d>0\) and a line bundle \(B\), then \(B\) is pseudo-effective and numerically nonzero. In particular \(P^2B\ge b(P)\).
\end{lemma}

\begin{proof}
On any smooth marked model $Y$ the section extends from the common open set by Hartogs, since the complements have codimension at least two. Thus $B_Y^{-1}$ injects into the corresponding symmetric power on $Y$. For every ample $P$ on $Y$ the Ricci-flat metric \cite{Yau} induces a Hermitian--Einstein metric of slope zero on this bundle. Semistability gives $P^2B_Y\ge0$. By continuity $y_P(B)\ge0$ throughout $\mathcal M$. The minimization formula at the start of Section~\ref{core:sec:drray} now gives $B\in C$ by duality.

If $B$ were numerically trivial it would be trivial by simple connectivity. Bochner would give a nonzero invariant in a positive symmetric power of the standard representation of $\SU(3)$ or its dual, impossible since $X$ has full $\SU(3)$ holonomy \cite{Bea,Yau}.
\end{proof}

Choose a fixed smooth flag \(X\supset S\supset C\) cut by two general members of \(|lP|\) with \(l\) sufficiently large and divisible, so \(E|_C\) is semistable of degree zero. The cotangent bundle has slope zero and is semistable by the Hermitian--Einstein metric induced by a Ricci-flat metric \cite{Yau}. Apply the restriction theorem \cite[(1.1)--(1.2)]{Fle} with a fixed very ample polarization on the ray of $P$. Only the restriction of $E$ itself is needed.

On \(C\) tensor operations preserve semistability in characteristic zero, as does finite pullback. In particular \(\xi_E\) is nef on $\PP_C(E|_C)$.

\begin{lemma}\label{flat:T3}\label{flat:lem:vol}
One has $\tau_{\OOm_X}\le4$.
\end{lemma}

\begin{proof}
Put \(r_j=\binom{j+2}{2}\). Repeated restriction to the flag and the bound by evaluation at one more point than the slope on \(C\) give
\[
 h^0(X,\Sym^j E(nP))\le r_j\big(n^3/6+O(n^2+1)\big)
\]
for \(n\ge0\) with \(nP\) integral, uniformly in \(j\). In fact the summands on \(C\) before summation are bounded by
\((i+1)r_j((n-il)l^2+1)\) for \(0\le i\le n/l\), and vanish above this range. At each stage sufficiently negative twists have no sections by restriction to the moving curves of the flag.

Apply the estimate to the conormal filtration of the diagonal of \(X\times X\). Take \(nP\) a large multiple of the fixed polarization and \(m=\lfloor n/(2+\gamma)\rfloor\) for \(\gamma>0\). Imposing order \(m\) on \(\OO(nP)\boxtimes\OO(nP)\) costs at most
\[
 \sum_{j<m}r_j\big((2n)^3/6+O(n^2)\big)
   = \frac{8 n^6}{36(2+\gamma)^3}+O(n^5),
\]
whereas the space of sections has dimension \(n^6/36+O(n^5)\). The first nonzero normal coefficient of a surviving section gives a section of \(\Sym^j\OOm_X(2nP)\) with \(j\ge m\). Let \(\gamma\) decrease to zero.

\end{proof}

\subsubsection{Point multiplicity on the generic plane}
Assume $b\ge 2^{19}$. By Lemma~\ref{flat:lem:vol} take one nonzero $F\in H^0(X,\Sym^m E(tP))$ with $t/m<a'=401/100$. Replace it by a power to have $200\mid m$.

Each factor of its plane form on the geometric generic fiber has multiplicity at most \(k=\lfloor t/b\rfloor\). Indeed, a horizontal prime has class \(j\xi_E+B\) with \(j>0\) and \(P^2B\ge b\) by Lemma~\ref{flat:lem:coeff}. Other components are vertical and have nonnegative base degree. Geometric generic factors are separable, and distinct primes have no common such factor.

For a closed point of the generic plane let \(W\) be its closure and \(W_C\) the cut over the general flag curve. Then
\begin{equation}\label{flat:eq:norm}
                       \xi_E W_C\ge b l^2 .
\end{equation}
On the normalization of \(W\) the projection is finite flat of degree \(d\) off codimension two in \(X\). Indeed a positive-dimensional fiber over the generic point of a divisor would give a proper subset of dimension at least three, and finite torsion-free modules over a discrete valuation ring are free. Take the norm of the quotient to \(\OO(1)\). This gives a nonzero map \(\Sym^d E\to B\), with \(B\) the norm line. It is obtained by taking the determinant of multiplication by the image of a vector. Both extend across codimension two on the smooth base. On \(C\), chosen to avoid the exceptional set, \(\deg B|_C=\xi_E W_C\). Apply Lemma~\ref{flat:lem:coeff}.

Let \(h\) be the largest point multiplicity on the geometric generic plane and choose \(W\) from a point attaining it. The order-\(k\) polar forms have no common curve. By Euler's homogeneous identity any common irreducible factor would divide every lower derivative, contradicting the multiplicity bound at its general smooth point. Realize all polars over \(C\) by contracting with sections of \(\Sym^k E^\vee|_C\otimes B_0\), where \(\deg B_0=2g(C)+1\). This bundle is generated by semistability and duality. The polar system on the threefold over \(C\) has class
\((m-k)\xi_E+tP+B_0\). Its only fixed divisors can be whole fibers by the generic assertion, which holds on an open set. Remove them. Two general members then intersect properly, with multiplicity at least \((h-k)_+^2\) along each generic branch of \(W_C\). To see the order along the branch, use coordinates centered on the moving point over an étale open set. All lower fiber coefficients vanish identically there. Intersect with the nef class \(\xi_E\), whose cube over \(C\) is zero. This yields
\[
   (h-k)_+^2 b l^2\le 2(m-k)(t l^2+2g(C)+1).
\]
Apply this to powers of $F$ with $l,g(C)$ fixed, varying the flag in an open set. The ratio $h/m$ is unchanged. Since $k/m\le a'/b$ the resulting bound is
\[
        h/m\le a'/b+\sqrt{2a'/b}<1/200 .
\]

\subsection{The conormal on one general curve}\label{flat:sec:prime}

\begin{proposition}\label{flat:prop:surface}
If $b(P)>2^{19}$ and $B$ is a prime divisor, then

\begin{equation}\label{flat:eq:prime}
                 PB^2\ge -10P^2 B .
\end{equation}
\end{proposition}
\begin{proof}
On a rational ray suppose $-PB^2>10P^2 B$. Put $c=m/200$, $p=m-c$, $D=3p-2$. Contraction with $F$ followed by multiplication gives
\[
    \Phi:\Sym^c E^\vee\otimes\Sym^{D-p}E\longrightarrow\Sym^D E(tP).
\]
It is generically surjective. The order-$c$ polars have no common zero on the geometric generic plane by $h<c$ and Euler's identity. Take three linear combinations with no common zero by successive dimension cuts. Their Koszul complex twisted by $D$ gives surjectivity in degree $D$ since $H^1(\OO(D-2p))=H^2(\OO(-2))=0$ on the plane.

Let $\Delta$ be the common divisorial part of the maximal minors and $R=\binom{D+2}2$. The $R$th exterior power of the source maps nontrivially to $\OO_X(RtP-\Delta)$ since $\det E$ is trivial. Restrict to a general flag curve as above. The exterior power is semistable of degree zero, so
\[
                    b\mult_B\Delta\le P^2\Delta\le Rt .
\]

Cut $B$ with a sufficiently high general multiple $lP$ after fixing $\Phi$. Write $\gamma:\bar C\to X$ for the normalization of the resulting integral curve, $d=lP^2B$. The conormal map from $\gamma^*\OO_X(-B)$ to $\gamma^*E$ is generically injective and its source has degree $-lPB^2>10d$. Hence $\mu_{\max}(\gamma^*E)>10d$. Write $Q$ for the last semistable quotient of $\gamma^*E$, of slope $-s$, and $U$ for its kernel. Since the rank is three and the total degree is zero, the other two slopes counted with multiplicity are at least $-s$, so $\mu_{\max}(\gamma^*E)\le2s$ and $s>5d$.

Put $\ell=13m/200$ and $G=\Sym^m E(tP)$. At a center on $\bar C$, take the Taylor expansion of $F$ on $X$. In Taylor degree $k$ give a coefficient using $j$ factors from $U$ weight $k+j$, in an adapted frame at the center. Vanishing in all weights below $\ell$ is intrinsic. Losing a kernel factor in a change of frame costs at least one Taylor degree. To formalize this, filter the bundle $\gamma^*\mathcal P^{\ell-1}_X(G)$ of pulled-back principal parts by weight, then by increasing Taylor degree within each weight. A frame on the pulled-back bundle at the centers can be extended over the truncated diagonal locally on $\bar C$, for example by changing a frame on $X$ using the base parameter. The graded pieces for $k+j<\ell$ are
\[
     \Sym^k\gamma^*\OOm_X\otimes\Sym^j U
                 \otimes\Sym^{m-j}Q\otimes\gamma^*\OO_X(tP).
\]
Their maximum slopes are at most
\[
                     (2k+3j-m)s+td<0
\]
by the slope filtration and semistability of tensor products in characteristic zero. The strict inequality uses $39/200+401/500<1$. Successively projecting to the lowest remaining graded piece shows that all terms of $F$ have weight at least $\ell$.

Contraction can remove at most $c$ kernel factors and multiplication cannot lower the weight. Thus in any local column of $\Phi$ the rows with $j$ kernel factors have order at least $H-j$, where $H=\ell-c=3m/50$. There are at least $j+1$ such rows for $0\le j<H$ since the two ranks are one and two in some order and $H<D/2$. At a general point of the cut the order of the ideal of minors equals $\mult_B\Delta$, since the residual ideal has codimension at least two. Every maximal minor uses every row. Hence
\[
 b\binom{H+2}{3}
   = b\sum_{j=0}^{H-1}(j+1)(H-j)
   \le b\mult_B\Delta\le Rt\le \frac{9m^2}2\frac{401m}{100}.
\]
Using $\binom{H+2}3\ge H^3/6$ gives $b\le501250<2^{19}$, a contradiction. Approximation gives the real case.

\end{proof}

\subsection{Moving components of jet kernels}\label{flat:sec:jets}\label{flat:S7}

We give a jet argument at a moving point. Seshadri constants are taken at smooth points.

\begin{lemma}\label{flat:T15}\label{flat:lem:jets}
Let \(M\) be smooth projective of dimension \(n\ge2\) and \(H\) an ample rational divisor. Let \(t>0\) be rational with \(H^n>(nt)^n\). Suppose \(\eps(H;x)\le t\) at very general points. For a sufficiently large divisible \(k\) there is a covering family of integral \(V\subset M\), \(1\le f=\dim V<n\), each a component of the base locus of a nonzero subseries of \(|kH|\) with generic order at least \(kt\) along \(V\). For such a member, writing \(a\colon U\to V\) for a resolution,
\begin{align}
                 H^f V&\le H^n/t^{n-f}, \label{flat:eq:deg}\\
 K_U\,a^*N_1\cdots a^*N_{f-1}
 &\le \big(K_M+(n-f)H/t\big)|_V\,N_1\cdots N_{f-1}\label{flat:eq:adj}
\end{align}
for nef classes \(N_i\) on \(V\).

\end{lemma}

\begin{proof}
Choose a rational $t'>t$ with $H^n>(nt')^n$. Following \cite[\S4, Lemmas~4.4--4.6]{OAI}, take the spaces $U_j(x)$ of sections vanishing to order at least $jkt'$ at the moving mark $x$, for $j=1,\ldots,n$. All are nonzero by asymptotic Riemann--Roch and the jet count. The first base locus contains a curve through a very general mark. Indeed there is such a curve with degree divided by multiplicity below $t'$, forcing every section of $U_1(x)$ to vanish along it. On the open set where the kernels are bundles the dimensions at the mark are constructible. At the geometric generic mark the nested base loci therefore have a common component through the mark for two consecutive indices, by repetition of a dimension between one and \(n-1\). Spread this component over a generically finite cover of the mark space, étale after shrinking. Its incidence dominates the evaluation space since the members contain the marks.

In local coordinates write a frame of sections of the higher kernel as \(u(x,y)\) with evaluation variable \(y\). Every mark derivative of order at most \(kt\) belongs at fixed mark to the lower kernel by differentiation along the moving diagonal. These derivatives vanish on the incidence. At a general smooth point of the incidence every \(y\)-direction lifts to its tangent space by generic smoothness. Differentiating the vanishing identities along such lifts gives vanishing of all mixed derivatives of total order at most \(kt\), by induction on the number of evaluation derivatives. Terms from the mark component of a lift have one fewer evaluation derivative. This proves the claimed generic order.

For \eqref{flat:eq:deg}, intersect \(n-f\) general members successively, dropping components in the base locus before further intersection. No component discarded contains \(V\), since \(V\) is a base component and the intermediate dimensions are larger. The multiplicity at its generic point is at least \((kt)^{n-f}\) by the local intersection inequality in a regular local ring. Pair with \(H^f\). For \eqref{flat:eq:adj} the generic log canonical threshold of the base ideal at \(V\) is at most \((n-f)/(kt)\) by blowing up the generic smooth center. The ideal there is primary to the maximal ideal, so a place computing the threshold centers on \(V\). Average sufficiently many general members with this total coefficient. A log resolution and Bertini give a pair log canonical at the generic point with \(V\) a non-klt center. Apply Hacon--Jiang \cite[Theorem 2.6]{HJ} on the normalization. The effective boundary has nonnegative pairing with the nef product, and resolution-exceptional divisors pair to zero by projection. This proves \eqref{flat:eq:adj}.
\end{proof}

The degree bound works on any smooth ambient slice on which the restricted system has the indicated component and order. At a general point of $V$ the base support is locally $V$, and the ideal lies in $\cI_V^{kt}$. Restricting to a smooth slice where the local intersection with $V$ has a component $F$ of positive codimension in the slice at this point gives a nonzero system with generic order at least $kt$ along $F$.

\Needspace{5\baselineskip}
\subsection{A jet determinant in characteristic zero}\label{flat:sec:det}\label{flat:S9}

We give a comparison motivated by \cite[\S6]{OAI}. It uses ordinary jets throughout. The choice of columns for the determinant will allow us to estimate its order from just the two base factors.

Let $W$ be a smooth connected complex projective variety of dimension $n\ge1$. Let $L$ be an integral Cartier divisor, $B$ a rational Cartier divisor, and $q$ a positive integer. On
\[
 Z_W=\PP_{W\times W}\big(\OO(L_1)\oplus\OO(L_2)\big),
 \qquad F=B_1+B_2+qM
\]
use the quotient convention, with $M$ the tautological class and subscripts denoting the two factors. The two coordinate sections of this bundle are called the axes. Put $d=2n+1$. For $k\ge1$ integral with $kB$ Cartier and integers $m,v\ge1$ put
\[
 R=\binom{m+d}{d},\quad \theta=\frac{m}{(d+1)k},\qquad
 J_{m,v}=\sum_{i=0}^{m+v-1}(m+v-i)\,
 h^0\big(W,\Sym^i\OOm_W\otimes\OO(k(2B+qL))\big).
\]
To generate $m$-jets means to surject onto the local quotient by the $(m+1)$-st power of the maximal ideal, with the indicated line bundle as coefficient.

\begin{lemma}[An ordinary jet determinant]\label{flat:T20}\label{jet:compare}
Suppose that $kF$ generates $m$-jets at some point off the axes. Then there are rational numbers $\lambda_1,\lambda_2\ge\theta$ with $\lambda_1+\lambda_2=q$ and a nonzero section
\[
 \sigma\in H^0(W\times W,Q_1\boxtimes Q_2),\qquad
 Q_i=\OO_W\big(kR(B+\theta K_W+\lambda_i L)\big)
\]
such that at \emph{every} $x\in W$,
\begin{equation}\label{jet:lower}
              \ord_{(x,x)}\sigma\ge v(R-J_{m,v}).
\end{equation}
The divisors defining $Q_i$ have integral coefficients. Each left hand side is at most the sum of the maximum orders of sections of $Q_1,Q_2$ at $x$.
\end{lemma}
\begin{proof}
Scale one summand of the bundle by $\C^\times$. From an eigenbasis of the full section space choose $R$ sections whose $m$-jets are independent at the specified point. Wedge these jets. The resulting nonzero eigensection belongs to the determinant of the principal parts bundle $\mathcal P^m(kF)$. By the filtration with terms $\Sym^j\OOm_{Z_W}\otimes\OO(kF)$ for $0\le j\le m$, the determinant has class
\[
 kR F+cK_{Z_W},\qquad
 c=\sum_{j=1}^m\binom{j+d-1}{d}=\binom{m+d}{d+1}=kR\theta .
\]
Indeed symmetry gives each of the $d$ variables the same total exponent in degree $j$. The canonical class is
\[
 K_{Z_W}=-2M+(K_W+L)_1+(K_W+L)_2 .
\]
The degree in the fiber is therefore $b=kRq-2c\ge0$. After pushforward, its $b+1$ monomials have distinct weights. The canonical linearization can shift all weights by one common character, which does not change this decomposition. Thus the determinant has a single fiber monomial of bidegree $(b_1,b_2)$, $b_1+b_2=b$. Its coefficient is the claimed section $\sigma$, with $\lambda_i=(c+b_i)/(kR)$. Around any point off the axes this monomial is a unit in local frames.

Over the diagonal take the section $T\simeq W$ given by addition $L\oplus L\to L$. It avoids the axes. The inverse image of the diagonal is $W\times\PP^1$ with $T$ constant in the second factor. Thus
\[
 0\longrightarrow\OOm_W\longrightarrow N^*_{T/Z_W}
                          \longrightarrow\OO_W\longrightarrow0 .
\]
As $T$ is regularly embedded, the restriction of $\OO(kF)$ to $\OO_{Z_W}/\mathcal I_T^{m+v}$ has a filtration with pieces
\[
 \Sym^i\OOm_W\otimes\OO(k(2B+qL)),\qquad
                         0\le i\le j<m+v .
\]
Here $j$ indexes the power of the ideal and $i$ comes from filtering the $j$-th symmetric power of the conormal bundle. Hence the dimension of sections on this thickening is at most $J_{m,v}$.

By a constant change of the $R$ chosen sections we can make at least $R-J_{m,v}$ vanish to order $m+v$ along $T$. The determinant changes only by a nonzero scalar. All Taylor coefficients through degree $m$ of each such column belong to $\mathcal I_T^v$, since each derivative costs at most one ideal power. This proves \eqref{jet:lower} because at the point over $(x,x)$ the monomial is a unit and smooth pullback preserves point orders.

Finally take bases of sections of the $Q_i$ adapted to their vanishing orders at $x$. Leading forms are independent within each order, so the tensor products of leading forms are independent within each bidegree. Different bidegrees in disjoint parameters cannot cancel. The last assertion follows by K\"unneth.
\end{proof}

\subsection{Semiampleness of nef line bundles}\label{flat:sec:nef}\label{flat:S11}

To identify the rational hull of the pseudo-effective cone with the effective cone, we need nonvanishing. The following threefold argument adapts \cite{OAI} using the jet kernels and determinant constructed above. It is independent of the prime divisor estimate.

\begin{proposition}\label{flat:T24}\label{flat:prop:nef}
On a smooth simply connected complex projective threefold \(X\) with \(K_X\sim0\), every nef Cartier divisor \(L\) is semiample.
\end{proposition}

Numerical triviality is clear by simple connectivity and bigness by base point freeness. If the nef reduction has dimension one or two, apply Chaudhuri \cite[Corollary~3(1) and the sentence following Corollary~3]{Ch} with \(K_X=0\), using \cite[Corollary~C]{arXiv-1808.00438} in dimension two. Numerical semiampleness is enough since numerical equivalence implies rational linear equivalence on \(X\). It remains to exclude a non-big nef class of maximal nef dimension. Thus for a contradiction assume
\begin{equation}\label{flat:eq:maxnef}
 L\not\equiv0,\qquad L^3=0,\qquad
             LC>0\ \text{on all curves through very general points}.
\end{equation}
Fix an integral very ample \(A\). Put \(\nu=\max\{i:L^i A^{3-i}>0\}\in\{1,2\}\) and \(\ell(B)=L^\nu A^{2-\nu} B\).

\begin{lemma}\label{flat:T25}\label{flat:lem:list}
Under \eqref{flat:eq:maxnef}, the primes with \(\ell(B)=0\) form a finite list \(\mathcal B\). Their real span does not contain \(L\).
\end{lemma}

\begin{proof}
Such a prime cannot move in a covering family. Otherwise let \(T\) be the minimal resolution of the normalization of a general member \(B\), and \(M=L|_T\) by pullback. On curves through very general points of \(T\) the class \(M\) has positive degree. Indeed a very general member is contained in none of the countably many exceptional closed sets on \(X\), so the same property holds on its resolution away from their inverse images and the exceptional locus. Also \(T\) is non-uniruled by non-uniruledness of \(X\). For \(\nu=1\) the identity \(LAB=0\) would give \(M\equiv0\) by Hodge index. For \(\nu=2\), \(M^2=0\), and \(LB^2\le0\) by the index theorem for \(Luv\). In this form \(L\) is isotropic outside the radical, since \(L^2A>0\), and \(B\) is orthogonal to it. The opposite inequality follows by using two distinct members. Thus \(K_T M\le LB^2=0\) by the conductor formula. Indeed, for $h:T\to B$ one has $h^*K_B=K_T+G$, $G\ge0$. Finite duality gives the effective conductor on the normalization. Its strict transform added to $K_T$ is nef on exceptional curves by minimality and adjunction, so the negativity lemma gives the formula. Now use $K_B=B|_B$.

On the minimal surface \(T_0\) the canonical divisor is nef. Its pullback and all exceptional components in the canonical divisor formula must therefore be orthogonal to \(M\). This descends \(M\) numerically to a nef \(M_0\) on \(T_0\). If \(K_{T_0}\not\equiv0\), Hodge index gives proportionality to \(M_0\), which contradicts the very general point condition by surface abundance. If \(K_{T_0}\equiv0\), numerical semiampleness on surfaces \cite[Corollary C]{arXiv-1808.00438} gives the same contradiction.

It follows that every nonzero effective integral divisor in \(\ker\ell\) has Iitaka dimension zero. A positive-dimensional linear system would have a moving part giving a covering family of primes of degree zero. Any dependence among the classes would give a rational dependence, and after clearing denominators two distinct linearly equivalent effective divisors supported on them. This proves finiteness. If \(L\) lay in their span it would be a rational combination. Run a klt threefold log minimal model program for a sufficiently small positive rational multiple of the reduced sum. The adjoint is effective up to rational linear equivalence. Existence of flips, termination and abundance \cite[Corollary~1.4.1]{BCHM}, \cite[Corollary~1.11(iii)]{BS}, \cite[Theorem~1.1]{KMM} yield a semiample adjoint of Iitaka dimension zero, since the program preserves the log pluricanonical sections. A nowhere zero canonical form on \(X\) has trivial divisor on the endpoint since the program extracts no divisors. Hence the entire sum is contracted. On a common resolution the pullback of \(L\) is numerically a signed exceptional divisor over the endpoint. It is nef, hence this signed divisor is nonpositive by negativity. Pairing with the square of a pulled-back ample class from \(X\) is a contradiction.
\end{proof}

\subsubsection{Two copies with a nef line twist}

Fix a rational \(0<\lambda<10^{-5}\). Choose rational ample \(P=rL+sA\) with \(r\to\infty\), \(s>0\) and \(\lambda^3<P^3<2\lambda^3\). In this section \(P\) is not normalized to cube one. Then \(s\asymp r^{-\nu/(3-\nu)}\), and uniformly on curves through a very general point and primes outside \(\mathcal B\),
\[
                 PC\ge r,\qquad P^2 B\ge r^\nu s^{2-\nu}\longrightarrow\infty
\]
by integrality. On \(Z_L=\PP_{X\times X}(\OO(L_1)\oplus\OO(L_2))\) write \(M\) for the tautological class. Put \(H=P_1+P_2+q M\), where \(q\) is a fixed integer so large that \(140q\lambda^6> (7\cdot8)^7\), and take \(r>q\). Then \(M\) is nef, \(H\) is ample, and \(H^7\) is bounded above independently of \(r\) and exceeds \((7\cdot8)^7\). In fact the term linear in \(q\) is \(140q(P^3)^2\), and in the other terms use
\(\pi_*M^{1+j}=\sum_{a+b=j} L_1^a L_2^b\) and \(qL\le P\) in nef order.

\begin{lemma}\label{flat:T26}\label{flat:lem:linejets}
Assume \eqref{flat:eq:maxnef} and fix $\lambda,q$ as above. For all sufficiently large \(r\) one has \(\eps(H;z)>8\) at very general \(z\in Z_L\).
\end{lemma}

\begin{proof}
Here and on $X$ the Seshadri constant has a single very general value, by the countably many families of pointed curves stratified by degree and multiplicity. If the assertion fails, apply Lemma~\ref{flat:lem:jets} with \(t=8\). Fix an irreducible incidence component dominating $Z_L$. Take a very general pair $(V,z)$ in it. Both images of $z$ in $X$ are very general, and $z$ is off the axes. For each projection of $V$ to its image in a factor $X$, use the component $F$ of the fiber through $z$. We can impose the general fiber and local restriction conditions for both projections at once, since $z$ is general on $V$. If $0<d=\dim F<4$, restriction to the corresponding ambient fiber gives
\[
 H_0^d F\le H_0^4/8^{4-d}\le H_0^4\le15qP^3<q,
\]
in the ambient \(Z_0=\PP_X(\OO\oplus\OO(L))\), where \(H_0=P+qM_0\). Here we used the observation following Lemma~\ref{flat:lem:jets} and the projective bundle formula. If \(F\) is generically finite over a curve or surface in the other copy of \(X\), the projection lower bound diverges. If it fills the bundle over its image \(W\), use the lower bound \(dqP^{d-1}W\), also excluding a point.

The remaining possibility is a multisection over \(X\) of degree \(a>0\). Intersect with the two axes and push to \(X\) to obtain effective divisors \(B_1,B_2\) differing numerically by \(\pm aL\). Each axis \(S\) has \(H_0-qS\) nef, so
\[
              qP^2 B_i\le qH_0^2 S F\le H_0^3 F .
\]
Both divisors must be supported on \(\mathcal B\), contrary to Lemma~\ref{flat:lem:list}. Both fiber dimensions are thus zero or four. A full fiber for one projection forces the other dimension to be between one and three. Therefore both projections are generically finite, and the degree bound for \(V\) excludes dimensions one and two. Thus \(V\) is a threefold dominating both copies.

On a resolution \(U\) write \(f_i\colon U\to X\) for the maps. Their degrees are bounded by \(H^3V/P^3\), and their ramification divisors \(J_i\sim K_U\) are effective. Since \(K_{Z_L}\) is minus the two axes, \eqref{flat:eq:adj} yields
\[
        P^2(f_i)_*J_i\le H^2J_i\le 4H^3V .
\]
Thus each finite normal Stein cover is unramified off \(\bigcup\mathcal B\), by purity. There are finitely many possibilities over \(X\), by finite generation of the fundamental group of the complement, the Riemann existence theorem and uniqueness of normalization.

For any realized pair of these covers, choose a common smooth birational model. It is non-uniruled since it dominates \(X\) generically finitely. By Hanamura's theorem in the form \cite[Theorem 3.8]{arXiv-1509.00271}, on a suitable smooth model its birational group is a countable union of cosets of an abelian variety acting regularly. Indeed the birational group scheme on that model has open identity component, and countably many components suffice since graphs are parametrized in the countable union of Hilbert schemes indexed by Hilbert polynomials. If the abelian variety has no dense orbit, the closure of the graphs from a single coset has dimension at most five, also after projection to \(X\times X\). Indeed vary the second coordinate in an orbit of dimension at most two on the open sets of definition and take closures. Each individual graph is the closure of that part. Countably many such closed subsets cannot cover an open set of \(X\times X\). Dominance of evaluation thus forces some realized model to have a dense orbit. An orbit of an abelian variety is a quotient abelian variety. In particular the corresponding \(U\) is birational to an abelian threefold \(T\).

Resolve further to obtain \(a\colon U\to T\). Write \(M_1=f_1^*L,\ N=a_*M_1\). The class \(N\) is pseudo-effective, hence nef on \(T\). It is big. Otherwise the connected kernel of the homomorphism defined by this line bundle on the abelian variety is positive-dimensional, and \(N\) is numerically trivial on its translates. The exceptional image has codimension at least two also on a general translate, by the fiber dimension theorem for the quotient by the connected kernel. Through a very general point of this translate take a curve avoiding that image, by general complete intersections or by taking the translate itself in dimension one. Its strict transform has zero \(M_1\)-degree, contrary to \eqref{flat:eq:maxnef} and generic finiteness.

Every \(a\)-exceptional prime occurs in \(J_1\), since \(K_T\sim0\), \(h^0(K_U)=1\) and discrepancies over the smooth \(T\) are positive. Thus \(M_1^\nu (f_1^*A)^{2-\nu}\) pairs to zero with each such prime by the branch bound and the definition of \(\mathcal B\). Replacing \(a^*N\) by \(M_1\) modulo these primes gives
\[
              M_1^\nu (f_1^*A)^{2-\nu} a^*N=0 .
\]
This is impossible since \(a^*N\) is big and the product of the other two nef factors is numerically nonzero, as tested by \(f_1^*A\).
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{flat:prop:nef}]
For large $r$, $\eps(P;x)>\lambda/3$ at a very general point of $X$. Otherwise apply Lemma~\ref{flat:lem:jets} again, on $X$ with $t=\lambda/3$ since $P^3>\lambda^3$. The resulting covering curves or surfaces would have bounded $P$-degree by \eqref{flat:eq:deg}, contrary to the lower bounds outside $\mathcal B$. Use the ample class \(\rho^*P-(\lambda/4)J\) on the point blowup. By Lemma~\ref{flat:lem:linejets} the system of $kH$ generates $4k$-jets off the axes at a very general mark for sufficiently divisible $k$, since on the point blowup the pullback of $H$ minus four times the exceptional divisor is ample. Use Serre vanishing with one additional negative exceptional twist.

Apply Lemma~\ref{jet:compare} to $W=X$, $B=P$, the given $L$, $m=4k$ and $v=k$. Then $\theta=1/2$, $K_X=0$. Fix a general flag cut by two members of $|\ell P|$ for $\ell$ sufficiently large and divisible. On its curve $C$ the symmetric powers of $\OOm_X$ are semistable of degree zero. At total restriction order $a$ their twisted slope is bounded by
\[
        (k(2P+qL)-a\ell P)\cdot C\le (3k-a\ell)\ell^2P^3
\]
since $P-qL$ is nef. The summands vanish for $a>3k/\ell$. Summing the slope bound plus one with multiplicity $a+1$ and the corresponding ranks as in Lemma~\ref{flat:lem:vol} gives
\[
 J_{4k,k}\le \binom{5k+3}{4}\left(\frac{27P^3}{6}k^3+O(k^2)\right)
                      <\tfrac14\binom{4k+7}{7}
\]
for large $k$, since $P^3<2\lambda^3$ and $\lambda<10^{-5}$. Here the binomial counts the total rank, using $\sum_{i<b}(b-i)\binom{i+2}{2}=\binom{b+3}{4}$. The factor $P^3$ in the flag estimate accounts for the change of normalization.

Each determinant factor has class $kR(P+\lambda_i L)$ with $0\le\lambda_i\le q$. Pair the strict transform of a section divisor with the square of the ample class on the blowup at $x$. Its order divided by $kR$ is at most $2P^3/(\lambda/4)^2<64\lambda$. The two orders together contradict \eqref{jet:lower}, which gives more than $3kR/4$ at $(x,x)$. This excludes \eqref{flat:eq:maxnef}.
\end{proof}

\subsection{Rational pseudo-effective classes in dimension three}\label{flat:sec:decomp}\label{flat:S12}

Let $\rho$ be the Picard number. We use the common divisor lattice and closed movable cone of the marked models in Section~\ref{ch:intro}. The next lemma bounds the denominators of the negative part in terms of $\rho$.

\begin{lemma}\label{flat:T27}\label{flat:lem:big}
For any big integral $D$ there is $1\le d\le 3^{\rho-1}$ such that $dN_\sigma(D)$ is integral, supported on at most $\rho-1$ primes, and $dP_\sigma(D)$ lies in the closed movable cone.

\end{lemma}

\begin{proof}
Run a klt program for a small positive multiple of an effective rational representative of $D$ to a $\Q$-factorial model $Z$ where $D_Z$ is nef \cite{BCHM}. The canonical form has zero divisor on $Z$ and effective divisor on a resolution, so $Z$ is canonical. A crepant $\Q$-factorial terminalization $f:Y\to Z$ is a smooth flop model of $X$ \cite{BCHM,arXiv-0704.1013,Kollar}. The discrepancy inequality on a common resolution gives, on pushing to $Y$,
\[
                   D_Y=f^*D_Z+N,\qquad N\ge0\ \text{exceptional}.
\]

Let \(E_1,\dots,E_k\) be the exceptional primes. For a very ample \(A\) on \(Y\), \(f^*f_*A-A=\sum b_iE_i\) is effective by negativity and relatively anti-ample. For each \(i\) a general contracted member \(C_i\) of a covering family on \(E_i\) then has \(E_i C_i<0\), \(b_i>0\), and \(E_j C_i\ge0\) for \(j\ne i\). One can choose \(-E_i C_i\le3\). Indeed on the minimal resolution of the normalization of \(E_i\) one has \(\pi^*K_{E_i}=K_T+G,\ G\ge0\) as in the proof of Lemma~\ref{flat:lem:list}. For a curve center take a general fiber after Stein factorization on \(T\), of \(K_T\)-degree at least \(-2\). For a point center \(K_T\) has negative intersection with an ample class by testing on a general very ample curve on \(T\), so \(T\) has Kodaira dimension \(-\infty\). Use the strict transform of a general ruling fiber or of a general line on a minimal model. Their \(K_T\)-degrees are \(-2\) or \(-3\). They avoid the blowup centers and are not contained in \(G\).

The matrix \(R=(-E_j C_i)_{ij}\) has nonpositive off-diagonal entries and \(Rb>0\). Conjugating by the diagonal of \(b_i\) gives positive row sums. Eliminating the first column preserves these signs and positive row sums in the Schur complement and can only decrease the remaining diagonal entries. The product of pivots gives
\[
           1\le d=\det R\le\prod_i R_{ii}\le 3^k,\qquad k\le\rho-1,
\]
where invertibility gives independence modulo pullbacks. Take $d=1$ if $k=0$. Intersecting with the $C_i$ and using Cramer's rule gives $dN$ integral. This is the entire asymptotic fixed part of $dD_Y$. Indeed $D_Z$ is semiample by base point freeness on $Z$, which has canonical singularities and $K_Z\sim0$, since $D_Z$ is nef and big, and $f_*\OO_Y(mdN)=\OO_Z$ by normality for every positive integer $m$. Strict transform preserves sections and fixed primes.

\end{proof}

\begin{lemma}\label{flat:T28}\label{flat:lem:eff}
Every integral pseudo-effective class on \(X\) has an effective multiple.
\end{lemma}

\begin{proof}
Take an integral representative \(D\) and a very ample \(A\). For each prime \(E\) let \(s_j=\sigma_E(jD+A)\) be the asymptotic fixed order, the infimum of the coefficient of $E$ in effective rational divisors rationally linearly equivalent to $jD+A$. Taking convex combinations gives $2s_j\le s_{j-1}+s_{j+1}$ for $j\ge1$. By Lemma~\ref{flat:lem:big}, \(s_j\in m^{-1}\Z\) for \(m=\operatorname{lcm}(1,\ldots,3^{\rho-1})\), and at most \(\rho-1\) primes occur at any step. The supports are nested by convexity and \(s_0=0\), so their union has at most $\rho-1$ primes. The differences \(s_{j+1}-s_j\) are nondecreasing and bounded above, since \(s_j=O(j+1)\) by intersection with \(A^2\). Since the differences lie in $m^{-1}\Z$, they are eventually constant. For each $E$ their limit is the limit of their averages $s_j/j=\sigma_E(D+A/j)$, hence equals $\sigma_E(D)$ by the definition of the boundary decomposition \cite[Chapter~III, \S1]{Nak}. Hence \(mN_\sigma(D)\) is integral effective, and \(mP_\sigma(D)\) is integral in the closed movable cone by passing to the limit.

Any integral $U$ in the closed movable cone can be made nef. If $U$ is not nef on $Y$, take $U+\delta A_Y$ in the movable interior but still outside the nef cone of $Y$, with $A_Y$ ample and $\delta>0$ small. The first facet crossed from a general ample point has departing labels \(\beta\) with \(\beta(U)<0\). This flop decreases \(k_Y(U)\) by at least two. This nonnegative integer cannot decrease indefinitely by Lemma~\ref{core:le:envelope}. Proposition~\ref{flat:prop:nef} gives an effective multiple on the nef model, which transfers by strict transform. Apply this to \(mP_\sigma(D)\) and add back the fixed part.
\end{proof}
\par\endgroup

\section{Two cohomological consequences}\label{ch:fc}

\begingroup
\label{fc:S1}

We retain the markings of Section~\ref{ch:intro}. At small scales in a noncollapsed sequence we need only a bound on the cubic form on real cohomology. In a collapsing sequence we test integral classes with zero cup square. We begin with a criterion for such classes that requires no degree estimate.

\begin{proposition}\label{fc:square}
Fix any smooth projective marked flop model $Y$. Suppose that $0\ne D\in V$ has
\[
                  P_Y D_Y^2\ge0\qquad(P\in\M).
\]
In particular this holds if $D_Y^2=0$ in real cohomology. Then $D$ or $-D$ belongs to $C$. If $D$ is integral, then
\[
                      |y_P(D)|\ge b(P)\qquad(P\in\M).
\]
\end{proposition}
\begin{proof}
The class $P_Y$ in the hypothesis need not be nef on $Y$. On a model where $P$ is nef, Lemma~\ref{core:le:envelope} gives $PD^2\ge P_Y D_Y^2\ge0$. Hence
\[
                 2y_P(D)^2=|D|_P^2+PD^2>0.
\]
The sign is constant on $\M$, a radial section of a convex cone. Every interior point of $C^\vee$ is a positive multiple of some $y_P$ by Section~\ref{core:sec:drray}. By closed cone duality this proves the assertion. For integral classes apply the definition of $b$ with this sign.
\end{proof}

\begin{theorem}\label{fc:T1}\label{fc:th:main}
There exist $B_*,\epsilon_*,J>0$ such that whenever $b(P)>B_*$,
\begin{enumerate}
\item $|D|_P\le 2y_P(D)$ on $C$, and the $|\cdot|_P$-ball of radius $\epsilon_*$ about $P$ lies in $\U$.
\item For each marked model $Y$ on which $P$ is nef and all $D_i\in V$,
\[
      |(D_1)_Y (D_2)_Y (D_3)_Y|
                    \le J\, |D_1|_P |D_2|_P |D_3|_P .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Smooth flop models are still simply connected. Removing the loci of codimension at least two from either smooth model leaves its fundamental group unchanged by transversality. At an ample point and for any prime $D$, Proposition~\ref{flat:prop:surface} gives
\[
           |D|_P^2\le 2 y_P(D)^2+10\,y_P(D).
\]
Since $y_P(D)\ge b(P)$ this gives input B with constant two when $b(P)>5$ and the prime estimate applies. Use the triangle inequality, closure and continuity from ample chambers. Now apply Lemma~\ref{core:le:short}, raising the threshold if necessary.
\end{proof}

The distinction matters for a moving ball. An integral two-class represented by a wedge of two one-forms has zero square. A sum of such forms can have nonzero square. For the sums in Lemma~\ref{sweep:T2}, a displacement on the product of two graphs gives vanishing of the square in cohomology. In the noncollapsed argument the classes can even have real coefficients. Section~\ref{ch:short2} uses the second assertion above and the Hodge index theorem to test a compactly supported extension of a K\"ahler class.
\par\endgroup

\part{The noncollapsed case}\label{part:II}

\section{Local primitives under a Ricci bound}\label{ch:pri}

\begingroup
\newcommand{\Ric}{\operatorname{Ric}}

\subsection{An interior estimate for one-forms}\label{pri:S1}

All manifolds are smooth and connected. Norms on forms are unnormalized \(L^2\) norms unless specified otherwise. Fix \(n\ge3\), \(v>0\). For a smooth real one-form \(b\) set
\[
 D_b(p,r)=\inf_{f\in W^{1,2}(B_r(p))}
       \|b-\dd f\|_{L^2(B_r(p))}.
\]
Write \(D(p,r)\) when \(b\) is understood. The infimum is monotone under ball inclusion, since a competitor restricts.

\begin{theorem}[Interior estimate]\label{pri:T1}\label{pri:th:loc}
Suppose \(M^n\) is complete, \(|\Ric|\le (n-1)R^{-2}\), and
\(\vol B_R(p)\ge vR^n\). There are \(a\in(0,1)\) and \(C<\infty\) depending only on \(n,v\) such that for every smooth real one-form \(b\) on a neighborhood of \(\ov B_R(p)\),
\[
 D_b(p,aR)\le CR\|\dd b\|_{L^2(B_R(p))}.
\]
In particular every smooth exact two-form \(\alpha\) there has a primitive \(u\) on \(B_{aR}(p)\) with \(\dstar u=0\) and \(\|u\|_2\le CR\|\alpha\|_2\).
\end{theorem}

A related global question under a lower Ricci bound is discussed in \cite[Conjecture~5]{arXiv-2405.19168}.

\paragraph{Reduction and geometric constants.}
Rescale distances by \(R^{-1}\) so that \(R=1\). Throughout the local proof \(M\) is complete, \(|\Ric|\le n-1\) and \(\vol B_1(p)\ge v\). By Bishop--Gromov comparison, for all \(x\in B_2(p)\) and \(0<t\le1\),
\[
      c_v t^n\le\vol B_t(x)\le C_n t^n .
\]
A subscript \(v\) allows dependence on \(n\) as well. We use scalar Poincaré inequalities on balls, with the gradient measured on a concentric enlarged ball, and the local scale invariant Sobolev inequality for compactly supported functions \cite[Theorem~3.1]{SC}. The scalar Poincaré bound with enlargement by a factor of three follows by integrating along minimizing segments between pairs of points and applying the segment inequality \cite[Theorem~2.11]{CC}. We will always leave room for the enlargement.

\subsection{Patching approximate gradients}\label{pri:sec:glue}\label{pri:S2}

\begin{lemma}\label{pri:T3}\label{pri:lem:pi}
For a constant \(L_0=L_0(n,v)\) and all sufficiently small \(r>0\) depending only on \(n,v\), the image of
\[
        \pi_1(B_{2r}(x),x)\longrightarrow\pi_1(B_{L_0r}(x),x)
\]
is finite for every \(x\in B_1(p)\).
\end{lemma}

\begin{proof}
The smaller group is generated by loops of length at most \(5r\), by subdividing a loop, approximating it by short geodesic segments within the ball and using minimizing paths to its base point. Fix a large integer \(N\) depending only on \(n,v\), then put \(L_0=10N\), \(L_0r\le1\). If the image is infinite there are \(N\) distinct deck transformations of the universal cover of the larger ball moving a chosen lift \(\tilde x\) by at most \(5Nr\), by taking words of length at most \(N\). Almost every point of \(B_{Nr}(x)\) is joined to \(x\) by a unique minimizing geodesic. Lift these segments starting at each of the \(N\) images of \(\tilde x\). Their endpoints give \(N\) disjoint copies in the measure sense, since the covering is locally isometric and segments lift uniquely in reverse. Thus
\[
   Nv' (Nr)^n\le N\vol B_{Nr}(x)
      \le\vol B_{6Nr}(\tilde x)\le C_n(6Nr)^n,\qquad v'=c_v .
\]
The last comparison takes place strictly inside the available radius on the cover. More explicitly, restrict the base to a smooth relatively compact domain containing \(\ov B_{8Nr}(x)\) and contained in the larger ball. On its lifted domain use a complete extension of the metric obtained by conformally enlarging it near the boundary downstairs and lifting. The balls of the radii used here are unchanged, so the Ricci bound applies throughout the minimizing segments for comparison. This is impossible for the chosen large \(N\).
\end{proof}

\begin{lemma}\label{pri:T4}\label{pri:lem:glue}
There exist \(C_0\ge10\), \(r_*>0\) depending only on \(n,v\) such that, for each \(0<\theta\le1/2\), there is \(K_\theta=K_\theta(n,v)\ge1\) with
\begin{equation}\label{pri:eq:glue}
  D(x,r)\le K_\theta\sup_{y\in B_{C_0r}(x)}D(y,\theta r).
\end{equation}
Here \(x\in B_1(p)\), \(r\le r_*\), and the balls used must lie in the domain of \(b\). It suffices that \(b\) be given on \(B_{(C_0+1)r}(x)\).
\end{lemma}

\begin{proof}
Take \(C_0=2L_0\) and \(r_*\) small enough for Lemma~\ref{pri:lem:pi} and all the volume comparisons in the patching argument. Put \(s=\theta r/100\). Take a maximal \(s\)-separated set \(x_i\) in \(B_{L_0r}(x)\). It has bounded cardinality depending only on \(n,v,\theta\). Write \(E\) for any strict upper bound of the supremum on the right of \eqref{pri:eq:glue}. Choose functions \(f_i\) on \(B_{100s}(x_i)\) with \(\|b-\dd f_i\|_2\le E\).

Use edges of length \(<5s\) between centers, and all triangles whose edges occur. For each edge choose a constant \(c_{ij}=-c_{ji}\) such that
\begin{equation}\label{pri:eq:overlap}
     \|f_i-f_j-c_{ij}\|_{L^2(B_{10s}(x_i)\cup B_{10s}(x_j))}
                    \le C_v sE.
\end{equation}
Apply the scalar Poincaré inequality on \(B_{16s}\) at one endpoint, with room for the gradient region. On a triangle the three estimates all apply on a ball of radius \(s\) at one vertex, whence
\[
       |c_{ij}+c_{jk}+c_{ki}|\le C_v s^{1-n/2}E .
\]
On a fixed finite complex the Euclidean distance to the kernel of the coboundary matrix is bounded by a constant times the norm of the coboundary. The bounded number of vertices gives only finitely many such matrices. We may therefore replace \(c\) by a cocycle \(c'\) satisfying \eqref{pri:eq:overlap} with a larger constant depending also on \(\theta\), by the upper volume bound.

Use this cocycle on the cover by \(U_i=B_{2s}(x_i)\) restricted to \(B_{L_0r}(x)\). Its periods define a homomorphism on the fundamental group of that ball. This can be seen directly by summing transition constants along a path subdivided into pieces in cover sets. The triangle relations give independence of subdivisions and homotopy invariance by subdivision of a homotopy square. The periods vanish on \(B_{2r}(x)\) by Lemma~\ref{pri:lem:pi}. In particular there are constants \(t_i\) on the vertices with \(U_i\) meeting \(B_r(x)\) such that \(c'_{ij}=t_i-t_j\) whenever two such centers have distance \(<4s\). Indeed each graph cycle of these edges is represented by a piecewise geodesic loop in \(B_{2r}(x)\), switching labels at the midpoints of the edges. This argument also handles disconnected overlaps.

Take a partition of unity \(\phi_i\) on \(B_r(x)\) supported in \(U_i\), with \(|\dd\phi_i|\le C/s\). For instance normalize cutoffs equal to one up to radius \(s\) and zero from radius \(3s/2\) onward. For \(f=\sum_i\phi_i(f_i-t_i)\),
\[
   \dd f-b=\sum_i\phi_i(\dd f_i-b)
       +\sum_{i,j}\phi_j\dd\phi_i\,(f_i-f_j-c'_{ij}).
\]
The second sum uses only overlapping labels. Equation~\eqref{pri:eq:overlap} bounds both terms in \(L^2\) by \(C(n,v,\theta)E\). Send \(E\) down to the stated supremum.
\end{proof}

\subsection{Improvement on an almost conical ball}\label{pri:sec:cone}\label{pri:S3}

Use the monotone ratio
\[
     V_x(t)=\frac{\vol B_t(x)}{\vol B_t(\mathbb H^n)},
\]
with denominator the radius \(t\) ball of curvature \(-1\).

\begin{lemma}\label{pri:T5}\label{pri:lem:cone}
Given \(\epsilon>0\) there is \(\eta\in(0,1/4)\), depending only on \(n,v,\epsilon\), such that if \(x\in B_1(p)\), \(0<r\le\eta\) and \(b\) is smooth on a neighborhood of \(\ov B_r(x)\), with
\[
          V_x(\eta r)-V_x(r/\eta)\le\eta ,
\]
then
\begin{equation}\label{pri:eq:imp}
     D(x,r/2)\le \epsilon D(x,r)+\eta^{-1}r\|\dd b\|_{L^2(B_r(x))}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose the conclusion fails as \(\eta_i\downarrow0\). Rescale the indicated balls to unit radius. The Ricci tensors now tend uniformly to zero. Take a pointed limit. By volume convergence \cite[Theorem~5.9]{CC1} the measure is \(\HHH^n\). The volume ratio on every fixed bounded range of positive radii in the rescaled space has one common positive limit after extraction. Indeed the original radii are between \(\eta_i r_i\) and \(r_i/\eta_i\), and the rescaled model volumes tend to Euclidean ones. Thus the \(\RCD(0,n)\) limit is a metric cone \(C(Y)\) with vertex \(o\) by the volume cone theorem \cite[Theorem~1.1]{arXiv-1512.03113} on arbitrarily large balls. The lower-dimensional alternatives are excluded by the positive \(n\)-volume. We use the following standard facts about this convergence.
\begin{itemize}
\item The regular set is open, with local \(C^{1,\alpha}\) metric convergence in harmonic charts after decreasing \(\alpha\) if necessary. Use the harmonic radius estimate of \cite[Theorem~2.11]{arXiv-1406.6534} on small balls close to Euclidean balls, following \cite{And}. The limiting metric is smooth Ricci-flat on this set. In harmonic coordinates the equation for the metric passes to the weak limit, as the Ricci tensor tends to zero and the first derivatives converge. Elliptic regularity gives smoothness.
\item The singular set has zero \(W^{1,2}\) capacity locally by the codimension-four bound \cite[Theorem~1.4]{arXiv-1406.6534}. Indeed, cover the singular set on a compact region by balls with arbitrarily small sum of radii to the power \(n-2\), and take the maximum of linear cutoffs on doubled balls. We also omit the vertex, even if regular.
\item Off the vertex the regular set is \((0,\infty)\times Y_0\), with metric \(\dd t^2+t^2g_{Y_0}\) and volume measure \(t^{n-1}\dd t\,d\mu_{Y_0}\). Here \(Y_0\) is the regular part of the link. This follows from dilation invariance of regularity and the metric cone formula. On the smooth part the squared radius has Hessian twice the metric, as follows locally from the cone identity along geodesics.
\end{itemize}

\paragraph{Projection.}
Subtract the \(L^2\)-projection of each \(b_i\) onto the closure of the gradients on the unit ball and divide by its distance from that space. The distance is positive by failure of \eqref{pri:eq:imp}. This gives smooth interior one-forms \(u_i\) with
\begin{equation}\label{pri:eq:res}
  \|u_i\|_2=1,\qquad \dstar u_i=0,\qquad
  \|\dd u_i\|_2\longrightarrow0,\qquad D_{u_i}(x_i,1/2)>\epsilon .
\end{equation}
The projection is closed distributionally. The residual is coclosed and has smooth exterior derivative, hence is smooth in the interior. Restrictions of the subtracted forms remain in the closure of the smaller gradient space. The factor \(r\) in \eqref{pri:eq:imp} is exactly the factor for the ratio of the two norms after rescaling.

Applying the integrated Bochner identity to a cutoff times \(u_i\) gives
\[
    \int_{B_{7/8}(x_i)}|\nabla u_i|^2\le C_v .
\]
Apply the local Sobolev inequality to \(|u_i|\) times a cutoff supported in \(B_{7/8}\) and equal to one on \(B_{4/5}\). The bound \(|\dd|u_i||\le|\nabla u_i|\) gives a uniform \(L^{2n/(n-2)}\) bound on \(B_{4/5}(x_i)\). On compact regular subsets of the limiting ball, Rellich compactness in the above charts now gives a subsequential strong \(L^2\) limit \(u\), weakly in \(W^{1,2}\). The limit satisfies \(\dd u=\dstar u=0\) and is smooth there. The singular set carries no missing \(L^2\) mass on interior balls. To see this, discard an open neighborhood of arbitrarily small limiting volume and use Hölder's inequality with the uniform Sobolev bound and volume convergence. Equivalently exhaust the regular set by compact smooth domains, use convergence of volume on each, and subtract from the volume of a slightly larger ball. In particular \(u,\nabla u\) have finite \(L^2\) norm on the regular part of \(B_{3/4}(o)\), the latter by lower semicontinuity.

\paragraph{The primitive on the cone.}
By Bochner and Kato, $\Delta|u|\ge0$ on the regular part. This holds weakly on $B_{3/4}(o)$ since $|u|$ is in $W^{1,2}$ there and the missing set has zero capacity. Indeed truncate in value before extending in $W^{1,2}$, then use capacity cutoffs on the test and Cauchy--Schwarz with $|\nabla u|\in L^2$. The same compactly supported Sobolev inequality holds there. First transfer smooth tests supported off the deleted set in the regular charts, then approximate bounded Sobolev tests by deleting that set with capacity cutoffs, and finally truncate general tests. For $z=|u|$, test subharmonicity by $\psi^2 z\min(z,H)^{p-2}$ for $p\ge2$ and an interior Lipschitz cutoff $\psi$, using value truncation of the test first. Cauchy--Schwarz and the product rule bound the squared gradient integral of $\psi z\min(z,H)^{p/2-1}$ by $C p^2\int z^p|\dd\psi|^2$. Sobolev and $H\to\infty$ raise the exponent by a factor $n/(n-2)$. Iterating from $p=2$ on balls with radii decreasing geometrically in excess over $2/3$ gives a finite bound there, since $\sum_{j\ge0}(j+1)((n-2)/n)^j<\infty$. Write $u=u_t\dd t+\gamma(t)$ in cone coordinates. On the link $|\gamma(t)|\le Ct$. Integrating $\partial_t\gamma=\dd_{Y_0}u_t$ from zero now shows that $f(t,y)=\int_0^t u_s(s,y)\,\dd s$ has $\dd f=u$ in distributions on the regular part, so there $f$ is smooth.

On \(B_{1/2}(o)\) this gradient can be approximated in \(L^2\) by gradients of smooth functions compactly supported in the regular part of \(B_{2/3}(o)\). Since $f$ is bounded, use capacity cutoffs at the singular set and vertex, an outer radial cutoff equal to one on a slightly larger ball, and ordinary smooth approximation. Pull each fixed approximation back to the converging manifolds in the regular charts and extend by zero. The local strong convergence and the absence of lost mass imply
\(\lim_i D_{u_i}(x_i,1/2)=0\). This contradicts \eqref{pri:eq:res}.
\end{proof}

\subsection{A comparison at one center}\label{pri:S4}

\begin{proof}[Proof of Theorem~\ref{pri:th:loc}]
Let \(K=K_{1/2}\ge1\) and \(C_0,r_*\) be as in Lemma~\ref{pri:lem:glue}. Use Lemma~\ref{pri:lem:cone} with \(\epsilon=1/(8K^2)\) to fix \(\eta\). Choose an integer $N>2(2+2|\log_2\eta|)/\eta$ with $2^N>4K$, and $a>0$ with $2^N a\le\min\{r_*,\eta/2,(10C_0)^{-1}\}$. With \(w(x)=1-d(x,p)\) choose \(x\in B_1(p)\) so that
\[
       w(x)D(x,aw(x))\ge\tfrac12\sup_{B_1(p)}w(y)D(y,aw(y)).
\]
The supremum is finite. We may assume \(D(p,a)>0\).

Write \(r_j=2^j a w(x)\) and \(d_j=D(x,r_j)\), \(0\le j\le N\). Then \(D(p,a)\le2d_0\). Iterating \eqref{pri:eq:glue} at ratio \(1/2\) gives
\[
     d_N\le K^{N+1}\sup_{d(y,x)\le 2C_0r_N} D(y,r_0/2)
          \le 4K^{N+1} d_0 .
\]
Indeed the total possible movement of any center is bounded by the geometric sum \(2C_0r_N\), so \(w(y)\ge w(x)/2\), and the enlarged balls remain in the domain.

For more than half of \(1\le j\le N\) the volume drop from \(\eta r_j\) to \(r_j/\eta\) at this \emph{same} \(x\) is at most \(\eta\). This follows by monotonicity since these intervals have overlap at most \(2+2|\log_2\eta|\). At one such index \(d_j\le4K^2d_{j-1}\). Otherwise \(d_N>(4K^2)^{N/2}d_0\) by monotonicity, contradicting the upper bound. Apply \eqref{pri:eq:imp} there to get
\[
        d_0\le d_{j-1}\le \tfrac12d_{j-1}+
                        \eta^{-1}r_j\|\dd b\|_{L^2(B_1(p))}.
\]
This proves the estimate. For the coclosed primitive use the orthogonal residual as in \eqref{pri:eq:res}.
\end{proof}
\par\endgroup

\section{Local K\"ahler potentials and holomorphic functions}\label{ch:kah}

\begingroup
\newcommand{\cH}{\mathcal H}
\newcommand{\dc}{\dd^c}
\newcommand{\ddc}{\dd\dd^c}
\newcommand{\cO}{\mathcal O}

\subsection{Local exactness of the Kähler form}\label{kah:S1}

Let \((Z,p)\) be a pointed Gromov--Hausdorff limit of complete Ricci-flat Kähler manifolds of complex dimension \(n\ge2\), with a positive lower bound for the volumes of the unit balls at the base points. Pass to a subsequence to fix a limiting complex structure and Kähler form \(\omega\) on the metric regular set \(\cR\). Put \(N=2n\) and use the limit Riemannian measure. Balls and open sets refer to \(Z\), with the intersection with \(\cR\) understood for differential equations. Write \(\dc=i(\db-\partial)\) and \(\Delta=\mathrm{div}\nabla\). With these choices \(\ddc(|z|^2/4)\) is the standard Kähler form on Euclidean space and \(\Delta(|z|^2/4)=n\).

\begin{theorem}\label{kah:T1}\label{kah:main}
Suppose that on \(B_\rho(x)\cap\cR\) there is a real one-form \(a\in L^2\) satisfying
\begin{equation}\label{kah:hyp}
                              \dd a=\omega
\end{equation}
in distributions. Then at all sufficiently small scales \(s>0\) there is a real Lipschitz function \(u_s\) on \(B_{2s}(x)\), smooth on its regular part, with
\[
 \ddc u_s=\omega,\qquad
 \sup_{B_{2s}(x)} |u_s-d(x,\cdot)^2/4|=o(s^2),\qquad
                         \Lip(u_s)\le C s.
\]
Every \(L^2\) form \(e\) of type \((0,1)\) on \(B_{2s}(x)\cap\cR\) which is distributionally \(\db\)-closed there admits a solution on \(B_s(x)\cap\cR\) of
\[
             \db f=e,\qquad \|f\|_{L^2(B_s(x))}\le C s\|e\|_{L^2(B_{2s}(x))}.
\]
Moreover a neighborhood of \(x\) is a normal complex analytic space with sheaf of functions the continuous functions holomorphic on \(\cR\).
\end{theorem}

All three assertions apply at each point of \(B_\rho(x)\), possibly with different thresholds for the scale. The estimates do not require a uniform primitive on the approximating manifolds. The direction from the limit to a potential is important here. One may have nonzero Kähler periods on compact curves of the approximating manifolds at arbitrarily small scales.

We treat the local problem of \cite[Question~5.1]{arXiv-2610.29891} under the additional assumptions of Ricci flatness and \eqref{kah:hyp}. On a tangent cone one has a distinguished potential and the analytic structure theorem of Liu and Székelyhidi \cite{arXiv-1903.04390}. On \(Z\) the analytic structure is itself part of the conclusion. We therefore construct holomorphic functions on the regular set by the method of \cite{arXiv-1507.05082,arXiv-1903.04390} and justify their extension to a neighborhood. The last step uses the theorem on tangent cones.

\subsection{One-forms across the singular set}\label{kah:regularity}\label{kah:S2}

We recall the background used below. The regular set is open with smooth convergence in regularity charts by Einstein regularity \cite{And}, in the harmonic radius form of \cite[Theorem~2.11]{arXiv-1406.6534} followed by elliptic regularity. The positive unit-volume lower bound gives pointed noncollapsed convergence with limit measure $\mathcal H^N$ and an $\mathrm{RCD}(0,N)$ limit \cite[Theorem~1.2(i)]{DPG}. We use volume comparison, local scale-invariant Sobolev and Poincaré inequalities \cite[Theorem~3.1]{SC}, \cite[Theorem~2.11]{CC}, volume convergence \cite[Theorem~5.9]{CC1}, and the local Sobolev-to-Lipschitz property \cite[Proposition~1.10]{GV}. These statements apply on bounded regions with constants determined by dimension and local noncollapse, and also after rescaling down to smaller balls. In particular the volume of each such ball of radius \(r\le1\) is comparable to \(r^N\). The singular set \(\Sigma=Z\setminus\cR\) has locally finite \(\cH^{N-4}\) measure. On compact subsets its \(\delta\)-neighborhood has volume \(O(\delta^4)\) by \cite[Theorem~1.15 and Remark~1.16]{arXiv-1605.05583}. Thus it has zero Sobolev \(2\)-capacity locally. The scalar Sobolev spaces used here can be computed on the regular set. Indeed first truncate a finite-energy function in value and then use cutoffs of vanishing energy near \(\Sigma\), followed by ordinary approximation on \(\cR\). This approximation also passes the two inequalities from the smooth spaces, first for compact regular tests (using a larger ball for the gradient in Poincaré), then by density. For Poincaré one may cut off beyond that larger ball before approximation. All local applications can use a smaller ball.

We give an extension argument at the critical codimension four. Use cutoffs on concentric balls of radii \(r,2r\) with
\[
               |\dd\chi|\le C/r,\qquad |\Delta\chi|\le C/r^2
\]
in the weak sense \cite[Lemma~3.1]{arXiv-1405.2222}. Apply the result in units \(r=1\), since rescaling preserves the zero Ricci lower bound. Cover the singular set in a compact region by balls of radius \(\delta\) with doubled balls of bounded overlap. Products of the complementary cutoffs give \(\eta_\delta\) vanishing near this part of \(\Sigma\), equal to one outside the \(3\delta\)-neighborhood, with
\begin{equation}\label{kah:cutoff}
   \|\dd\eta_\delta\|_2=O(\delta),\qquad
   \|\Delta\eta_\delta\|_2=O(1).
\end{equation}
The Laplacian product rule handles the overlap terms.

For functions and one-forms we use either the real operator \(D=\dd+\dstar\), or \(D=\sqrt2(\db+\db^*)\) on functions and \((0,1)\)-forms. The adjoint without a weight is the metric adjoint. The Bochner identity on \(\cR\) in these degrees is \(D^*D=\nabla^*\nabla\), by Ricci flatness and the Kähler identities. The symbol bound is \(|[D,\chi]\alpha|\le C|\dd\chi|\,|\alpha|\).

These assertions also hold for a direct sum of the indicated operators, which we use for a function paired with a \((0,1)\)-form.

\begin{lemma}\label{kah:T2}\label{kah:domain}
If \(\alpha,D\alpha\) are locally \(L^2\) up to \(\Sigma\) on an open set, with the equation understood only on the regular set, then \(\alpha\) is locally in the \(W^{1,2}\) closure of sections cut off away from \(\Sigma\). In particular the integrated Bochner identity holds for compactly supported such sections.
\end{lemma}
\begin{proof}
Multiply by a cutoff compactly supported in the open set and extend by zero, denoting the result again by \(\alpha\). Solve
\[
          (1+\nabla^*\nabla)w=\alpha+D^*D\alpha
\]
in the completion of \(C_c^\infty(\cR)\) for the norm \(\|w\|_2^2+\|\nabla w\|_2^2\) under a square root. The right side is a bounded functional by the integrated Bochner formula on compact tests. Then \(v=\alpha-w\) is in \(L^2\) globally and solves \((1+\nabla^*\nabla)v=0\) on \(\cR\). Elliptic regularity and Kato's inequality give \(\Delta |v|\ge |v|\) there.

This scalar inequality holds against all nonnegative compactly supported Lipschitz tests with bounded Laplacian on \(Z\). Indeed first multiply a test by \(\eta_\delta\). Off \(\Sigma\) local elliptic regularity permits these tests in the distribution inequality by approximation. The term with \(\Delta\eta_\delta\) tends to zero by \eqref{kah:cutoff} and absolute continuity of the integral of \(|v|^2\). The gradient terms tend to zero as well. Now take a nonnegative compactly supported Lipschitz \(\zeta\) and \(\psi=(1-\Delta)^{-1}\zeta\). This is nonnegative, bounded and Lipschitz by its heat integral and Lipschitz contraction (apply \cite[Theorem~4.1]{arXiv-1303.4382} to two point masses at equal heat times, with \(K=0\)). Its Laplacian \(\psi-\zeta\) is bounded. Both \(\psi\) and its gradient are in \(L^2\). Test with \(\chi_R\psi\) for the ball cutoffs at radii \(R,2R\) and let \(R\to\infty\). The derivative errors vanish by Cauchy--Schwarz. The result is \(\int |v|\zeta\le0\). Thus \(v=0\), proving the assertion.
\end{proof}

We will use the following consequences, including for rescaled balls in \(Z\).
\begin{lemma}\label{kah:T3}\label{kah:moser}
Assume $\vol B_r(y)\ge v r^N$ with $v>0$ fixed, allowing constants to depend on $v,N$. Suppose \(\alpha,D\alpha\in L^2\) on \(B_{2r}(y)\cap\cR\), and
\[
                |D\alpha|\le (A/r)|\alpha|+B .
\]
Then
\[
       \|\alpha\|_{L^\infty(B_r(y))}
          \le C_A\big(r^{-N/2}\|\alpha\|_{L^2(B_{2r}(y))}+r B\big).
\]
For a function \(f\in L^2(B_{2r}(y))\) with \(\db f\) in \(L^2\) and \(\Delta f\) bounded on the regular part, one has
\[
 \|f\|_{L^\infty(B_r)}+r\|\dd f\|_{L^\infty(B_r)}
    \le C\big(r^{-N/2}\|f\|_{L^2(B_{2r})}+r^2\|\Delta f\|_{L^\infty(B_{2r})}\big).
\]
The second assertion also holds for a function in \(W^{1,2}\) with bounded Laplacian.
\end{lemma}

\begin{proof}
Rescale to \(r=1\). Write \(F=D\alpha\) and use the weak identity
\(\int\langle\nabla\alpha,\nabla z\rangle=\int\langle F,Dz\rangle\)
for compactly supported \(W^{1,2}\) tests, by Lemma~\ref{kah:domain}. For \(p\ge2\) take
\(z=\chi^2 h^{p-2}\alpha\), \(h=(|\alpha|^2+B^2+\lambda^2)^{1/2}\), \(\lambda>0\), initially truncating \(h\) at a large level in the multiplier. The derivative of this multiplier gives a nonnegative term on the left after taking real parts. Since \(|F|\le(A+1)h\), Cauchy's inequality followed by removal of the truncation gives
\[
   \int |\dd(\chi h^{p/2})|^2
        \le C(A+1)^2 p^4 \int (\chi^2+|\dd\chi|^2)h^p .
\]
For the truncation one uses \(|\dd h|\le|\nabla\alpha|\) and bounds the right side by the untruncated integral, at each exponent already known to be integrable. The local Sobolev inequality, iteration at exponents \(2(N/(N-2))^j\) on balls decreasing from radius two to one and \(\lambda\downarrow0\) give the first assertion.

For the function use Lemma~\ref{kah:domain} first, then the scalar Caccioppoli inequality on slightly smaller balls, with tests cut off from the singular set by Sobolev approximation. Apply the first assertion to \(\dd f\), whose exterior derivative vanishes and whose codifferential is \(-\Delta f\). Apply it once more to \(f\) using the gradient bound. One may use any fixed finite number of intermediate radii.
\end{proof}

\subsection{An approximate potential at a small scale}\label{kah:first}\label{kah:S3}

\begin{lemma}\label{kah:transfer}
On a ball \(B_R(q)\subset Z\) with \(\vol B_R(q)\ge vR^N\), let \(b\) be a bounded smooth one-form on the regular part with \(\dd b\in L^2\). The estimate of Theorem~\ref{pri:T1} passes to this setting, giving
\begin{equation}\label{kah:transferestimate}
 \inf_f\|b-\dd f\|_{L^2(B_{aR}(q))}
                      \le C R\|\dd b\|_{L^2(B_R(q))}.
\end{equation}
The constants \(a>0,C<\infty\) depend only on dimension and the noncollapse bound. Here \(f\) can be taken in \(W^{1,2}\).
\end{lemma}
\begin{proof}
Transfer the estimate from the smooth approximations. In units \(R=1\) cut \(b\) off outside \(B_{9/10}(q)\), leaving it unchanged on \(B_{4/5}(q)\). Multiply by cutoffs vanishing near the singular set and tending to one with gradients tending to zero in \(L^2\). These exist by zero capacity. The term with the cutoff derivative has vanishing norm since the form is bounded. The resulting one-forms, after smoothing on the regular part, converge along with their exterior derivatives in \(L^2\). For each fixed cutoff transfer the form by regular convergence and extend by zero. Thus on diagonal smooth approximants we have \(b_i\) converging locally in \(L^2\) on the regular part and
\[
    \limsup_i\|\dd b_i\|_{L^2(B_{2/3}(q_i))}
                   \le\|\dd b\|_{L^2(B_1(q))}.
\]
The norms of \(b_i\) are bounded as well. Theorem~\ref{pri:T1} gives functions with bounded gradient norms and the stated error bound on a smaller ball. Subtract their averages on a further fixed smaller ball and use scalar Poincaré. A weak limit on a regular exhaustion gives \(f\) with the required gradient error by lower semicontinuity. It belongs to \(W^{1,2}\) across the singular set by truncation and the same capacity cutoffs. This proves \eqref{kah:transferestimate} with a smaller universal \(a\).
\end{proof}
\begin{lemma}\label{kah:T4}\label{kah:init}
In the metrics rescaled by \(s^{-2}\), with Kähler form also rescaled, one can find on \(B_4(x)\) a uniformly Lipschitz function \(u\) and on the regular part a smooth real one-form \(a_0\), such that
\[
 \left\|u-\tfrac14 d(x,\cdot)^2\right\|_\infty+\|a_0\|_\infty=o(1),
 \qquad \ddc u=\omega-\dd a_0,\qquad
                \db^*a_0^{0,1}=0 .
\]
All distances and forms in this statement use the rescaled metric, and \(s\to0\). The function is smooth on the regular part.
\end{lemma}

\begin{proof}
From any sequence of scales tending to zero we can pass to a measured tangent cone. Indeed the volume ratios have the same positive limit at every fixed rescaled radius by Bishop--Gromov. Apply noncollapsed convergence and volume rigidity \cite[Theorem~1.1]{arXiv-1512.03113} at arbitrarily large radii. The one-dimensional alternatives are excluded by positive \(N\)-volume. Regular charts converge smoothly there as well, by diagonal approximation by the original Einstein manifolds. Work first on balls of radius eight in these units. Use the distance in this metric. Take \(v=d(x,\cdot)^2/4\) and solve the scalar Dirichlet problem on \(B_8\) with \(\Delta u=n\), \(u-v\in W^{1,2}_0(B_8)\). The zero boundary Sobolev inequality is uniform, using Poincaré on a larger ball with a definite exterior volume fraction by cone convergence. Thus the variational solution exists.

For details of the approximation, \(\sigma=n-\Delta v\) is a nonnegative measure by Laplacian comparison. For example pass the smooth weak inequality against nonnegative compact regular tests by uniform distance convergence and chart convergence, then use capacity cutoffs since \(v\) is locally Lipschitz. Its mass on \(B_8\) tends to zero. Indeed test by a radial cutoff equal to one on \(B_8\), supported inside \(B_9\), and use \(|\dd d(x,\cdot)|=1\) almost everywhere and volume convergence to the cone. The weak maximum principle gives \(u\le16\), since \(v-16\) belongs to \(W^{1,2}_0(B_8)\) by truncation. A uniform lower bound follows by the Sobolev inequality and truncation. In fact if \(w=16-u\) and \(A_k=\{w>k\}\), testing by \((w-k)_+\) gives
\[
        (h-k)|A_h|^{(N-2)/(2N)}
                      \le C n |A_k|^{(N+2)/(2N)}\quad(h>k\ge0).
\]
Iteration at \(k_j=K(1-2^{-j})\) for fixed large \(K\) bounds \(w\) above. We use only this uniform bound. Testing \(\Delta(u-v)=\sigma\) by the bounded difference yields \(\|\dd(u-v)\|_2^2=o(1)\). One may approximate the test by uniformly bounded compactly supported Sobolev approximants and bound each pairing by its supremum times the mass. Poincaré now gives \(u-v\to0\) in \(L^2\). Lemma~\ref{kah:moser} applied to \(u\), with constant Laplacian, bounds its gradient uniformly on a slightly larger ball than \(B_7\). Local Lipschitz control and the lower ball volume bounds then give \(u-v\to0\) uniformly on \(B_7\). On compact regular subsets off the vertex the convergence of \(u\) to the cone potential is smooth by the equation.

The Bochner formula gives a useful direct estimate. On the regular part,
\[
 \tfrac12\Delta(|\dd u|^2-u)=|\nabla^2 u-\tfrac12 g|^2 .
\]
By Lemma~\ref{kah:domain} applied to \(\dd u\), the Hessian is locally in \(L^2\) up to the singular set. The gradient of the function on the left is therefore locally in \(L^2\), so the formula passes across that set by capacity cutoffs. Test it with a nonnegative cutoff with uniformly bounded Laplacian supported on \(B_7\) and equal to one on \(B_6\), constructed as in Section~\ref{kah:regularity} by taking one minus a finite product of complementary ball cutoffs of fixed small radius. The bracket on the left tends to zero in \(L^1\) since \(|\dd v|^2=v\). It follows that
\[
               \|\omega-\ddc u\|_{L^2(B_6)}=o(1).
\]

Take a primitive from \eqref{kah:hyp}, scaled along with \(\omega\), and project off the closure of gradients on \(B_8\). The resulting \(a'\) is coclosed, smooth on the regular part by interior ellipticity of \(\dd+\dstar\), and bounded on \(B_6\) by Lemma~\ref{kah:moser}. No uniform bound is needed. Apply Lemma~\ref{kah:transfer} to \(a'-\dc u\) on \(B_6\) and project off gradients on the resulting smaller ball. This gives a coclosed form \(a_0\) of norm \(o(1)\) in \(L^2\). Its derivative \(\omega-\ddc u\) has type \((1,1)\) and zero trace by \(\Delta u=n\). The sum and difference of the two complex divergences are determined by the real divergence and the trace of \(\dd a_0\), respectively. Hence \(\db a_0^{0,1}=\db^*a_0^{0,1}=0\) on the regular part, and Lemma~\ref{kah:moser} gives the supremum bound on a further fixed smaller ball. To obtain the radius four in the statement, start in distance units a fixed larger multiple of \(s\), using the uniform lower volume ratio. The potential and primitive rescale by the square of that fixed factor and the estimates are preserved.
\end{proof}

\subsection{Coercivity from an approximate potential}\label{kah:weight}\label{kah:S4}

In the next two sections use the scale of Lemma~\ref{kah:init}. On an open subset \(U\subset B_4\) let \(u\) be real and Lipschitz with bound \(M\), smooth on the regular part. Assume
\begin{equation}\label{kah:approx}
        \ddc u=\omega-\dd a,\qquad
         a\text{ real},\qquad \|a^{0,1}\|_\infty\le\eps .
\end{equation}
Take \(r=h-u\) for a constant \(h\) and assume \(r\le4\). All the defining functions used below have their positive superlevel sets relatively compact in the metric domain of definition, away from the outer sphere. More generally it suffices that \(\{r\ge t\}\Subset U\) for each \(t>0\). Write \(U_\delta=\{r>\delta\}\). Take \(b=256\). For \(p=b,b+4\) use the weight
\[
 \phi_p=-p\log r+\psi,\qquad
       \|z\|_p^2=\int |z|^2 r^p e^{-\psi}
\]
on \(U_\delta\), where \(\psi=0\) unless stated otherwise. We allow a bounded Lipschitz \(\psi\), smooth and plurisubharmonic on the regular part. The subscript denotes a weight, with the exponent in \(L^2\) always two. Denote the weighted adjoint by \(\db_p^*\).

\begin{lemma}\label{kah:T5}\label{kah:coercive}
For \(0<\delta\le1\) and \(\eps^2/\delta\) sufficiently small, every compactly supported smooth \((0,1)\)-form on \(U_\delta\cap\cR\) satisfies
\begin{equation}\label{kah:coer}
 Q_p(\alpha):=\|\db\alpha\|_p^2+\|\db_p^*\alpha\|_p^2
 \ \ge\ \frac p8\int
       \left(\frac{|\alpha|^2}{r}
            +\frac{|\,\partial r\cdot\alpha\,|^2}{r^2}\right) r^p e^{-\psi}.
\end{equation}
Here \(\partial r\cdot\alpha=\sum r_j\alpha_{\bar j}\) in a unitary frame. The smallness threshold does not depend on \(\psi\). The estimate also holds for forms with support compact in \(U_\delta\) and in the joint \(L^2\) domain on its regular part.
\end{lemma}
\begin{proof}
In unitary coordinates with \(\omega=i\sum\dd z^j\wedge\dd\bar z^j\) at the point, the weighted Bochner formula is
\[
 Q_p(\alpha)=\|\nabla^{0,1}\alpha\|_p^2+
      \int\sum_{j,k}(\phi_p)_{j\bar k}
                    \alpha_{\bar j}\ov{\alpha_{\bar k}}\,r^p e^{-\psi}.
\]
It follows by expanding the squares and commuting covariant derivatives, with zero Ricci term. See also \cite[Lemma~2.1]{arXiv-2610.29891}. The two terms in the Hessian from \(-p\log r\) are \(p u_{j\bar k}/r\) and \(p r_j r_{\bar k}/r^2\). Since \(\ddc=2i\partial\db\), the metric part of the first term gives \(p|\alpha|^2/(2r)\).

To estimate the error integrate by parts in
\[
        \int\sum_{j,k}(\nabla_j a_{\bar k})\alpha_{\bar j}
                    \ov{\alpha_{\bar k}}\,r^{p-1} e^{-\psi}.
\]
The derivative on the first factor of \(\alpha\), together with the derivative of the weight \(r^p e^{-\psi}\), gives the weighted divergence \(-\db_p^*\alpha\). On the conjugated factor it gives the conjugate of an antiholomorphic derivative. The remaining derivative hits \(1/r\). The other term in \(\dd a\) is handled by conjugation. Thus the absolute error in the formula for \(Q_p\) is at most
\[
 C_n p\eps \int \frac{|\alpha|}{r}
    \left(|\db_p^*\alpha|+|\nabla^{0,1}\alpha|
                      +\frac{|\,\partial r\cdot\alpha\,|}{r}\right)r^p e^{-\psi}.
\]
Apply Cauchy's inequality, spending at most \(Q_p/2\), half the antiholomorphic derivative term and half the normal term. The remaining cost is bounded by
\(C_n p^2\eps^2\delta^{-1}\int|\alpha|^2r^{p-1}e^{-\psi}\).
Absorption proves \eqref{kah:coer}. For the last assertion use Lemma~\ref{kah:domain} and approximation, since for fixed \(\delta>0\) and fixed \(\psi\) the gradient of the weight exponent is bounded and the weighted and unweighted norms are equivalent.
\end{proof}

\subsection{An estimate up to the edge of a sublevel set}\label{kah:dual}\label{kah:S5}

Use the maximal distributional \(\db\) on the regular part of \(U_\delta\), and denote its Hilbert adjoint for the weight \(r^b e^{-\psi}\) by \(\db_b^*\). Write \(Q_b\) as in \eqref{kah:coer} with this adjoint. On the joint domain,
\begin{equation}\label{kah:edge}
 \int_{U_{\delta}}|\alpha|^2 r^{b+3}e^{-\psi}
          \le C_M\left(Q_b(\alpha)+\delta^2\|\alpha\|_b^2\right)
\end{equation}
under the smallness condition of Lemma~\ref{kah:coercive}. We keep $\delta>0$ even for an exact potential.

Indeed take a Lipschitz cutoff \(\chi\) in \(r\), zero up to \(5\delta/4\) and one from \(2\delta\) on, with gradient bounded by \(C M/\delta\). Apply \eqref{kah:coer} to \(\chi\alpha\) at \(p=b+4\). The change of adjoint gives
\[
   \db_{b+4}^*(\chi\alpha)=\db_b^*(\chi\alpha)
                        -4\chi\,\partial r\cdot\alpha/r .
\]
In the squared estimate twice the squared norm of the extra term is absorbed by the normal term since \(32<(b+4)/8\). The remaining cutoff terms cost at most \(C_M\delta^{-2}(2\delta)^4\|\alpha\|_b^2\). Use $r\le4$ elsewhere. The omitted strip $r\le2\delta$ costs at most $(2\delta)^3\|\alpha\|_b^2$. This proves \eqref{kah:edge}.

For any $\db$-closed $e$ with $\|e\|_{b-3}<\infty$ minimize
\[
       E=\|e-\db f\|_b^2+\delta^2\|f\|_b^2
\]
on $U_\delta\cap\cR$ in the maximal domain. Its graph norm is equivalent to that given by the quadratic part. The residual $\xi=e-\db f$ lies in the joint domain and satisfies $\db\xi=0$, $\db_b^*\xi=\delta^2 f$. Testing against $f$ gives $E=(e,\xi)_b$. Consequently
\begin{equation}\label{kah:orth}
  E\le\|e\|_{b-3}\|\xi\|_{b+3}
     \le C_M\delta\|e\|_{b-3}\sqrt E .
\end{equation}
Indeed $Q_b(\xi)+\delta^2\|\xi\|_b^2=\delta^2E$ in \eqref{kah:edge}. This single bound will give both the iteration and the exact solution.

\subsection{Iteration and the weighted estimate}\label{kah:S6}

Use $\psi=0$ and $e=a^{0,1}$ in \eqref{kah:approx}, so $\db e=0$. Assume also
\begin{equation}\label{kah:induct}
                           |\db^*e|\le\eps .
\end{equation}
This holds initially with zero. Start with $h=2$, the data of Lemma~\ref{kah:init} and $M$ larger by two than the initial Lipschitz bound. Put
\[
              \delta=\eps^{3/2},\qquad l=\eps^{1/(2(b+N+2))}.
\]
For the minimizer above, smooth in the regular interior by its elliptic equation, $\|(\xi,\delta f)\|_b\le C_M\delta\eps$. We claim on $\{r>l\}$ that

\begin{equation}\label{kah:sup}
 \|\xi\|_\infty+\|\db^*\xi\|_\infty\le\eps^2,\qquad
 \|f\|_\infty+\|\dd f\|_\infty\le\eps^{1/2}.
\end{equation}
On balls of radius comparable to $l$ within $\{r>l/2\}$ the pair $Z'=(\xi,\delta f)$ has unweighted $L^2$ norm at most $C_M\delta\eps l^{-b/2}$ and
\[
             |D Z'|\le C_M |Z'|/l+C\delta\eps
\]
by the adjoint equation and $\db f=e-\xi$. Lemma~\ref{kah:moser} gives
\[
   l^{-1}\|Z'\|_\infty+\|\db^*\xi\|_\infty
        \le C_M\delta\eps l^{-(b+N+2)/2}=C_M\delta\eps^{3/4}
\]
on $\{r>3l/4\}$. Moreover $|\Delta f|=2|\db^*(e-\xi)|\le4\eps$ there by \eqref{kah:induct}. The function estimate of Lemma~\ref{kah:moser} on smaller balls gives $|\dd f|\le C_M\eps^{3/4}$. Since $\delta\eps^{3/4}=\eps^{9/4}$ this proves \eqref{kah:sup}.

On the smaller domain define
\[
  a'=a-\dd\Re f-\dc\Im f,\quad u'=u+\Im f,\quad
                  h'=h-4l,\quad \eps'=\eps^2 .
\]
Since \((\dd\Re f+\dc\Im f)^{0,1}=\db f\), we have \((a')^{0,1}=\xi\) and \(\ddc u'=\omega-\dd a'\). The assumptions are preserved. The new domain may be taken to be \(\{r>2l\}\), with \(r'=h'-u'\le r-3l\). In particular the next positive superlevels are relatively compact inside it. To make explicit the Lipschitz control in this construction, keep the functions defined on \(B_4\) by extending the \emph{increments} in \(u\) only. Multiply \(\Im f\) by a scalar cutoff of \(r/l\) equal to zero up to \(5/4\) and one from \(2\) onwards, and extend by zero. The added function has norm and Lipschitz constant at most \(C_M\eps^{1/2}/l\) by \eqref{kah:sup} and the Sobolev-to-Lipschitz property. Its smooth equation is used only on \(\{r>2l\}\). These global Lipschitz representatives on the ball ensure that the balls used for \eqref{kah:sup} stay in the preceding domains. Equivalently one can do all the extensions on a slightly larger initial ball, with the increments supported in \(B_3\) since \(u\) stays uniformly close to \(d(x,\cdot)^2/4\) and \(h\le2\).

Both the loss in \(h\) and the sum of the Lipschitz costs tend to zero with the initial \(\eps\), by \(\eps_{j+1}=\eps_j^2\). Thus \(M\) suffices throughout, and all the domains contain \(B_2(x)\). There the functions converge uniformly to a Lipschitz function \(\hat u\) with \(\ddc\hat u=\omega\) on the regular set in distributions, since the \(a_j\) tend uniformly to zero. Tracing this equation gives smoothness on \(\cR\) by elliptic regularity. The initial \(\eps\) tends to zero as the scale decreases. Scaling back proves the first assertion of Theorem~\ref{kah:main}.

\begin{proposition}\label{kah:T8}\label{kah:solve}
In the unit scale above use this exact potential on \(B_2(x)\) and set \(r=1/2-\hat u\). On \(V=\{r>0\}\) let \(\psi\) be bounded Lipschitz and plurisubharmonic and smooth on the regular set. For every closed \((0,1)\)-form \(e\) in \(L^2(V\cap\cR,r^{b-3} e^{-\psi})\), where closed means \(\db e=0\), one has a solution of \(\db f=e\) with
\begin{equation}\label{kah:solvest}
         \int_V |f|^2 r^b e^{-\psi}
                   \le C\int_V |e|^2 r^{b-3} e^{-\psi}.
\end{equation}
The constant is independent of \(\psi\).
\end{proposition}
\begin{proof}
Apply \eqref{kah:orth} on $U_\delta$ with $a=0$ in \eqref{kah:approx} and the given weight. The minimizers satisfy
\[
          \|f_\delta\|_b+\delta^{-1}\|e-\db f_\delta\|_b
                         \le C_M\|e\|_{b-3}.
\]
Extend $f_\delta$ by zero for the weighted $L^2$ norm. A weak subsequential limit as $\delta\downarrow0$ solves the equation by testing on compact regular sets, which eventually lie in $U_\delta$. This proves \eqref{kah:solvest}.

When \(\psi=0\) the input weight is bounded above and the output weight is bounded below on \(B_1\), which after restoring the length scale (the norm of the data is a one-form norm) proves the second assertion of Theorem~\ref{kah:main}.
\end{proof}

\subsection{Holomorphic functions on the limit}\label{kah:functions}\label{kah:S7}

Here we prove the analytic assertion of Theorem~\ref{kah:main}. Take as \(\cO\) the sheaf in that assertion. Every holomorphic function on the regular set which is locally \(L^2\) up to \(\Sigma\) has a unique locally Lipschitz extension. Indeed use Lemma~\ref{kah:domain} for functions with \(\db f=0\) and Lemma~\ref{kah:moser}. We frequently use the same argument on varying balls. Also the regular part of a connected open set is connected. Otherwise the bounded indicator of a component would have zero weak differential on the open set by zero capacity, hence would be constant by local Poincaré.

\begin{lemma}\label{kah:T9}\label{kah:coordinates}
At any \(y\in B_\rho(x)\) there are arbitrarily small radii \(a>0\) and \(n\) functions in \(\cO(B_a(y))\) forming a map \(F\) with \(F(y)=0\), \(\inf_{\partial B_{a/2}(y)}|F|>0\). These may be chosen to have full complex differential rank on a dense open subset of the regular part.
\end{lemma}
\begin{proof}
Rescale a sequence to a tangent cone at \(y\). This is a tangent of the given noncollapsed Kähler limit with two-sided Ricci bounds, with the complex structure obtained by regular convergence. Use \cite[Proposition~12]{arXiv-1903.04390} for separation of points and regular tangents on that cone. By compactness finitely many continuous functions, holomorphic on the regular cone, separate the vertex from the sphere of radius \(1/2\). Append functions giving local coordinates at one regular point in the unit ball. Subtract their values at the vertex and project generically to \(\C^n\), retaining separation from that sphere and full rank at the chosen point. Indeed the functions are Lipschitz on compact sets as above, and the sphere has zero \(\cH^{2n}\) measure by the cone volume formula. The set of linear maps vanishing on any one nonzero vector has real codimension \(2n\). Over patches where one coordinate is bounded away from zero one can solve for one column of the matrix by a Lipschitz formula, giving measure zero for the union of these bad sets.

On the rescaled balls in \(Z\) we can approximate these cone functions by elements of \(\cO(B_1)\). To see this, cut off each function near the cone singular set and vertex with vanishing \(W^{1,2}\) cost on a slightly larger ball containing \(\ov B_2\), with an outer cutoff beyond \(B_2\). Approximate the cutoffs smoothly on the regular set. Transfer back by regular convergence and extend by zero. By choosing the cutoffs progressively along a subsequence, the resulting functions converge in \(L^2\) on the balls, with \(\db\) tending to zero there in \(L^2\). The error is the \(\db\) of the transferred function on \(B_2\), hence is closed. Correct on \(B_1\) by the unweighted consequence of Proposition~\ref{kah:solve} at \(y\), where the given primitive restricts to a neighborhood. The corrected functions converge uniformly on compact subballs by Lemma~\ref{kah:moser}, volume convergence and full support. They converge smoothly on compact regular subsets by elliptic regularity. Subtracting their values at \(y\) proves the separation property. The differential rank assertion follows by the identity theorem and connectedness of the regular part of the ball.
\end{proof}

\begin{lemma}\label{kah:T10}\label{kah:separate}
The holomorphic functions on \(V\) in Proposition~\ref{kah:solve} separate points.
\end{lemma}
\begin{proof}
For distinct \(y_1,y_2\in V\) use Lemma~\ref{kah:coordinates} at each in disjoint relatively compact balls in \(V\). In the respective half balls let \(g_i=|F_i|^2\), where the boundary values are bounded below by \(4c_i>0\). Let \(\chi_i\) be one up to \(c_i\) and zero from \(2c_i\) onwards, smooth with values in \([0,1]\). Use the functions
\[
      \psi_\delta=A\hat u
             + n\sum_{i=1}^2\chi_i(g_i)\log(g_i+\delta),
                     \qquad 0<\delta<1 ,
\]
extending the cutoff terms by zero. They are bounded Lipschitz for fixed \(\delta\) and smooth on the regular set. They are plurisubharmonic there with \(A\) independent of \(\delta\). Indeed the logarithm without cutoff is plurisubharmonic, and all complex Hessian errors in the transition regions are uniformly bounded in metric norm since \(F_i\) are Lipschitz and holomorphic. Apply Proposition~\ref{kah:solve} to \(e=\db\chi_1(g_1)\). Its right hand side in \eqref{kah:solvest} stays bounded. By weak compactness, first for each fixed larger value of \(\delta\) and then by monotone convergence, we obtain a solution \(f\) integrable in squared norm against the limiting weight. Near both points it is holomorphic on the regular part and extends continuously as above. It must vanish at both, since \(g_i\le C d(y_i,\cdot)^2\) and \(d(y_i,\cdot)^{-2n}\) is not locally integrable by volume comparison. Now \(\chi_1(g_1)-f\) separates the points.
\end{proof}

\subsection{A finite local projection}\label{kah:normal}\label{kah:S8}

We detail the passage to an analytic space so that no compactness or projectivity of \(Z\) is required. Around a point \(y\) of \(V\) take the map of Lemma~\ref{kah:coordinates} with its ball contained in \(V\). Take a small Euclidean ball \(B\) about zero disjoint from the image of the half-ball boundary. The component \(U\) containing \(y\) of the preimage of \(B\) in the half ball is open, by local path connectedness. Then \(F:U\to B\) is proper, since the component is relatively closed in the preimage and the half-ball closure is compact. Its differential has full rank on a dense part of \(U\cap\cR\).

Put \(E=F(U\cap\Sigma)\). This is relatively closed and locally of finite \(\cH^{2n-4}\) measure, by properness and local Lipschitz bounds. Over \(B\setminus E\) the map is a proper holomorphic map of manifolds, with finite fibers. Indeed a positive-dimensional compact analytic fiber there would have a positive-dimensional compact irreducible component, on which the functions of Lemma~\ref{kah:separate} would be constant. Its image is the whole connected complement of \(E\) by the proper mapping theorem for finite maps \cite[pp.~61--74]{GR} and full rank. Here \(B\setminus E\) is path connected, since for each fixed endpoint the set of other endpoints for which a segment meets \(E\) has measure zero by the dimension bound. Denote the generic degree by \(d>0\).

For \(g\in\cO(U)\) let \(P_g(z,T)\) be the monic degree \(d\) polynomial with roots \(g\) on a general fiber over \(z\). Its coefficients are holomorphic over \(B\setminus E\), first off the branch locus by symmetric functions and then across it by local boundedness. They extend holomorphically over \(B\), again by local boundedness and the size of \(E\). For the latter extension one can use cutoffs of arbitrarily small \(W^{1,1}\) cost and the distributional Cauchy--Riemann equations. The identity \(P_g(F,g)=0\) holds throughout \(U\) by density. In fact the preimage of the generic unbranched set is dense, by full rank on a dense open part. Any finite list of points of a fiber can be separated simultaneously by one \(g\), using a generic linear combination in Lemma~\ref{kah:separate}. This proves that all fibers have at most \(d\) points.

Now choose \(g\) separating the points of one unbranched degree \(d\) fiber outside \(E\). The map \((F,g)\) has image precisely the reduced analytic hypersurface
\[
                         H=\{P_g(z,T)=0\}\subset B\times\C.
\]
Indeed the discriminant is nonzero generically, all roots at any point are limits of generic roots, and the map is proper. The hypersurface is irreducible by connectedness of \(U\cap\cR\) and the identity theorem applied to the preimages of its irreducible components. It is enough here to work over a smaller ball with finitely many components, or to note that the locally finite components have full-dimensional image under the finite projection and each consumes at least one sheet.

Let \(\widetilde H\to H\) be the normalization. On the open subset over the complement of the discriminant and \(E\), the map from \(U\) lifts biholomorphically. It extends to a continuous map \(U\to\widetilde H\) holomorphic on the regular set. For precision, the finite normal space over a sufficiently small base neighborhood can be realized in its product with a finite-dimensional complex space using local generators of the finite analytic algebra. Over the complement of the discriminant the roots give local holomorphic graphs, so the lift there is defined even over \(E\) by the normalization isomorphism. The coordinate functions of the lift are locally bounded by finiteness, and extend first on \(U\cap\cR\) across the pullback of the discriminant by the Riemann extension theorem, then continuously across \(\Sigma\) by Lemmas~\ref{kah:domain} and \ref{kah:moser}. The equations and the patching identities hold by continuity. This construction uses the standard finite normalization theorem \cite[pp.~130--166]{GR}.

The lift is onto by properness and density. Every function in \(\cO(U)\) descends to a holomorphic function on \(\widetilde H\). In fact over the complement of the discriminant its values on the separate sheets are holomorphic even across \(E\). To see this on a small ball with distinct roots, use the inverse branches off \(E\), local boundedness by properness and the same removability argument on that ball. Normality then extends across the discriminant, again by local boundedness. By continuity the descended function pulls back to the original one. This gives injectivity of the lift by Lemma~\ref{kah:separate}. A proper continuous bijection here is a homeomorphism. The same local argument with bounded functions on smaller neighborhoods identifies the sheaves, since the lift is now a homeomorphism. Conversely, pullbacks of holomorphic functions are continuous and holomorphic on the regular part by construction. This proves the remaining assertion of Theorem~\ref{kah:main}.
\par\endgroup

\section{Symplectic slices in dimension six}\label{ch:slice}

\begingroup
\newcommand{\Rm}{\mathrm{Rm}}

\subsection{The transverse model}\label{slice:S1}
Consider compact connected Ricci-flat Kähler threefolds \((X_i,g_i,\omega_i)\) with trivial canonical bundle,
\begin{equation}\label{slice:setup}
     \vol(X_i)=1,\qquad \diam(X_i)\le D .
\end{equation}
The choice of volume normalization is immaterial. We measure distances in units $s_i\le1$.

Pass to a pointed Gromov--Hausdorff limit \(Z\) in these units. We use smooth convergence on the regular part by \cite[Theorem~2.11]{arXiv-1406.6534} and interior Einstein estimates, including convergence of the parallel complex structures and unit parallel complex volume forms after taking subsequences. Consider \(x\in Z\) with all tangent cones isometric to
\begin{equation}\label{slice:model}
                      \C\times(\C^2/\Gamma),\qquad
                  1\ne\Gamma\subset\SU(2)\text{ finite}.
\end{equation}
These are the generic singular points in the sense of two-dimensional Hausdorff measure \cite[Theorem~1.15]{arXiv-1605.05583}. Indeed the transverse spherical group there acts freely. On the flat cover its fixed space is exactly the plane factor, which the parallel complex structure must preserve. The trivial canonical bundles give unit parallel volume forms by compactness and Ricci flatness. The transverse group preserves the induced complex volume form. If necessary choose orthogonal complex coordinates accordingly.

The main use of this model will be at the singular orbits of a cone. We will find a transverse slice with a negative definite intersection form, using harmonic approximations to the line projection. Even though the desired conclusion concerns a limit, the slice and the intersection pairing are constructed on the approximating smooth manifolds. The component with boundary is treated here. For the exclusion of extra closed components see Lemma~\ref{slice:noclosed} in Section~\ref{ch:short2}.

\subsection{Smooth charts with a packing bound}\label{slice:pack}\label{slice:S2}

Let $(M^n,g)$ be a complete smooth Ricci-flat manifold with $n\ge5$ and $\vol B_1(p)\ge v>0$. All constants below may depend on $n,v$. We use the neck decomposition, the estimates on its packing measure and the harmonic radius comparison in \cite[Definition~3.1, Theorems~7.1 and~3.10, Lemma~3.11]{arXiv-1605.05583}. All three results apply to the constant sequence with limit $M$. First fix a strict lower volume ratio for centers in $B_6(p)$ and radii at most one by comparison. For the harmonic radius comparison take error $1/2$. Choose $\tau<10^{-6}$ below all thresholds, then $\delta$ sufficiently small for all three results with this lower volume bound (fix the remaining curvature tolerance at one).

\begin{lemma}\label{slice:T2}\label{slice:packing}
There is a choice $0<R(z)\le1/100$ for every $z\in\ov B_4(p)$ with two properties.
\begin{enumerate}
\item In units $R(z)$, a fixed neighborhood of $z$ has a smooth chart with uniform bounds on the metric and its inverse and on each fixed number of their derivatives.
\item If the balls $B_{10R(z_j)}(z_j)$ are disjoint, then $\sum_j R(z_j)^{n-4}\le C$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply the unit decomposition in units of a fixed small $\lambda\le1$ on balls centered in $\ov B_4(p)$. If $C_*$ is the content bound in unit distances, choose $\lambda(1+C_*)^{1/(n-4)}<1$. Thus each resulting piece has radius at most one in the original units, and each piece meeting the ball being covered has center in $B_6(p)$. This avoids any need for noncollapse on larger scales in applying the neck estimates. By comparison a uniformly bounded number of these $\lambda$-balls covers $\ov B_4(p)$. Assign each point to a single piece. In original units the pieces are regular balls $B_b$ with harmonic radius greater than $2b$ at their centers, and regions $\mathcal N_a\cap B_a$ in necks of outer radius $2a$. The sum of $b^{n-4}$ and $a^{n-4}$ over the pieces is bounded. The smooth case has no remaining singular set. On a regular ball take $R=b$, truncated at $1/100$. On a neck take $R=d(z,\mathcal C)$ with the same truncation, where $\mathcal C$ is its set of centers. The distance is positive and at most $a$ since the neck center belongs to $\mathcal C$. The harmonic radius is at least half this distance by the cited comparison, whose region with excluded radii multiplied by $10^{-6}$ includes the neck. Interior Einstein estimates in harmonic coordinates give the first assertion for both types of piece.

The balls with $R=1/100$ are dealt with by volume. A regular piece can supply at most one of the remaining disjoint balls. The same is true on a neck for radii $R\ge a/10$. On a neck with $R<a/10$ choose the nearest center $x$. Its excluded radius $r_x$ is at most $R$. The associated packing measure $\mu_a$ gives
\[
   \mu_a(B_{2R}(x))\ge cR^{n-4},
   \qquad B_{2R}(x)\subset B_{10R}(z)\cap B_{1.4a}.
\]
Here the ball of radius $4R$ about $x$ lies inside the neck's outer ball. All the selected centers lie in $B_{1.1a}$. Take a maximal $a/10$-separated subset of them. Its cardinality is bounded by doubling, and the $a/3$ balls at that subset cover the disjoint $B_{2R}(x)$. Each has measure at most $Ca^{n-4}$ by the upper estimate since $r_x<a/10$ and its double is inside $B_{2a}$. Summation first on a single neck, then over the decomposition, proves the claim.
\end{proof}

\subsection{A uniform estimate for critical values}\label{slice:grad}\label{slice:S3}

\begin{proposition}\label{slice:T3}\label{slice:small}
In the setting of Section~\ref{slice:pack} let $n-4\le k\le n$ and let $f:B_{16}(p)\to\R^k$ have harmonic components and $|\dd f|\le C_0$. Write
\[
   \sigma_f(z)=\min_{|v|=1}|\dd(v\cdot f)(z)| .
\]
Then
\[
    \lim_{\delta\downarrow0}\ \sup_{M,p,f}
       \mathcal L^k\big(f(\{z\in\ov B_4(p):\sigma_f(z)\le\delta\})\big)=0 ,
\]
where $n,k$, the volume lower bound and $C_0$ are fixed.
\end{proposition}

\begin{proof}
First,
\begin{equation}\label{slice:l4}
                     \int_{B_{10}(p)}|\nabla^2 f|^4\le C .
\end{equation}
For a real component $u$ put $H=\nabla^2 u$. Interior Bochner gives an $L^2$ bound on $B_{12}$. Test $\nabla^*\nabla H=\Rm*H$ against $\chi^2 H$ with a bounded Lipschitz cutoff supported there, equal to one on $B_{10}$. Put $E=\int\chi^2|H|^4$. The curvature estimate \cite[Theorem~1.6]{arXiv-1605.05583} gives $\int\chi^2|\nabla H|^2\le C(1+\sqrt E)$. Integrate one derivative off a factor $H=\nabla\dd u$ in $E$. The bounded gradient and Cauchy--Schwarz give
\[
        E\le C\sqrt E\left(1+\left(\int\chi^2|\nabla H|^2\right)^{1/2}\right),
\]
which proves \eqref{slice:l4}.

At each point in the set being mapped choose a unit minimizing vector $v_z$ and put $R=R(z)$ from Lemma~\ref{slice:packing}. Fix $0<\tau<1$. Consider first the points at which
\[
                 \sup_{B_{60R}(z)}|\dd(v_z\cdot f)|\le\tau .
\]
Choose disjoint balls $B_{10R}(z)$ whose fivefold enlargements cover these points. The image of each enlargement lies in a box of width at most $100\tau R$ in direction $v_z$ and at most $100 C_0 R$ in the perpendicular directions, by integration on radial segments. Their total image measure is at most $C\tau\sum R^k\le C'\tau$.

Fix $\gamma>0$ so small that $B_{10\gamma R}(z)$ is inside the smooth chart with a fixed margin. For all the remaining points, provided $\delta$ is sufficiently small depending on $\tau$, we claim
\begin{equation}\label{slice:osc}
          \int_{B_{\gamma R}(z)}|\nabla^2 f|^4\ge c(\tau)R^{n-4}.
\end{equation}
Otherwise take a sequence with $\delta\to0$ and ratio tending to zero. Rescale distances by $R^{-1}$ and take $u=(v_z\cdot(f-f(z)))/R$. We can take a noncollapsed limit on balls of radius $100$ in these units, with convergence of $u$ locally uniform and smooth on compact regular subsets by \cite[Theorem~2.11]{arXiv-1406.6534} and interior elliptic estimates. The central chart gives a regular center and a limiting harmonic function with zero Hessian there on an open ball and zero differential at the center. The limit is constant on this ball. By taking limits of minimizing segments to the center \cite[Theorem~1.7]{arXiv-1102.5003}, the regular part of the limiting open ball of radius $90$ is connected. Unique continuation and density give constancy on the whole ball. The scalar interior gradient estimate then gives $\sup_{B_{60}}|\dd u|\to0$, a contradiction.

Now choose disjoint $B_{\gamma R}(z)$ with fivefold enlargements covering the remaining set. Equations \eqref{slice:l4} and \eqref{slice:osc} give $\sum R^{n-4}\le C(\tau)$. In units $R$, after subtracting the central value and dividing the map by $R$, the images of points with $\sigma_f\le\delta$ in the enlarged ball have measure $o_\delta(1)$ uniformly. Indeed the harmonic maps are smoothly precompact in the charts on a larger compact subdomain. Along any convergent sequence, the indicated images are eventually in every open neighborhood of the compact set of critical values on that subdomain. This set has measure zero by Sard's theorem. Returning to the original units costs $R^k$. The second contribution is at most $C(\tau)o_\delta(1)$. Let $\delta\to0$, then $\tau\to0$.
\end{proof}

\subsection{A symplectic fiber in a product neighborhood}\label{slice:slice}\label{slice:S4}
Return to manifolds as in \eqref{slice:setup}, in distance units $s_i\le1$. Bishop comparison gives the local volume lower bound with a constant depending only on $D$. Consider a ball of radius \(20\) in these units tending in pointed Gromov--Hausdorff distance to the corresponding ball in \eqref{slice:model}. We use only conclusions with fixed margins valid for every sufficiently close such ball. The complex structures are parallel and converge smoothly off the singular axis after taking subsequences. Choose the orientation of the complex coordinate \(z\) on the splitting line to make it holomorphic for the limit. We construct harmonic approximations $f$ to $z$ on $B_{16}$ using only this product ball.

For either real component $z_1$ take smooth domains $B_{18-\eps_i}\subset U_i\subset B_{18+\eps_i}$ by smoothing distance, with $\eps_i\downarrow0$. On $\partial U_i$ approximate $z_1$ uniformly by continuous data, for instance by Lipschitz extension from increasingly fine nets with the coordinate values of their images. Solve the Dirichlet problem. The maximum principle and interior gradient estimate give uniform bounds on $B_{16}$ for the solutions and their gradients, and locally uniform subsequential convergence on $B_{18}$. The limit is harmonic off the axis.

To check boundary values at $y\in\partial B_{18}$ take $q$ at radius $19$ on the same ray. In the Euclidean quotient $y$ is the unique point of $\ov B_{18}$ at distance one from $q$. For $q_i\to q$ put $a_i=d(q_i,\ov U_i)\to1$. The function $a_i^{-4}-d(q_i,\cdot)^{-4}$ is nonnegative and weakly superharmonic on $U_i$ by Laplacian comparison. Off any neighborhood of $y$ it is bounded below on $\partial U_i$ by a positive constant. Near $y$ the data differ from $z_1(y)$ by arbitrarily little. Comparison with a constant times this barrier plus that error gives the desired boundary value.

Lift the bounded limit to the Euclidean ball. A tube of radius $t$ about the axis has volume $O(t^4)$, so cutting it out in the distributional harmonicity test costs $O(t^2)$ even for two derivatives on the cutoff. Uniqueness on the full ball identifies the limit with $z_1$. This gives the required complex harmonic $f$ by combining the components. On compact subsets of the regular locus the convergence to the coordinate is smooth. In particular
\begin{equation}\label{slice:almost}
                       \sup_{B_5}|\bar\partial f|\longrightarrow0.
\end{equation}
Indeed the \(L^2\) norm on \(B_6\) tends to zero by the gradient bound, smooth convergence and volume convergence. The Kähler identities and Bochner formula imply that the square norm of \(\bar\partial f\) is subharmonic, so the local mean value estimate gives \eqref{slice:almost}. Here and for scalar harmonic gradients above, one may use Caccioppoli for the harmonic function and scalar iteration on the subharmonic squared norm with the local Sobolev inequality of \cite[Theorem~3.1]{SC}. The uniform interior gradient bound also allows iteration starting from the $L^2$ norm of the squared error in \eqref{slice:almost}. The uniform conclusions here can equivalently be formulated by contradiction along balls approaching the product.

Let \(\rho\) approximate distance to the axis, agreeing with a smooth transverse radial coordinate on the regular annulus \(1/8<\rho<2\), \(|f|<3\). Such a choice is possible by regular convergence and interpolation with a continuous approximation inside, taking the annulus with slightly wider margins. We work in the neighborhood
\[
              U=\{|f|<2,\ \rho\le1\}\ \text{ in }B_4.
\]
It is separated from the outer metric sphere by the product approximation. Its only included boundary is the side \(\rho=1\), where \(f\) is submersive. Properness over compact subdisks is understood throughout. On the regular annulus the joint coordinates with \(f\) instead of \(z\) still give a smooth product over a slightly smaller disk, by \(C^\infty\) convergence. Denote by \(W_w\) the full fiber in \(U\) at \(w\), oriented by base and ambient orientations.

\begin{proposition}\label{slice:T4}\label{slice:symplectic}
Given \(\epsilon>0\), for all balls sufficiently close to the product there is a set of values in \(|w|<1\) of area at least \(\pi-\epsilon\) for which the full fiber is smooth and symplectic with the prescribed orientation. The unique component with boundary has zero first real cohomology and negative definite intersection form.
\end{proposition}
\begin{proof}
Take \(\delta>0\) in Proposition~\ref{slice:small} with $n=6$, $k=2$, so that the image of $\{\sigma_f\le\delta\}$ in the relevant ball costs less than \(\epsilon\) in area. Take \eqref{slice:almost} sufficiently small compared with \(\delta\). At all points of the remaining fibers the differential is surjective and its kernel is symplectic with the fiber orientation. Indeed the complex-linear part has norm bounded below, and the conclusion follows by compactness for normalized maps near a surjective complex-linear map to the line. This also gives a uniform positive lower bound, depending on \(\delta\), for the two-dimensional Jacobian along these fibers.

The single boundary component is identified with $S^3/\Gamma$. The symplectic form is close to the standard form there, so is positive on the standard contact planes, with the boundary orientation unchanged. Thus the component with boundary is a weak filling. Ohta--Ono \cite[Lemma~1.1 and Theorem~1]{OO} give negative definiteness. If its first real cohomology were nonzero, a primitive integral class would give a connected cyclic double cover. The covering splits on the boundary since the class restricts to zero in $H^1(S^3/\Gamma,\Z)$ there. The weak-to-strong collar modification can be made separately on each copy. This would give a connected filling with two standard boundary components, contrary to \cite[Theorem~3]{OO}.

\end{proof}
\par\endgroup

\section{Local exactness in noncollapsed limits}\label{ch:short2}

\begingroup
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\dc}{\dd^c}
\newcommand{\cW}{\mathcal W}
\newcommand{\pr}{\mathrm{pr}}

\subsection{The local exactness theorem}\label{short2:S1}
On a compact Kähler threefold put
\[
   J_3(g)=\sup_{\|D\|\le1}\left|\int_X D^3\right|,\qquad D\in H^2(X,\R).
\]
Use the ordinary harmonic $L^2$ norm for Riemannian volume. We work with the real cubic throughout this section.

\begin{theorem}\label{short2:T1}\label{short2:main}
Let \(X_i\) be compact connected Ricci-flat Kähler threefolds with holomorphically trivial canonical bundle,
\begin{equation}\label{short2:sequence}
 \vol X_i=1,\qquad \diam X_i\le D,\qquad J_3(g_i)\le J .
\end{equation}
Consider a pointed Gromov--Hausdorff limit of a subsequence in any distance units \(0<s_i\le1\), with the parallel structures taken along a further subsequence on the regular set. At each point of the limit the limiting Kähler form admits a local square-integrable primitive on the regular part. In particular the conclusions on potentials and the normal analytic structure in Theorem~\ref{kah:main} hold.

\end{theorem}

The theorem requires neither a Betti number bound nor $h^{2,0}=0$. Section~\ref{ch:reallat} uses the potentials to approximate the Kähler class by rational classes of bounded denominator.

\paragraph{Structure of the proof.}
On a complete limit at shrinking scales, suppose the Kähler class is defined and vanishes on a separating band. We use its compactly supported extension from the inside. By the cubic bound its cube has integral zero. The Hodge index formula then forces all its interior regular periods to vanish. The obstruction to local exactness is more delicate and may involve very small cycles close to a whole curve of singular points.

We record two kinds of numbers on the smooth manifolds. One is an ordinary period on a cycle in a region of regular convergence. The other is the signed self-intersection of a restriction to a transverse four-dimensional slice, computed using a cutoff at its boundary. The negative definite intersection form of a symplectic filling is essential. Merely controlling ordinary periods on the regular part of a limiting link could miss entire lattices in a nearby link.

Cone dilations compare both measurements with one constant across arbitrarily many dyadic steps. Decay by any positive power then forces vanishing, inwards at a fixed point or outwards after rescaling at moving centers. A single weighted choice of ball converts this vanishing into a local estimate for the distance from exact forms. To apply it near a bad point we approach the supremum of bad densities, ensuring that the finer limits needed in the estimate are good.

\subsection{Limits and compactly supported classes}\label{short2:limits}\label{short2:S2}
Fix a sequence as in \eqref{short2:sequence}, with Kähler forms $\omega_i$ and unit parallel holomorphic volume forms $\Omega_i$. In six dimensions rescaling distances by \(s^{-1}\) multiplies the harmonic norm in degree two by \(s^{-1}\).

We use the class \(\cW\) of all pointed Gromov--Hausdorff limits of subsequences with arbitrary basepoints and metrics \(s_i^{-2}g_i\), \(0<s_i\le1\). Include the complex structures and volume forms by subsequential smooth convergence on compact subsets of the regular part, with the corresponding unit normalization. Further limits, including blowing up members of \(\cW\), are taken by diagonal selection. The regular set \(\cR\) is open, with smooth Ricci-flat convergence there by \cite[Theorem~2.11]{arXiv-1406.6534} and the Einstein equation. Write \(\Sigma=W\setminus\cR\). We use the following facts about noncollapsed Ricci limits as in Section~\ref{kah:regularity}.
\begin{itemize}
\item Volume converges and at scales up to one all ball volumes are comparable to the sixth power of the radius. For limits with \(s_i\to0\), the latter statement holds on every scale with the same constants. We call this Euclidean volume growth. All blow-downs of such spaces are in \(\cW\), by diagonal selection with sufficiently small \(s_i\).
\item Limit volume ratios are monotone. Tangent cones and cones at infinity in the case of Euclidean growth are metric cones. Constancy of the volume ratio at all radii gives a metric cone with that center by \cite[Theorem~1.1]{arXiv-1512.03113} on arbitrarily large balls. The one-dimensional alternatives have zero six-volume.
\item The singular set has locally finite two-dimensional Hausdorff measure. Its \(t\)-neighborhood on compact sets has volume \(O(t^4)\). We use the tubular estimate of Jiang--Naber \cite[Theorem 1.15 and Remark 1.16]{arXiv-1605.05583}.
\item Regular points can be joined by a minimizing geodesic with regular interior, taking a limit of minimizing segments \cite[Theorem~1.7]{arXiv-1102.5003}. We use also the local Poincaré and Sobolev inequalities and the zero Sobolev two-capacity of the singular set. The latter follows by cutting off on shrinking tubes. All local estimates allow a fixed enlargement of the ball.
\end{itemize}
In particular limits of compact pieces of uniformly controlled regular geometry stay in \(\cR\). Here and below a regular region of definite scale means a region with bounded curvature on a definite neighborhood in rescaled units. There are smooth charts with all fixed-order bounds on a smaller neighborhood, by noncollapse and Einstein regularity. When comparing convergences one can pass to common smooth charts there. All references to convergence of cycles mean transport by such charts on a neighborhood of their compact support.

Write \(\cW_0\) for the subclass realized by \(s_i\to0\). The cubic norm in the rescaled metric is then at most $Js_i^3\to0$. Every limit in \(\cW\) with Euclidean volume growth is in \(\cW_0\), since a positive lower bound on the units forces a bounded diameter. In particular cones, and all the blow-downs used here, belong to this subclass. Given finitely many further fixed rescalings of such a limit one can take the smooth index large enough that the largest distance unit still tends to zero.

Here is the transfer construction for a fixed finite nerve on a neighborhood of a compact region. For a compactly supported class one can include one exterior open set with constant partition label far away. Shrink a cover with margins. On the approximating manifolds choose smooth partitions $\phi$ with the same nerve constraints and bounded gradients in the rescaled metric. They can be taken to converge smoothly on compact regular sets and uniformly on the compact region after extraction. Start with nonnegative Lipschitz cutoffs with margins and sum bounded below, using distances to finite nets. Apply heat flow upstairs at a sufficiently small fixed positive time, then truncate smoothly below a small positive threshold to preserve the margins. The displacement is uniformly small by the Gaussian bound \cite[(2.13)]{arXiv-1812.03712} and doubling, and Lipschitz constants do not increase under the heat flow by \cite[Theorem~4.1]{arXiv-1303.4382} at equal times. On regular compact sets use interior parabolic estimates. Normalize the sums. The margins preserve all empty intersections of closed supports. In the exterior case one can arrange that only the exterior label is used far away.

For an alternating real cocycle $c$ the closed Whitney form is
\begin{equation}\label{short2:whitney}
            \tau(c)=\sum_{a,b,d} c_{abd}\,\phi_a\,\dd\phi_b\wedge\dd\phi_d .
\end{equation}
It is bounded, smooth on the regular set and represents the nerve pullback class by integration on simplices. The full alternating sum restricts to twice the coordinate area form times \(c_{abd}\) on an oriented triangular face. Closedness follows from the cocycle identity and \(\sum\dd\phi_a=0\). Thus on the abstract nerve the piecewise smooth form integrates to \(c\). Naturality follows by simplicial approximation and Stokes applied to the straight simplex homotopies on subdivided cycles. This also applies on the approximants, including integrality for integral cocycles. On a compact regular cycle the nerve maps agree up to homotopy by linear interpolation in common simplices. We need this construction both on the initial compact limit and for compact regions in a member of $\cW_0$.

\subsection{Local exactness and the analytic locus}\label{short2:analytic}\label{short2:S3}
Call \(x\in W\) good if on \(B_s(x)\cap\cR\) for some \(s>0\) there is an \(L^2\) one-form \(a\) with \(\dd a=\omega\) in distributions. By Theorem~\ref{kah:T1} a good point has local Lipschitz potentials, smooth on the regular part, and a normal analytic neighborhood whose sheaf consists of the continuous functions holomorphic on the regular part. Here $\dc=i(\db-\partial)$. Holomorphic functions in this sheaf are locally Lipschitz, by the harmonic gradient estimate or Lemmas~\ref{kah:T2} and \ref{kah:T3}. A cone is good everywhere, by its potential \(r^2/4\). Indeed the radial volume law and Laplacian comparison give \(\Delta(r^2/4)=3\) as in the deficit calculation of Lemma~\ref{kah:init}, now with zero deficit. On the regular set the potential is smooth and Bochner with \(|\dd(r^2/4)|^2=r^2/4\) gives Hessian \(g/2\). Its \(\dc\) is locally bounded. We call a limit good if all its points are good. We first establish some consequences. Cohomology without displayed coefficients is real.

\begin{lemma}\label{short2:T3}\label{short2:quotient}
On a good limit the analytic smooth locus equals \(\cR\). The singularities are canonical. Outside a closed discrete set the space and the metric are smooth orbifolds. Along the singular curves there the local model as a complex space is
\(\C\times(\C^2/\Gamma)\) with \(\Gamma\subset\SU(2)\) finite.
\end{lemma}
\begin{proof}
In a smooth analytic chart choose a holomorphic coordinate frame. Its top exterior differential on \(\cR\) is \(h\Omega\), where \(\Omega\) is the limit unit parallel volume form. The function \(h\) is locally bounded by the Lipschitz bounds on the coordinates. It extends holomorphically by Section~\ref{kah:S7}. It is nowhere zero since its zero set is contained in the image of \(\Sigma\), of locally finite real two-measure in these coordinates. Thus the metric has both a lower and an upper Euclidean bound, the first by the coordinate gradient bound and the second by its determinant. The extension argument for the potential below now shows that the metric is smooth in the chart.

For clarity, the length metric is also the smooth one locally after this extension. The given metric is the local completion from the regular set, by regular geodesics and density. Smooth lengths can in turn be approximated by lengths avoiding the closed subset of locally finite real two-measure, for instance by perturbing polygonal paths in a coordinate ball and using Fubini. These arguments apply on smaller balls to avoid shortcuts outside the chart. This proves the assertion about the smooth locus.

The nowhere vanishing form \(\Omega\) trivializes the reflexive canonical sheaf by normality. On a resolution its meromorphic pullback has locally integrable squared norm, since \(\Omega\wedge\bar\Omega\) is a constant multiple of the volume measure downstairs off the exceptional set. In a smooth chart a pole along a divisor would violate this integrability. Thus all discrepancies are nonnegative. By \cite[Lemma 5.8]{GK} on the codimension-two structure of analytic klt spaces, we have a product with a klt surface germ at singular points outside a closed discrete subset of this threefold. Use a linearized finite surface cover free off the origin as in \cite[p.~909]{GK}. On the product cover the pulled-back volume form and the reciprocal of its coefficient extend holomorphically over the axis by Hartogs. Invariance at a fixed point forces determinant one, and averaging an inner product puts the transverse group in \(\SU(2)\).

We explain metric extension in the quotient charts, since some of our limits will be noncompact. Work on a smaller relatively compact local smooth uniformizing space with its finite map to \(U\subset W\). Over \(\cR\) we have a local isometry for the pulled back metric. For a bounded coordinate \(f\) upstairs let
\[
                 F=\left(\sum_{\text{over a point}}|\dd f|^2\right)^{1/2}.
\]
It is subharmonic on \(U\cap\cR\) by Bochner and Kato. For balls with \(B_{2t}\Subset U\), the Caccioppoli inequality for \(f\) gives \(\int_{B_t}F^2\le C t^4\). Indeed integrate on the preimage with a pulled back cutoff and first cut away the singular set by the zero-capacity cutoffs downstairs. The bound for \(f\) makes the extra error tend to zero, and the finite number of sheets only changes the constant. Cover a compact part of \(\Sigma\) by \(O(t^{-2})\) balls of radius \(t\), using the tubular volume estimate and noncollapse. In the \(O(t)\)-tube we get \(\int F^2\le Ct^2\). A second Caccioppoli inequality, now for the rough harmonic one-forms \(\dd f\), with a cutoff at distance \(t\) from \(\Sigma\), bounds the local integral of the sum of \(|\nabla\dd f|^2\) uniformly as \(t\downarrow0\). Here the error on the tube is at most \(Ct^{-2}\int_{\text{tube}}F^2\). Thus \(F\) has locally finite Dirichlet energy, and weak subharmonicity extends by zero capacity. The local mean value bound gives the desired upper bound on all the coordinate gradients.

On the smooth cover the volume form extends as a nowhere vanishing holomorphic form by removal in codimension two, applied also to the inverse coefficient. The determinant argument again gives uniform ellipticity. In both applications, the continuous pulled back potential has bounded Euclidean Laplacian off the exceptional subset, which in a smooth chart has locally finite real two-measure. The same trace bound holds distributionally. Indeed both the potential and its first derivatives are bounded on the complement by metric comparability and the Lipschitz bound. In each of the two first-order integrations insert cutoffs off a ball cover of radii \(t_i\le t\) with bounded \(\sum_i t_i^2\). The total derivative cost is \(O(\sum_i t_i^5)=o(1)\). Interior Poisson regularity gives \(W^{2,p}_{\mathrm{loc}}\) for every finite \(p\).

Choose local holomorphic coordinates making the nonvanishing volume form constant by integrating its coefficient in one coordinate. The complex Monge--Ampère right hand side is then constant. Extend log determinant from a compact ellipticity interval of complex Hessians by the infimum of its supporting affine functions there. Composing with complex projection gives a concave uniformly elliptic operator on real Hessians, since projection preserves positivity and controls the trace of each positive increment. The solution is a viscosity solution even at the omitted points. For a strict upper or lower contact, perturb the test by small linear functions on a smaller closed ball. All perturbed contacts are interior. The slopes producing contact in the omitted set have measure zero, since they belong to its image by the difference of the two gradients, locally \(C^{0,1/2}\) by the \(W^{2,p}\) bound with \(p>12\). That image has Hausdorff dimension at most four. Thus one can pass to the limit from regular contacts. Subtracting a quadratic with a fixed Hessian solving the equation normalizes the operator to vanish at zero. The real Evans--Krylov theorem \cite[Theorem~6.6]{CCaf} gives interior \(C^{2,\alpha}\) regularity. Schauder estimates for the original equation give smoothness. The metric completion assertion follows as above, now taking a finite quotient.
\end{proof}

Write $\Sigma_*$ for the singular points with no neighborhood having both the smooth orbifold metric and the product chart of Lemma~\ref{short2:quotient}. The complementary condition is open, so $\Sigma_*$ is closed and discrete. It may contain orbifold points. For example, the even sign changes on $\C^3$ give the quotient $w^2=xyz$ by the invariants $a^2,b^2,c^2,abc$. Its three singular axes meet at the origin, where there is no such product chart.

On a cone, $\Sigma_*$ is invariant under dilations and hence contained in the vertex. The link is a compact connected smooth Riemannian orbifold with \(\Ric=4g\) in the orbifold sense. This follows from the smooth cone identity lifted to local charts. For instance the squared radius is smooth there by its constant Laplacian and Lipschitz bound, and the Hessian identity holds by continuity. Its first real cohomology vanishes, by the orbifold Bochner argument. One can use the usual proof on invariant charts, minimizing the norm of a closed one-form modulo gradients, using compactness, and integrating the Bochner formula. The orbifold de Rham resolution of the constant sheaf follows by averaging on each finite chart. If the vertex is regular the cone is Euclidean.

\subsection{Primitives on punctured neighborhoods}\label{short2:puncture}\label{short2:S4}

\begin{lemma}\label{short2:T5}\label{short2:annulus}
Let $q$ be any point of a good limit $W$. Write $A(s,t)=\{s<d(q,\cdot)<t\}$. There are $s_q>0$ and $C_q<\infty$ such that for $0<s<s_q$ and any smooth orbifold one-form $b$ on $A(s/8,8s)$,
\[
   \inf_f\|b-\dd f\|_{L^2(A(s/2,2s))}
                      \le C_q s\|\dd b\|_{L^2(A(s/8,8s))}.
\]
For smooth approximants converging to $(W,q)$ at $q_i\to q$, the same estimate holds on their annuli about $q_i$ for each such fixed $s$ and all $i\ge i_0(s)$. One can use smooth functions on a neighborhood of the closed middle annulus in either case.
\end{lemma}
\begin{proof}
Take a neighborhood of $q$ meeting $\Sigma_*$ at most at $q$. Its punctured part is a smooth orbifold. Every tangent cone at $q$ is good by its radial potential. Its link has zero first real cohomology by the preceding argument. In particular at an orbifold point the link is $S^5/G$. Even for a nonfree action, a closed orbifold one-form lifts to an exact form on $S^5$, and averaging its primitive gives an invariant primitive. These cone and link arguments also hold without a cubic bound. They use only noncollapse of the Ricci-flat Kähler sequence and the parallel structures.

If either estimate fails, take $s_j\downarrow0$ and violations with constants tending to infinity. In the approximant case, failure of a proposed bound at a fixed $s_j$ gives arbitrarily late violating indices. Choose them so that in units $s_j$ the pointed distances to the corresponding rescalings of $(W,q)$ tend to zero on expanding balls. Thus in both cases a subsequence converges in these units to a tangent cone at $q$. Normalize the left side to one in the rescaled metric. The norms of the exterior derivatives then tend to zero. On the rescaled annuli apply Lemma~\ref{kah:transfer} for the orbifold case and Theorem~\ref{pri:T1} for smooth approximants. These give local gradients with error $o(1)$ on a fixed finite net. We work strictly inside the large annulus, where each orbifold form is bounded on compact sets. The local Sobolev functions can be smoothed on slightly smaller balls with arbitrarily small additional error, using averaging in finite charts.

Here are details of the passage from these gradients to a single one. Choose a small \(h>0\) and an \(h\)-net on the closed cone annulus with radii \(1/3,3\). Take $h$ small enough that the enlarged balls needed for the interior estimates stay in the large annulus. On the sequence use the transported centers and potentials \(f_a\) on radius \(100h\) balls. Use the fixed flag complex on pairs of centers at distance \(<6h\) in the limit. By scalar Poincaré, \(f_a-f_b\) differs from a constant \(c_{ab}\) by \(o(1)\) in \(L^2\) on the radius \(10h\) balls of both endpoints of an edge. The triangle sums are \(o(1)\), by overlap and noncollapse. Project \(c\) to a cocycle with error \(o(1)\) using the fixed finite coboundary matrix.

The cocycle pulls back to zero on the open inner cone annulus with radii \(1/3,3\), since the link has zero first real cohomology. For example, use a partition on the cone with supports in radius \(2h\) balls. Every cycle of edges of length at most \(5h\) among net points within \(3h\) of the annulus of radii \(1/2,2\) can be realized in the open annulus by short geodesics between its endpoints. Switching labels at the midpoints gives the same period as the partition map. In fact at the switching points the two labels are within \(5h/2\), and together with the nearby partition labels they span simplices of the edge complex. Thus on these edges the cocycle is given by differences of vertex constants. Subtract the constants from the \(f_a\) and patch by a partition on radius \(2h\) balls of the rescaled spaces, with bounded gradients. For large indices overlapping supports have limiting center distance at most $5h$. The errors of the patched gradient are \(o(1)\) on the inner annulus. This contradicts normalization.
\end{proof}

\begin{lemma}[Negativity near a point]\label{slice:noclosed}
On a manifold in \eqref{short2:sequence} let $U\in H^2(X,\R)$ restrict to zero off $B_r(x)$. For $r$ sufficiently small, $U$ has a closed representative supported in $B_{Cr}(x)$ of $L^2$ norm at most $C\|U\|$. In particular
\[
  \left|\int U\omega^2\right|\le Cr^3\|U\|,\qquad
  0\le \int U^2\omega+\|U\|^2\le Cr^6\|U\|^2 .
\]
The constants depend only on the diameter bound. No compact real four-dimensional submanifold $F$ without boundary, with $\omega|_F$ symplectic and with trivial normal bundle, can lie in such a ball. In particular this excludes closed symplectic components of regular fibers of smooth maps to a real surface.
\end{lemma}
\begin{proof}
There is $16r\le s\le Cr$ with the annular estimate of Lemma~\ref{short2:annulus} for smooth forms at $x$, with constant at most $C$. Otherwise take failures with $C=i$ and $r_i<i^{-2}$. Among scales in $[16r_i,i r_i]$ there are $s_i$ giving a pointed conical limit in units $s_i$. Indeed divide the interval into $\lfloor\sqrt{\log i}\rfloor$ equal parts in log scale and use the midpoint of a part with smallest drop of volume ratio. Both endpoint factors tend to infinity and the drop tends to zero. The cone is good by the radial potential and its link has zero first real cohomology. The proof of Lemma~\ref{short2:annulus} with Theorem~\ref{pri:T1} on the smooth balls gives a fixed annular constant, a contradiction.

Write $u$ for the harmonic representative and $u=\dd a$ outside the ball. On the middle annulus take a smooth $f$ with $\|a-\dd f\|_2\le Cs\|u\|_2$. Use an exterior cutoff $\chi$, zero up to $3s/4$, one beyond $3s/2$, with $|\dd\chi|\le C/s$. The representative
\[
       u-\dd(\chi a+f\,\dd\chi)=(1-\chi)u-\dd\chi\wedge(a-\dd f)
\]
has the claimed bounds. Pairing it with any unit parallel two-form costs at most $Cr^3\|U\|$ by volume comparison. This proves the first integral bound. The trace part $t$ of $u$ and its real $(2,0)+(0,2)$ part $v$ are parallel by the K\"ahler identities and Bochner. Thus $\|t+v\|_2\le Cr^3\|U\|$. The middle expression in the second bound equals $3\|t\|_2^2+2\|v\|_2^2$ by the Hodge star formula.

For such a submanifold $F$ use $U=\mathrm{PD}[F]\in H^2(X,\R)$, supported in a tubular neighborhood inside the ball. It is nonzero since $\int_F\omega^2>0$. Its square vanishes by the self-intersection formula since the normal Euler class is zero. This contradicts the second bound for small $r$. At a regular fiber the differential identifies the normal bundle with the fixed tangent space of the target.
\end{proof}

\begin{proposition}\label{short2:T6}\label{short2:exact}
On a good $W$, for the inclusion $j:\cR\hookrightarrow W$ one has $j_*\R=\R$ and $R^1j_*\R=0$. Consequently for every open $U\subset W$,
\begin{equation}\label{short2:inject}
                  H^2(U)\longrightarrow H^2(U\cap\cR)
                  \quad\text{is injective}.
\end{equation}
\end{proposition}
\begin{proof}
Normality gives local connectedness of the regular locus across the missing set. At an orbifold point take a basis of linearized balls $B/G$ with effective action. The preimage of the regular set is $B$ minus the fixed subspaces of the nonidentity elements. These subspaces have real codimension at least four, since their images lie in $\Sigma$ and a finite isometric quotient preserves Hausdorff dimension. The complement is simply connected by perturbing filling disks relative to their boundary to avoid all the subspaces. It is a finite covering of the regular part of $B/G$, which therefore has zero first real cohomology. This includes quotient points of $\Sigma_*$.

Near a non-orbifold point start with a smooth closed one-form on the regular part. On the punctured neighborhood, modify it by a differential to extend over the orbifold locus. Indeed, on small quotient charts write it as $\dd f_i$ on the regular set. Subtract the differential of a partition average of the $f_i$, using also regular charts. On each chart the new form extends smoothly, since the differences $f_i-f_j$ are locally constant up to the missing set by local regular connectedness.

Lemma~\ref{short2:annulus} now gives exactness on every sufficiently small middle annulus. The infimum there is zero, so all periods on its regular part vanish by pairing against compactly supported smooth dual forms. Take bands $0.6s<d<1.6s$ at successive dyadic radii. All portions of the overlap with the next band are connected to each other inside $s/2<d<s$ by convergence after scaling to cones with connected link. Indeed a finite chain of balls in the limiting annulus works with strict margins. Their regular parts are connected through slightly larger balls by regular geodesics. Thus the primitives can be adjusted by constants to agree on the overlaps. This proves the stalk assertions. The low-degree Leray sequence gives \eqref{short2:inject}. We may use \v Cech cohomology since the open spaces involved are paracompact and locally contractible by local subanalytic triangulation \cite{Tri}.
\end{proof}

\begin{lemma}\label{short2:T7}\label{short2:kahlerclass}
On a good \(W\) the local potentials give a class \([\omega]\in H^2(W)\) whose restriction to \(\cR\) is the ordinary Kähler class.
\end{lemma}
\begin{proof}
On overlaps a difference of two potentials is locally the real part of a holomorphic function. Indeed its \(\dc\) is closed on the regular set and is locally exact there, up to the singular set, by Proposition~\ref{short2:exact}. The conjugate function so obtained has bounded gradient and extends continuously on smaller balls by regular geodesics. The sheaf assertion for good limits applies. The usual connecting maps for pluriharmonic differences give \([\omega]\) with the normalization of \(\dc\) above. Equivalently, take local primitives \(\dc u_i\), write their differences as \(\dd f_{ij}\) with the continuous conjugate functions just obtained on a refinement, and take the constant cocycle of triple sums. This construction is compatible with holomorphic pullback by using the potentials.

\end{proof}

\paragraph{A bounded primitive for the nerve comparison.}
On any compact region in a good limit we can choose a finite refined cover as in Lemma~\ref{short2:kahlerclass}, with
\begin{equation}\label{short2:nervepot}
   \dd\dc u_a=\omega,\qquad \dd f_{ab}=\dc u_a-\dc u_b,\qquad
   f_{ab}+f_{bd}+f_{da}=c_{abd}
\end{equation}
on the regular set, $f_{ab}=-f_{ba}$ and $c$ constant on each triple overlap. Indeed cover the compact pairwise overlaps of a shrinking by finitely many neighborhoods with conjugates. Refine to diameter below their Lebesgue numbers, retain parent labels and choose one conjugate for each new pair near its closed overlap. Triple sums are locally constant by regular connectedness near each point. Refine once more for constancy on the triples. Functions and gradients in these formulas are bounded on the necessary supports.

For a partition as in Section~\ref{short2:S2} the bounded one-form
\begin{equation}\label{short2:nerveA}
     A=\sum_a\phi_a\left(\dc u_a-\dd\sum_b\phi_b f_{ab}\right)
              \qquad\text{satisfies}\qquad \dd A=\omega-\tau(c).
\end{equation}
Indeed terms involving $\dd\phi_a\wedge\dd f_{ab}$ cancel the terms with $\dd\phi_a\wedge\dc u_a$, and $\sum f_{ab}\dd\phi_a\wedge\dd\phi_b=\tau(c)$ by the triple sums. Adding a constant cochain to the $f_{ab}$ allows any change of $c$ by a coboundary.

\begin{lemma}\label{short2:T2}\label{short2:compactclass}
Let $W\in\cW_0$ be good. Fix $l<u$. Suppose $t$ is continuous, $\{t\le u\}$ compact, and $[\omega]$ zero on a band $\{l<t<u\}$. Then $\omega$ has zero period on every compact regular two-cycle in $\{t<l\}$.
\end{lemma}
\begin{proof}
Choose a closed subband strictly inside the band with positive width in $t$. On the inside and through this subband choose the preceding cocycle. After refinement we may assume it is identically zero on the subband. Indeed its restriction to the compact subband becomes a coboundary on a finite refinement by the definition of \v{C}ech cohomology. Use a shrinking and extend the refinement to a neighborhood of the subband, adjoining sets off it. Compactness and the margins retain the nerve constraints. Extend the correcting cochain arbitrarily on the remaining pairs and adjust $f_{ab}$ by constants. Thus $\tau(c)$ vanishes on the subband. Cut in its middle and extend by zero to obtain a bounded closed form $\alpha$ on $\cR$. For the partition construction one can add a single exterior label with transition strictly inside the subband, giving coefficient zero to all triples there. Equivalently take $\tau(c)$ on the inside up through the middle of the subband and extend by zero in an open strip of vanishing. The supported labels have the same nerve constraints on the approximants. In particular we get smooth closed $\alpha_i$ supported on a bounded ball in the rescaled metrics, uniformly bounded there, converging smoothly on compact regular sets to $\alpha$.

On a neighborhood of the support on the inside, $\omega-\alpha=\dd A$ as in \eqref{short2:nerveA}. With the singular locus excised by cutoffs of vanishing Dirichlet energy, Stokes gives
\[
               \int_{\cR}\alpha^2\wedge\omega=\int_{\cR}\alpha^3 .
\]
The cutoff error is bounded by a constant times the $L^1$ norm of its derivative. Both integrals are limits on $X_i$ with $\alpha_i$ and $\omega_i'=s_i^{-2}\omega_i$, by the uniform bounds and volume convergence off a regular exhaustion. Write $V_i=\|[\alpha_i]\|_{s_i^{-2}g_i}=O(1)$. The original harmonic norm is $s_iV_i$, and the original support radius is $O(s_i)$. Lemma~\ref{slice:noclosed} and the cubic bound give
\[
  \big(1-Cs_i^6-Js_i^3 V_i\big)V_i^2
       \le\left|\int_{X_i}\alpha_i^2\wedge(\omega_i'-\alpha_i)\right|\longrightarrow0 .
\]
Indeed wedging with $\omega_i'$ and taking the squared harmonic norm both cost $s_i^{-2}$ relative to original units. Thus $V_i\to0$.

A compact regular cycle has a smooth compactly supported dual four-form on $\cR$. Transport it by the regular charts and extend by zero. Its norms stay bounded, so pairing with the harmonic representatives tends to zero. Pairing with $\alpha_i$ gives the same result, which in the limit is the period of $\alpha$. This is the period of $\omega$ on the original inside by \eqref{short2:nerveA}.
\end{proof}

\subsection{Holomorphic approximation at infinity}\label{short2:infinity}\label{short2:S5}

We use the affine cone theorem of Liu--Székelyhidi \cite[Theorem~1, the discussion after Corollary~2 and the end of \S4]{arXiv-1903.04390}. A cone occurring here admits a holomorphic embedding by finitely many homogeneous functions, with the real dilation and the Reeb flow induced by linear actions. The degrees of homogeneous holomorphic functions on such Ricci-flat cones are algebraic numbers. This applies also to cones obtained by successive pointed limits, by diagonal selection, since a cone is its own tangent cone. The holomorphic structure agrees with the one above by the description on the regular locus and extension across the singular set.

\begin{proposition}\label{short2:T8}\label{short2:functions}
Let \(W\in\cW\) be good with Euclidean volume growth. Suppose \(R_j\to\infty\) and \(W\), in the metric \(R_j^{-2}g\) at a fixed point, tends to a cone \(C\). Every homogeneous holomorphic function on \(C\) of positive degree is the limit of global holomorphic functions on \(W\), uniformly on rescaled compact sets and smoothly on regular compact sets. The assertion also holds for pointed convergence of a sequence of cones in \(\cW\) with their vertices, including convergence of the parallel structures on regular compact sets.
\end{proposition}
\begin{proof}
This is the part of the argument of Sun--Zhang \cite[Section 2]{arXiv-2610.29891} that we need on a possibly singular limit. We include the extension. We can use the distance in the weight since only its first derivative occurs in the estimates on the varying spaces.

Let \(n=3\), take \(a>n\) transcendental and use \(r=d(p,\cdot)\) in whichever metric is under consideration. We need the following analogue of \cite[Proposition~2.2]{arXiv-2610.29891} for the cones of \(\cW\)
\begin{equation}\label{short2:hardy}
 \int\left(|\db\xi|^2+|\db^*_{a\log r^2}\xi|^2\right)r^{-2a}
               \ge \kappa\int|\xi|^2 r^{-2a-2}.
\end{equation}
Subscripts on adjoints denote the weight $e^{-\phi}$ for subscript $\phi$. The forms are of type $(0,1)$ with finite $W^{1,2}$ norm and compact support away from the vertex. Here is a verification that the same $\kappa>0$ works throughout $\cW$, following \cite{arXiv-2610.29891}. Work first with smooth forms supported on the regular set. Write $T=Jr\partial_r$, $t=\log r$, $b=a+1-n$. Identify covectors by radial parallel transport and set $v=e^{-bt}\xi$. The right integral without its coefficient is $\|v\|_{L^2(\dd t\,\dd V_Y)}^2$. The weighted Bochner identity expresses the left side as
\[
   \int\left(|\nabla^{0,1}\xi|^2
            +2a r^{-2}|\xi^\perp|^2\right)r^{-2a}\,\dd V,
\]
where $\perp$ excludes the line of $\db r$. Its radial complex derivative contributes
\[
 \tfrac12\|(\partial_t+b+i\nabla_T)v\|^2
      =\tfrac12\|\partial_t v\|^2+\tfrac12\|(b+i\nabla_T)v\|^2 .
\]
Indeed the link operator is formally self-adjoint since $T$ preserves volume, and is independent of $t$ under the specified identification. Thus the cross term integrates to zero.

If the estimate fails, normalize $\|v\|=1$ and let the energy tend to zero. By averaging in $t$, a nonzero slice can be chosen on each link such that after normalization in link $L^2$ its perpendicular component, its $(b+i\nabla_T)$ image and its horizontal $(0,1)$ covariant derivative all tend to zero. The horizontal derivatives are taken in link units, since the factor $r^{-1}$ has been absorbed by the weight. Extend each normalized slice by radial parallel transport times $r^b$. On fixed annuli these extensions thus have $\nabla^{0,1}$ tending to zero. After radial cutoff the unweighted Bochner identity bounds the full $W^{1,2}$ norm. The uniform scalar Sobolev inequality for the norm gives an \(L^3\) bound, so the \(L^2\) mass outside a large compact regular exhaustion of a fixed annulus is uniformly small in the limit, by volume convergence. On the exhaustion use Rellich compactness. The degree of the radial extension passes to the limit since the radial fields converge smoothly on regular annuli by the cone Poisson equation. It equals $F\db r^2$ with $F$ nonzero and holomorphic, since $\nabla^{0,1}\db r^2=0$. Its degree is $b-1=a-n$. The function extends across the orbifold locus by removability on the local covers, and across the vertex by normality. This contradicts algebraicity of degrees. Truncation of the fiber norm and capacity cutoffs give \eqref{short2:hardy} for $W^{1,2}$ forms with the stated support.

In the rescaled spaces put \(\phi=a\log(1+r^2)\) and
\[
  N(\xi)=\int\frac{|\xi|^2}{1+r^2}e^{-\phi},\qquad
  Q(\xi)=\int\left(|\db\xi|^2+|\db^*_\phi\xi|^2\right)e^{-\phi}.
\]
We claim \(Q\ge cN\) with \(c>0\) uniform for large \(j\). Start with smooth compactly supported forms on the regular part. We give the compactness details. On bounded regions with bounded weight and first derivative, local \(W^{1,2}\) bounds follow from the local unweighted Bochner identity after a cutoff. Sobolev gives strong \(L^2\) compactness on interior compact sets as above. The first derivatives of the rescaled distance functions converge strongly in \(L^2\) on compact regular subsets of a cone annulus. In fact the functions converge uniformly, their gradients converge weakly, and all gradient norms are one almost everywhere. The same argument works across the center by exhaustion. Thus the weighted adjoint equations pass weakly to limits and the quadratic energies are lower semicontinuous.

For every fixed \(A>1\), sufficiently far out in the sequence and for every \(T\ge T_A\) there is an estimate
\[
          Q(\xi)\ge(\kappa/2) N(\xi)
        \qquad\text{if }\supp\xi\subset\{e^{-A}T\le r\le e^A T\}.
\]
Otherwise take failures with \(j,T\to\infty\), rescale distances further by \(T^{-1}\) and subtract \(2a\log T\) from the weight. In the new variables the denominator becomes \(T^{-2}+r^2\). Normalize the weighted norm \(N\) to one. These spaces converge subsequentially to a cone, also for a varying sequence of cones. The preceding compactness argument on a slightly wider annulus gives a violation of \eqref{short2:hardy}.

An estimate \(Q\ge c_1 N\) follows for forms supported outside a fixed ball. Multiply by \(A^{-1/2}\chi((\log r-t)/A)\) for \(\chi\in C^\infty_c(-1,1)\) of squared norm one and integrate the annular estimates in \(t\). The derivative costs at most \(C A^{-2}N\), since \(r\ge1\) there. Take \(A\) large, and the starting radius larger than \(e^A T_A\). If the global claim failed, take \(N(\xi_j)=1\), \(Q(\xi_j)\to0\). A local strong limit \(\xi\) on the original limit cone satisfies \(\db\xi=\db_\phi^*\xi=0\) and \(N(\xi)\le1\). It is nonzero, since otherwise a cutoff to the exterior and the exterior estimate would force \(N(\xi_j)\to0\). The weighted Bochner identity on the cone now gives a contradiction. Indeed the weight \(a\log(1+r^2)\) has strictly positive complex Hessian on the regular locus. Apply the identity to the limiting form cut off beyond \(T\), with derivative \(O(1/T)\) on \(T<r<2T\). The error tends to zero by finiteness of \(N\). The identity on compact regions follows by the \(W^{1,2}\) approximation of Lemma~\ref{kah:T2}, or by the same approximation and restricting the positive Hessian term to any regular compact set. Thus \(\xi=0\), as desired.

For the Hilbert complex use the maximal distributional \(\db\) on the regular part with the displayed weight. The estimate extends to the joint domain of this operator and the Hilbert adjoint. Indeed the adjoint agrees distributionally on the regular part, and the weight has bounded local first derivative. Multiply by outer cutoffs, use Lemma~\ref{kah:T2} for local \(W^{1,2}\) across \(\Sigma\), then approximate by compactly supported smooth forms on the regular set in both graph norms. The outer cutoff errors go to zero by the weighted \(L^2\) bound. For a distributionally \(\db\)-closed \((0,1)\)-form \(e\) with finite right hand side the estimate gives a solution
\begin{equation}\label{short2:globalsolve}
       \db u=e,\qquad \int |u|^2 e^{-\phi}
                   \le C\int |e|^2(1+r^2)e^{-\phi}.
\end{equation}
Indeed in pairing \(e\) against a test in the domain of the adjoint, project the test orthogonally to the kernel of the next \(\db\). This leaves its adjoint image unchanged, since the orthogonal complement is perpendicular to the preceding image. Use \(Q\ge cN\), Cauchy--Schwarz, and Hilbert space duality.

Given a homogeneous holomorphic function of degree \(d>0\), choose the transcendental \(a>n+d\). Cut the function off at large radius \(T\), with derivative \(O(1/T)\). The squared error on the right of \eqref{short2:globalsolve} is \(O(T^{2n+2d-2a})\) there. For each fixed \(T\), cut off near the singular set of the cone by zero capacity with arbitrarily small additional error. Approximate smoothly on the regular set and transport to the converging spaces, extending by zero. With a diagonal choice the right hand side for the \(\db\) error tends to zero. Subtract the solutions of \eqref{short2:globalsolve}. The holomorphic results converge locally in \(L^2\) to the given function, and locally uniformly by the local harmonic estimates, including across the singular set as in Section~\ref{ch:kah}. Smooth convergence on compact regular subsets follows by elliptic regularity.
\end{proof}

\subsection{Periods and transverse intersection numbers}\label{short2:measure}\label{short2:S6}

We now define tests on the \emph{smooth} spaces in \eqref{short2:sequence}. They depend only on the real cohomology class. The classes to be tested need not have bounded norm.

\subsubsection{A tube}
Use a smooth map \(f\) to the plane, an oriented base disk \(D\), and a region over \(D\) with a side boundary, proper over compact subdisks. Require that near the side the region and projection have product coordinates
\[
                       D\times(-1,1)\times S,\qquad f=\pr_D ,
\]
where the region is on the nonpositive side of the interval coordinate, and \(S\) is a three-dimensional spherical space form. For a closed two-form \(\alpha\), change it by an exact form in the collar to \(\alpha_0\) vanishing near the side. This is possible since \(H^2(S)=0\). Set
\begin{equation}\label{short2:intersection}
                 I(\alpha)=\int_{\text{region}}\alpha_0^2\wedge f^*\psi ,
                    \qquad \psi\in\Omega^2_c(D),\quad\int_D\psi=1.
\end{equation}
The side collar is taken slightly beyond the included boundary. One can shrink \(D\) around the support of the test. This number is independent of the choices, including the original representative of the class. For changes by exact forms use \(H^1(S)=0\) to make the primitive of the change vanish near the side. For changes of \(\psi\) use compactly supported exactness of the difference on \(D\). Both assertions then follow by Stokes.

At any regular value \eqref{short2:intersection} is the intersection form on the full fiber evaluated on the restricted class, using the orientation induced from the ambient manifold and the plane. Indeed one can concentrate the test in a disk of regular values and integrate along fibers. The relative and absolute degree-two classes of a fiber agree by the rational homology sphere boundary. Cutting a regular fiber along further rational homology three-spheres adds the intersection forms on the pieces. This follows also by making the representatives zero on all the collars. There is no assumption on the connectedness of general fibers in this definition.

We use invariance under small changes several times. Suppose the side is moved to another position in a regular product collar and the base map is changed by a uniformly small homotopy over the compact region involved, with the maps close in \(C^1\) on the collar. Take the test in a still smaller common disk. Choose the representative vanishing on a collar containing both positions of the side over that disk. In the common region the difference of the pullbacks in \eqref{short2:intersection} is exact by the homotopy formula. Its primitive is supported away from the remaining base boundary. Thus Stokes gives equality, with no submersion requirement in the interior during the homotopy. This includes passage to smaller transverse radii when the intervening annulus is regular and is a product over the common base disk. Changes by orientation preserving base coordinates have no effect.

\subsubsection{Measurements at a smooth scale}
Here are explicit control conditions, to specify which tests have compactness. Work in distance units \(s\) about \(y\) and let \(0<\delta<1/100\). Define \(N_\delta(y,s;\alpha)\) to be the supremum of the following nonnegative quantities, including zero.
\begin{enumerate}
\item The absolute period over any finite real piecewise smooth two-cycle of mass at most one, in \(B_{1/\delta}(y)\), with curvature bounded by \(\delta^{-2}\) on the \(\delta\)-neighborhood of its support. The mass bound can be taken on a presentation by simplices with absolute coefficients.
\item The number \(\sqrt{|I(\alpha)|}\) in a tube given by \(|f|<2,\ \rho\le0\). Use the control conditions below.
\end{enumerate}
In the second item take smooth \(f,\rho\) with values in \(\C,\R\), respectively, bounded by \(100\), of Lipschitz constant at most \(1/\delta\). Require
\[
       \{|f|\le 2,\ \rho\le 1\}\subset B_{1/\delta}(y).
\]
In the part of this set with \(|\rho|\le1\) require a product parametrization over the closed disk times \([-1,1]\) with third factor \(S^3/\Gamma\) in its unit round metric, \(\Gamma\subset\SU(2)\) of order at most \(1/\delta\). The first two coordinates are \(f,\rho\). Use bounds \(1/\delta\) for the first two covariant derivatives of the parametrization and its inverse, and the same curvature condition as in the first item on the collar. All requirements are in the distance units of the measurement. Only strictly smaller base disks and subcollars will be used in comparisons. The functions may always be taken on the entire manifold by arranging \(\rho>1\) elsewhere. For a local product construction this is done by increasing \(\rho\) on a wider regular side and cutting off the base coordinates beyond a larger disk, first raising \(\rho\) there where \(|f|>2\). Fixed factors in the chosen coordinates of a given tube can be absorbed by decreasing \(\delta\).

These measurements are monotone as \(\delta\) decreases. Changing the center by a bounded multiple of \(s\) is allowed on decreasing \(\delta\) by a fixed factor. For instance changing it by \(\le 2s\) is allowed on replacing \(\delta\) by \(\delta/2\). For an arbitrary real closed two-form $\beta$ write
\[
             E(\beta;y,s)=\inf_{\lambda}
                 \|\beta-\dd\lambda\|_{L^2(B_s(y))}
\]
over smooth one-forms on neighborhoods of the closed ball. It is monotone under ball inclusion. Its vanishing implies exactness on the open ball by testing against compactly supported closed dual forms. Both $E$ and $N_\delta$ are homogeneous in absolute value. In original distance units, for $s\le 1$,
\begin{equation}\label{short2:size}
    N_\delta(y,s;\beta)\le C_\delta s^{-1} E(\beta;y,2s/\delta)
                     \le C'_\delta s^2 \sup|\beta| .
\end{equation}
For the first inequality, in units $s$ subtract from $\beta$ its orthogonal projection onto the $L^2$ closure of the exact forms used in the infimum on $B_{2/\delta}$. The residual is closed and coclosed in the interior, hence smooth. The subtracted form is exact there by the same duality test. Thus all measurements are unchanged. The residual has $L^2$ norm $s^{-1}E$ in these units. On the cycle supports and the side collars its $C^1$ norm is at most $C_\delta s^{-1}E$ by interior elliptic estimates and bounded geometry. This gives the period bound. On the collar take a primitive bounded by the same expression by integration in the interval and disk and a fixed primitive operator on the spherical factor. There are only finitely many such factors up to isometry for fixed $\delta$, since there are finitely many groups of bounded order and only finitely many unitary representations of each in dimension two up to conjugacy. Use the chart bounds and a cutoff to make the form vanish near the side, preserving the $L^2$ bound up to a fixed factor. Use a fixed unit bump on the base in \eqref{short2:intersection} and $|f^*\psi|\le C_\delta$. This proves the first inequality. The second follows by volume comparison.

\subsubsection{Data on a fixed good limit}
Fix a smooth convergence sequence to a good \(W\), including a choice of the regular identifications. For each compact regular two-cycle \(A\) denote its period on the approximants by \(p_A\). For each connected generic singular curve stratum \(S\), denote by \(w_S\) the value of \eqref{short2:intersection} on the approximants in a small product tube near any point of \(S\). Here use the quotient charts of Lemma~\ref{short2:quotient}, omit discrete exceptions, and orient the curve by its complex structure. We call these numbers data on \(W\), but they are evaluated on the smooth approximants. They are defined eventually for each fixed finite selection. A relation involving finitely many compact chains in \(\cR\) holds exactly on all sufficiently late approximants. There is no asserted convergence of the numbers for an arbitrary sequence of classes.

To define the tube, transport its side and an open collar by regular convergence. Extend the projection to the inside by smooth uniform approximation of the continuous projection on \(W\). For example, use a partition of unity on balls of small radius with the values at approximating centers, blending with the transported functions on a wider regular collar. Lipschitz functions admit uniformly Lipschitz approximations this way, by bounded overlap, with a final smoothing on each manifold. For the transverse defining function take constants deep inside and outside with a regular transition. This construction defines \(w_S\) independently of choices by the invariance above. For two nearby chart choices, use first a common smaller chart, over a disk near a point in the overlap. On a small transverse annulus the changes of orbifold charts lift to smooth changes with invertible normal linear part. The small transverse spheres can be nested by further shrinking, and the region between them is a product over a still smaller disk with spherical annular fibers, by the linear approximation and radial interpolation. The two base projections agree on the stratum after an oriented reparametrization, so their uniform difference near the stratum can be made arbitrarily small relative to the chosen base disk. Stokes then gives equality. A compact path in the stratum uses only finitely many such comparisons. In particular these statements concern equality of quadratic forms on the approximants, even for very large classes.

\begin{lemma}\label{short2:T9}\label{short2:control}
Consider smooth approximants converging to a good \(W\). Fix a center converging to \(y\in W\) and work at scale one. After a subsequence, any sequence of tests for \(N_\delta\), with \(\delta>0\) fixed, is bounded by a fixed multiple of the maximum of finitely many
\[
                         |p_A|,\qquad\sqrt{|w_S|}.
\]
All the cycles, strata and constants in this statement can be fixed on \(W\) after extraction, and the bound holds for all real classes on each sufficiently late approximant.
\end{lemma}
\begin{proof}
A sequence of regular cycle supports has a subsequential compact limit in the regular part, by the definite regular scale. Enclose it in the interior of a compact smooth domain in \(\cR\). Periods on finitely many basis cycles there determine a smooth representative on the domain with supremum bounded by a fixed multiple of those periods. This is finite-dimensional de Rham theory. The mass bound proves the claim.

For tube tests, after taking a subsequence the maps converge locally uniformly. On a smaller side collar they converge in \(C^1\), with a regular limiting product chart, using the two derivative bounds in regular coordinates. Indeed pass to a fixed spherical factor and use the inverse derivative bound for a nonsingular limit differential. The limit parametrization is injective in the interior, since two distinct local inverse neighborhoods with the same image point would still overlap on the approximants. No other part of the side appears in the interior of the control ranges, by compactness of its parametrizing domain. We can smooth a limiting \(C^1\) collar by a small perturbation.

Use a smaller base disk. Replace the limiting projection by a uniformly close map on \(W\) smooth in local analytic embeddings, with \(C^1\) control on the collar. Such approximation is obtained by partitions of unity from ambient charts. By Sard choose a value in the smaller disk regular both on the regular part and on the generic curve strata, avoiding the discrete exceptions. The intersection with the singular locus in the cut region is finite by compactness, since it is discrete away from the finitely many avoided points and stays off the side. More explicitly, along a closed curve stratum the regular value condition gives isolated points, and any accumulation at a missing endpoint would place that endpoint in the same fiber. Near each intersection, in a quotient chart the projection is a submersion on the stratum. On a small product neighborhood it can be used, up to orientation, as the first two real coordinates, by the implicit function theorem upstairs. Cut off small tubes about these points with spherical side, over a sufficiently small common disk of values. On the remainder the central fiber is compact and regular, with spherical space form boundaries. There is a fibration over a smaller disk there by ordinary proper submersion with boundary.

Transport the new projection and sides on this compact regular region to the approximants. Extend inside the little tubes as above, using arbitrary smooth uniform approximations. By the homotopy invariance, the original intersection number is unchanged. Take a regular value upstairs in the smaller disk. Cutting its full fiber shows that the result is a fixed quadratic form in periods on the compact regular piece, plus a sum of the \(w_S\), each with the sign of the local degree on its curve stratum. The assertion follows. Closed components of the regular piece are included in the same intersection calculation.
\end{proof}

\subsection{The link and a separating collar}\label{short2:collar}\label{short2:S7}

Fix a cone \(C=C(Y)\) in \(\cW\). Its link is the orbifold described after Lemma~\ref{short2:quotient}. The singular locus of \(Y\) is a finite disjoint union of circles, possibly empty. Indeed the singular curves off the vertex have no exceptional points there, by dilation invariance of the local product property. The radial and Reeb fields span the curve tangents, the first being tangent by dilation, and the second by complex invariance. A component on the link is consequently an orbit of the nowhere vanishing Reeb field there. A finite chart cover gives finiteness. Small normal tubes have spherical space form boundaries over the circles. Removing their open interiors gives a compact core \(Y_0\) carrying the homotopy type of the regular link.

Define \(M_C\) on sufficiently close smooth approximants by a maximum of finitely many numbers. Take absolute periods on a basis of \(H_2(Y_0)\) at radius one, and \(\sqrt{|w_S|}\) once on each singular curve off the vertex. Empty maxima are zero. In the Euclidean case take zero. Shrinking a tube or moving the basis radially through any fixed compact annulus gives the same tests up to fixed linear changes of basis, with exact equality of the transverse numbers. The choices in this definition are fixed for each \(C\).

We will compare these tests to tests on a second space close to \(C\). To avoid ambiguity about the order of limits consider
\begin{equation}\label{short2:double}
         X_{ji}\ \xrightarrow[\ i\to\infty\ ]{}\ W_j,\qquad
                       W_j\ \xrightarrow[\ j\to\infty\ ]{}\ C .
\end{equation}
For the next proposition impose the following hypotheses on \eqref{short2:double}. The \(X_{ji}\) are members of \eqref{short2:sequence} rescaled to \(s_{ji}^{-2}g_{ji}\), with \(s_{ji}\to0\) as \(i\to\infty\) for each fixed \(j\). The spaces \(W_j\) are good and satisfy one of the two alternatives of Proposition~\ref{short2:functions}. Either they are cones based at their vertices, or all are rescalings of a single good space \(W\) of Euclidean volume growth at one fixed point, with distances divided by \(R_j\to\infty\). Both alternatives provide the required global holomorphic approximation. Goodness by itself would not suffice.

Fix the identifications on the regular core and the sides, and transport in two steps. All constructions on the left of \eqref{short2:double} are for sufficiently large fixed \(j\) and then sufficiently large \(i\). Constants may depend on this \(j\).

\begin{proposition}\label{short2:T10}\label{short2:collarmeasure}
Under the preceding hypotheses on \eqref{short2:double}, for all sufficiently large \(j\) there is an open separating collar \(B_j\) in \(W_j\) within the metric annulus of radii \(1/2,2\), with the following properties.
\begin{enumerate}
\item Each fixed compact cycle in \(B_j\cap\cR_{W_j}\) has absolute period bounded on \(X_{ji}\) by \(K M_C\).
\item Every generic singular curve stratum meeting \(B_j\) has \(\sqrt{|w_S|}\le K M_C\) there.
\end{enumerate}
The bounds hold simultaneously for all real classes, with \(K\) allowed to depend on \(j\) and the chosen cycle or transverse test, independently of \(i\). The collar is a band between two levels of a continuous function smaller than both levels on the ball of radius \(1/2\) and larger than both outside radius \(2\).
\end{proposition}

We prove the proposition in several steps.

\subsubsection{Coordinates near the singular circles}
On one circle choose a homogeneous holomorphic function \(h\) of degree \(d>0\) nonzero at one point, using the cone embedding. Along its complex orbit, the modulus is constant on each circle and its argument varies at speed \(d\) in Reeb time. Normalize the modulus to one at radius one. If the minimal period of the flow on the circle is \(T\), then \(m=dT/(2\pi)\) is a positive integer. On the orbit the restriction of \(h\) is the \(m\)-th power of a one-to-one holomorphic coordinate on the orbit annulus. Indeed, up to constant phase that coordinate is \(\exp(2\pi(\log r+i\tau)/T)\) in Reeb time \(\tau\). This follows from the commuting flows in \(\log r\) and Reeb time with their induced complex structure. Over a small normal tube in a slightly larger annulus there is therefore a single-valued root
\[
                   g=h^{1/m},\qquad t=|g|^{m/d}.
\]
Indeed the tube retracts to the orbit and \(h\) has no zeros there. We choose one branch. The root is holomorphic and \(t=r\) on the orbit. Both \(t\) and the ambient radius are homogeneous of degree one under real dilation. The transverse tube can be chosen invariant under dilation within the annulus. In smooth quotient coordinates the projection \(g\) is a submersion on the curve. For example one can use a smooth orbifold tubular neighborhood in the link, extended by dilation, with angular and radial coordinates replaced by \(g\) at fixed normal coordinates. For sufficiently small tube width these changes are diffeomorphisms on local covers by the inverse function theorem, uniformly over a compact subannulus. Thus the lateral boundary is a smooth bundle of \(S^3/\Gamma\) over the planar annulus of values.

We describe some margins in this construction. Take the original annuli wide enough for \(1/3\le r\le 3\) and work over \(3/4<t<5/4\), with room on either side. Choose a small normal width \(b\) in link units. A transverse defining function can be taken smooth and homogeneous of degree zero on the regular shell with widths between \(b/2\) and \(2b\). On the core interpolate \(t\) and \(r\) by a smooth function of this defining function, equal to \(t\) through the side of the chosen tube and on a slightly wider shell, and to \(r\) outside. This interpolation is homogeneous of degree one, with strictly positive radial derivative. Work simultaneously in the disjoint tubes of all circles.

On \(W_j\), approximate \(h\) by the holomorphic functions of Proposition~\ref{short2:functions}. Their roots \(g_j\) can be chosen in the same tubes. Indeed first uniformly approximate the continuous coordinate \(g\) by continuous functions in a slightly smaller tube, using partitions of unity and Gromov--Hausdorff approximations. The quotient of the holomorphic function by the \(m\)-th power of this approximation is uniformly close to one. Its principal root gives a continuous choice by multiplication, holomorphic locally by the root equation. On the regular side and on all compact regular pieces the chosen \(g_j\) converge smoothly to \(g\). The transported shell separates the interior by using the continuous transverse defining function, kept constant deep inside, as in the construction of tubes in Section~\ref{short2:measure}. Uniform convergence and the margins in the chosen larger annuli ensure properness of the cut tubes over compact subannuli of values. In particular no metric sphere is used as a fiber boundary.

Inside each tube use \(t_j=|g_j|^{m/d}\), with the same interpolation on the smooth regular core using the transported cone radius. The functions on that core are smooth with positive derivative along the transported radial direction. Extend the resulting function continuously inward and outward, below and above the working range, respectively. The core portion of any narrower band about a value near one is consequently a product with the truncated regular link, with small changes of its side understood by isotopy. This follows by flowing in the transported radial direction, tangent to the lateral sides. The entire band separates as asserted in the proposition.

\subsubsection{Regular fibers at a fixed scale}
For a fixed large \(j\), exclude the images of all points of $\Sigma_*$ in the tube, including its exceptional quotient points. Also exclude the critical values of \(g_j\) on the regular locus and on each remaining singular curve stratum. There are only finitely many such values on a compact subannulus in the working range. On the side there is a submersion by smooth convergence. In the interior this finiteness follows from local analyticity. In a local embedding the critical set on the smooth locus is described by the rank minors of the defining equations augmented by the differential of \(g_j\). Its closure there is the union of the analytic components meeting the smooth locus. On each such component the function is constant. The analogous assertion on each analytic curve follows by normalization. Work in finitely many neighborhoods over the compact subannulus. This allows also components mapping to a single value.

On the complement of these values the truncated fibers are compact orbifolds with smooth boundary \(S^3/\Gamma\) and at most finitely many isolated quotient points. Over a regular value, at each intersection with a singular curve the projection on the curve is submersive. In an orbifold chart the lifted map is then a submersion, and one can use equivariant horizontal lifts tangent to the boundary. Properness gives local trivializations by integrating these lifts. Thus the regular part of the tube is a smooth fiber bundle over the punctured planar annulus with the singular points removed in each fiber. The regular part of a fiber retracts onto the compact piece \(L\) obtained by deleting small open conical neighborhoods of these points, leaving spherical space form boundaries. All the fibers over this connected punctured base have the same topology. The finite sets of points are transported by the orbifold trivializations.

\subsubsection{One filling and its intersection form}\label{short2:filling}
We justify the following assertions for this fixed \(j\):
\begin{equation}\label{short2:L}
      L\ \text{is connected},\qquad H^1(L)=0,\qquad
      \text{the intersection form of \(L\) is negative definite}.
\end{equation}
Moreover the periods on \(L\) and the transverse numbers at the deleted points, with square roots of absolute values, are bounded by \(K M_C\) on the smooth approximants, as in the proposition.

Fix one ordinary value $v$ of $g_j$ in the working annulus. Use a base disk about it with room in a larger annulus. The outer intersection number $I$ on $X_{ji}$ is the corresponding $w_S$ from $C$. Indeed on base disks of fixed small size the outer side is regular and the double transports give the same number by Section~\ref{short2:measure}. Finitely many such disks suffice. One can then shrink the disk at $v$ with $j$ fixed. For tube width $b$ sufficiently small and $j$ sufficiently large the outer boundary of the fiber is positive on the standard contact planes. In units comparable to $b$ the cone fiber at the side is smoothly close to a linear transverse disk modulo $\Gamma$, cut on a round sphere. This follows in the orbifold charts since $\dd g$ is nonzero along the orbit and vanishes on the normal space by $\Gamma$-invariance. The positivity persists on both transports.

We realize this particular fiber on $X_{ji}$ by filling each of its finitely many quotient points $z$ separately. Transport $g_j$ smoothly on compact regular sets, with a smooth uniform approximation elsewhere. Its level $v$ persists on the compact regular piece, where it is symplectic with its complex orientation. At $z$ use orbifold coordinates $(u,y)$ with $u=c_z(g_j-v)$ and the metric standard at the origin, for a complex constant $c_z\ne0$. This choice is possible by the equivariant inverse function theorem. In distance units $h_i\downarrow0$ sufficiently slowly, the smooth approximants there converge to $\C\times\C^2/\Gamma_z$ with first coordinate $u/h_i$. Arrange by the same slow choice that the transported functions in this coordinate differ by $o(1)$ from the first coordinate, smoothly on fixed regular shells and uniformly inside. Outside these boxes the entire level is the transported punctured fiber up to isotopy, with no other components, and is symplectic. Indeed for each fixed small box size this follows by compactness away from the level, and regular convergence on the part of the level outside the boxes. Take the diagonal over a decreasing sequence of sizes. The compact pieces for different sizes differ only by product collars.

Inside each box take a harmonic approximation $f_i$ to $u/h_i$ as in Section~\ref{ch:slice}. Choose $w_i\to0$ giving a full symplectic fiber by Proposition~\ref{slice:symplectic}, first working in each fixed small target disk. Replace the transported normalized function by $f_i-w_i$ near the center. Interpolate on $1<|y|/h_i<2$ for $|u|/h_i<1$, where the two functions are smoothly close to the projection. The level stays transverse and symplectic there. Close the cutoff in $1<|u|/h_i<2$, where the uniform approximation keeps the level absent. These boxes and cutoffs can be specified by continuous coordinate norms with smooth approximations inside and transported smooth coordinates on the regular shell. Return to the original base coordinate after each replacement. Thus $v$ is a regular value, and the changes, uniformly $o(1)$ and fixed near the outer side, preserve $I$. To compute a small piece's intersection number, first cut at a fixed small transverse radius at $z$ over a fixed disk about $v$. This gives exactly $w_{S_z}$ by the homotopy on this fixed tube. By the slow diagonal choice above the part from that radius down to the replacement box adds only a transported product collar to the fiber and leaves its intersection pairing unchanged. The local degrees are positive.

The resulting regular fiber over the disk is symplectic of real dimension four and lies in a shrinking ball in the original units. Lemma~\ref{slice:noclosed} excludes closed components. Its single outer boundary therefore gives a connected weak filling. The argument at the end of Section~\ref{ch:slice} gives zero first real cohomology and a negative definite intersection form. Each attached piece meets the compact part $L$ in just one rational homology sphere, so $L$ is connected. Mayer--Vietoris makes its first cohomology a summand and splits the degree-two pairing orthogonally. This proves \eqref{short2:L} and, in a fixed period basis on $L$,
\begin{equation}\label{short2:split}
             -I= B_L(p_L,p_L)+\sum_{z}(-w_{S_z}),
                \qquad B_L>0,\qquad -w_{S_z}\ge0 .
\end{equation}
Since $\sqrt{|I|}\le M_C$, this gives both bounds at any fixed ordinary fiber. The construction is independent of the class tested.

\begin{proof}[Completion of the proof of Proposition~\ref{short2:collarmeasure}]
Choose an interval of values near one for \(t_j\) with closure avoiding the radial values of all the finitely many exclusions in all the tubes. Its width may depend on \(j\). The open band is \(B_j\). In each tube the band in the regular set is a bundle over a planar annulus with fiber homotopy equivalent to \(L\). Its second cohomology injects into the second cohomology of a fiber by \eqref{short2:L} and the cohomology sequence of a mapping torus. In fact the possible kernel is the cokernel of monodromy minus identity on \(H^1(L)\), which vanishes. Equivalently the second homology is generated by fiber cycles. Every singular curve meeting the band there meets an ordinary fiber to which \eqref{short2:split} applies.

Glue these tubes to the transported smooth core using slightly overlapping shells. On each overlap the first cohomology comes from the base annulus, since the side fiber is a rational homology three-sphere. It is thus supplied by the tube. Mayer--Vietoris shows that the core and the tube fiber cycles together generate the second homology of the regular band. The core periods are bounded by \(M_C\) using the transported radial isotopy and a fixed linear change of basis. Each relation in this homology uses only a compact regular chain and so holds on all sufficiently late \(X_{ji}\). This proves the proposition. If the link has no singular circles, only the smooth core is needed.
\end{proof}

\subsection{From a collar to the interior}\label{short2:interior}\label{short2:S8}

\begin{lemma}\label{short2:T11}\label{short2:relative}
Suppose \(W\) is good and \(H_4(W)=0\). For \(l<u\) let \(B=\{l<t<u\}\) be a separating band of a continuous function, with \(\{t\le u\}\) compact. Every compact regular two-cycle inside \(\{t<l\}\) is homologous in \(\cR\) to a finite real combination of cycles in \(B\cap\cR\).
\end{lemma}
\begin{proof}
It suffices by duality over a field to take a class in \(H^2(\cR)\) zero on \(B\cap\cR\) and show that it vanishes on each such cycle. By Mayer--Vietoris its restriction on the inside extends by the zero class on the outside to a class \(\beta\) on \(\cR\). One can take a representative zero on the outside of a slightly smaller band, by cutting off a primitive on the band. Its support has compact closure in \(W\), though it need not be compact in \(\cR\).

Under ordinary to Borel--Moore Poincaré duality on the smooth oriented \(\cR\) \cite[Chapter~V]{Bred}, \cite[\S10.1]{Goresky}, \(\beta\) is represented by a locally finite four-cycle whose support still has compact closure in \(W\). For example lift \(\beta\) to cohomology relative to the exterior open set and use the cap product with a sufficiently fine locally finite fundamental cycle. Enclose this closure in the interior of a compact \(K\) which is a finite union of closed analytic chart balls (intersections with closed ambient balls compactly contained in the charts). The cycle gives a class in
\[
             H_4^{\mathrm{BM}}(K\setminus\Sigma)
                           =H_4(K,K\cap\Sigma).
\]
Here one needs only compact triangulated pairs \cite[\S5.4]{Goresky}. For clarity, embed the finite union using finitely many real subanalytic cutoff coordinates \((a_i,a_i F_i)\), where \(F_i\) are local analytic embeddings and \(a_i=(r_i^2-|F_i|^2)_+\) on their charts, extended by zero with compact support there. Choose the positive sets to cover \(K\). The map is injective and continuous, hence a homeomorphism onto its image. The images of \(K\) and \(K\cap\Sigma\) are compact subanalytic sets, by taking graphs in relatively compact chart pieces and projecting. They admit a compatible triangulation \cite{Tri}. The same construction works for any larger finite union, including \(K\) among the sets to triangulate.

Since \(\dim_{\R}(K\cap\Sigma)\le2\), the relative class lifts to \(H_4(K)\). A finite representative bounds in \(W\) by \(H_4(W)=0\). Enclose the compact image of this bounding chain and \(K\) in a larger such union \(K'\). The class is zero in \(H_4(K',K'\cap\Sigma)\). In a compatible triangulation the finite-pair identification above commutes with the inclusion, which is proper also on deleting \(\Sigma\). Thus the original class in \(H_4^{\mathrm{BM}}(\cR)\) is zero by proper pushforward, as required.
\end{proof}

\begin{lemma}\label{short2:T12}\label{short2:stein}
Let \(W\) be good with Euclidean volume growth and \([\omega]=0\). Then \(W\) is Stein. In particular it has no positive-dimensional compact analytic subsets and \(H_4(W)=0\).
\end{lemma}
\begin{proof}
Write \(r=d(p,\cdot)\). On any compact ball use \eqref{short2:nerveA} with $c=0$ to get a bounded primitive of $\omega$ on its regular part. Indeed $[\omega]=0$ makes the finite cocycle a coboundary on a refinement, as in Lemma~\ref{short2:compactclass}. For all sufficiently large \(R\) there is on \(B_{2R}(p)\) a Lipschitz potential \(u_R\) for \(\omega\) with
\[
                     \sup |u_R-r^2/4|=o(R^2).
\]
Indeed apply Sections~\ref{kah:S3}--\ref{kah:S6} in units \(R\). Along any sequence tending to infinity a subsequence converges to a cone, with a uniform positive lower volume ratio. These and the primitive on a fixed larger multiple of the ball are all that is used in Lemma~\ref{kah:init}. No initial bound on the primitive is required. The iteration is in fixed units. Each potential is strictly plurisubharmonic. In a local embedding \(F\), the difference \(u_R-\epsilon|F|^2\) is plurisubharmonic on the regular part for small \(\epsilon>0\) by the local gradient bound for the coordinates. It is continuous and locally bounded across the singular locus, hence weakly plurisubharmonic on the whole chart. Continuity then gives plurisubharmonicity by \cite[Definition~1.5, Theorem~1.10 and Corollary~1.12]{DemPSH}. In particular the difference extends locally to a plurisubharmonic function in the ambient coordinates. Adding back the positive quadratic gives an ambient strictly plurisubharmonic extension.

Take \(R_j=2^j\), starting sufficiently late, and put
\(F_j=R_j u_{R_j}-R_j^3/56\). On \(R_j/2\le r\le R_j\) use \(\max(F_j,F_{j+1})\), using the first function alone in the initial inner ball. Indeed
\[
             F_{j+1}-F_j=R_j(r^2/4-R_j^2/8)+o(R_j^3)
\]
is negative near the inner end and positive near the outer end. The pieces agree across seams and \(F_j\ge cR_j^3\) on the indicated annulus. This gives a continuous strictly plurisubharmonic exhaustion, since locally one can subtract the same small positive quadratic before taking a finite maximum. Use this exhaustion for both functions in Narasimhan's criterion \cite[Theorem~II, p.~195, and Definitions~1--2, pp.~198--199]{Nar} to conclude that $W$ is Stein. The homotopy dimension bound for a Stein threefold \cite[\S0.1.1]{arXiv-2410.04291} then gives $H_4(W)=0$.

\end{proof}

Here is the implication of the preceding results for a \emph{fixed} complete good limit \(W\). In the statement, the measurements \(M_C\) are at the blow-down scales in \eqref{short2:double}, with consistent choices of the core and tube transports.

\begin{proposition}\label{short2:T13}\label{short2:propagate}
Suppose \(X_i'\to W\) is a smooth approximating sequence, and \(W\) is good with Euclidean volume growth. Let \(R_j\to\infty\) give a cone \(C\) at infinity. Let \(\alpha_i\) be any sequence of real closed two-forms on \(X_i'\). Suppose that for every sufficiently large fixed \(j\),
\begin{equation}\label{short2:outerzero}
             M_C(\omega_i')\longrightarrow0,\qquad
             M_C(\alpha_i)\longrightarrow0 \qquad(i\to\infty)
\end{equation}
in distance units \(R_j\). Here \(\omega_i'\) are the Kähler forms for the convergence to \(W\), before the blow-down. Then for every fixed compact regular cycle of \(W\) and each generic singular curve stratum,
\[
                         p_A(\alpha_i)\to0,\qquad w_S(\alpha_i)\to0 .
\]
In particular \(N_\delta(y_i,1;\alpha_i)\to0\) for any fixed \(0<\delta<1/100\) and converging centers.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{short2:collarmeasure} at fixed \(j\). Use the units before blow-down for the two-forms in \eqref{short2:outerzero}. At fixed \(j\) the Kähler form in the blown-down units differs only by the constant \(R_j^{-2}\). Thus by regular convergence the actual Kähler form on \(W\) has zero period on every cycle in the regular collar. By \eqref{short2:inject} its class vanishes on the collar. Lemma~\ref{short2:compactclass} now gives zero on all interior regular periods.

Exhausting by these collars gives zero on every regular period of \(\omega\). Thus \([\omega]=0\) by \eqref{short2:inject} on \(W\).

By Lemma~\ref{short2:stein} we have \(H_4(W)=0\), so Lemma~\ref{short2:relative} expresses each fixed inner regular cycle by finitely many regular cycles of the chosen collar. These relations in \(\cR\) persist on the approximants. The second part of \eqref{short2:outerzero} and Proposition~\ref{short2:collarmeasure} give the required vanishing for \(\alpha_i\). Each irreducible singular curve through the inside reaches the collar, since it is closed and cannot be compact. Its generic stratum remains connected on removing discrete exceptions, as seen on its normalization. Transport of the transverse number along a fixed compact path gives the other assertion. The conclusion about \(N_\delta\) follows from Lemma~\ref{short2:control} by contradiction on a subsequence.
\end{proof}

We need also the quantitative, fixed-space version for a sequence of cones \(W_j=C_j\to C\). In this case \(H_4(C_j)=0\) by contractibility and every singular curve away from the vertex is unbounded. Therefore for each sufficiently large \emph{fixed} \(j\), the two bounds of Proposition~\ref{short2:collarmeasure} control any fixed regular periods and generic transverse numbers on \(C_j\) by \(K_j M_C\) on approximants. Indeed move the cycles to the inside by dilation on \(C_j\), and use Lemma~\ref{short2:relative}. This includes the tests \(M_{C_j}\) themselves. Neither a uniform bound on \(K_j\) nor a uniform bound on the number of critical values in the construction of the collars is required.

\subsection{Uniform comparison on cones}\label{short2:uniform}\label{short2:S9}
We specify the compactness argument in detail. All smooth approximants here and below are taken from the given sequence in admissible units, allowing subsequences and the diagonal choices of Section~\ref{short2:limits}. Transports to a fixed cone use regular convergence for the cycles and the entire side collars, and uniform approximation of the tube projections inside. These choices can also be made after passing through an intermediate good limit in \eqref{short2:double}. In comparing two choices realizing the same convergence on a compact regular set, the transition maps tend smoothly to the identity there. This follows in smooth charts from convergence of the metrics and the isometry equation for the transition maps. Thus fixed compact cycles are homologous for large indices and side changes have the invariance of Section~\ref{short2:measure}. If using different identifications of the cone we always transport the entire list of tests together. In a subsequential limit the discrepancy is a pointed isometry preserving the limiting structures after alignment. No choice of basis varying with the smooth index is required.

\begin{lemma}\label{short2:T14}\label{short2:delta}
There exists \(0<\delta_0<1/100\) such that for every fixed cone \(C\in\cW\) and every fixed \(0<\delta\le\delta_0\) the comparisons
\begin{equation}\label{short2:equiv}
                N_\delta(y,1;\alpha)\le K M_C(\alpha),
             \qquad M_C(\alpha)\le K N_\delta(y,1;\alpha)
\end{equation}
hold for all classes on sufficiently late smooth approximants centered at the vertex. The constant may depend on \(C,\delta\). The assertion is sequential, for every sequence converging to \(C\) with the indicated transports.
\end{lemma}
\begin{proof}
The first estimate holds for every fixed \(\delta\). A failing sequence of tests has the bound in Lemma~\ref{short2:control}. On \(C\), all regular cycles used there are homologous to fixed linear combinations of the basis, and all transverse numbers are included in \(M_C\). This gives a contradiction.

For the second estimate, at a fixed cone the transported tests defining \(M_C\) are themselves admissible up to a constant at some positive threshold depending on the cone. For a cycle use a constant rescaling of its real coefficients to meet the mass bound. For a tube use the regular bounds on its fixed smooth side, the Lipschitz extensions with uniformly bounded constants on the interior, and the freedom of changing these extensions by homotopy. These bounds apply equally to transports through sufficiently close intermediate spaces when the side and cycles converge smoothly and the projections are uniformly approximated. For the latter assertion one may replace the interior extensions on the final smooth spaces by direct uniformly Lipschitz approximations from \(C\), keeping the transported collar. The changes are uniformly small, so they leave all intersection numbers unchanged.

If no common positive threshold existed, take \(\delta_j\downarrow0\) and cones \(C_j\) for which the second estimate fails, and pass to \(C_j\to C\). For each \(j\) use a smooth sequence tending to \(C_j\) witnessing failure with unbounded ratios. If the witnesses use different sequences for different proposed constants, choose one late member for each constant, with errors tending to zero also on a regular exhaustion and in the chosen finite transports. Apply the last paragraph of Section~\ref{short2:interior} to these double limits. For all large fixed \(j\), \(M_{C_j}\le K_j M_C\) eventually. The tests \(M_C\) are controlled by \(N_{\delta_j}\) by the preceding paragraph since their threshold stays positive. This contradicts the choice for that fixed \(j\). In these and subsequent uses a ratio is infinite when the denominator vanishes and the numerator is positive.
\end{proof}

\begin{lemma}\label{short2:T15}\label{short2:block}
Fix \(0<\delta\le\delta_0\). There is \(K_\delta<\infty\) independent of the positive integer \(m\) such that for every fixed \(m\), on any smooth sequence tending to any cone of \(\cW\) at scale one, for all sufficiently late indices (the starting index may depend on \(m\)),
\begin{equation}\label{short2:blockeq}
             N_\delta(y,1;\alpha)
                     \le K_\delta N_\delta(y,2^{-m};\alpha)
\end{equation}
for every real class. The reverse comparison, with the same constant, holds as well. Here \(y\) tends to the vertex.
\end{lemma}
\begin{proof}
If this fails there are \(m_j\), cones \(C_j\to C\), and sequences tending to each fixed \(C_j\) with ratios exceeding \(j\). On \(C_j\) take the core cycles, collars and projection approximations from \(C\), and take their dilates by \(2^{-m_j}\) in \(C_j\). On the smooth sequence converging to this fixed \(C_j\), the two transported lists from \(C\) have identical absolute periods and transverse intersection numbers for all sufficiently late indices. For the cycles this uses the compact homology swept by the dilation in the regular part of \(C_j\). For the sides, the full path of dilates for this fixed \(j\) has compact regular collars. Over small subintervals the moving side and projection are compared by the homotopy in Section~\ref{short2:measure}. A finite chain of subintervals suffices. Choose one continuous interior extension on \(C_j\) and carry it along by precomposition with inverse dilation. Over the compact parameter interval for this fixed \(j\) these data vary continuously, smoothly on the collars. It suffices to approximate the interior maps uniformly at a finite subdivision on the smooth manifolds. The unchanged classes are tested by the two transported lists in their respective distance units. The closeness needed on each subinterval is a condition on maps and collars. The resulting equalities therefore hold simultaneously for all real classes. The projections on \(C_j\) need not be submersions in the interior.

Now select one sufficiently late smooth member for each \(j\), after this equality holds. Choose it so close to \(C_j\) in \emph{both} scale units that the two diagonal sequences converge to \(C\) with the prescribed transports. This is possible because the inner identifications of \(C_j\) with \(C\) are exactly the same in their own scale units, by dilation of \(C_j\). The first comparison in \eqref{short2:equiv} at the outer scale and the second at the inner scale bound the ratios on this diagonal sequence, a contradiction. The same argument exchanges the two scales since the intermediate equality is exact. Thus there is no accumulation of comparison constants over the \(m\) steps.
\end{proof}

For a fixed realizing sequence with K\"ahler forms $\omega_i'$ choose centers $y_i\to y$ independently of the radius and put
\[
 n_\delta(y,s)=\limsup_i N_\delta(y_i,s;\omega_i').
\]

\begin{proposition}[Vanishing in either direction]\label{short2:T16}\label{short2:centered}
Fix $0<\delta\le\delta_0$. Let smooth approximants converge at $y_i$ to $(Z,y)$ in given distance units. Use $s_k=2^{-k}$, or $s_k=2^k$ if $Z$ has Euclidean volume growth. For any real classes $\alpha_i$ put
\[
       q_k=\limsup_i N_\delta(y_i,s_k;\alpha_i).
\]
If $q_k=O(2^{-\epsilon k})$ for some $\epsilon>0$, then $q_k=0$ for all sufficiently large $k$. In particular $n_\delta(y,2^{-k})=0$ eventually.
\end{proposition}
\begin{proof}
Choose $m$ with $K_\delta 2^{-\epsilon m}<1$. We claim $q_k\le K_\delta q_{k+m}$ for all sufficiently large $k$. Otherwise pass to failures $k\to\infty$ for which $Z$ in units $\max(s_k,s_{k+m})$ converges to a cone based at its vertex. For each fixed pair of radii take $i$ sufficiently late both to retain the strict failure and to realize this same conical limit on the diagonal. Indeed both upper limits are finite for large $k$. Choose the first measurement arbitrarily close to its upper limit after the second is permanently below its upper limit plus an error smaller than the available margin after multiplication by $K_\delta$. It contradicts Lemma~\ref{short2:block}, using its reverse comparison for the outward direction. Iterating the claim gives $q_k\le C2^{-\epsilon k}(K_\delta 2^{-\epsilon m})^l$ for every $l\ge1$. Apply \eqref{short2:size} to $\omega_i'$ in the inward direction for the last assertion.
\end{proof}

\subsection{Moving centers}\label{short2:moving}\label{short2:S10}

\begin{lemma}\label{short2:T17}\label{short2:external}
Let \(X_i'\to W\) be smooth approximants to a good limit of Euclidean volume growth, and fix \(0<\delta\le\delta_0\). If for each sufficiently large fixed dyadic \(R\) both
\[
          N_\delta(y_i,R;\omega_i')\to0,\qquad
          N_\delta(y_i,R;\alpha_i)\to0
\]
at the pointed centers, then all compact regular periods of \(\alpha_i\) tend to zero and \(N_\delta(y_i,1;\alpha_i)\to0\).
\end{lemma}
\begin{proof}
Choose a subsequence of dyadic blow-down radii \(R_j\) giving a cone \(C\). For all sufficiently large fixed \(j\) the comparisons \(M_C\le K N_\delta(y_i,R_j;\cdot)\) in those scale units hold for sufficiently late \(i\), using the double transports. Otherwise diagonal selection gives a smooth sequence tending to \(C\) contradicting Lemma~\ref{short2:delta}. The constants can be taken bounded on that diagonal by the same contradiction argument. Thus \eqref{short2:outerzero} holds, and Proposition~\ref{short2:propagate} applies.
\end{proof}

For the next two estimates consider a sequence of balls $B_{R_j}(x_j)$ in the original smooth manifolds with $R_j\downarrow0$. Use the following hypothesis.
\begin{equation}\label{short2:gooddown}
 \begin{gathered}
  \text{Every pointed limit at centers }d(y_j,x_j)=O(R_j)\\
  \text{in units }0<s_j=O(R_j)\text{ is good.}
 \end{gathered}
\end{equation}
Include all subsequences. All such limits have Euclidean volume growth. We do not yet assume this hypothesis for arbitrary balls. Let $\beta_j$ be any smooth closed real two-forms with $|\beta_j|\le 2$, including the case $\beta_j=\omega_j$. Write
\[
  M_\delta(y,s)=\max\{N_\delta(y,s;\omega_j), N_\delta(y,s;\beta_j)\}.
\]

\begin{lemma}[Outward decay at moving centers]\label{short2:T18}\label{short2:outward}
Assume \eqref{short2:gooddown}. Take $y_j\in B_{64R_j}(x_j)$, $0<r_j\le R_j$ and $0<H_j\le C r_j^2$. Pass to a pointed limit in units $r_j$ about $y_j$. If for some $0<\delta\le\delta_0$ and $\epsilon>0$
\[
     \limsup_j M_\delta(y_j,2^kr_j)/H_j \le C2^{-\epsilon k}
                        \qquad(k=0,1,\ldots),
\]
then $M_\delta(y_j,r_j)/H_j\to0$ and the periods of $\beta_j/H_j$ on all fixed compact regular two-cycles tend to zero.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{short2:centered} outwards to $\omega_j/H_j$ and $\beta_j/H_j$. At all sufficiently large fixed dyadic radii both measurements tend to zero. So does the one for the rescaled Kähler form $r_j^{-2}\omega_j$, since $H_j/r_j^2$ is bounded. The limit is good with Euclidean volume growth, so Lemma~\ref{short2:external} applies to both normalized forms.
\end{proof}

\subsection{Localization of the distance from exact forms}\label{short2:localization}\label{short2:S11}

The gluing estimate uses the distance \(E\) on one convergent sequence. It requires neither the moving-center hypothesis nor a bound on the size of the two-forms. Its rate comes from summing squared errors over a cover of the singular curves.

\begin{lemma}\label{short2:T19}\label{short2:glue}
Let smooth approximants converge to a good $W$ at $y_i\to y$. Let $\alpha_i$ be smooth closed real two-forms whose periods on all fixed compact regular two-cycles of $B_4(y)$ tend to zero. Write
\[
     D(h)=\limsup_i\sup_{z\in B_4(y_i)} E(\alpha_i;z,h).
\]
Then
\begin{equation}\label{short2:smallscale}
   \limsup_i E(\alpha_i;y_i,1)
                   \le C\liminf_{h\downarrow0} D(h)/h .
\end{equation}
\end{lemma}
\begin{proof}
Assume the lower limit is finite. Take the entire exceptional set
\[
                     Q=\Sigma_*\cap\ov B_3(y)
\]
from Lemma~\ref{short2:quotient}, including any orbifold points where the product chart fails. This set is finite. Choose $0<t<1/16$ so small that its $10t$-balls are disjoint and Lemma~\ref{short2:annulus} applies at every $q\in Q$ with $s=t$. Its constants are bounded by a single constant independent of $t$, by finiteness. Transport centers to the approximants, suppressing the index. First work on $B_2(y_i)$ outside the closed $t/16$-balls at $Q$. Keep $t$ fixed, then take $h$ sufficiently small depending on $t$, then $i$ sufficiently large depending on both.

Take a maximal $h$-separated set $z_a$ on $\Sigma\cap\ov B_{5/2}(y)$ outside the open $t/32$-balls at $Q$. The disjoint $h/3$-balls have volume at least $c h^6$ and lie in the $h$-tube of $\Sigma$ in $B_3(y)$, of volume at most $C h^4$. Thus there are at most $C h^{-2}$ centers, independently of $t$. Their $5h$-balls have bounded overlap. Let
\[
        e=\sup_{z\in B_4(y_i)} E(\alpha_i;z,Lh)+1/i
\]
with $L>500$ large enough that Theorem~\ref{pri:T1} at radius $(L-20)h$ gives control on radius $120h$. This $L$ is fixed by noncollapse. Require $Lh<t/128$. Choose $A_a$ on $B_{Lh}(z_a)$ with $\|\alpha_i-\dd A_a\|_2\le e$.

Write $\rho$ for distance to $\Sigma$ truncated at one, using one for the empty set. Use smooth uniformly Lipschitz approximations $\rho_i$ by smoothing distances to approximating nets. On the exterior $\rho_i\ge h/8$ inside $B_3(y_i)$ take a single $A_0$ with error $o_i(1)$. Indeed this region lies in the transport of a compact smooth domain in $B_4(y)\cap\cR$ chosen with margins. On the domain subtract a linear combination of fixed smooth closed forms dual to basis cycles. The coefficients tend to zero and the remainder is exact. Put $m=e+o_i(1)$, including this error.

For fixed $t$ the compact set used for the net lies in the product locus of Lemma~\ref{short2:quotient}. Use normal coordinates $u$ in the singular curve and the normal exponential map in an orthonormal frame over this disk, with normal variable $v$ and $\rho=|v|$. Parallel transport along radial paths in the disk makes the group action on the normal coordinates constant. By compactness there is $h_0(t)>0$ such that for $0<h<h_0(t)$ all these charts contain
\[
                  |u|<200h,\qquad h/4<|v|<5h
\]
with a margin. In units $h$ the lifted metrics there are uniformly as close as desired to the Euclidean product. The same holds after regular transport for large $i$. The threshold for $h$ may depend on $t$, but a fixed metric comparison suffices below.

On this shell $\|\dd(A_a-A_0)\|_2\le m$. Lift to the product and use the absolute Hodge decomposition on a fixed smooth rotation-invariant intermediate domain in scaled units, containing $|u|/h\le80$, $3/8\le |v|/h\le4$ and retracting to $S^3$. Its first real cohomology vanishes. On the fixed Euclidean domain the absolute Hodge estimate bounds the $L^2$ distance to gradients by a constant times the $L^2$ norm of the exterior derivative. To see the estimate, project off gradients by the scalar Neumann problem. The residual is coclosed with zero normal component. Integration by parts for $\dd+\dstar$ bounds its squared gradient norm by the squared exterior derivative norm plus a boundary term bounded by the fixed curvature of the boundary times the squared boundary norm. The trace inequality absorbs this up to an interior $L^2$ term. Failure of the estimate would therefore give unit residuals converging strongly in $L^2$ to a closed form perpendicular to gradients. Such a form is exact by the vanishing of $H^1$ and the absolute boundary condition, a contradiction. Both norms transfer by metric comparison alone. Average the function over the group. The covering factors cancel between the two norms. Scaling back gives error at most $Chm$ with $C$ independent of $t$. Subtract the differential of the function from $A_a$, cutting the function off beyond the region needed. Thus
\[
       \|A_a-A_0\|_{L^2(B_{70h}(z_a)\cap\{h/2\le\rho_i\le3h\})}\le Chm .
\]

For each inner pair at distance at most $11h$ use Theorem~\ref{pri:T1} to choose $f_{ab}=-f_{ba}$ with
\[
       \|A_a-A_b-\dd f_{ab}\|_2\le Chm
\]
on both $100h$-balls. At each center fix a regular ball $P_a$ of radius $h/20$ at normal distance $3h/2$ over the center. Normalize $f_{ab}$ by mean zero on $P_a$ for one ordering. On the product shell $|u|<30h$, $3h/4<|v|<5h/2$ at $z_a$ its differential has norm at most $Chm$ by comparison with $A_0$. Hence $\|f_{ab}\|_2\le Ch^2m$ there by scalar Poincar\'e, applied for example on the fixed lifted shell. The normalizing ball has uniformly positive volume fraction by noncollapse, as does its full preimage. This shell contains every $P_d$ for $d$ adjacent to both labels, and the part of the $5h$-ball overlap with $h\le\rho_i\le2h$. For each inner triangle the sum $f_{ab}+f_{bd}+f_{da}$ is thus bounded by $Ch^2m$ in $L^2(P_a)$. Its gradient has norm at most $Chm$ on $B_{15h}(z_a)$. Scalar Poincar\'e gives the same $Ch^2m$ bound on $B_{5h}(z_a)$ by the volume fraction of $P_a$. With $f_{a0}=f_{0a}=0$ we already have the required pair and triangle bounds on the overlaps used with the exterior.

Take a partition $\phi_a$ with gradients $O(1/h)$, on the $5h$-balls and the exterior, with $\phi_0=0$ for $\rho_i\le h$ and $\phi_0=1$ for $\rho_i\ge2h$. Indeed if $\rho_i\le2h$ in the region under consideration, a nearest singular point in the limit lies outside the $t/32$-balls up to the transport error, since $Lh<t/128$. The $5h$-balls therefore cover this region with a margin. Put
\begin{equation}\label{short2:patch}
          A=\sum_a\phi_a A_a+\sum_{a,b}\phi_b f_{ab}\,\dd\phi_a .
\end{equation}
In $\alpha_i-\dd A$ the terms beyond the average of the local errors are
\[
 -\sum_{a,b}\phi_b\,\dd\phi_a\wedge(A_a-A_b-\dd f_{ab}),
 \qquad \sum_{a,b,d}\phi_d(f_{ab}+f_{bd}+f_{da})\dd\phi_a\wedge\dd\phi_b .
\]
Indeed $\sum\dd\phi_a=0$. Each localized term has $L^2$ norm at most $Cm$. There are boundedly many neighbors per center, so at most $Ch^{-2}$ such terms with bounded overlap. Summing squared norms and adding the single exterior error gives $\|\alpha_i-\dd A\|_2\le Ch^{-1}m$.

For each $q\in Q$ within $5/4$ of $y$ choose $A_q$ with error at most $e'=\sup_{z\in B_4(y_i)} E(\alpha_i;z,9t)+1/i$ on its $9t$-ball. No other deleted ball meets a neighborhood of the unit ball. Both $A_q$ and $A$ are defined on $A(t/8,8t)$ about the transported center. By the smooth version of Lemma~\ref{short2:annulus}, after subtracting a gradient from $A_q$ their $L^2$ difference on $A(t/2,2t)$ is at most $C_q t(h^{-1}m+e')$. Extend the correcting function by cutoff beyond the interpolation region. A cutoff of gradient $O(1/t)$ cancels the factor $t$. The annuli are disjoint and their number is bounded independently of $t$. Letting $i\to\infty$ gives
\[
           \limsup_i E(\alpha_i;y_i,1)\le C(h^{-1} D(Lh)+D(9t)).
\]
Here $C$ is independent of $t,h$. Choose $u_n\downarrow0$ with $D(u_n)/u_n\to b=\liminf_{u\downarrow0}D(u)/u<\infty$. For each fixed sufficiently small $t$ take $h=u_m/L$ and let $m\to\infty$. The right side tends to $C(Lb+D(9t))$, even though $h_0(t)$ may shrink with $t$. Now take $t=u_n/9$ and let $n\to\infty$. Since $D(u_n)\to0$, this gives \eqref{short2:smallscale} after absorbing the fixed $L$.
\end{proof}

\subsection{A quantitative estimate and the local primitive}\label{short2:finalstep}\label{short2:S12}

\begin{proposition}\label{short2:T20}\label{short2:uniformglue}\label{short2:allcenters}
Assume \eqref{short2:gooddown} and write $x=x_j$, $R=R_j$. Fix $0<\delta\le\delta_0$, $\epsilon>0$ and $0<\gamma<1$. There are $C<\infty$ and $\delta'>0$ such that eventually
\begin{align}
   M_\delta(y,r)&\le C(R/r)^\epsilon M_{\delta'}(x,R)
    &&(y\in B_{64R}(x),\ 0<r\le R),\label{short2:subpower}\\
   \frac{E(\beta_j;x,R)}{R^3}&\le C\left(\frac{M_{\delta'}(x,R)}{R^2}\right)^\gamma .
   \label{short2:holder}
\end{align}
\end{proposition}
\begin{proof}
Decrease $\epsilon$ so that $p=3-(2+\epsilon)\gamma>1$. We select one ball for both estimates. On the range of \eqref{short2:subpower} put
\[
 e(y,r)=\frac{E(\beta_j;y,r)}{r^3},\qquad
 F(y,r)=\max\left\{M_\delta(y,r),\
       \mathbf1_{\{d(x,y)+8r\le8R\}}\,r^2 e(y,r)^{1/\gamma}\right\}.
\]
The restriction on the second term leaves room to change centers on smaller balls. By volume comparison and \eqref{short2:size}, $e\le C$ and $F\le C_\delta r^2$. It suffices to bound $\sup (r/R)^\epsilon F(y,r)$ by $C M_{\delta'}(x,R)$, using the second term at $(x,R)$.

Otherwise take a failing subsequence and a ball where $H=F(y,r)$ satisfies
\[
   (r/R)^\epsilon H\ge\tfrac12\sup_{z,t}(t/R)^\epsilon F(z,t)
                     >j M_{\delta/j}(x,R).
\]
For each fixed $k\ge0$ with $2^kr\le R$, maximality gives $M_\delta(y,2^kr)/H\le2\cdot2^{-\epsilon k}$. If $R<2^kr\le2^kR$, comparison in the original units for that fixed $k$ bounds this ratio by $C_{k,\delta}/j$ eventually. Indeed the center changes by at most $64R$ and the two units differ by at most $2^k$. The collar, curvature and support bounds then fit the threshold $\delta/j$, and dividing the cycle coefficients by $2^{2k}$ suffices for the mass bound.

Pass to a limit at $y$ in units $r$. Lemma~\ref{short2:outward} gives $M_\delta(y,r)=o(H)$, so the second term realizes $H$ and $e=e(y,r)>0$. Set
\[
      \alpha_j=\frac{\beta_j}{r^2e}
               =e^{1/\gamma-1}\frac{\beta_j}{H}.
\]
Its compact regular periods tend to zero by the same lemma and boundedness of $e$. For $d(y,z)<4r$ and $0<u\le1/2$ we have $d(x,z)+8ur\le8R$. Comparing the second terms gives
\[
       E(\beta_j;z,ur)\le 2^\gamma u^p E(\beta_j;y,r).
\]
In the new units the $L^2$ norm of a two-form is multiplied by $r^{-1}$. Thus the unit error of $\alpha_j$ is one, while the errors at these centers on $u$-balls are at most $2^\gamma u^p$. This gives $D(u)\le 2^\gamma u^p$ in Lemma~\ref{short2:glue}. Since $p>1$, \eqref{short2:smallscale} gives $1\le C\liminf_{u\downarrow0}u^{p-1}=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{short2:main}]
Write $\Theta_z(s)=\vol B_s(z)/(\omega_6 s^6)$, with $\omega_6$ the Euclidean unit-ball volume, and take density to mean its limit at zero. Suppose some point of a member of $\cW$ is not good. Take such points $q_j$ of $Z_j\in\cW$ with volume densities tending to the supremum $\Theta_*$ of the bad densities. For each $j$ fix a smooth sequence realizing $Z_j$, in its chosen units. Take a dyadic radius $t_j\le j^{-2}$ so small that
\[
 \Theta_{q_j}(jt_j)\ge \Theta_*-2/j,
 \qquad n_{\delta_0/j}(q_j,t_j)=0
\]
by Proposition~\ref{short2:centered}, choosing the densities within $1/j$ of the supremum. At this fixed radius the lower limit of $E$ for the K\"ahler forms at the corresponding centers is positive. Otherwise choose a subsequence with closed exact approximations converging to these forms in $L^2$. Theorem~\ref{pri:T1} supplies primitives on a fixed smaller ball with uniformly bounded $L^2$ norms. A weak limit on a regular exhaustion gives a local $L^2$ primitive near $q_j$, contradicting badness.

Select a sufficiently late smooth member for each $j$ and return to original units. Denote the centers and corresponding radii by $x_j,R_j$, taking $R_j\to0$ and increasing the smooth indices. We can require
\[
 \Theta_{x_j}(jR_j)\ge\Theta_*-3/j,\qquad
  0<b_j=\frac{E(\omega_j;x_j,R_j)}{R_j^3},\qquad
         \frac{N_{\delta_0/j}(x_j,R_j;\omega_j)}{R_j^2}\le b_j^2/j.
\]
Indeed the scaled ratios are unchanged in returning to original units. For fixed $j$ the normalized error is eventually bounded below by a positive number depending on $j$, while the measurements tend to zero.

Now \eqref{short2:gooddown} holds. Indeed suppose $d(x_j,y_j)\le C R_j$ and the new distance unit is $u_j\le C R_j$. For fixed $A>0$ eventually $A u_j<(j+C)R_j$, and comparison and inclusion give
\[
 \Theta_{y_j}(A u_j)\ \ge\
 \Theta_{y_j}((j+C)R_j)\ \ge\
 (j/(j+C))^6\Theta_{x_j}(jR_j).
\]
Pass first to the pointed limit and then let $A\to\infty$. The asymptotic volume ratio is therefore at least $\Theta_*$, also at every other point of the limit by inclusion of large balls. A bad point of this limit would have density at most $\Theta_*$. All volume ratios about it would therefore coincide, making the space a cone at that point. The radial potential makes the cone good, a contradiction. Thus Proposition~\ref{short2:uniformglue} with $\gamma=1/2$ and $\beta_j=\omega_j$ applies. It gives $b_j\le C b_j/\sqrt j$, impossible. The final assertions follow from Theorem~\ref{kah:main}.
\end{proof}

\begin{corollary}\label{short2:uniformholder}
For $0<\gamma<1$ and smooth closed real two-forms $|\beta|\le2$, estimate \eqref{short2:holder} holds for all smooth manifolds satisfying the hypotheses in \eqref{short2:sequence}, at every center and every sufficiently small radius, with $C,\delta'$ and the upper cutoff on the radius depending only on $D,J,\gamma$. In particular if $N_{\delta'}(x,R;\omega)=N_{\delta'}(x,R;\beta)=0$, then $\beta$ is exact on $B_R(x)$, even without a size restriction on $\beta$. Conversely exactness of both forms on $B_{2R/\delta'}(x)$ forces both measurements to vanish.
\end{corollary}
\begin{proof}
If not, choose failures with radii tending to zero, constants tending to infinity and thresholds tending to zero. Theorem~\ref{short2:main} supplies \eqref{short2:gooddown} throughout this sequence, contradicting Proposition~\ref{short2:uniformglue}. By monotonicity one can use any smaller fixed threshold as well. For the forward exactness assertion rescale $\beta$ by a nonzero constant to meet the norm bound and use the zero-distance criterion for $E$. For the converse all the tested cycles and all the tube regions over the test disks lie strictly inside the given open ball. Their periods and intersection numbers vanish by exactness there. No primitive on a neighborhood of its closure is needed.
\end{proof}
\par\endgroup

\section{Approximation of the K\"ahler class}\label{ch:reallat}

\begingroup
\newcommand{\Psef}{\operatorname{Psef}}
\newcommand{\Ric}{\mathrm{Ric}}

\subsection{Rational approximation with bounded denominator}\label{reallat:S1}
Let $(M,g,\omega)$ be a closed connected Ricci-flat K\"ahler threefold with holomorphically trivial canonical bundle. Use the ordinary harmonic $L^2(g)$ norm on cohomology. Write $J_3(g)$ for the norm of the real cubic as in Section~\ref{ch:short2}.

\begin{theorem}\label{reallat:T1}\label{reallat:th:approx}
Given $D,J<\infty$ and $\delta>0$, there exists $N<\infty$ as follows. If
\[
 \vol_g(M)=1/6,\quad\diam_g M\le D,\quad J_3(g)\le J,
\]
there are an integral class $\alpha$ and an integer $1\le m\le N$ such that
\[
                   \|[\omega]-\alpha/m\|_{L^2(g)}<\delta.
\]
\end{theorem}

The assertion is specific to the location of $[\omega]$ in the lattice. A bounded shortest vector in an arbitrary Euclidean lattice would give no such conclusion for a prescribed unit vector.

Theorem~\ref{short2:main} applies after a fixed change of volume normalization. In the proof we now approximate a real cocycle on the limit by a rational one.

\subsection{Quantitative use of the nerve}\label{reallat:S2}
\begin{proof}[Proof of Theorem~\ref{reallat:th:approx}]
Assume the assertion fails and take a sequence with no such approximation for $m\le i$. Pass to a compact limit $Z$ with smooth convergence on its regular part $Z^o$ with local potentials by Theorem~\ref{short2:main}. Use the finite cocycle $c$ of \eqref{short2:nervepot} on all of $Z$. We have smooth partitions on the approximants converging uniformly and smoothly on compact regular sets, with a common Lipschitz bound as in Section~\ref{short2:S2}. On $Z^o$ write $\omega-\tau(c)=\dd A$ with $A$ bounded by \eqref{short2:nerveA}.

By the zero two-capacity of the singular set, there are smooth cutoffs $\chi$ compactly supported in $Z^o$ with $1-\chi$ and $\dd\chi$ arbitrarily small in $L^2$. Thus $\dd(\chi A)$ approximates $\omega-\tau(c)$ in $L^2$. Approximate $c$ by a rational cocycle $c'$ on this fixed finite nerve, using that its equations have integer coefficients. Choose $\chi,c'$ so that
\[
           \|\omega-\tau(c')-\dd(\chi A)\|_{L^2(Z^o)}<\delta/2.
\]
On $M_i$ use the corresponding Whitney forms $\tau_i(c')$ and transfer the fixed compactly supported one-form by the regular charts. The $L^2$ norms of the differences converge. Indeed on regular compacta this follows by smooth convergence and the uniform bounds make the loss off a regular exhaustion arbitrarily small by volume convergence. Taking harmonic projection gives the desired strict inequality upstairs for large $i$. Multiplication by a single common denominator $m$ of $c'$ gives an integral class, by the nerve pullback formula in Section~\ref{short2:S2}. This contradicts the choice of the sequence.
\end{proof}

\subsection{Volume growth at large diameter}\label{reallat:S3}
\begin{lemma}\label{reallat:T3}\label{reallat:le:small}
Let $M$ be a closed connected six-manifold with $\Ric\ge0$, volume $V$ and diameter $L$. Write $\omega_j$ for the Euclidean unit $j$-ball volume. For every $x\in M$ and $s>0$,
\[
 B=\vol B_s(x)\le 24sV/L,\qquad
                (B/s^4)^5 L^2\le\omega_6^3(24 V)^2 .
\]
\end{lemma}
\begin{proof}
Take $y$ at distance $d\ge L/2$ from $x$. For $s<d$ the ball lies in the annulus of radii $d-s,d+s$ about $y$. Thus by Bishop comparison
\[
     B\le\big[1-((d-s)/(d+s))^6\big]V\le 12sV/(d+s).
\]
For $s\ge d$ use $B\le V$. Multiply the square of the linear bound by the cube of $B\le\omega_6 s^6$.
\end{proof}

For fixed $V$ and $R>0$ this gives uniformly
\[
    \sup_{x\in M,\ s>0} s^{-2}\vol B_{Rs}(x)^{1/2}
                 \le R^2\omega_6^{3/10}(24V/L)^{1/5}.
\]

\subsection{Integral classes on marked flop models}\label{reallat:S4}
Fix a simply connected smooth projective complex threefold $X$ with $K_X\sim0$ and its marked smooth projective flop models. On a model $Y$ write $\Lambda=N^1(Y)_\Z$ for the image of the Cartier divisors, and use
\[
 P^3=1,\quad P\text{ ample},\qquad
 b(P)=\inf_{0\ne E\in\Lambda\cap\Psef(Y)}P^2E,\qquad
 |E|_P^2=2(P^2E)^2-PE^2 .
\]
Here $\Psef(Y):=\overline{\operatorname{Eff}(Y)}$ denotes the pseudo-effective cone of $Y$. All real two-classes have type $(1,1)$ by the triviality of the canonical bundle, simple connectivity and Serre duality. For $E=aP+E_0$ with $a=P^2 E$ the harmonic representative of $E_0$ is primitive. The star sends $P$ to $P^2/2$ and $E_0$ to $-P E_0$, in terms of harmonic representatives. Thus the harmonic norm for the Ricci-flat metric $g_P$ satisfies
\[
 \|E\|_{L^2(g_P)}^2=\tfrac32(P^2E)^2-PE^2,
 \qquad \|E\|_{L^2(g_P)}\le |E|_P\le \sqrt 2\,\|E\|_{L^2(g_P)} .
\]

\begin{proposition}\label{reallat:high}
Fix \(X\) as above. On ample points above a fixed threshold for \(b(P)\), $J_3(g_P)$ has a uniform upper bound, and every nonzero integral two-class modulo torsion with zero real cup square has harmonic norm at least $\sqrt{3/2}\,b(P)$. For each \(D_0<\infty\), the points here with \(\diam(g_P)\le D_0\) admit a big integral class \(D\) with \(P^2 D\) bounded uniformly in terms of \(D_0\) and \(X\). In particular
\[
         b(P_i)\longrightarrow\infty\quad\Longrightarrow\quad
         \diam(g_{P_i})\longrightarrow\infty .
\]
\end{proposition}
\begin{proof}
Proposition~\ref{fc:square} gives the lower bound by the displayed Hodge formula. By the norm comparison Theorem~\ref{fc:th:main} gives a uniform cubic bound and a fixed ball about \(P\), for \(|\cdot|_P\), contained in the movable interior. Here the integral two-classes modulo torsion are exactly \(\Lambda\) by the Lefschetz theorem on \((1,1)\)-classes. Choose \(\delta\) in Theorem~\ref{reallat:th:approx} so that \(\sqrt2\delta\) is smaller than the ball radius and smaller than \(1/2\). Then \(D=\alpha\) in that theorem is big and
\[
      P^2 D\le m(1+\sqrt2\delta)\le 2N ,
\]
where $N$ depends on $D_0$ and $X$. This bounds $b(P)$ for bounded diameter.
\end{proof}
\par\endgroup

\part{Scales and frames in a collapse}\label{part:III}

\section{The lengths detected by ball volumes}\label{ch:lengths}

\begingroup
\newcommand{\Ric}{\mathrm{Ric}}

\subsection{Common length scales at typical centers}\label{lengths:S1}

Let $M$ be a closed connected Riemannian $n$-manifold with $\Ric\ge0$. Write $V_x(r)=\vol B_r(x)$ for ordinary volume, $\mu=\dvol/\vol M$ for probability measure, and $D=\diam M$.

\begin{theorem}\label{lengths:T1}\label{lengths:th:main}
There are numbers
\[
                       D=\ell_1\ge\cdots\ge\ell_n>0
\]
depending on $M$, with $\prod_{j=1}^n\ell_j\asymp_n\vol M$, with the following property. For each $0<\epsilon<1$ there is a subset of $\mu$-measure at least $1-\epsilon$ on which, simultaneously for $0<r<\infty$,
\begin{equation}\label{lengths:eq:main}
             C^{-1}\prod_{j=1}^n\min(r,\ell_j)
                 \le V_x(r)\le C\prod_{j=1}^n\min(r,\ell_j),
                         \qquad C=C(n,\epsilon).
\end{equation}
\end{theorem}

The factor $C(n,\epsilon)$ can be taken to be $C_n\epsilon^{-C_n}$. No bound on the number of scales between diameter and injectivity radius is assumed. Repeated or comparable lengths are permitted. The comparison describes volumes. It gives no differentiable torus action.

Here is a sequential version. All rescalings in this section multiply \emph{lengths}, so $r^{-1}M$ has metric tensor $r^{-2}g$. We use $a_i\ll b_i$ for $a_i/b_i\to0$ and $a_i\asymp b_i$ for two-sided comparability by positive constants.

\begin{theorem}\label{lengths:T2}\label{lengths:th:seq}
Take a sequence $M_i$ as above with the lengths of Theorem~\ref{lengths:th:main}, and measurable sets $A_i$ with $\inf\mu_i(A_i)>0$. After passing to a subsequence, group comparable lengths into consecutive blocks, with successive blocks separated by ratios tending to zero. Let
\[
             R_{i,1}=D_i,\ R_{i,2},\dots,R_{i,m}
\]
be the first length in each block, and $0=k_0<k_1<\cdots<k_m=n$ the cumulative block sizes. There are centers $x_i\in A_i$, satisfying \eqref{lengths:eq:main} with a uniform constant, for which the following statements hold, after further extraction.
\begin{enumerate}
 \item At scale $R_{i,h}$ there is pointed measured convergence to
 \[
                 \R^{k_{h-1}}\times K_h,
 \]
 where $K_h$ is compact, nontrivial and has essential dimension $k_h-k_{h-1}$.
 \item For \emph{every} sequence $s_i$ with $R_{i,h+1}\ll s_i\ll R_{i,h}$ the limit at scale $s_i$ is Euclidean of dimension $k_h$. Use $R_{i,m+1}=0$.
\end{enumerate}
Measures in these statements are normalized by the volume of a unit ball in the rescaled metric.
\end{theorem}

The essential dimension is the dimension of the Euclidean tangent at almost every point. For rescaling results see \cite{CC,CC2,KW,arXiv-1703.09590}. We use harmonic coordinates to find the next scale separately at a selected center. Take the greatest distance at which the coordinate map contracts a pair based there by a factor of at least two. This gives both a compact factor at that scale and a bound on inverse images at larger scales. We then compare different centers. The constants obtained by subsequence arguments are ineffective.

\subsection{A comparison between different centers}\label{lengths:sec:flow}\label{lengths:S2}

\label{lengths:expvol}
We use the result below also on measured limits. On a complete $\RCD(K,N)$ space with full support and measure $m$, $1<N<\infty$, write
\[
 \rho(x,y)=\sup_{s>0}\left|\log\frac{m(B_s(x))}{m(B_s(y))}\right|,\qquad
 H(x,y)=\sup_{a,b\in[0,1]}\rho(\gamma(a),\gamma(b))
\]
on pairs with a unique constant-speed minimizing segment $\gamma$ from $x$ to $y$. For almost sure uniqueness and measure contraction we use \cite[Corollaries~1.4 and~1.5]{GRS}. These quantities are measurable by testing countable dense parameters and radii. The segment varies continuously on this set of pairs by properness. Put $H=0$ on its null complement. Write $K_-=\max\{-K,0\}$.

\begin{proposition}\label{lengths:T3}\label{lengths:pr:flow}
There are $c_N>0$ and $C_N<\infty$ such that on each ball $U=B_R(p)$
\begin{equation}\label{lengths:eq:expvol}
   \frac{1}{m(U)^2}\int_{U\times U}\exp(c_N H(x,y))\,\dd m(x)\,\dd m(y)
                               \le C_N\exp(C_N R\sqrt{K_-}) .
\end{equation}
\end{proposition}

\begin{proof}
First take a unique segment of length at most $2R$. Choose $0<q\le1/4$ with $q^{-1}\le C_N(1+R\sqrt{K_-})$ and $K_-(6qR)^2\le N-1$. Let $0<t\le1/2$ and $h=\min(t,q)$. On $[t-h,t+2h]$ the segment is still unique, of length $l\le6qR$. Unless it is constant, scale this piece to length one. The rescaled space is $\RCD(-(N-1),N)$. By Deng \cite[Theorem~5.9(1)]{arXiv-2009.07956} all equal-radius balls centered on the middle third have comparable volumes for radii up to a dimensional constant in these units. Use a fixed trimming fraction $1/20$ there and a bounded number of parameter steps. Larger radii are handled by containment and Bishop comparison, since for $s\ge c l$ the ratio $m(B_{s+l})/m(B_s)$ at a fixed center is bounded by $(1+l/s)^N\exp(C_N l\sqrt{K_-})$.

Thus $\rho$ between any two points with parameters in $[t,t+h]$ is at most $C_N$. Starting at $0<d<1/10$ the steps double the parameter until it reaches $q$, then add $q$. Stop at $1/2$ and argue from the other end as well. This gives
\[
 \sup_{a,b\in[d,1-d]}\rho(\gamma(a),\gamma(b))
             \le C_N\big(1+R\sqrt{K_-}+\log(1/d)\big)=:L_d .
\]

Sample $x,y$ independently with law $m|_U/m(U)$, and put $\nu=m/m(U)$ on the ambient space. Then
\begin{equation}\label{lengths:trim}
 \operatorname{Law}(\gamma(d),\gamma(1-d))\le
    (1-2d)^{-N}\exp(C_N d R\sqrt{K_-})\,\nu\otimes\nu .
\end{equation}
Indeed contract $x$ a fraction $d$ towards $y$ using measure contraction. In the resulting product bound keep the restriction to pairs at distance at most $2R$. Now contract $y$ by $d/(1-d)$ towards the new first point. Uniqueness gives precisely the indicated subsegment. Each contraction by $\theta$ costs at most $(1-\theta)^{-N}\exp(C_N\theta R\sqrt{K_-})$ by the measure contraction formula and $\sinh((1-\theta)b)\ge(1-\theta)e^{-\theta b}\sinh b$ for $b\ge0$. This proves the joint bound.

Both new points belong to $(1+2d)U$ and have $H\le L_d$. By \eqref{lengths:trim}, the $\nu\otimes\nu$ mass of $\{H\le L_d\}$ in the enlarged product is at least $(1-2d)^N\exp(-C_N dR\sqrt{K_-})$. The extra product mass is at most $(1+2d)^{2N}\exp(C_N dR\sqrt{K_-})-1$ by Bishop comparison. Hence
\[
             \Pr\{H(x,y)>L_d\}\le C_N d(1+R\sqrt{K_-}),
\]
using the trivial bound one if $dR\sqrt{K_-}>1$. Take $d=e^{-j}$, $j\ge3$, and sum the exponential tails with $c_N$ sufficiently small. This proves \eqref{lengths:eq:expvol}.
\end{proof}

\begin{corollary}\label{lengths:whole}
Suppose $K\ge0$. Sample two points independently in a ball, each with density at most $A$ relative to the ball probability. Except on a set of probability at most $\eta>0$, the volumes of equal-radius balls centered anywhere on their \emph{whole} segment, including both ends, are comparable simultaneously at all radii with a factor at most $(C_N A^2/\eta)^{1/c_N}$.
\end{corollary}
\begin{proof}
Apply Markov's inequality to \eqref{lengths:eq:expvol}. Finitely many edges can be treated by the union bound without independence between edges.
\end{proof}

\subsection{Passing through a range of Euclidean limits}\label{lengths:sec:one}\label{lengths:S3}

Allow complete $\RCD(K,N)$ spaces with $K$ fixed and $N$ finite.

Pointed measured subsequences exist after normalizing volumes at the unit scale. At almost every point of a nontrivial limit the measured tangent is unique and Euclidean of a fixed dimension $k\ge1$, and the density
\[
                      \lim_{t\downarrow0}\frac{m(B_t(x))}{t^k}
\]
is positive and finite. See \cite{CC1,arXiv-1804.07128,arXiv-1701.03906}, in particular \cite[Theorem~4.1]{arXiv-1701.03906}. Spheres of positive radius have limit measure zero by annulus comparison.

We use measured splitting only for $\RCD(0,N)$ spaces, including limits for which the rescaled lower bounds tend to zero. If such a space splits metrically as $\R^j\times Y$, its measure in these coordinates is Lebesgue measure times a measure on $Y$. Indeed the Busemann function of a coordinate line is the corresponding coordinate up to sign and translation. The isometries in Gigli's splitting theorem translate just that coordinate, since equality of the distance and the coordinate displacement forces the other coordinates to agree \cite[Theorems~1.4 and~6.8]{arXiv-1302.5555}. Iterate over the $j$ lines. Taking product tangents at regular points gives additivity of essential dimensions, with dimension zero for a point. A nontrivial geodesic factor has positive essential dimension since it has no point tangent.

When $p_i$ is the current center we usually take $m_i$ normalized on $B_1(p_i)$. We often pass to subsequences.

\begin{lemma}\label{lengths:T6}\label{lengths:le:regular}
Suppose the unit scale has a nontrivial pointed measured limit $(Z,z,m)$ of essential dimension $k$, and $A_i\subset B_1(p_i)$ have fixed positive fraction. Then, after passing to a subsequence, there are centers $p_i'$ converging to a $k$-regular point $z'$ and $\delta_i\to0$ so that
\begin{enumerate}
 \item $A_i$ has fixed positive fraction in $B_{\delta_i}(p_i')$.
 \item For every $x_i\in B_{\delta_i}(p_i')$ and $\delta_i\le s_i\to0$, the pointed limit at $x_i$ and scale $s_i$ is $\R^k$.
 \item Uniformly over these $x_i$ we have $V_{x_i}(s)\asymp s^k V_{p_i}(1)$ for $\delta_i\le s\le1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a weak limit of the measures $1_{A_i}m_i$, with mass bounded below and dominated by $m$. Choose $z'$ where its Radon--Nikodym derivative has a positive Lebesgue value, the tangent and density assertions above hold and $d(z,z')<1$. Differentiation holds by doubling. Take $p_i'\to z'$. At each sufficiently small fixed dyadic radius the restricted mass fraction stays bounded below for large $i$, and the volume ratio to the $k$-th power is between positive fixed constants. At these radii the pointed rescalings converge to the corresponding rescaling of $Z$.

Let $\delta_i$ decrease dyadically to zero sufficiently slowly that all these estimates hold down to $\delta_i$, and the measured convergences of the zooms at dyadic radii down to $\delta_i$ have errors tending to zero in a metric for pointed measured convergence. This is possible by diagonal selection over finite lists. The tangent assertion at $p_i'$ follows also for intermediate radii by rescaling by bounded factors. Moving a distance at most $\delta_i$ just changes the basepoint in a Euclidean limit when the radius is at least $\delta_i$, by subsequence extraction. Doubling compares the volumes after recentering, and handles fixed larger radii as well.
\end{proof}

For the next three lemmas put $V_x(t)=m_i(B_t(x))$ and assume pointed measured convergence to $(\R^k,c\,\dd z,0)$ with $k\ge1$ and $0<c<\infty$.

\begin{lemma}\label{lengths:T7}\label{lengths:le:split}
Outside sets of $m_i$-mass tending to zero in $B_1(p_i)$, all sequences of centers $x_i$ and all $s_i\to0$ have the following property. Every limit at scale $s_i$ splits off $\R^k$, with projection given by the harmonic coordinate approximations after centering and dividing by $s_i$.
\end{lemma}
\begin{proof}
Use harmonic approximations $f_i$ on $B_4$ with uniform convergence to the limiting coordinates, bounded Lipschitz constants, bounded Hessian energies and Gram matrices $G_i\to I$ in mean square on $B_3$. These follow from \cite[Theorem~4.4(3), Corollaries~4.5 and~4.12 and Theorem~4.6(1)]{arXiv-1703.04939}, interior gradient estimates and Bochner with cutoff. Require the centered maximal function of $1_{B_3}|G_i-I|^2$ at radii up to one to be below a threshold tending to zero sufficiently slowly. This costs $o(1)$ mass by weak type $(1,1)$. In every indicated rescaling the limiting coordinates are harmonic with identity Gram matrix on expanding balls, by the same stability results. The limiting lower Ricci bound is zero.

We recall why a harmonic function $h$ with $|\dd h|=1$ on any complete $\RCD(0,N)$ space is a splitting coordinate. It is one-Lipschitz by \cite[Proposition~1.10]{GV} on arbitrarily large balls. At any $o$ put $A(r)=\int_{B_r(o)}e^{\lambda h}\,\dd m$, with $\lambda>0$. Testing $\Delta e^{\lambda h}=\lambda^2e^{\lambda h}$ by radial cutoffs with linear taper gives $\lambda A(r)\le A'(r)$ almost everywhere. The singular part of $\dd A$ is nonnegative. Thus $A(R)\ge e^{\lambda(R-\epsilon)} A(\epsilon)$ for $0<\epsilon<R$. Send $\lambda\to\infty$ and then $\epsilon\downarrow0$ to get $\max_{\overline B_R(o)}h=h(o)+R$, and use $-h$ too. Opposite maximizing segments give a line through $o$ by properness. Apply measured splitting \cite[Theorems~1.4 and~6.8]{arXiv-1302.5555}. Comparison with points arbitrarily far in both directions gives $h-h(o)$ equal to the line coordinate. In the application the other components are constant along that factor by orthogonality and continuity. Iterate.
\end{proof}

\begin{lemma}[The last distance contracted by the coordinates]\label{lengths:T8}\label{lengths:le:bridge}
For any retained centers in Lemma~\ref{lengths:le:split} put
\[
 q_i=\max\{d(x_i,z):z\in\overline B_2(p_i),\
              2|f_i(z)-f_i(x_i)|\le d(x_i,z)\}.
\]
Then $q_i\to0$ and every scale $q_i\ll s_i\ll1$ has limit $\R^k$, allowing $q_i=0$. When $q_i>0$, at scale $q_i$ every limit is a product $(\R^k\times L,(0,o))$ with $L$ compact and $\max_{y\in L}d(o,y)=\sqrt3/2$. In the manifold setting with $k<n$ we have $q_i>0$. For approximants of essential dimension $k$ we have $q_i=0$ eventually.
\end{lemma}
\begin{proof}
Use uniform convergence of the coordinates, and observe
\begin{equation}\label{lengths:inverse}
              d(x_i,z)\le\max\{q_i,2|f_i(z)-f_i(x_i)|\}
                              \qquad (z\in\overline B_2(p_i)).
\end{equation}
In units $s_i\to0$ with $q_i/s_i\to b<\infty$, Lemma~\ref{lengths:le:split} gives
\[
              \sqrt{|v|^2+d(o,y)^2}\le\max\{b,2|v|\}
                        \qquad ((v,y)\in\R^k\times L).
\]
Since $k\ge1$, we may take $|v|=b/2$ for each $y$, giving $d(o,y)\le\sqrt3 b/2$. If $b>0$, a subsequential limit of maximizing points has distance $b$ and $2|v|\le b$, so equality is attained. The closed bounded factor is compact by properness. A nontrivial factor increases dimension, excluded for approximants of essential dimension $k$ by lower semicontinuity \cite[Theorem~2.6]{BPSmap}. For manifolds with $k<n$, take a short geodesic in a kernel direction of $\dd f_i(x_i)$.
\end{proof}

\begin{lemma}\label{lengths:T9}\label{lengths:le:vol}
Outside a further $o(1)$ mass in $B_1(p_i)$, for one constant $C$,
\begin{equation}\label{lengths:eq:V}
\begin{aligned}
 V_{x_i}(t)&\le C t^k V_{p_i}(1) &&(0<t\le1),\\
 V_{x_i}(t)&\ge C^{-1}t^k V_{p_i}(1) &&(0<t\le1,\ t\ge q_i).
\end{aligned}
\end{equation}
If $s_i\to0$ and $q_i=O(s_i)$ then in these units with measures $s_i^{-k}m_i$ the limits are products with measure $\dd z\otimes\sigma$ and $\sigma(L)=c$. Given measurable $A_i\subset B_1(p_i)$ of fixed positive fraction and $\eta>0$, all but at most $\eta V_{p_i}(1)$ mass of $A_i$ are retained for all sufficiently large $i$ and satisfy
\[
 m_i(A_i\cap B_t(x_i))\ge\beta V_{x_i}(t) \qquad(0<t\le1)
\]
for some $\beta>0$ independent of $i$.
\end{lemma}
\begin{proof}
The measures $\nu_i=(f_i)_*(1_{B_2}m_i)$ converge to $c\,\dd z$ in total variation on $B_{3/2}(0)$. Indeed let $\psi_i$ be a Lipschitz spatial cutoff in $B_3$ equal to one on $B_2$, times a smooth Gram cutoff supported near $I$ and equal to one closer to $I$. The coordinate derivatives of $(f_i)_*(\psi_i m_i)$ have bounded mass. Integrate by parts against $\psi_i\sum_b(G_i^{-1})_{ab}\nabla f_i^b$ for each slot $a$. Its divergence has bounded $L^1$ norm by the Hessian estimate. Mollification and compactness in bounded variation give densities precompact in $L^1$. The spatial cutoff adds no mass on $B_{3/2}(0)$ eventually and the Gram cutoff discards $o(1)$ mass. Weak convergence gives the assertion.

Consequently outside $o(1)$ mass of centers,
\begin{equation}\label{lengths:eq:density}
     \sup_{0<t\le1/4}t^{-k}|\nu_i-c\,\dd z|(B_t(f_i(x_i)))=o(1).
\end{equation}
Apply the Euclidean weak maximal inequality to the variation on $B_{3/2}(0)$ with slowly decreasing threshold. The exceptional set has Lebesgue measure $o(1)$, hence also $\nu_i$-mass $o(1)$ there. This proves the display. Now the Lipschitz bound gives the volume upper estimate for \emph{all} $0<t\le1$, including $t<q_i$. For $q_i\le t\le1$ the preimage in $B_2(p_i)$ of the ball of radius $t/4$ about $f_i(x_i)$ lies in $\overline B_t(x_i)$ by \eqref{lengths:inverse}. Its mass is bounded below by a positive multiple of $t^k$ by \eqref{lengths:eq:density}. Distance spheres at positive radii are null. For $q_i=O(s_i)$ the preimage in $B_2$ of any bounded ball in rescaled target coordinates stays in a bounded rescaled source ball. Hence projecting the limiting measure gives $c\,\dd z$ by \eqref{lengths:eq:density}, as claimed.

For the last assertion at each failure of a fraction bound $\beta$ take a witnessing ball of one fifth the failing radius. Select disjoint witnesses whose fivefold enlargements cover the failures. Their enlargements together contain at most $C\beta m_i(B_2)$ mass of $A_i$ by doubling and disjointness. By doubling choose $\beta$ so that this is at most $\eta V_{p_i}(1)/2$, leaving the other half of the budget for the discarded centers.
\end{proof}

\subsection{The finite list of scales}\label{lengths:S4}

\begin{proposition}\label{lengths:T10}\label{lengths:pr:local}
Given closed $M_i$ as above and sets of uniformly positive probability, after a subsequence there are centers $x_i$ in these sets and scales
\[
             D_i=R_{i,1}\gg R_{i,2}\gg\cdots\gg R_{i,m}>0
\]
with block sizes as in Theorem~\ref{lengths:th:seq}, satisfying both of its convergence assertions. Define $\tilde\ell_{i,j}=R_{i,h}$ for $k_{h-1}<j\le k_h$. At the chosen centers,
\begin{equation}\label{lengths:eq:local}
                V_{x_i}(t)\asymp\prod_{j=1}^n\min(t,\tilde\ell_{i,j})
                                       \qquad (t>0)
\end{equation}
with constants independent of $i$ and $t$.
\end{proposition}

\begin{proof}
Begin at diameter scale with a compact nontrivial limit and the given sets. We describe a step starting with unit balls at a scale $R$, sets of fixed positive fraction in them and a pointed measured limit of essential dimension $k$. Work in units of $R$. Lemma~\ref{lengths:le:regular} gives $\delta_i$-balls with a fixed positive fraction of the sets and Euclidean limit $\R^k$ in these new units. The volume law with exponent $k$ between $\delta_i$ and one and the corresponding convergence are uniform for all centers in the small balls. At the diameter step the starting ball can be taken to be all of $M_i$ up to a null set.

Apply Lemma~\ref{lengths:le:vol} in the new balls to the portion of the prescribed sets in them.

It gives a center $z_i$ and a scale $q_i$ in units of $\delta_i R$. In units of $R$ we now have the volume law of exponent $k$ down to $q_i\delta_i$, and Euclidean convergence at every $q_i\delta_i\ll s_i\ll1$. For the latter, divide $s_i$ by $\delta_i$ and consider limits zero, positive finite or infinite. These conclusions persist if we move the center a distance at most $q_i\delta_i$, by doubling for the volume law and vanishing displacement in the intermediate zooms.

By Lemma~\ref{lengths:le:bridge} we stop precisely when $k=n$, or equivalently $q_i=0$. Otherwise start the next step on the $q_i\delta_i R$-ball about $z_i$, intersecting it with the current prescribed set. The new fraction stays bounded below. The pointed limit there is a product with $\R^k$ and a compact nontrivial factor. Its essential dimension strictly exceeds $k$. Later selections stay in this ball and merely change the basepoint of this product in these units.

This procedure has at most $n$ steps since the dimensions increase. All later selections belong to the earlier retained sets. Hence the final centers have the asserted convergences and at them we have
\[
  \frac{V_{x_i}(s)}{V_{x_i}(R_{i,h})}
       \asymp(s/R_{i,h})^{k_h},
       \qquad R_{i,h+1}\le s\le R_{i,h},\quad s>0.
\]
The change of the center of the reference ball in this comparison costs a bounded factor by doubling. On the last interval the absolute volume is comparable with $s^n$. Indeed let $s\downarrow0$ for each fixed manifold in the last comparison and use $V_x(s)/s^n\to\omega_n$. Multiply the comparisons starting at the last interval to obtain \eqref{lengths:eq:local}. 
\end{proof}

\subsection{Recovery of the lengths from volume growth}\label{lengths:S5}

For $D=l_1\ge\cdots\ge l_n>0$ put $P_l(t)=\prod_j\min(t,l_j)$. Then
\begin{equation}\label{lengths:eq:coeff}
         \sup_{t>0}\frac{P_l(t)}{t^k}=\prod_{j>k} l_j
                                     \qquad(0\le k\le n).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{lengths:th:main}]
By \eqref{lengths:eq:expvol} on $M$, the set of centers $z$ satisfying $\int\exp(c\rho(x,z))\,\dd\mu(x)\le2C$ has probability at least $1/2$. Some such $z$ has $V_z\asymp_n P_l$ at all radii for a single list $l$. Otherwise apply Proposition~\ref{lengths:pr:local} to these sets along a sequence requiring unbounded comparison factors. Take $\ell=l$ and evaluate at $D$ for the total volume. The comparison factor at $x$ is at most that at $z$ times $\exp(\rho(x,z))$. Apply Markov's inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lengths:th:seq}]
Intersect the given sets with the sets in Theorem~\ref{lengths:th:main} using $\epsilon$ less than half the given lower fraction. Apply Proposition~\ref{lengths:pr:local} to that intersection. Equation \eqref{lengths:eq:coeff} applied twice, and division of successive products, show that $\ell_{i,j}/\tilde\ell_{i,j}$ stays bounded above and below for every $j$. Grouping comparable lengths gives exactly the same blocks. At each of the finitely many specified scales take a subsequence on which its ratio to the corresponding selected scale has a positive finite limit. This only rescales the product. The Euclidean assertions between successive blocks remain unchanged.
\end{proof}

\begin{corollary}\label{lengths:T11}\label{lengths:co:tails}
For an intrinsic choice in Theorems~\ref{lengths:T1} and~\ref{lengths:T2}, put
\[
 A_k(x)=\sup_{t>0}\frac{V_x(t)}{t^k},\qquad
 M_k=\exp\int\log A_k\,\dd\mu\qquad(0\le k\le n).
\]
One can take $\ell_1=D$ and $\ell_j=M_{j-1}/M_j$ for $2\le j\le n$.
\end{corollary}
\begin{proof}
Use $z$ and its list $l$ from the proof of Theorem~\ref{lengths:T1}. Then $|\log A_k(x)-\log A_k(z)|\le\rho(x,z)$, of bounded mean. Hence $M_k\asymp_n A_k(z)\asymp_n\prod_{j>k} l_j$ by \eqref{lengths:eq:coeff}. The ratios give comparable lengths, so both theorems still apply. They are ordered since $k\mapsto\log A_k(x)$ is convex as a supremum of affine functions, and $M_0/M_1\le D$.
\end{proof}

\begin{corollary}\label{localvol:T3}\label{localvol:th:lengths}
On $B_R(p)$ for $0<R\le D$, Theorem~\ref{lengths:th:main} holds with $D$ replaced by $R$, volume by $V_p(R)$, probability restricted and renormalized, and radii $0<t\le R$. On a convergent sequence in $R$ units with pointed limit of essential dimension $d<n$, these lengths satisfy $\ell_d\asymp R$ and $\ell_{d+1}/R\to0$.
\end{corollary}
\begin{proof}
Start Proposition~\ref{lengths:pr:local} at this ball in $R$ units. In a pointed limit the restricted measures of the prescribed sets have a nonzero weak limit dominated by the limit measure. The unit sphere is null by volume comparison. Thus an interior point of positive density with Euclidean tangent and positive finite rectifiable density is available for Lemma~\ref{lengths:le:regular}. This first step gives the initial block of size $d$. All subsequent steps take place in smaller balls. Take suprema only over $0<t\le R$. Formula \eqref{lengths:eq:coeff} still holds on this range, and $A_0(x)=V_x(R)\asymp_n V_p(R)$. Use \eqref{lengths:eq:expvol} on the starting ball to choose one list as above. Division of successive products transfers the initial block and the separation to that list.
\end{proof}

\subsection{Identifying the density at a change of scale}\label{lengths:scaling}

\begin{proposition}\label{lengths:mass}
Let $(X_i,d_i,m_i,p_i)$ be complete $\RCD(K,N)$ spaces converging in the pointed measured sense to $(X,d,m,p)$ of essential dimension $k>0$. Write $w(x)=\lim_{r\downarrow0}m(B_r(x))/(\omega_k r^k)$ almost everywhere. Use any coupling of normalized restrictions to balls about the base points of a common fixed radius for which the positions $x_i,x$ approach each other in probability in a common realization.
\begin{enumerate}
\item If all spaces have essential dimension $k$, then $\log w_i(x_i)\to\log w(x)$ in every finite $L^a$.
\item Let $s_i\to0$. In any joint limit in law of positions and pointed measured spaces in $s_i$ units at $x_i$ with measures $s_i^{-k}m_i$, almost surely wherever the limiting measure is nonzero the limit space is
\[
       \R^k\times L,\qquad \dd z\otimes\sigma,\qquad
                L\text{ compact},\qquad \sigma(L)=w(x).
\]
This holds also for uniformly bounded reweightings of the sampling probabilities.

\end{enumerate}
\end{proposition}
\begin{proof}
Here is a localization used in both parts. Given events of probability bounded below, take a nonzero weak limit of their restricted position laws on $X$. It is dominated by a constant times $m$. Choose an interior regular point $y$ of positive relative density at which $w$ has positive finite approximate value $c=w(y)$. For $y_i\to y$ choose $r_i\downarrow0$ arbitrarily slowly so that rescaling there by $r_i$ with measure divided by $r_i^k$ gives limit $(\R^k,c\,\dd z,0)$. We may retain at least $c_0 r_i^k$ probability of the events with $x_i\in B_{r_i}(y_i)$ and $w(x)=c+o(1)$. Indeed at each fixed radius use the half-ball about $y$, discard a small fraction by approximate continuity and take $i$ large to make the coupling error negligible. Then diagonalize. The retained laws divided by $r_i^k$ are dominated by a fixed multiple of the rescaled measures on the approximants. We can therefore sample centers satisfying all three scale lemmas above.

In part 1 a discrepancy in probability is impossible. On localizing such events we have $q_i=0$, so every sequence of vanishing scales at retained centers gives Euclidean limits of density $c$ by Lemma~\ref{lengths:le:vol}. Choose scales small enough to approximate $w_i(x_i)$, unchanged by the simultaneous rescaling. This proves convergence in probability. By \eqref{lengths:eq:expvol} the difference of the logarithmic errors in two independent samples has a uniform exponential moment. Since the second error is at most one in absolute value with probability tending to one, so does the first error, giving the $L^a$ assertion.

For part 2 include $w(x)$ in the laws. Its relation to $x$ persists by the fixed marginal or domination thereof. The desired product condition is relatively closed for nonzero measure and positive finite $w$, taking $L$ a point or an $\RCD(0,N)$ factor. Indeed the unit-ball mass is at most $\omega_k\sigma(B_1(o))$, with $o$ the marked point of $L$. For radius $D>2$ about $o$, comparison at a farthest point gives $\sigma(B_1(o))\le C_N\sigma(L)/D$ by the annulus of radii $D\pm1$. Hence diameters stay bounded and compactness gives the assertion.

Localize events at positive distance from this condition with unit-ball masses bounded below by $b>0$. Choose $s_i=o(r_i)$. In the Euclidean rescalings put $t_i=s_i/r_i$. Choose a retained center $z_i$ such that the set with $m_i(B_{t_i})\ge bt_i^k$ in these rescaled units has a fixed positive fraction in all balls of radii at most one there, by Lemma~\ref{lengths:le:vol}. Indeed the fraction argument discards arbitrarily little measure from that set, so by domination we may choose the center from the localized events. If $q_i=O(t_i)$, the same lemma gives the required product after extraction, contrary to the positive distance.

Otherwise take $q_i/t_i\to\infty$ and rescale at $z_i$ by $q_i$, dividing the current measure by $q_i^k$. The product limit has dimension $j>k$. The fraction bound in the unit ball now gives $m_i(B_{u_i})\ge b u_i^k$ at a positive fraction of centers in these new units, with $u_i=t_i/q_i\to0$. Localize this set once more, at a regular point of dimension $j$ and scale $\lambda_i\gg u_i$ tending to zero. Lemma~\ref{lengths:le:vol} in the resulting Euclidean sequence gives an upper bound $C(u_i/\lambda_i)^j$ at retained centers, including below their contraction radii. Restoring the factor $\lambda_i^j$ contradicts $b u_i^k$. This proves part 2.

\end{proof}

\subsection{Uniform control along a whole segment}\label{lengths:profiles}

For each $r$ in any given set of positive radii fix a pointed compact space $K_r$. On a complete $\RCD(0,N)$ space, $1<N<\infty$, put
\[
      q(x)=\sup_r r^{-1}d_{\mathrm{pGH}}\big((\ov B_r(x),x),K_r\big).
\]
This is lower semicontinuous. Distances on balls are ambient distances.

\begin{proposition}\label{lengths:profile}
Sample $x,y$ independently with law $\mu$, the normalized measure on a bounded geodesically convex Borel region of positive measure. For their minimizing segment $\gamma$, $b\ge0$ and $\eta>0$,
\[
       \Pr\{\sup_t q(\gamma(t))>b+\eta\}\le C(N,\eta)\mu\{q>b\}.
\]
\end{proposition}
\begin{proof}
Suppose the threshold is exceeded at $0<t\le1/2$, parametrizing from $x$ on $[0,1]$. There is $\delta=\delta(N,\eta)>0$ such that $q>b$ on $[(1-\delta)t,t]$. This is immediate for a constant segment. Otherwise scale the piece $[0,2t]$ to unit length. For small radii in these units use \cite[Theorem~1.1]{arXiv-2009.07956} on its middle half. For larger radii use that ball distance is at most center distance in a geodesic space. The estimate is uniform in $r$. Endpoint exceedance is included by lower semicontinuity.

Fix $y$ and write $F_u x=\gamma(1-e^{-u})$. These maps form a semigroup almost everywhere by uniqueness of subsegments, and $(F_u)_*\mu\le e^{Nu}\mu$ by measure contraction \cite[Corollaries~1.4--1.5]{GRS}. The unique segment depends continuously on its endpoints on the full-measure set of uniqueness by properness. Put $f=1_{\{q>b\}}$, $a=(\log 2)/m$, and $Tg=e^{-Na}g\circ F_a$. For $\lambda>0$ set $g=f-\lambda$ and
\[
       Z=\max_{0\le k\le m}\sum_{j=0}^{k-1} T^j g,\qquad D=\{Z>0\}.
\]
On $D$ we have $Z\le g+TZ$. Since $Z\ge0$ and $\int TZ\le\int Z$, integration gives $\lambda\mu(D)\le\int f$.

At $v=-\log(1-t)\le2t$ the final interval in $u$ on which $f(F_u x)=1$ has length at least $\delta t$. For all large $m$, at least a fraction $\delta/4$ of the grid points $0\le ja<v$ lie in this interval. Their weights are at least $2^{-N}$, so $x\in D$ with $\lambda=2^{-N}\delta/8$. Apply Fatou, integrate in $y$, and exchange the endpoints for the second half.
\end{proof}
\par\endgroup

\section{Parallel frames and translation quotients}\label{ch:frame}

\begingroup
\newcommand{\dc}{\mathrm d^c}

\subsection{The scale of the lattice test}\label{frame:S1}

Write $\lambda_d(g)$ for the shortest Hodge norm of a nonzero integral class modulo torsion in degree $d$, with value $+\infty$ if the free group is zero. For $\lambda_2^0$ restrict the minimum to classes with zero cup square in real cohomology. The Hodge norm is the ordinary, unnormalized $L^2$ norm of the harmonic representative. Let $(M_i,g_i,J_i)$ be connected compact Ricci-flat Kähler threefolds with $K_{M_i}\simeq\OO_{M_i}$. Assume
\begin{equation}\label{frame:eq:latt}
     \vol_{g_i}M_i=V>0,\qquad \diam_{g_i}M_i\longrightarrow\infty,\qquad
     \lambda_2^0(g_i)(\diam_{g_i}M_i)^{1/5}\to\infty,\qquad
     \inf_i\lambda_3(g_i)>0 .
\end{equation}
Allow \emph{arbitrary} $s_i>0$, and use the notation
\[
   h_i=s_i^{-2}g_i,\quad \omega_i=h_i(J_i\,\cdot,\cdot),\qquad
   b_i=\vol_{h_i}B^{h_i}_1(p_i),\quad m_i=b_i^{-1}\dvol_{h_i}.
\]
Let $\Omega_i$ be the parallel complex volume form with the normalization of a unitary coframe, choosing its phase arbitrarily. We use real unit vectors $e_a$ in such a frame, so $|\Omega_i(e_1,e_2,e_3)|=1$ for an orthonormal Lagrangian frame.

\begin{theorem}\label{frame:T1}\label{frame:th:main}
Suppose $(M_i,h_i,p_i)$ converge in the pointed Gromov--Hausdorff sense to
\[
               \R^j\times K,\qquad j\in\{1,2\},\quad K\text{ compact}.
\]
\begin{enumerate}
\item If $j=2$, the splitting plane $U$ is isotropic for the Kähler form. The factor $K$ is a flat torus, possibly a point, with tangent space contained in $JU$. In particular $\dim K\le 2$. The limit measure is proportional to the product of Lebesgue and Haar measures.
\item If $j=1$, then $b_i\to0$.
\end{enumerate}
In (1) we identify directions by evaluating coordinate gradients in an asymptotically unitary frame, as in Section~\ref{frame:sec:period}.
\end{theorem}

\subsection{Analytic preliminaries}\label{frame:sec:analysis}\label{frame:S2}

In this section we allow any product $\R^j\times K$ with $j\ge1$ and $K$ compact. Pass to pointed measured convergence with the measures $m_i$. By Ricci limit theory and the splitting theorem \cite{arXiv-1302.5555}, the measure on the product is $\dd x\,\dd\nu$ with a finite nonzero measure $\nu$ of full support on $K$. The factor is a compact $\RCD(0,N)$ space for some finite $N$, or a point. We use the product Dirichlet form, by iterating \cite[Theorem~3.7]{arXiv-1512.03177} with interval $\R$. Our convention is $\Delta=\Div\nabla$ and $\Gamma(f,g)=\langle\dd f,\dd g\rangle$. We recall some details of approximation to specify the amount of regularity that the frame argument uses.

On the product take finite sums of smooth compactly supported functions of $x\in\R^j$ times eigenfunctions of $-\Delta_K$. These functions and their Laplacians are bounded and Lipschitz. Indeed the compact factor has compact Sobolev embedding into $L^2$ by doubling and Poincaré, and its heat flow at positive time takes $L^2$ to bounded Lipschitz functions by the heat kernel and gradient bounds. This applies to eigenfunctions. This test space is dense in the form domain, by the spectral resolution on $K$ and the product formula. We use the usual Sobolev-to-Lipschitz property, meaning that a function of weak gradient at most one has a one-Lipschitz representative.

\begin{lemma}\label{frame:T2}\label{frame:le:lift}
Let closed Ricci-flat manifolds of fixed dimension, with volume divided by unit ball volume at the base point, converge in the pointed measured sense to $Z$. For bounded Lipschitz $q$ of bounded support on $Z$ set $f=(1-\Delta)^{-1}q$. This includes the preceding product tests by taking $q=f-\Delta f$. One can choose smooth $f_i$ converging locally uniformly and strongly in $W^{1,2}$, with
\[
  |f_i|+|\nabla f_i|+|\Delta_i f_i|+|\nabla\Delta_i f_i|\le C_f,
  \qquad
  \int|\Hess f_i|^2\,\dd m_i\le C_f ,
\]
and $\Delta_i f_i\to\Delta f$ locally uniformly and strongly in $L^2$. The mixed scalar products of gradients of such approximations converge strongly in $L^2_{\loc}$ to the corresponding scalar products. In the product case, for a Euclidean coordinate with cutoff in the Euclidean factor, the Hessians converge to zero in $L^2$ on compact subsets of the region where the cutoff is one.
\end{lemma}
\begin{proof}
Approximate $q=f-\Delta f$ by uniformly Lipschitz, uniformly bounded smooth functions $q_i$ of uniformly bounded support, converging to the datum under measured convergence. For instance use Lipschitz extension in a common metric realization on a large ball, a cutoff farther out and approximation in smooth charts with arbitrarily small loss of the Lipschitz bound. Solve $(1-\Delta_i)f_i=q_i$. The maximum principle bounds $|f_i|$ by $\sup|q_i|$. At a maximum of $|\nabla f_i|^2$, Bochner gives
\[
  0\ge |\Hess f_i|^2+|\nabla f_i|^2-
                     \langle\nabla f_i,\nabla q_i\rangle .
\]
Thus $\sup|\nabla f_i|\le\sup|\nabla q_i|$. The equation gives the bounds on $\Delta_i f_i$ and its gradient. By Bishop comparison the normalized measures satisfy the uniform growth bound in \cite[(5.2) and Theorem~5.4]{arXiv-1605.07908}. The data converge strongly in $L^2$, so the resolvents do as well by integrating the heat flows against $e^{-t}\,\dd t$. The integral tails are uniform by $L^2$ contraction. Testing the equation with $f_i$ gives convergence in energy. Equicontinuity gives the asserted uniform convergence on compact sets. The integrated Bochner identity bounds the Hessians.

For clarity, on each fixed ball the scalar products of gradients are bounded in $W^{1,2}$ by the Hessian bounds. Local Rellich compactness applies with $m_i$. It also follows by approximation by averages on a finite small-ball net using the uniform Poincaré inequalities. On any such limit, \cite[Theorem~4.4]{arXiv-1703.04939} gives strong local $L^1$ convergence of the squared gradients, using the local convergence of the functions and the uniform bounds on their gradients and Laplacians. Polarization and the gradient bound give the asserted strong local $L^2$ convergence of the pairings. This identification requires no product structure. Finally apply
\[
 \tfrac12\Delta_i|\nabla f_i|^2
           =|\Hess f_i|^2+\langle\nabla f_i,\nabla\Delta_i f_i\rangle
\]
against a nonnegative smooth cutoff in the Euclidean variable, supported where $f$ is linear. Its approximants may be taken nonnegative, equal to zero outside a slightly larger compact region and with bounded gradients and Laplacians. Indeed compose the resolvent approximations to a cutoff with a smooth truncation zero below a small positive level and one above a larger level, and extend by zero across a collar where the truncation vanishes. In the first term after integration by parts use $|\nabla f_i|^2\to1$ and the zero integral of the cutoff Laplacian. In the last term move one derivative onto the cutoff and $f_i$, using $\Delta_i f_i\to0$ there. This proves the last assertion.
\end{proof}

On any fixed bounded cylinder we may also use functions pulled back from $K$ alone, or Euclidean coordinates alone, by taking a larger cutoff in the lemma. If two such approximations have the same limit on an open set, the $L^2$ norm of the difference of their gradients tends to zero on smaller compact sets. This follows either from the lemma or by one integration by parts with a cutoff. We always use the $h_i$ metric for tensor evaluations and the renormalized measures $m_i$ for local convergence.

\subsection{Periods on the Euclidean factor}\label{frame:sec:basic}\label{frame:S3}

Use Lemma~\ref{frame:le:lift} to lift the coordinates $x_a$ to functions $r_{i,a}$ on expanding balls, with uniformly bounded gradients and $\Delta_i r_{i,a}\to0$ locally uniformly. Indeed take $f=x_a\chi(x/R)$ with $\chi=1$ on $B_2(0)$ and supported in $B_3(0)$. The datum $f-\Delta f$ is $O(R)$ with Lipschitz constant independent of $R\ge1$. Extend it with the same bounds, using a cutoff of slope $O(1/R)$ and smoothing with bounded loss. The gradient estimate above is uniform in $R$. At fixed $R$ the lifted Laplacians tend uniformly to zero on $B_R(p_i)$. Let $R$ increase sufficiently slowly to have $|\Delta_i r_{i,a}|\le 1/R$ there, with $U_{i,a}=\nabla r_{i,a}$ satisfying
\[
 \langle U_{i,a},U_{i,c}\rangle\to\delta_{ac},\qquad
 \nabla U_{i,a}\to0\qquad\text{in }L^2_{\loc}(m_i).
\]

A two-form of bounded pointwise $h_i$-norm supported in a fixed-radius ball about $p_i$ has $L^2(g_i)$ norm at most
\begin{equation}\label{frame:eq:scaling}
    C s_i\sqrt{b_i}=O((\diam_{g_i}M_i)^{-1/5}),\qquad
        b_i\le \min\big(\vol B_1(0_{\R^6}),V s_i^{-6}\big).
\end{equation}
We used Lemma~\ref{reallat:le:small}, since \(s_i\sqrt{b_i}=s_i^{-2}\vol_{g_i}(B_{s_i}(p_i))^{1/2}\). For a different center use the volume of its own unit ball in the first bound. The final rate is uniform in the center. In degree three the $L^2$ norm is unchanged under constant rescaling.

Choose a smooth nonnegative top form $\rho(x)\,\dd x_1\wedge\cdots\wedge\dd x_j$ of integral one supported in the unit ball of $\R^j$. For fixed $R\ge1$ set
\begin{equation}\label{frame:eq:bump}
      B_{i,R}=R^{-j}\rho(r_i/R)
              \dd r_{i,1}\wedge\cdots\wedge\dd r_{i,j}.
\end{equation}
Here and below use a cylinder that contains the indicated region and an outer collar. For example take a ball of radius $2R+2\diam K+10$ and use the coordinate approximation on a larger ball. On the outer collar the Euclidean norm exceeds $R$, and \eqref{frame:eq:bump} is extended by zero. It represents an integral class by pullback of the compactly supported generator, or by the regular fiber interpretation. This argument uses only maps defined near the support, with the outer boundary mapped away from the support.

For $j=2$ the bounded functions $\omega_i(U_{i,1},U_{i,2})$ tend in local $L^2$ to a constant $w$ after extraction, by Poincaré and the derivative estimates. The form $B_{i,1}$ has pointwise square zero. Hence \eqref{frame:eq:scaling} and \eqref{frame:eq:latt} imply $[B_{i,1}]=0$ in real cohomology for large $i$. Pair with $\omega_i^2/2$ and divide the integral by $b_i$. Since $*(\omega_i^2/2)=\omega_i$, passage to the limit gives
\[
                       \nu(K)w=0 .
\]
This proves isotropy. To locate the compact directions we next construct a translation action.

\subsection{A full frame on expanding balls}\label{sheet:sec:frame}\label{sheet:S2}\label{frame:sec:frame}\label{frame:S4}
\begin{proposition}\label{sheet:T3}\label{sheet:pr:flat}
Let closed Ricci-flat $n$-manifolds converge in pointed measured Gromov--Hausdorff sense to $(Z,d,m,o)$, normalizing by unit ball volumes. Suppose on expanding balls there are $n$ smooth vector fields $Y_{i,a}$ with uniformly bounded norms and divergences and with
\[
     \ip{Y_{i,a}}{Y_{i,c}}\to\delta_{ac}\quad\text{in }L^2_{\loc},
          \qquad \nabla Y_{i,a}\to0\quad\text{in }L^2_{\loc}.
\]
Then $Z$ is the metric quotient of $\R^n$ by a closed additive subgroup acting by translations, and $m$ is proportional to Haar measure. If functions with uniformly bounded gradients have gradient components in the frame converging locally in mean square to fixed orthonormal vectors, their locally uniform limits are affine orthonormal coordinates on a Euclidean factor.
\end{proposition}

\begin{proof}
We give the details of the action used in this assertion. We use the usual Ricci limit Dirichlet form with $\Gamma(f,f)=|\dd f|^2$, and write $W^{1,2}$ for its form domain. First construct operators
\[
                  D_a:W^{1,2}(Z)\longrightarrow L^2(Z).
\]
For real functions in the form domain we will prove
\begin{align}
   \Gamma(f,f)&=\sum_a (D_a f)^2,\qquad
                 \int (D_a f)g=-\int fD_a g,\label{sheet:eq:dir}\\
   \int (D_a f)(D_c g)&=\int (D_c f)(D_a g).
                                                   \label{sheet:eq:comm}
\end{align}
Here and below use the normalized measures. Use the resolvent lifts of Lemma~\ref{frame:T2} for a countable dense family of $f=(1-\Delta)^{-1}q$ with bounded Lipschitz data of bounded support. Use only the general resolvent assertion, without a splitting hypothesis. These resolvents span a form core by density of the data in $L^2$ and spectral truncation. Thus the $Y_{i,a} f_i$ are locally bounded in $W^{1,2}$ and converge after extraction strongly in $L^2_{\loc}$ by local Rellich compactness. This compactness follows also by approximation with averages on a finite net using uniform Poincaré inequalities. Let the limits be $D_a f$.

For the first identity of \eqref{sheet:eq:dir} the Gram hypothesis identifies the sum of squares with the limit of $|\nabla f_i|^2$. The latter limit equals $\Gamma(f,f)$ by the local convergence in the same lemma. For localization in the remaining identities use cutoffs equal to one on $B_R$ and with Lipschitz constant at most $2/R$, supported in $B_{2R}$. Integration by parts gives skew symmetry. For \eqref{sheet:eq:comm} integrate by parts in the antisymmetrized expression before passing to the limit. The bracket and the divergences tend to zero locally in $L^2$, so for fixed $R$ only the cutoff error remains. This is bounded by $C/R$ using global $L^2$ bounds for $f_i,g_i$ and their gradients. Let $R$ increase. The identities extend by continuity, and $D_a$ are local by the first identity. On bounded regions the same convergence of components holds for locally strong form approximations by density and the field bound, with an outer cutoff when necessary.

We next realize $D_a$ by isometries. For a field $Y_{i,a}$ take its flow for bounded times, cutting it off outside expanding balls. All arguments on fixed bounded sets use only the original field. On such sets the Jacobians stay uniformly bounded above and below. Their deviation from one tends to zero in mean, by integrating the divergence along the flow. For fixed $R,T$ the mean over $B_R^2$ of
\[
       \sup_{|t|\le T}
          |d(\phi_i^t x,\phi_i^t y)-d(x,y)|
\]
tends to zero. Indeed the absolute derivative is bounded by the integral of $|\nabla Y_{i,a}|$ along a minimizing segment, for almost every pair and time. Apply the segment inequality \cite[Theorem~2.11]{CC} on a fixed larger ball and the Jacobian bounds.

Here are details of passage to an action. For rational times take the joint measures of $(x,\phi_i^t x)$ on bounded sets, using vague convergence in pointed realizations. Bounded displacement gives full marginal measures $m$ in the limit. The distortion estimate implies that any two points in the support have equal distances in the two projections. Thus this support is the graph of an onto isometry, using completeness and full support of $m$. Flow compositions pass to the limit by taking joint measures of triples and using the graph property for each pair. The second pair has the same limit graph by the Jacobian bounds. Uniform bounded speed gives a continuous group for all times. Denote its pullback on functions by $U_a(t)$. This is a strongly continuous unitary group on $L^2$ preserving the form norm since it comes from measure preserving isometries. It is strongly continuous on $W^{1,2}$ as well, by weak continuity there and equality of norms.

For the resolvents the fundamental theorem of calculus along trajectories passes to the limit to give
\[
                U_a(t) f-f=\int_0^t U_a(s)D_a f\,\dd s.
\]
Indeed test against a continuous function of bounded support, use the graph convergence and approximate $Y_{i,a}f_i$ in $L^2$ on the relevant ball by continuous functions of the limit with the Jacobian bound. Bounded speed extends graph convergence to every fixed time. The identity extends to the entire form domain. To check commutation, differentiate
\[
              \ip{D_c U_a(t) f}{U_a(t)g}_{L^2}.
\]
In the difference quotient of the first factor move $D_c$ to the other factor by skew symmetry. Strong form continuity and the $L^2$ derivative just proved give zero derivative by \eqref{sheet:eq:comm}. Thus $D_c U_a(t)=U_a(t)D_c$ on the form domain. Differentiation of $U_c(-s)U_a(t)U_c(s)f$ in $L^2$ now proves commutation of the groups. We obtain an isometric action $\tau_v$ of $\R^n$, whose pullback derivatives in the direction $v$ are $\sum v_aD_a$.

The orbit map of any $p\in Z$ is one-Lipschitz. Indeed along $\tau_{tv}$ a one-Lipschitz function varies by at most $|t||v|$ by the derivative formula and \eqref{sheet:eq:dir}, first almost everywhere and then everywhere by continuity. Use local cutoffs on sufficiently large balls for distance functions. Conversely, for $C>1$ define
\[
             f_C(x)=\inf_{v\in\R^n}\{|v|+C d(x,\tau_v p)\}.
\]
This function is locally in the form domain, is $C$-Lipschitz, and varies along the action by at most the norm of the parameter change. The derivative formula in rational directions therefore gives $\sum(D_a f_C)^2\le1$. By the Sobolev-to-Lipschitz property it is one-Lipschitz. To apply the global property, cap at a large level and subtract that level, obtaining bounded support by the one-Lipschitz orbit bound. Thus $f_C(x)\le d(p,x)$. Let $C\to\infty$ and extract a bounded sequence of almost minimizing parameters. A limiting parameter sends $p$ to $x$ and has norm at most $d(p,x)$. This proves the metric quotient assertion. A closed additive subgroup is the orthogonal sum of a linear subspace and a discrete subgroup, a lattice in its own linear span. Invariance gives Haar measure up to a constant. Finally the action derivative formula applies locally to the functions in the last assertion, either directly by integration on the approximants or by form convergence. Constant derivatives yield affine functions with coefficient vectors perpendicular to all periods.

We record a local convergence consequence used below. If $f_i\to f$ locally uniformly with locally bounded gradients and convergence of their energy measures to $|\dd f|^2 m$, then
\[
             Y_{i,a} f_i\longrightarrow D_a f\qquad
                         \text{strongly in local }L^2 .
\]
For a compactly supported Lipschitz test $\psi$, take a strong energy recovery $\psi_i$ with supports in a fixed interior collar. A distance cutoff outside $\supp\psi$ is harmless by strong $L^2$ convergence and lower semicontinuity on a neighborhood of the support. Then $Y_{i,a}\psi_i\to D_a\psi$ strongly in local $L^2$, by approximation in form norm with the original core and the uniform field bounds. Indeed the energies of differences from each core lift converge by strong form convergence and the pairing in \cite[Theorem~5.4]{arXiv-1605.07908}. Integrating $\psi_iY_{i,a}f_i$ by parts gives weak convergence as $\Div Y_{i,a}\to0$ in local $L^2$. Finally the Gram convergence and gradient bound give convergence of the sum of the squared components against continuous interior cutoffs, by \eqref{sheet:eq:dir}. This proves strong convergence of the tuple on the subsequence realizing the action.

\end{proof}
\subsection{Rotation and the transverse directions}\label{frame:sec:period}\label{frame:S5}

\begin{proof}[Proof of Theorem~\ref{frame:th:main}(1)]
Put $a_i=U_{i,1}$, $b_i'=U_{i,2}$ and
\[
                 c_i=\big(\Re\Omega_i(a_i,b_i',\cdot)\big)^\sharp .
\]
By isotropy and Gram convergence, $a_i,b_i',c_i$ and their $J_i$-rotations form an asymptotically orthonormal six-frame with the standard complex volume form in the limit. Indeed on a complex orthonormal pair the construction gives the unique third unit vector for which the complex determinant is one. All fields are bounded on the expanding balls and their covariant derivatives tend to zero in local $L^2$. The first two divergences are the bounded coordinate Laplacians. Their rotations have zero divergence by skew symmetry of $J_i$. The last pair comes from the real and imaginary parts of $\Omega_i(\nabla r_{i,1},\nabla r_{i,2},\cdot)$ up to sign. Both divergences vanish by alternation and Hessian symmetry.

By Proposition~\ref{sheet:pr:flat} the two coordinates give constant orthogonal directions $u_1,u_2$ in a translation quotient of $\R^6$. Write $\omega,J,\Omega$ for the standard tensors in this frame. Compactness of $K$ leaves no further Euclidean factor, so $K$ is a flat torus with Haar measure up to scale.

The Euclidean and torus directions are orthogonal. The components of the lifted gradients in this frame converge to the derivatives $D_a$ of Proposition~\ref{sheet:T3}. For a circle-valued character use the approximations of its real and imaginary parts, and divide the resulting complex-valued function by its modulus on a large compact cylinder. The modulus tends uniformly to one there. The pullback $\eta_i$ of the angular one-form of integral one has bounded norm and its frame components converge strongly in local $L^2$ to a constant vector $v$ by the derivative formula for the translation action. These vectors span the torus direction space. Evaluations on these forms and the Euclidean gradients converge to the corresponding constant evaluations of $\Omega$ and $\omega$, since the frames are asymptotically unitary with fixed phase.

Use the three-form $B_{i,R}\wedge\eta_i$. It is integral by the compactly supported cup product on the cylinder followed by extension by zero. For any fixed character,
\[
    \limsup_i\|B_{i,R}\wedge\eta_i\|^2_{L^2(h_i)}
        \ \le\ C R^{-2}\nu(K)|v|^2\int\rho^2\,\dd x .
\]
Here $L^2(h_i)$ uses ordinary volume. This follows from the convergence of evaluations and the upper bound for $b_i$. First choose $R$ large. Then for large $i$ the real cohomology class is zero by \eqref{frame:eq:latt}. Pairing with $*_{h_i}\Omega_i$ and dividing by $b_i$ gives
\[
                         \Omega(u_1,u_2,v)=0 .
\]
Thus $v$ belongs to the complex span of the two Euclidean directions. It is orthogonal to their real span, so belongs to the real span of $Ju_1,Ju_2$. This proves (1).
\end{proof}

\subsection{One Euclidean direction}\label{frame:sec:one}\label{frame:S6}

\begin{proof}[Proof of Theorem~\ref{frame:th:main}(2)]
Suppose $j=1$ and, on a subsequence, $b_i\ge b>0$. Write $r_i=r_{i,1}$, $B_i=B_{i,1}$ and $\alpha_i=\dc r_i=-\dd r_i\circ J_i$. In the cylinder of \eqref{frame:eq:bump} take the whole closed strip $|r_i|\le1$. The exterior collar puts it in a ball of fixed radius $A$ about $p_i$. At every point $x$ of the strip,
\[
   \vol_{h_i} B_1(x)\ge (1+A)^{-6} b,\qquad
   \|\dd\alpha_i\|_{L^2(B_1(x),m_i)}
       \le 2\|\Hess r_i\|_{L^2(B_{A+1}(p_i),m_i)}=o(1)
\]
by volume comparison and Lemma~\ref{frame:le:lift}. Theorem~\ref{pri:T1} at radius one therefore gives a fixed $\delta>0$ and smooth functions $f_x$ on $B_{100\delta}(x)$ with $\|\alpha_i-\dd f_x\|_{L^2(m_i)}=o(1)$ uniformly in $x$. Here $100\delta$ is strictly smaller than the output radius, so one can smooth on the smaller balls. The normalization of measure multiplies both norms by the same factor.

Choose a maximal $\delta$-separated set in the strip. Its size is bounded by volume comparison. On a neighborhood of the strip take a smooth partition $\rho_a$ subordinate to the $2\delta$-balls, with uniformly bounded gradients. Normalize $f_a$ to have mean zero on the $10\delta$-ball about its center. Poincar\'e gives bounded local $L^2$ norms. Join centers at distance at most $5\delta$ and fill all triangles. For each edge,
\[
                  f_a-f_b=c_{ab}+o_{W^{1,2}}(1)
\]
on both $7\delta$-balls, by Poincar\'e on a $14\delta$-ball containing them. The triple enlargement lies in both input balls. The constants are bounded and antisymmetric, and their cyclic sums are $o(1)$ by testing on a $2\delta$-ball at one vertex, of mass bounded below. Pass to a fixed finite complex and replace the constants by their limiting cocycle $c$.

Set $F_i=\sum_b\rho_b f_b$ and $w_a=\sum_b\rho_b c_{ab}$. On overlaps $w_a-w_b=c_{ab}$, so $\tau_i=\dd w_a$ is a global closed form on this neighborhood. Since $F_i=f_a-w_a+o_{W^{1,2}}(1)$ there on each chart,
\[
                  \alpha_i=\dd F_i+\tau_i+o_{L^2(m_i)}(1).
\]
The cocycle equations have integer coefficients. Expand $c$ in a fixed finite spanning family of integral cocycles. Each corresponding form $\tau_i^{(l)}$ has uniformly bounded norm and integral periods by its integer transition constants. By compactly supported cup product, $B_i\wedge\tau_i^{(l)}$ extends by zero to an integral class. Its square vanishes and its norm satisfies \eqref{frame:eq:scaling}, so \eqref{frame:eq:latt} kills it in real cohomology for large $i$. The same holds for $B_i\wedge\tau_i$, and $B_i\wedge\dd F_i=-\dd(F_i B_i)$. Pairing with $\omega_i^2/2$ and dividing by $b_i$ would therefore give a limit of zero. In fact
\[
  \frac1{2b_i}\int B_i\wedge\alpha_i\wedge\omega_i^2
       =\int\rho(r_i)|\nabla r_i|^2\,\dd m_i
       \longrightarrow\nu(K)>0 ,
\]
a contradiction.
\end{proof}
\par\endgroup

\section{Heat entropy and the volume density}\label{ch:density}

\begingroup
\subsection{The trace identity and corrected heat entropy}\label{density:S1}

Ren \cite[Theorem~1.3 and Section~3]{arXiv-2610.41449} obtains a distributional formula for the logarithmic density and a corrected heat entropy on complete finite-dimensional spaces. We give a proof on compact spaces using averages over balls. Differentiating the average along short segments gives strong $L^2$ convergence of the directional derivatives in \eqref{density:eq:balltrace}. This yields both the trace identity and the chain rule used below. Averaging the entropy inequality at the heat scale then controls volumes at every center.

Let $(X,\dist,\m)$ be a compact nontrivial $\RCD(K,N)$ space of full support, $1<N<\infty$, and normalize $\m(X)=1$. We write $d$ for the essential dimension and $\omega_d$ for the volume of the Euclidean unit ball in that dimension. At $\m$-almost every point the number
\[
    w(x)=\lim_{r\downarrow0}\frac{\m(B_r(x))}{\omega_d r^d}
\]
exists and belongs to $(0,\infty)$, by rectifiability, the density theorem and constancy of the dimension \cite{arXiv-1701.03906,arXiv-1804.07128}. Use the Hausdorff normalization agreeing with Lebesgue measure. On the regular set of full measure, $\m=w\mathcal H^d$. Set $W=\log w$ almost everywhere. Our convention is $\Delta=\Div\grad$ and $P_t=\exp(t\Delta)$, with heat kernel $p_t$ relative to $\m$.

\begin{theorem}\label{density:T1}\label{density:th:upper}
One has $W\in L^2(\m)$ and
\begin{equation}\label{density:eq:traceid}
                  \int_X W\Delta u\,\dm=\int_X \tr(\Hess u)\,\dm
                         \qquad (u\in D(\Delta)).
\end{equation}
Moreover $W$ has an upper semicontinuous representative, allowed to take the value $-\infty$ on a null set. There is a finite constant $C_X$ such that
\begin{equation}\label{density:eq:ball}
                      \m(B_r(x))\le C_X r^d
                            \qquad (x\in X,\ r>0).
\end{equation}
\end{theorem}

The constant in \eqref{density:eq:ball} is not asserted to be uniform under collapse. For instance even the density of probability on a thin flat torus of fixed diameter can be large. There is no lower bound by a positive multiple of $r^d$ in this assertion.

Fix $x$, write $p=p_t(x,\cdot)$, $f=-\log p$, and put
\begin{align}
 I(t,x)&=\int p|\dd f|^2\,\dm,\qquad G(t,x)=P_t W(x),\nonumber\\
 \Ent(t,x)&=\int p f\,\dm-\frac d2(1+\log(4\pi t)),\label{density:eq:defN}\\
 \mm(t,x)&=\Ent(t,x)+t I(t,x)-\frac d2-2G(t,x).\label{density:eq:defW}
\end{align}
We use $g$ for the metric tensor on the tangent module, with $|g|_{\HS}^2=d$ almost everywhere. Write $\delta f=\Delta f-\tr(\Hess f)$.

\begin{theorem}\label{density:T2}\label{density:th:entropy}
At positive times one has
\begin{equation}\label{density:eq:entropy}
 \partial_t\mm(t,x)
   \le -2t\int p\left(
      \left|\Hess f-\frac{g}{2t}\right|_{\HS}^2
          +\frac{(\delta f)^2}{N-d}
                   \right)\dm -2Kt I(t,x) .
\end{equation}
When $N=d$ we omit the quotient and $\delta f=0$. In particular $\mm$ is nonincreasing if $K\ge0$. At almost every point $\mm(0+,x)=-W(x)$. For $0<t\le1$ and every $x$,
\begin{equation}\label{density:eq:comparison}
 \left|\Ent(t,x)-\log\frac{\m(B_{\sqrt t}(x))}{t^{d/2}}\right|\le C,\qquad
                   \Ent(t,x)-C\le G(t,x)\le \tfrac12\Ent(t,x)+C_X .
\end{equation}
\end{theorem}

Unless specified, constants $C$ can depend on $K,N$ and an upper diameter bound. We allow $C_X$ to depend also on the particular space. We do not assume that the regular set is open or that $W$ has a square-integrable gradient.

\subsection{Averaging along short segments}\label{density:S2}

We use the second order calculus of \cite{arXiv-1407.0809,arXiv-1412.0441}. Tests are bounded Lipschitz functions $u\in D(\Delta)$ with $\Delta u\in W^{1,2}$. They include finite sums of eigenfunctions. Integrated Bochner gives
\begin{equation}\label{density:eq:B}
                 \int|\Hess u|_{\HS}^2\,\dm
                 \le\int\big((\Delta u)^2-K|\dd u|^2\big)\,\dm .
\end{equation}

Write $v_r(x)=\m(B_r(x))$. For $0<r\le1$ put
\[
 k_r(x,y)=\tfrac12(r^2-\dist(x,y)^2)_+,\qquad
 A_r(x)=\int k_r(x,y)\,\dm(y).
\]
By doubling $A_r(x)\asymp r^2 v_r(x)$. We shall differentiate this mass in the center. The choice of kernel makes both endpoint derivatives of a function on a segment appear with the same weight.

Let $\gamma$ be the constant-speed minimizing segment from $x$ to $y$ on $[0,1]$, unique for almost every pair. Set $u_\gamma=u\circ\gamma$. For a two-tensor $H$ write $H_\gamma(t)$ for its evaluation twice on the velocity. For Lipschitz $h$ and tests $f,g$ this means $(h\,\dd f\otimes\dd g)_\gamma=(h\circ\gamma)f'_\gamma g'_\gamma$. Define
\[
 Q_r f(x)=\frac{\int k_r(x,y) f(y)\,\dm(y)}{A_r(x)},\qquad
 S_r H(x)=\frac1{A_r(x)}
       \int_{B_r(x)}\!\int_0^1 H_\gamma(t)\,\dd t\,\dm(y).
\]

\begin{lemma}\label{density:T3}\label{density:le:uniform}
The operators $Q_r$ and $S_r$ are uniformly bounded from their respective $L^2$ spaces to $L^2(\m)$. For each test $u$, almost every $u_\gamma$ is in $W^{2,2}(0,1)$ and satisfies
\[
  u''_\gamma=(\Hess u)_\gamma,\qquad
  u'_\gamma(0)=\ip{\dd u(x)}{\dd_x k_r},\quad
  u'_\gamma(1)=-\ip{\dd u(y)}{\dd_y k_r}
                         \quad\text{if }\dist(x,y)<r .
\]
\end{lemma}
\begin{proof}
For the derivative formulas, fix $y$, sample $x$ by $\m$ and restrict to $[0,3/4]$. This is part of an optimal transport to $y$. The restriction has bounded compression by measure contraction \cite[Corollaries~1.4--1.5]{GRS}. It has bounded support and our tests belong to $H^{2,2}$. After linear reparametrization apply \cite[Theorems~1.1--1.2]{GT} to this optimal geodesic test plan. In the original parameter the velocity is the gradient of $-\dist(\cdot,y)^2/(2(1-t))$. Indeed for $t<s\le3/4$, put $a=(s-t)/(1-t)$. The dual potentials for half squared distance are $a\dist(\cdot,y)^2/2$ and $-a\dist(\cdot,y)^2/(2(1-a))$, by the triangle inequality and completion of a square, with equality along the contraction.

Reverse the construction, fixing $x$, on $[1/4,1]$. In each direction the composition is $C^2$ in time with values in $L^2$ of the plan. Fubini for the two weak derivatives and the one-dimensional trace theorem give the identities, including the endpoint values. On the overlap the scalar derivatives agree. For products of test differentials their evaluations are thus measurable, by taking scalar difference quotients.

For the bounds, use the probability on pairs
\[
    \dd\pi_r=\mathbf1_{\{\dist(x,y)<r\}}\,v_r(x)^{-1}\,\dm(x)\,\dm(y).
\]
Each $\gamma(t)$ has law at most $C\m$. For $t\le1/2$ replace $v_r(x)$ by the comparable $v_r(y)$ and contract the $x$-ball toward $y$. The resulting law for fixed $y$ is bounded by $C\mathbf1_{B_r(y)}\m/v_r(y)$, which integrates to at most $C\m$ by doubling. Reverse for the other half. Since $|H_\gamma(t)|\le r^2 |H|(\gamma(t))$, Jensen's inequality gives both bounds. These estimates also define the evaluations in $L^2(\pi_r\otimes\dd t)$ by density from products of test differentials with Lipschitz coefficients. They agree with the Hessian evaluations above by the same compression estimate.
\end{proof}

\begin{lemma}\label{density:T4}\label{density:le:limit}
As $r\downarrow0$, for fixed $L^2$ data,
\[
                 Q_r f\to f,\qquad S_r H\to\tr H
                                   \qquad\text{strongly in } L^2 .
\]
\end{lemma}
\begin{proof}
Uniform continuity and then density give the first assertion. For the second take $H=h\,\dd f\otimes\dd g$ as above. In the segment integral replace $h(\gamma(t))$ by $h(x)$, $f'_\gamma(t)$ by $f(y)-f(x)$ and $g'_\gamma(t)$ by $g'_\gamma(1)$. The error before division and averaging is bounded by
\[
 C r^3\left(1+\int_0^1(|\Hess f|+|\Hess g|)(\gamma(t))\,\dd t\right).
\]
Indeed both derivative factors are $O(r)$, and the oscillation of each is bounded by the integral of its absolute second derivative. Lemma~\ref{density:le:uniform} and its law estimate give an $O(r)$ error in $L^2(\m)$ after normalization. Integration by parts in $y$ gives the remaining expression exactly as
\[
 \frac{h(x)}{A_r(x)}
 \int k_r(x,y)\big(\ip{\dd f}{\dd g}(y)+(f(y)-f(x))\Delta g(y)\big)\,\dm(y).
\]
The last term is $O(r)$ in $L^2$, and the first tends to $h\ip{\dd f}{\dd g}$. Lemma~\ref{density:le:uniform} and continuity of trace extend this limit to all $H$.
\end{proof}

\subsection{Differentiating the logarithmic density}\label{density:S3}

By layer integration $A_r(x)=\int_0^r s v_s(x)\,\dd s$. Thus
\[
      Z_r=\log\frac{(d+2)A_r}{\omega_d r^{d+2}}\longrightarrow W
                              \quad\text{almost everywhere and in }L^2 .
\]
Indeed choose $z$ with finite limiting logarithm and $\rho(\cdot,z)\in L^2$ by \eqref{lengths:eq:expvol}. Then $|Z_r(x)-Z_r(z)|\le\rho(x,z)$. Each $Z_r$ is Lipschitz by compactness and positivity of $A_r$.

For a test $u$ put $D_u=\ip{\grad u}{\grad\,\cdot\,}$. Differentiate $A_r$ under the integral in $W^{1,2}$, using the uniform Lipschitz bound on the kernel for fixed $r$. By Lemma~\ref{density:le:uniform} the integrand on the ball is $u'_\gamma(0)=u'_\gamma(1)-\int_0^1u''_\gamma$. The sphere has zero measure by volume comparison. Integration by parts in $y$ gives $\int_{B_r(x)}u'_\gamma(1)\,\dm(y)=\int k_r(x,y)\Delta u(y)\,\dm(y)$. Lemma~\ref{density:le:limit} now gives
\begin{equation}\label{density:eq:balltrace}
            D_u Z_r=Q_r\Delta u-S_r(\Hess u)
                   \longrightarrow\Delta u-\tr\Hess u
                                      \qquad\text{in } L^2 .
\end{equation}
The formula holds for every $u\in D(\Delta)$. Indeed for fixed $r$, $D_u Z_r$ is continuous in $u$ in graph norm since $Z_r$ is Lipschitz. The right side is continuous uniformly in $r$ by Lemma~\ref{density:le:uniform} and \eqref{density:eq:B}. Approximate by finite eigenfunction sums. Integrating and using $\int D_u Z_r\,\dm=-\int Z_r\Delta u\,\dm$ gives \eqref{density:eq:traceid}.

\subsection{Entropy with the density correction}\label{density:S4}

We record the heat estimates also for use on the complete, possibly noncompact $\RCD(0,N)$ spaces in Section~\ref{ch:lastdir}. Write $p=p_t(x,\cdot)$. For $0<t\le2$, each $x$ and almost every $y$,
\begin{equation}\label{density:eq:heat}
 \frac{e^{-C\dist(x,y)^2/t}}{C v_{\sqrt t}(y)}
 \le p(y)\le p(y)+\sqrt t|\dd p|(y)+t|\Delta p|(y)
 \le\frac{C e^{-\dist(x,y)^2/(Ct)}}{v_{\sqrt t}(y)} .
\end{equation}
Here $C=C(K,N)$ by \cite[(2.13)--(2.15)]{arXiv-1812.03712}. The Laplacian estimate stated there for almost every pair extends to every pole. The identity $\ip{p_{t/2}(x,\cdot)}{p_{t/2}(z,\cdot)}_{L^2}=p_t(x,z)$ gives $L^2$ continuity in the pole. Apply the bounded operator $\Delta P_{t/2}$, approximate the pole and pass to an almost everywhere convergent subsequence. Either center can be used in the volume factor by doubling and enlarging $C$.

On our compact $X$ the kernel at fixed positive time is a test function by heat regularization and is bounded away from zero. Thus $f=-\log p$ is a test function. The chain and integration by parts rules give
\begin{align}
   \partial_t\Ent&=I-d/(2t),&
   \int p\Delta f\,\dm&=I,\label{density:eq:N'}\\
   \partial_tG&=\int W\Delta p\,\dm=\int\tr(\Hess p)\,\dm
                            =\int p\,\delta f\,\dm .\label{density:eq:G'}
\end{align}
The last equality uses $\Hess p=p(\dd f\otimes\dd f-\Hess f)$. In particular
\begin{equation}\label{density:eq:IG}
                 \int p\,\tr(\Hess f)\,\dm=I-\partial_t G .
\end{equation}

For completeness the Fisher information derivative is
\[
                        \partial_t I=-2\int p\,\dd\Gamma_2(f).
\]
Here $\Gamma_2(f)=\frac12\Delta|\dd f|^2-\ip{\dd f}{\dd\Delta f}\m$ as a measure. Indeed $f_t=\Delta f-|\dd f|^2$, where the subscript here denotes differentiation, and
$\int p\ip{\dd f}{\dd|\dd f|^2}\,\dm=\int\Delta p\,|\dd f|^2\,\dm$. Differentiating $I$ gives the displayed formula. All differentiations can be made on compact time intervals away from zero by heat regularization. Use the improved Bochner inequality and the trace identity on the stratum of rank $N$ \cite[Proposition~3.2 and Theorem~3.3]{arXiv-1412.0441}
\[
        \Gamma_2(f)\ge\left(K|\dd f|^2+
            |\Hess f|_{\HS}^2+\frac{(\delta f)^2}{N-d}\right)\m
\]
with the convention in Theorem~\ref{density:th:entropy}. Differentiate \eqref{density:eq:defW} and apply \eqref{density:eq:IG}. This gives
\begin{align*}
 \partial_t\mm
    &=2I-d/(2t)+t\partial_t I-2\partial_tG\\
    &\le -2t\int p\left(
        |\Hess f|_{\HS}^2-\frac1t\tr(\Hess f)+\frac d{4t^2}
                           +\frac{(\delta f)^2}{N-d}\right)\dm-2KtI .
\end{align*}
This is \eqref{density:eq:entropy}. It explains the coefficient two of the density correction.

The Gaussian estimates give the first part of \eqref{density:eq:comparison}. In fact the heat expectation of $\dist(x,\cdot)^2/t$ is uniformly bounded and the logarithmic difference between $p$ and $1/v_{\sqrt t}(x)$ is bounded by $C(1+\dist(x,\cdot)^2/t)$. We also have $tI\le C$ for $0<t\le1$. Indeed, since $\partial_t I\le -2K I$, integrate $I$ between $t/2$ and $t$ and use \eqref{density:eq:N'} and the first entropy comparison at the two times, together with doubling. In particular $\partial_t\mm\le C$ on this time range, so $\mm(0+,x)$ exists, possibly infinite. Since $\mm(1,x)$ is bounded on $X$, we get $\mm(t,x)\ge-C_X$ for $0<t\le1$.

At almost every $x$, rescale distances by $t^{-1/2}$ and divide $\m$ by $t^{d/2}w(x)$. The pointed measured limit is Euclidean with Lebesgue measure. The rescaled kernel at time one is $t^{d/2}w(x)p_t(x,\cdot)$. By heat kernel convergence \cite[Theorem~3.3]{arXiv-1701.03906} and the Gaussian tail bounds, its entropy relative to the rescaled measure tends to $\frac d2(1+\log(4\pi))$. Hence $\Ent(t,x)\to W(x)$. The heat average $G(t,x)$ tends to $W(x)$ at Lebesgue points by Gaussian bounds and differentiation. Also $tI\to d/2$ there. For a direct verification, integrate \eqref{density:eq:N'} over $[t,\lambda t]$ and $[t/\lambda,t]$ for fixed $\lambda>1$. Both integrals of $I$ tend to $(d/2)\log\lambda$. Use that $e^{2Kt}I$ is nonincreasing, then let $\lambda\downarrow1$. It follows that
\[
                         \mm(0+,x)=-W(x)\qquad\m\text{-a.e.}
\]
In particular $W\le C_X$ almost everywhere. For fixed $t>0$ the functions in \eqref{density:eq:defW} are continuous in $x$ by the continuous heat kernel and semigroup law. For the gradient integral, $p_t(x,\cdot)$ depends continuously on $x$ in $W^{1,2}$ by first smoothing for time $t/2$ and using continuity in $L^2$ at time $t/2$. The limit $\mm(0+,\cdot)$ is lower semicontinuous since $\mm(t,\cdot)-Ct$ increases as $t$ decreases to zero. This gives the asserted representative.

\subsection{An estimate at every center}\label{density:S5}

For $0<t\le1$ the inequality $\mm(t,x)\ge-C_X$ and the bound on $tI$ give $2G(t,x)\le\Ent(t,x)+C_X$. For the other direction take $r=\sqrt t$ and $B=B_r(x)$. Denote a mean by a subscript. By \eqref{lengths:eq:expvol}, $W$ has bounded mean oscillation, even in square mean, since $|W(y)-W(z)|\le\rho(y,z)$ for almost every pair. For $y\in B$,
\[
   |\Ent(t,y)-\Ent(t,x)|+|G(t,y)-W_B|\le C .
\]
Indeed use doubling for the ball volumes. On $B_{2^j r}(x)$ the mean of $|W-W_B|$ is at most $C(1+j)$ by telescoping. Gaussian summation gives the second bound.

The time-zero value and $\partial_t\mm\le C$ give $\Ent(t,y)\le 2G(t,y)-W(y)+C$ almost everywhere. Average over $B$ to obtain
\[
           \Ent(t,x)\le 2W_B-W_B+C\le G(t,x)+C .
\]
This proves \eqref{density:eq:comparison}, and $G\le C_X$ gives \eqref{density:eq:ball}.

We record two consequences for the small-scale geometry. For $0<t\le1$ the estimates imply
\[
             \mm(t,x)\le -\Ent(t,x)+C,\qquad
             \m(B_{\sqrt t}(x))\le C t^{d/2}e^{-\mm(t,x)}.
\]
Thus $\mm(0+,x)=+\infty$ forces vanishing upper $d$-density. If $K\ge0$ and $\mm(0+,x)$ is finite, integrating \eqref{density:eq:entropy} gives vanishing dissipation on intervals shrinking to zero. We will use this in Section~\ref{density:poles}.

\begin{corollary}\label{density:paths}
If \(K\ge0\), then for \(\m\otimes\m\)-almost every pair the entire minimizing segment consists of regular Euclidean points with finite corrected entropy \(\mm(0+,\cdot)\).
\end{corollary}
\begin{proof}
For almost every pair there is a minimizing segment entirely in the $d$-regular set by \cite[Definition~6.3 and Theorem~6.5(1)]{arXiv-2009.07956}. It is unique for almost every pair by \cite[Corollary~1.4]{GRS}. Almost surely its endpoints have positive finite $d$-density. By \eqref{lengths:eq:expvol} the lower $d$-density is then positive on the whole segment. The preceding estimate excludes infinite corrected entropy at each of its points.

\end{proof}

\subsection{Pointwise control and a directional chain rule}\label{density:direction}

\begin{proposition}\label{density:polynomial}
If $x$ has only Euclidean $d$-dimensional tangents, put
$\theta_r=\m(B_r(x))/(\omega_d r^d)$. Then
\begin{align}
  G(r^2,x)&=\log\theta_r+o(1),&
  \lim_{r\downarrow0}\theta_r&=\exp(-\mm(0+,x))\in[0,\infty).
                         \label{density:eq:every}\\
  w(y)&\le C\theta_r(1+\dist(x,y)/r)^a
        &&\text{for almost every $y$ and all small $r$}.
                         \label{density:eq:rel}
\end{align}
In the measures $\m(B_r(x))^{-1}\m$ on $B_{Ar}(x)$ for fixed $A$, $w/\theta_r\to1$ in measure. No lower bound on $\theta_r$ is assumed.
\end{proposition}
\begin{proof}
Divide distances by $r$ and measures by $r^d\theta_r$. The limit is Euclidean with Lebesgue measure by measured splitting as in Section~\ref{lengths:sec:one}. The new logarithmic density $W-\log\theta_r$ tends to zero in every finite $L^p$ on fixed balls by Proposition~\ref{lengths:mass}. This proves the last assertion.

Use \eqref{density:eq:heat} and the summation in Section~\ref{density:S5} with the mean of $|W-\log\theta_r|$ on $B_{2^jr}(x)$. It is bounded by $C(1+j)$ and tends to zero for each fixed $j$, so $G(r^2,x)=\log\theta_r+o(1)$.

Heat kernel convergence with the same scaling gives $\Ent(r^2,x)=\log\theta_r+o(1)$ by Gaussian tails. This holds also at fixed time multiples with the same leading term, since $\theta_{Ar}/\theta_r\to1$. Hence $r^2 I(r^2,x)\to d/2$ by the adjacent interval argument of Section~\ref{density:S4}. This proves \eqref{density:eq:every}.

For $R=1+\dist(x,y)/r$, telescope the means from each ball to a common containing ball of radius $2Rr$. We get
\[
       G(r^2,y)\le\log\theta_r+C(1+\log R),\qquad
       \Ent(r^2,y)\ge\log\theta_r-C(1+\log R),
\]
the second by doubling and \eqref{density:eq:comparison}. Since
$W(y)\le-\mm(r^2,y)+C\le2G(r^2,y)-\Ent(r^2,y)+C$
almost everywhere, exponentiating proves \eqref{density:eq:rel}.
\end{proof}

\begin{lemma}\label{density:ren}
For $u\in D(\Delta)$ and $\chi\in C^1(\R)$ with bounded derivative,
\[
                  D_u\chi(W)=\chi'(W)(\Delta u-\tr\Hess u)
\]
in distributions.
\end{lemma}
\begin{proof}
By Section~\ref{density:S3}, $\chi(Z_r)\to\chi(W)$ in $L^2$, and the bounded multipliers $\chi'(Z_r)$ converge almost everywhere. By \eqref{density:eq:balltrace}, $D_u\chi(Z_r)=\chi'(Z_r)D_u Z_r$ therefore converges strongly in $L^2$ to the indicated derivative. Integrate by parts against a Lipschitz test.
\end{proof}

Since $W\le C_X$, extend $e^{2s}$ smoothly with bounded values and derivative above this range. Thus
\begin{equation}\label{density:dirwt}
  -\int w^2\Div(\phi\grad u)\,\dm
        =2\int\phi w^2(\Delta u-\tr\Hess u)\,\dm .
\end{equation}
This holds for bounded Sobolev $\phi$ by approximation with uniformly bounded Lipschitz functions, since $\Div(\phi\grad u)=\phi\Delta u+\ip{\dd\phi}{\dd u}$ in $L^1$. It holds locally for harmonic functions by multiplying them by an outer cutoff.

\paragraph{A multiplier for the density.}\label{density:multiplier}
Suppose $b$ is bounded and Sobolev, and a one-form $Z\in L^2$ satisfies
\[
             b(\Delta u-\tr\Hess u)=Z(\grad u)
\]
for a countable family of test functions with bounded Laplacian whose span is graph dense in $D(\Delta)$. For every bounded $C^1$ function $\chi$ with bounded derivative we have
\[
   b\chi(W)\in W^{1,2},\qquad
   \dd(b\chi(W))=\chi(W)\dd b+\chi'(W)Z .
\]
Indeed use Lemma~\ref{density:ren} and test its identity against $b$ by bounded Sobolev approximation. Thus the integral of $b\chi(W)\Delta u$ equals minus the integral pairing of the displayed right side with $\dd u$. This extends in graph norm. Testing with finite eigenfunction sums proves Sobolev membership by the spectral theorem. Repeat with $b$ multiplied by scalar tests to recover the indicated differential in every generating gradient direction.

In particular $b w^{1/j}\to b$ strongly in $W^{1,2}$. Extend $\chi(z)=\exp(z/j)$ above the upper bound for $W$, and use dominated convergence and the factor $1/j$ in the second term. At quasi-every point where $b$ has nonzero precise value, $W$ therefore has a finite approximate limit. Indeed a subsequence converges quasi-everywhere, so for some $j$ both $b$ and $b w^{1/j}$ have nonzero precise values there. Their ratio, defined where $b\ne0$, tends in measure on shrinking balls to a positive number since the omitted fraction tends to zero. Apply $j\log$ to that ratio. Here we use the Sobolev precise value theorem \cite[Theorem~7.1]{arXiv-1703.00752} for this countable list.

\subsection{A radial potential and the dimension bound}\label{density:poles}

\begin{proposition}\label{density:radial}
Let $(Y,\dist,\mu)$ be a complete $\RCD(0,N)$ space of essential dimension $j\ge1$. Suppose $u=\dist(p,\cdot)^2/2$ satisfies
\begin{equation}\label{density:eq:pole}
                      \Delta u=d,\qquad \Hess u=g_Y
\end{equation}
locally, including at $p$, with $d\ge2$. Then $Y$ is $\RCD(0,d)$ and is a metric measure cone with vertex $p$. If $j=d$, then $\Delta v=\tr\Hess v$ on $D(\Delta)$ and $\mu$ is proportional to $\HHH^d$.

If $X$ is as in this section, with $K\ge0$, $d\ge2$ its essential dimension, then every measured tangent at a point of finite corrected entropy satisfies \eqref{density:eq:pole}. The same conclusion holds for moving centers $x_i$ and scales $r_i\to0$ if
\begin{equation}\label{density:eq:drop}
       \mm(a r_i^2,x_i)-\mm(b r_i^2,x_i)\longrightarrow0
                    \qquad(0<a<b<\infty).
\end{equation}
\end{proposition}

\begin{proof}
First assume \eqref{density:eq:pole}. All calculations with $u$ are local. It can be replaced on any bounded ball by a compactly supported test function of $u$ since $|\dd u|^2=2u$ almost everywhere and $\Delta\chi(u)=d\chi'(u)+2u\chi''(u)$. For any test $v$ set $D=\grad u\cdot\grad$. With $\Gamma_2$ polarized, we have
\begin{equation}\label{density:eq:mixedpole}
              \Gamma_2(u)=d\mu,\qquad
      2\Gamma_2(u,v)=[\Delta,D]v=2\Delta v\,\mu .
\end{equation}
Read the commutator as a distribution relative to $\mu$. Indeed against a compactly supported test $\phi$ the commutator pairs as
\[
 -\int\big(\ip{\dd\phi}{\dd Dv}
                   +\ip{\dd v}{\dd(D\phi+d\,\phi)}\big)\,\dd\mu
       =-2\int\ip{\dd v}{\dd\phi}\,\dd\mu .
\]
The two Hessians of $u$ give the right side. The remaining terms cancel by $\int D\ip{\dd v}{\dd\phi}\,\dd\mu=-d\int\ip{\dd v}{\dd\phi}\,\dd\mu$.

Apply $\Gamma_2(v+s u)\ge0$ for rational $s$ locally and take the discriminant to get $\Gamma_2(v)\ge(\Delta v)^2\mu/d$. This gives the improved dimension bound by the Bochner formulation \cite[Definitions~2.11--2.12]{arXiv-2502.20998}. To detail the extension, first test with a nonnegative bounded heat regularization of a bounded weight in $D(\Delta)$ with bounded Laplacian, times a radial cutoff $\chi(u/R^2)$ equal to one on $B_R(p)$. The cutoff derivative and Laplacian cost $O(1/R)$ and $O(1/R^2)$, respectively. Let $R\to\infty$, then remove smoothing using the uniform bounds on the weight and its Laplacian. Approximate $v\in D(\Delta)$ with $\Delta v\in W^{1,2}$ by heat smoothing and approximating the input at fixed smoothing time by bounded $L^2$ data. This converges in the required norms by the spectral theorem. All other conditions already hold on $Y$.

Radial testing gives $\mu(B_R(p))=C R^d$ for every $R>0$. Indeed the distance pushforward $\sigma$ satisfies $\int(r\phi'+d\phi)\,\dd\sigma=0$ on positive radii, with no atom at zero. Apply the volume cone theorem \cite[Theorem~1.1]{arXiv-1512.03113} on arbitrarily large balls. Its weighted ray is a cone over a point. The two-point sphere alternative on arbitrarily large scales would give a line through $p$ by properness. Measured splitting as in Section~\ref{lengths:sec:one} would then give the Lebesgue line up to a constant factor, since the inner balls are intervals. This contradicts $d\ge2$. In the remaining case each closed ball of radius $R/2$ is a measured cone ball. For $R>4$ its link can be identified with the fixed sphere of radius one, using the cone cosine rule and the radial projection of $\mu|_{B_1(p)}$ with the normalization from $C$. Every point of positive radius has a unique radial direction in this sphere, read off by equality of its distance to the direction with the difference of the radii. These identifications agree on overlaps and give a global measured cone.

When $j=d$, the nonnegative form $\Gamma_2(v)-|\Hess v|^2\mu$ from \cite[Theorem~3.3]{arXiv-1412.0441} vanishes on $u$. Polarizing gives $\Gamma_2(u,v)=(\tr\Hess v)\mu$, so \eqref{density:eq:mixedpole} gives $\Delta v=\tr\Hess v$. Graph approximation and \cite[Theorem~2.15(2)]{arXiv-2502.20998} give the final assertion on the measure.

Now assume \eqref{density:eq:drop}. Use distances divided by $r_i$ and unit ball mass one. The dissipation integral in \eqref{density:eq:entropy} is unchanged on passing to the corresponding time interval $[a,b]$, since changing the reference measure adds only a spatial constant to the negative logarithm of the heat kernel. On compact positive-time intervals the rescaled kernels from $x_i$ converge locally uniformly, with locally bounded gradients and Laplacians and positive local lower bounds. Their negative logarithms $f_i$ converge to $f$ with strong local gradient convergence by heat kernel convergence \cite[Theorem~3.3]{arXiv-1701.03906} and local stability \cite[Theorem~4.4]{arXiv-1703.04939}. The dissipation tends to zero, giving
\[
             \Delta f_i\longrightarrow d/(2t),\qquad
                    \Hess f_i-g_i/(2t)\longrightarrow0
\]
in local space-time mean square. In the first assertion take the trace in the original $d$-dimensional modules and use the defect term.

Consequently on the limit at almost every fixed time,
\[
        \Delta f=d/(2t),\qquad \Hess f=g_Y/(2t),
             \qquad \dd(|\dd f|^2-f/t)=0 .
\]
Indeed extract with vanishing local errors at almost every time. Test the Hessian product formula against gradients of two positive-time heat flows of bounded continuous data of bounded support in a common realization. On inner balls, pairings of gradients of these flows and $f_i$ converge strongly in $L^2$ by polarization of the same stability theorem and local gradient bounds. These pairings have bounded local Sobolev norms by Bochner with cutoffs. In each term of the product formula the derivative of such a pairing is tested against a strongly converging gradient. Its contraction converges weakly in $L^2$ by \cite[Theorem~4.6(2)]{arXiv-1703.04939}, since the latter gradient is locally bounded. The vanishing $L^2$ tensor error identifies the resulting Hessian on the limit with $g_Y/(2t)$ on these gradients. They generate the module by density and heat approximation. The last equality follows by the product rule. This passage does not require equality of the ranks.

By Poincar\'e the last scalar is constant in space. Since $\partial_t f=\Delta f-|\dd f|^2$, the quantity $t(f(t,y)-f(t,p))$ is independent of $t$, first distributionally modulo spatial constants and then pointwise by continuity. Short-time Gaussian estimates with exponents $4\pm\epsilon$ \cite[Theorem~1.1]{arXiv-1407.5289} give its value $\dist(p,y)^2/4$. Substitution proves \eqref{density:eq:pole}. At a fixed center of finite corrected entropy \eqref{density:eq:drop} holds automatically.
\end{proof}
\par\endgroup

\section{Complex differentials and capacity}\label{ch:cap}

\begingroup
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\dbar}{\bar\partial}

\subsection{Rank at a Euclidean point}\label{cap:S1}

Suppose that complete smooth Ricci-flat K\"ahler threefolds $M_i$, with a unit parallel complex volume form, converge in the pointed measured Gromov--Hausdorff sense to $(X,\dist,\m,o)$. The measures on $M_i$ can be constant multiples of Riemannian volume. We require the limit measure to be nonzero and locally finite. Let \(d\in\{3,5\}\) be the essential dimension of \(X\). Write \(\RR_d\) for the set where all measured tangents are Euclidean \(d\)-space with the usual normalized measure. We use the $W^{1,2}$ capacity with the full Sobolev norm. A property holds quasi-everywhere if it holds off a set of zero capacity.

The task is to obtain rank $d-1$ quasi-everywhere on the Euclidean regular set, with harmonic coordinates that retain a controlled normalization at small scales. Section~\ref{ch:lastdir} recovers the last gradient by a common argument. In dimension five the accompanying note \emph{Detecting the last gradient with a parallel volume form} gives an independent proof of this last step. In dimension three we assume that the complex volume form vanishes on the limiting horizontal three-plane.

The proof works with additional scalar products furnished by the parallel tensors upstairs. Given finitely many harmonic functions $f_j$ obtained as locally uniform limits of harmonic functions $f_{i,j}$, take limits of
\[
 \ip{\dd f_{i,j}}{\dd f_{i,k}},\qquad
 \ip{J_i\grad f_{i,j}}{\grad f_{i,k}},\qquad
 |\partial f_{i,j}\wedge\partial f_{i,k}|^2 .
\]
The compactness argument below gives these scalar limits in strong local $L^2$ along a subsequence, with values in $W^{1,2}_{\loc}$. We use the extra type information to produce $(d-1)/2$ independent complex rows.

For \(d=3\) we assume, in this section, that the limiting complex volume form evaluated on any three horizontal gradients is zero almost everywhere. We may use a countable family of gradients spanning the tangent module, with all scalar evaluations taken on the same subsequence. The terminology is justified by adjoining any other lifted gradient to a real basis and taking the Gram determinant. Since the intrinsic rank is three, the additional gradient has zero orthogonal residual in the ambient six-space almost everywhere. Hence all the alternating evaluations on the additional gradients are determined by those on the basis. In particular the type projections of any harmonic triple have complex rank at most two almost everywhere. This is the one additional hypothesis in the three-dimensional argument.

\subsubsection*{Conventions and compactness}
We use the local calculus, convergence and capacity results of \cite{arXiv-1605.07908,arXiv-1703.04939,arXiv-1701.03906,arXiv-1903.04302,arXiv-1407.0809}. We recall the facts needed here. The limit is $\RCD(0,6)$. Balls are doubling and satisfy a scale invariant Poincar\'e inequality with dimensional constants. Locally bounded sequences in $W^{1,2}$ have locally strongly $L^2$ convergent subsequences on smaller balls. Energy is lower semicontinuous. Bounded $W^{1,2}$ functions have quasi-continuous representatives compatible with finite products and Lipschitz composition. An almost everywhere inequality of two such functions holds quasi-everywhere for their representatives. Strong $W^{1,2}$ convergence has a subsequence converging quasi-everywhere. These facts can be used locally after multiplying by Lipschitz cutoffs. For example, the sets where the absolute value of the representative exceeds $b>0$ have capacity at most $b^{-2}$ times the squared Sobolev norm.

The notation $\fint_B$ denotes mean integral. Harmonic functions bounded on a slightly larger ball have interior gradient and mean squared Hessian bounds. On the smooth spaces these follow from the harmonic gradient estimate and
\begin{equation}\label{cap:eq:bochner}
 \tfrac12\Delta |\dd f|^2=|\Hess f|^2 .
\end{equation}
All scalar products considered above have local energy bounds by the product rule. For locally uniformly converging harmonic functions the gradient scalar products converge strongly in local $L^2$. Indeed by compactness they have limits, identified by the Laplacian of products and local convergence of the energy pairing. The same reasoning applies to functions with locally bounded gradients and Laplacians, using the integrated Bochner estimate on smaller balls. Heat kernels with poles in bounded sets at times in compact positive intervals are examples. All algebraic relations between the resulting bounded scalar functions pass to the limit and then hold quasi-everywhere. Throughout, countably many subselections can be made together.

On balls converging to Euclidean balls, one can approximate linear coordinates on smaller concentric balls by harmonic functions with converging gradient products. This follows from local harmonic approximation, taking a radius with stable Dirichlet problem as in \cite{arXiv-1703.04939}. Equivalently, take harmonic replacements of approximations to the coordinates on a larger ball. The convergence on interior balls is uniform by the mean value and gradient estimates. We always leave room for this enlargement. In particular one can choose the harmonic functions on the original smooth sequence, take their limits and keep their gradient estimates. We will also use small rescalings of the limit balls. Assertions on such sequences, involving only mean integrals of the scalar products on finitely many fixed relative balls at each step, can be tested by a diagonal choice of smooth approximations.

\subsection{Complex combinations at decreasing radii}\label{cap:S2}

Write $f=(f_1,\ldots,f_d)$ for a real harmonic map. For complex row vectors $a\in\C^d$ use the Hermitian quadratic form
\begin{equation}\label{cap:eq:mat}
           A_B(a)=\fint_B|\dbar(a f)|^2 .
\end{equation}
On the limit the integrand denotes the scalar limit obtained above. The sum of the squared norms of the two type components is the squared norm of the complexified real differential.
Put \(m=(d-1)/2\), \(k=m+1\), so that \(m+k=d\). We will make \(m\) rows approximately holomorphic. The other \(k\) rows supply a frame for the type projection.

\begin{lemma}\label{cap:T2}\label{cap:le:dec}
Fix an arbitrarily small $\epsilon>0$. There are $0<\theta<1/10$ and a tolerance for Euclidean approximation with the following consequence. Suppose balls $B_j=B_{\theta^j r_0}(x)$ and their fixed enlargements are within that tolerance of the corresponding Euclidean \(d\)-balls, in rescaled measured distance. Suppose $f$ is harmonic on the initial enlargement, is nearly a linear orthonormal coordinate map there, and is normalized to have mean real Gram matrix $I$ on $B_0$. The normalizations $f^{(j)}=L_j f$ to mean Gram matrix $I$ on $B_j$ exist, with $L_0=I$ and
\begin{equation}\label{cap:eq:transport}
  \|L_{j+1}L_j^{-1}\|,\ \|L_jL_{j+1}^{-1}\|\le\theta^{-\epsilon}.
\end{equation}
At step $j$ the form \eqref{cap:eq:mat} for $f^{(j)}$ has \(k\) eigenvalues bounded below by a fixed $c>0$. The sum of its \(m\) smallest eigenvalues is at most $C\theta^{3j/2}$. The real Gram matrix of $f^{(j)}$ is as close to $I$ in mean square on $B_j$ as prescribed in advance, by reducing the tolerances.
\end{lemma}

\begin{proof}
Here are details of the scale induction. Use units with $B_j=B_1$, scaling the values as lengths, and require the map on $B_2$ to be within $\sigma$ in supremum norm of Euclidean coordinates up to translation and orthogonal change, in a measured approximation on $B_4$. A harmless change in the initial tolerances allows for normalization. In the infinitesimal-tolerance limit the real Gram matrix converges to $I$ on interior balls by harmonic compactness. Moreover the Hessians tend to zero in local mean square by \eqref{cap:eq:bochner}, testing against cutoffs with uniformly bounded Laplacian and subtracting a constant from $|\dd f|^2$. Such cutoffs on slightly larger balls are available under a Ricci lower bound \cite[Theorem~6.33]{CC}, or by \cite[Lemma~3.1]{arXiv-1405.2222} on balls of fixed radius ratio. Thus all the complex Gram entries tend to constants by Poincar\'e. Their limit comes from \(d\) real orthonormal covectors in a Hermitian three-space, by evaluation at good points. For \(d=5\) projection to either type has rank three. For \(d=3\) the vanishing assumption is a closed algebraic condition on the Gram entries, so in this comparison the projection has rank at most two and hence exactly two by real independence. Thus the \(k\)-th largest eigenvalue of \(A\) is uniformly positive by compactness, and the remaining \(m\) eigenvalues tend to zero.

The real approximation condition propagates. For fixed $\sigma$ let the measured distance tolerance tend to zero. On the Euclidean limit the harmonic error from a linear map has interior second derivatives bounded by $C\sigma$ and first derivatives bounded by $C\sigma$. Taylor approximation on $B_{2\theta}$ followed by normalization on $B_\theta$ gives, in the new units, error at most $C\theta\sigma$. Indeed normalization of the mean Gram matrix changes the derivative at the center to within $C\theta\sigma$ of an orthogonal matrix. The normalizing matrix and its inverse have norms at most $1+C\sigma$. Choose $\theta$ small and then $\sigma$ small. Compactness gives the same conclusions with strict room in the desired bounds for sufficiently small distance tolerance. This also proves the assertion on the mean squared real Gram error. Comparisons in changing approximations are legitimate since the limiting identifications are Euclidean isometries.

For the quantitative decay let $b$ be the square root of the sum of the \(m\) small eigenvalues at the current step. Use \(m\) orthonormal rows \(a_l\) realizing this sum. If $b=0$ the conclusion at the next step is immediate. Otherwise consider the $(0,1)$-forms
\[
                \beta_l=b^{-1}\dbar(a_l f),\qquad 1\le l\le m .
\]
They are rough harmonic on the smooth spaces, since $\Ric=0$, the differential of a harmonic function is harmonic and the type projection is parallel. For a statement on limit balls one first chooses the diagonal approximants with all mean errors negligible compared to $b^2$. The forms have total mean square one on $B_1$. By subharmonicity of their squared norms and the interior mean value inequality, they are bounded on $B_{3/4}$, with bounded gradient energy there by Caccioppoli on a slightly larger ball.

Let the tolerances tend to zero for a fixed $\theta$. We choose \(k\) fixed linear combinations of $\dbar f_j$ after subselection to have limiting Gram matrix $I$ and gradient energy tending to zero on interior balls. Call them $E_a$. The contractions $\ip{\beta_l}{E_a}$ converge strongly in local $L^2$ on $B_{3/4}$. They tend to harmonic functions. Indeed their Laplacians are contractions of the first derivatives, tending to zero in $L^1$. One can test against compactly supported functions with convergent values and weakly convergent Laplacians, or use harmonic approximation and the energy pairing. In the Euclidean limit a test of the first kind is obtained by composing a smooth test function with the converging harmonic coordinates, with an outer cutoff in a collar on which the composition vanishes.

In both dimensions the sum of the squared contractions recovers \(|\beta_l|^2\) in local \(L^1\), with error tending to zero. For \(d=5\) this follows by the convergence of the frame Gram matrix to the identity in measure and the interior bound. For \(d=3\) take the scalar limits on each individual ball first, at its fixed \(b>0\). Where the chosen two rows are independent, \(\beta_l\) belongs to their complex span by the rank condition above. Thus the same Gram argument applies there. On any strictly interior ball the exceptional fraction tends to zero, and the mean value bound for the normalized form bounds its contribution. Equivalently one may take smooth diagonal approximants for which every scalar integral in this comparison has error \(o(1)\) after the division by \(b^2\). No rank restriction on the type projections of three arbitrary gradients on the smooth approximants is required.

Subtracting the values at the center of the limiting harmonic functions in these frames gives
\[
       \sum_l \fint_{B_\theta}
              \left|\beta_l-\sum_a c_{la}E_a\right|^2
                    \le C\theta^2+o(1)
\]
with bounded constants $c_{la}$. In the original rows this is a change of size $O(b)$. Here $b\to0$ by the type rank calculation. After the real normalization for the new ball the changed rows can be orthonormalized with bounded cost. The new sum of the \(m\) least eigenvalues is thus at most $(C\theta^2+o(1))b^2$. We choose $\theta$ initially so that this is at most $\theta^{3/2}b^2$ for small enough tolerances, with the absolute constants just obtained. The compactness argument proves the one-step assertion uniformly. Iteration proves the lemma.
\end{proof}

We state explicitly how we use this conclusion simultaneously at different centers. From now on take $\epsilon=10^{-5}$. Use countably many compact sets $S$ whose union contains $\RR_d$. They may contain other points as well. Work on each $S$ in a ball with fixed harmonic coordinates $f$ for which the preceding estimates hold at all centers in $S$. To obtain the cover, fix successively smaller dyadic initial radii, impose closeness to Euclidean balls at every radius up to a fixed large multiple of the initial radius, and use a finer tolerance than the one required. The conditions with closed tolerances give closed sets locally, by continuity of rescaled pointed balls and measures, or one may take closures with a slightly enlarged tolerance. Restrict to bounded sets. Use finitely many centers in each bounded piece and choose harmonic approximations on larger balls about them as above. Nearby centers can use the same coordinates on the initial ball by restriction and translation, with bounded initial normalizations. The initial maps exist with the needed accuracy by compactness as the finer tolerance tends to zero. Each member of the cover can be further restricted to arbitrarily small compact pieces. In these local arguments fix the length unit and allow constants depending on the piece.

\begin{lemma}\label{cap:T3}\label{cap:le:pairs}
After such restriction, there are \(m\) complex coefficient rows \(a_l(x)\) on $S$, orthonormal and H\"older of exponent $1/2$, with
\begin{align}
  \sum_l\fint_{B_r(x)}|\dbar(a_l(x) f)|^2 &\le C r,\label{cap:eq:pair}\\
 \left|\bigwedge_{l=1}^m\partial(a_l(x) f)\right|^2
                        &\ge c r^{4\epsilon}
    \quad\text{on a fraction at least $1-\tau$ of }B_r(x) . \label{cap:eq:lower}
\end{align}
Here $\tau>0$ can be prescribed in advance by reducing the tolerances in Lemma~\ref{cap:le:dec}. The coefficients inside each ball are constant, and $0<r<r_*$ with $r_*>0$ uniform on the piece.
\end{lemma}
\begin{proof}
In the fixed coordinates the real mean Gram matrix at radius $r$ is bounded below by $c r^{2\epsilon}I$ by \eqref{cap:eq:transport}. The \(k\)-th largest eigenvalue of $A$ is at least $c r^{2\epsilon}$, and the \(m\) least are at most $C r^{3/2-2\epsilon}$. For the latter estimate use the \(m\)-dimensional subspace transported by $L_j$ and the bound on its inverse. Intermediate radii follow by inclusion, doubling and the min-max principle. The low eigenspaces at $r$ and $r/2$ have projections differing by at most $C r^{3/4-2\epsilon}$, by evaluating rows of the first space on the smaller ball and using its spectral gap. The same estimate compares centers within distance $r$ by using a common larger ball. Thus the limiting \(m\)-planes are H\"older, and we may use orthonormal rows given by projection of \(m\) fixed rows and Gram--Schmidt locally. The error in replacing the finite-scale plane by the limiting one is $O(r^{3/4-2\epsilon})$. Local boundedness of the unnormalized gradients proves \eqref{cap:eq:pair}.

At the geometric radii a fraction arbitrarily close to one has real Gram matrix at least $c r^{2\epsilon}I$, by the normalized mean square estimate. For intermediate radii use the next larger geometric ball and doubling, taking the tolerance after fixing $\theta$. On a fraction arbitrarily close to one the antiholomorphic parts in \eqref{cap:eq:pair} have sum of squares $O(r)$. Every unit combination of the rows has full differential of squared norm at least $c r^{2\epsilon}$ at those points. Subtracting the contribution of the antiholomorphic part proves \eqref{cap:eq:lower}.
\end{proof}

\subsection{A logarithmic estimate}\label{cap:S3}

Our purpose is to exclude complex rank below \(m\) on a set of positive capacity in $S$. There is a difficulty in applying the logarithm to \eqref{cap:eq:lower}. The rows depend on the center and the error in \eqref{cap:eq:pair} is an absolute estimate. The following construction only pays for derivatives of the varying rows where the exterior product is small.

\subsubsection{Implicit choice of scale}
Work first on the smooth approximations, writing $f$ for the approximating harmonic functions. Choose finite sets $S_i$ tending to $S$ in a common metric realization of the measured convergence. Extend the limiting rows as bounded H\"older functions to the common space, using the extension theorem for scalar Lipschitz functions in the square-root distance. The extension need not preserve orthonormality. On $M_i$ write $\rho=\dist(\cdot,S_i)$. There are approximating rows $a_l(y,R)$ with
\begin{equation}\label{cap:eq:smoothrow}
 |a_l(y,R)-a_l(y)|\le C R^{1/2},\qquad
 |\dd_y a_l(y,R)|+|\partial_R a_l(y,R)|\le C R^{-1/2}.
\end{equation}
For example use Lipschitz partitions on maximal separated nets at successive dyadic radii and interpolate smoothly in log radius. Doubling bounds the overlap and gives \eqref{cap:eq:smoothrow}. One can keep the rows fixed for large radii. The estimates hold for weak spatial derivatives. Differentiations below can also be carried out by smoothing at a much smaller scale on each fixed smooth manifold.

For constant rows $a=(a_1,\ldots,a_m)$ put
\[
           D_a=\lambda\,\bigwedge_{l=1}^m\partial(a_l f),
        \qquad W_a=|D_a|^2 ,
\]
where $\lambda>0$ is a fixed sufficiently small constant. Write $W(y,R)=W_{a(y,R)}(y)$. Let $p=16$ and $0<\eta<1/16$. On $\rho<2^{-p-2}$ define
\begin{equation}\label{cap:eq:implicit}
       Q=\max\{\rho^{1/p},\eta+W(y,Q^p)\},\qquad R=Q^p.
\end{equation}
There is a unique solution in $[\eta,1/2]$. Indeed $W\le C\lambda^2$ and the derivative of its composite with $Q^p$ in $Q$ is bounded by $C\lambda^2 Q^{p/2-1}$ by \eqref{cap:eq:smoothrow}. Fix $\lambda$ small enough for contraction. The maximum with $\rho^{1/p}$ can equivalently use $\max\{\rho,\eta^p\}^{1/p}$, so $Q$ is locally Lipschitz. Put $H=\log(e^2/Q)$.

For each fixed $\eta$ we work sufficiently far along the approximating sequence. Estimates below will be independent of $\eta$. On every ball centered at $S_i$ of small radius $r$ in the range used below, the conclusions of Lemma~\ref{cap:le:pairs} hold for the extended rows at that center, up to changing fixed constants. Here and below the radii are bounded away from zero for fixed $\eta$. This follows by compactness and strong convergence of the scalar products. To transfer a lower bound on a fraction one can first use a smaller concentric ball and slightly reduce the lower bound. To transfer the integral upper bound one can use a larger ball.

\subsubsection{Pointwise estimates}
Use the following nonnegative quantities and one-form, with the rows evaluated at $(y,R)$ after taking the indicated constant-row derivatives.
\[
 L=\sum_j|\Hess f_j|,\quad
 T=\sum_l|\nabla\dbar(a_l f)|,\quad
 U=|\nabla D_a|,\quad
 Z=\dd W_a,\quad
 E=\sum_l|\dd[a_l(y,Q^p)]|.
\]
We have $U+T\le C L$. The constants below can depend on the local gradient bound. On $Q=\eta+W$, differentiating the row dependence separately gives
\begin{equation}\label{cap:eq:DQ}
               |\dd Q-Z|\le C\sqrt Q\,E .
\end{equation}
On the distance branch $Q=\rho^{1/p}$ we have $|\dd Q|\le Q/(pR)$. These estimates hold almost everywhere, including on the equality set by locality. In both cases $|\dd Q|\le C(\sqrt Q L+Q/R)$ by moving the $Q$ derivative of $W$ to the left as in the contraction argument. Hence
\begin{equation}\label{cap:eq:E}
 E\le C R^{-1/2}+C R^{1/2}|\dd Q|/Q
     \le C R^{-1/2}+ C R^{1/2}L/\sqrt Q .
\end{equation}

The Bochner and algebraic estimates that retain the logarithmic cancellation are
\begin{align}
      \Div Z&\ge 2U^2-C L(T+E),\label{cap:eq:divZ}\\
      |Z|^2 &\le 2W U^2+C W U T,\qquad |Z|\le2\sqrt W U .
                                                        \label{cap:eq:kato}
\end{align}
Here and below $W=W(y,R)$. To verify \eqref{cap:eq:divZ}, with fixed rows each $\partial(a_l f)$ is rough harmonic. For \(m=2\), in the rough Laplacian of their exterior product the cross derivatives pair a $(1,0)$ with a $(0,1)$ derivative. By symmetry of the Hessian the $(0,1)$ derivative of $\partial(a_l f)$ is bounded by $|\nabla\dbar(a_l f)|$. The derivative of the coefficients in the divergence of $Z$ has size at most $C LE$. For \eqref{cap:eq:kato}, in a real orthonormal frame paired by $J$ the $(0,1)$ part of $\nabla D_a$ has size at most $C T$. For a purely $(1,0)$ derivative the real part of the Hermitian contraction with $D_a$ has squared norm at most $WU^2/2$. Adding the other type and using its bound by $U$ as well gives the displayed estimate since $Z$ is twice the real part.

\subsubsection{Controlling all scales by one maximal function}

Put $H=\log(e^2/Q)$ as above and $F=H^{1/4}$. Use a Lipschitz cutoff $\zeta$ equal to one near $S_i$ and supported in the working neighborhood, with $\rho$ bounded below on the support of $\dd\zeta$. Define
\[
      \mathcal A=\int\zeta^2|\dd F|^2,\qquad
      \mathcal D=\int_{\supp\zeta}R^{-2}H^{1/2}.
\]
Use the locally normalized measures. For fixed $\eta$ both integrals are finite. We claim that, uniformly,
\begin{equation}\label{cap:eq:maxD}
                         \mathcal D\le C(1+\mathcal A).
\end{equation}
At a point $y$ with $H(y)$ sufficiently large, take $r=R(y)$ and $x\in S_i$ within distance $r$ of $y$. On a fixed positive fraction of $B_{2r}(x)$ we have
\[
                             H(z)< H(y)/2 .
\]
Indeed at the points where $H(z)\ge H(y)/2$ we have $Q(z)\le e\,Q(y)^{1/2}$ and
\[
  |a(z,R(z))-a(x)|\le C(r^{1/2}+r^{1/4}).
\]
Here $a(x)$ denotes the extended rows. The squared exterior product for these fixed rows, including $\lambda^2$, is at most $C(r^{1/(2p)}+r^{1/4})$ there, since $W(z,R(z))\le Q(z)$. This excludes the fraction from \eqref{cap:eq:lower} for small $r$, since $4\epsilon<1/(2p)$. Fix for example $\tau=1/8$ in Lemma~\ref{cap:le:pairs}.

Use the centered maximal operator $\mathcal M$ and the $L^1$ Poincar\'e inequality, which follows from the segment inequality \cite[Theorem~2.11]{CC} on the smooth spaces. Telescoping concentric averages at $y$ gives
\[
   H(y)^{1/4}\le C\fint_{B_{3r}(y)}|F(y)-F(z)|\,\dd\m_i(z)
              \le Cr\,\mathcal M(\zeta|\dd F|)(y).
\]
For the first inequality use the preceding fraction and doubling. For the second, $\zeta=1$ on the fixed enlargements for all large $H(y)$. The $L^2$ maximal estimate proves \eqref{cap:eq:maxD}, since the other integrand values are bounded.

\subsubsection{The terms from changing the rows}

For every $\delta>0$ we have
\begin{equation}\label{cap:eq:small}
           \int\zeta^2Q^{-2}(T^2+E^2)
                    \le C_\delta+\delta\mathcal A .
\end{equation}
For $E$ use \eqref{cap:eq:E}, giving
$Q^{-2}E^2\le C Q^{-2}R^{-1}+ C R Q^{-3}L^2$.
The first term is $o(R^{-2}H^{1/2})$ as $H\to\infty$, and the second has bounded integral.

For $T$ put $B_j=\dbar f_j$. For one row $a=a(y,R)$ let $\beta=\sum a_j B_j$ and $T_a=\sum a_j\nabla B_j$. We have $|\beta|^2\le CR$. In fact freeze the row at a nearest point of $S_i$, apply \eqref{cap:eq:pair} on the ball of radius $4R$ and the interior mean value inequality to the squared norm of this rough harmonic form. Changing the row costs $O(\sqrt R)$ in norm. At radii bounded below enlarge the constant.

Test the rough harmonic equation of $B_j$ against $\zeta^2Q^{-2}\bar a_j\beta$, sum and take real parts. Since $|\nabla\beta-T_a|\le C E$, Cauchy's inequality gives
\[
 \int\zeta^2 Q^{-2}|T_a|^2
 \le C + C\int\zeta^2Q^{-2}
          \big(E^2+R|\dd Q/Q|^2+\sqrt R\,E L\big).
\]
The last term comes from differentiating the coefficient outside $\beta$. It is bounded inside the parentheses by $E^2+R L^2$. Also $R|\dd Q/Q|^2\le C(RL^2/Q+R^{-1})$ by \eqref{cap:eq:E} and its proof. Thus the same estimates as for $E$ give \eqref{cap:eq:small}.

\subsubsection{The energy estimate}

Test \eqref{cap:eq:divZ} against $\zeta^2 Q^{-1}H^{-1/2}$. Write $w=\zeta^2 Q^{-1}H^{-1/2}$. Terms with $\dd\zeta$ cost a bounded amount. Integration by parts gives
\[
  \int 2w U^2 \le C+\int w\left(
               (1-1/(2H))\,\ip{Z}{\dd Q}/Q+C L(T+E)\right).
\]
On the branch $Q=\eta+W$, \eqref{cap:eq:DQ} and \eqref{cap:eq:kato} bound the expression in parentheses by
\[
                    (2-H^{-1})U^2+C L(T+E).
\]
On the distance branch use $|Z|\le2\sqrt Q\,U$ and $|\dd Q|\le Q/(pR)$ to bound it by $U^2+C Q R^{-2}+C L(T+E)$. Thus
\[
   \int \zeta^2 Q^{-1} H^{-3/2} U^2
      \le C + C\int\zeta^2\big(Q^{-2}(T^2+E^2)+H^{-1/2}R^{-2}\big).
\]
The same upper bound with changed constants holds for $\mathcal A$ by differentiating $F$ on the two branches. By \eqref{cap:eq:maxD} the term with $H^{-1/2}$ is bounded by $C_\delta+\delta\mathcal A$ for every $\delta>0$. Use \eqref{cap:eq:small} and absorb to obtain
\begin{equation}\label{cap:eq:bounded}
                  \mathcal A+\mathcal D\le C.
\end{equation}

\subsubsection{Consequence for capacity}
Take $\zeta$ to be a fixed cutoff in $\rho$. Now \eqref{cap:eq:bounded} bounds $\zeta F$ in the full Sobolev norm, since $F^2=H^{1/2}$ and $F$ is bounded where $\dd\zeta$ is supported. At each fixed $\eta$ pass to the limit to get a Sobolev function $F_\eta$ including this cutoff, with uniformly bounded norm.

We keep the same coefficient rows for both conclusions, including in dimension three. Write \(G_a(y)=|\bigwedge_l\partial(a_l f)(y)|^2\) for constant rows \(a\), computed from the limiting type Gram entries. For \(y\in S\) put \(G(y)=G_{a(y)}(y)\) using their quasi-continuous representatives and the continuous choice of rows. On the smooth spaces in \(\rho<\eta^p/2\) we have $Q=\eta+W$. By \eqref{cap:eq:smoothrow}, bounded gradients and the uniform bound for the rows,
\[
 Q\le \eta+C\lambda^2G_{a(y)}(y)+C\lambda^2 Q^p
\]
with the smooth Gram entries on the right. Fix \(\lambda\) sufficiently small at the outset to absorb the last term. On passing to the limit we get, quasi-everywhere on \(S\),
\begin{equation}\label{cap:eq:FH}
       F_\eta\ \ge\
       \left(\max\left\{1,\log\frac{e^2}{2\eta+C G}\right\}\right)^{1/4}.
\end{equation}
To justify the last passage, cover \(S\) by finitely many open balls of radius \(h<\eta^p/10\) centered on \(S\), using the common metric realization. On twice each ball replace the continuous rows by their values at its center at the cost of \(O(\sqrt h)\) in the denominator. For sufficiently large smooth index the cutoff is one and \(\rho<\eta^p/2\) there. For the frozen rows the inequality passes almost everywhere on the doubled ball by strong local \(L^2\) convergence. At fixed $\eta,h$ the modified right side is a Lipschitz function of the bounded Gram entries. Multiply the positive part of the right side minus $F_\eta$ by a cutoff equal to one on the smaller ball. This is the zero Sobolev function, so its quasi-continuous representative vanishes outside a set of zero capacity \cite[Proposition~1.18]{arXiv-1903.04302}. Take a countable sequence \(h\downarrow0\) and use continuity of the polynomial expression in its row entries and bounded quasi-continuous Gram entries. Only constant rows enter the Sobolev comparison. This proves \eqref{cap:eq:FH}.

In addition, for the same rows the opposite type parts vanish quasi-everywhere on \(S\). In fact on balls of radius \(h\) in the preceding cover, \eqref{cap:eq:pair} on the doubled ball and subharmonicity give squared norms at most \(Ch\) for the rows frozen at the center. Apply the mean value estimate before taking the limit, at fixed \(h\). These inequalities again hold quasi-everywhere on the smaller open balls and one passes to the same countable limit.

The estimate also gives a quantitative conclusion on $S$ itself,
\[
                          \int_S G^{-2p}\,\dd\m<\infty .
\]
Indeed $R^{-2}H^{1/2}=e^{-4p}F^2\exp(2pF^4)$. At fixed $\eta$ the same bound for this integral holds in the limit with $F_\eta$, by strong local $L^2$ convergence of the cut-off functions and truncation, using $0\le\zeta\le1$. Now use \eqref{cap:eq:FH} and Fatou's lemma. The harmonic tuple depends on the compact piece.

For the capacity assertion take a sequence $\eta\downarrow0$ in \eqref{cap:eq:FH}. Outside one set of zero capacity, $F_\eta\ge b_\eta=(\log(e^2/(2\eta)))^{1/4}$ on $S\cap\{G=0\}$ for every member of this sequence. Thus
\[
 \operatorname{Cap}_2(S\cap\{G=0\})\le
     4 b_\eta^{-2}\|F_\eta\|_{W^{1,2}}^2\longrightarrow0
\]
by the level set estimate at $b_\eta/2$ and \eqref{cap:eq:bounded}. This uses only a uniform norm bound as $\eta$ decreases. At quasi-every point of $S$ we thus have $G>0$, and the real and imaginary parts of the \(m\) differentials have real rank \(2m\). Indeed the differentials are of type \((1,0)\) with nonzero exterior product in a positive Hermitian Gram space, and the conjugates have the other type. All the required Gram relations hold outside a common set of zero capacity by polynomial identities for the original finite tuple. In particular some $m$ of the original type components are independent, since their span contains the $m$ independent combinations. We have proved the following.
\begin{proposition}\label{cap:T4}\label{cap:pr:complex}
For the countably many local harmonic maps above, quasi-everywhere on \(\RR_d\) some such map has real gradient rank at least \(d-1\), and \(m\) of its components have nonzero exterior product of their \((1,0)\) differentials. In dimension three we assume the vanishing of the horizontal complex volume form.
\end{proposition}
\par\endgroup

\section{Recovery of the last gradient}\label{ch:lastdir}

\begingroup
\newcommand{\bB}{\mathcal B}

\subsection{The rank of the gradient matrix}\label{lastdir:sec:statement}\label{lastdir:S1}
Let $(X,\dist,\m)$ be a compact $\RCD(0,N)$ space with probability measure, $N<\infty$, and essential dimension $d\ge 2$. Use the nonpositive Laplacian and denote the heat kernel based at $x$ by $p_t$. Write $w$ for the rectifiable density. At a Euclidean $d$-regular point $x$ put $\theta_r=\m(B_r(x))/(\omega_d r^d)$. Proposition~\ref{density:polynomial} bounds $w/\theta_{\sqrt t}$ by a fixed polynomial in $\dist(x,\cdot)/\sqrt t$, and this ratio tends to one in measure on every fixed multiple of the heat scale with ball probability. We allow $\theta_r\to0$.

For bounded Sobolev combinations $Z$ of test gradients write
\[
                   h(Z)=\Div Z-\tr\nabla Z .
\]
Here $\Div$ is measured divergence. By the product rule $h(a Z)=a h(Z)$ for bounded Sobolev $a$. This notation applies also to local harmonic gradients. By \eqref{density:dirwt},
\begin{equation}\label{lastdir:eq:density}
          -\int w^2\Div Z\,\dm=2\int w^2 h(Z)\,\dm
\end{equation}
for such fields with compact support in their domain. We also work on a possibly noncompact noncollapsed $\RCD(0,d)$ space up to constant measure normalization. There $h=0$ by \cite[Theorem~2.15(2)]{arXiv-2502.20998} and the product rule, and $w$ is constant. The same identities and relative bounds apply. Indeed volume convergence \cite[Theorem~1.3]{DPG} on the rescaled unit balls gives density one for the Hausdorff normalization at every Euclidean regular point.

Let $v=(v_1,\ldots,v_d)$ be harmonic on a ball about $x$. Write $G$ for its gradient Gram matrix and $G_r$ for the mean of $G$ on $B_r(x)$. The condition on the coordinates at $x$ is the following. For all sufficiently small $r$, $G_r$ is positive definite and
\begin{equation}\label{lastdir:eq:normalize}
 \lim_{r\downarrow0}\fint_{B_r(x)}
       |G_r^{-1/2}G G_r^{-1/2}-I|^2\,\dm=0 .
\end{equation}
It is important that the condition allows a singular limiting matrix before normalization.

\begin{theorem}\label{lastdir:T1}\label{lastdir:th:main}
Fix a tuple as above on an open ball. Outside a set of zero $W^{1,2}$ capacity the following assertion holds at each Euclidean $d$-regular point $x$ at which \eqref{lastdir:eq:normalize} holds. If the precise matrix $G(x)$ has rank at least $d-1$, it has rank $d$ and the $d$-density at $x$ is positive.
\end{theorem}

The proof uses the fact that the trace of a symmetric endomorphism of a line determines it. The last direction is found by minimizing a heat-weighted squared gradient, allowing the minimizing coefficients to depend on time. The orthogonal projection of this row onto the last line is independent of the minimizing coefficients. We differentiate its energy with weight $w^2$ to cancel the trace defect.

\subsection{Localization and estimates at the center}\label{lastdir:sec:est}\label{lastdir:S2}

The harmonic gradients are locally bounded by \cite[Theorem~2.32]{arXiv-2502.20998}. Localizing with cutoffs, the Bochner inequality and gradient product rule give $G_{ab}\in W^{1,2}_{\rm loc}\cap L^\infty_{\rm loc}$ \cite[Propositions~3.1.3 and~3.3.22(i), Corollary~3.3.9]{arXiv-1407.0809}. Use the precise representatives at points of mean square convergence. The exception has zero capacity by \cite[Theorem~7.1]{arXiv-1703.00752} with $p=2$, using local compactness, doubling and the local Poincar\'e inequality. We work on countably many smaller balls. By reordering the rows write $v=(f_1,\ldots,f_{d-1},u)=(f,u)$ where the Gram matrix $A$ of $\dd f$ has $A(x)>0$.

We will use the following convention throughout. Take a bounded Lipschitz cutoff $\lambda$ supported in a smaller harmonic ball, equal to one on a neighborhood of the working center, with bounded Laplacian. Such cutoffs exist on $\RCD$ spaces \cite[Lemma~3.1]{arXiv-1405.2222}. When a test localization is needed, heat regularize a slightly larger cutoff for short time and compose with a smooth scalar cutoff restoring its plateau and support margin. This works by uniform approximation of the original Lipschitz function, and the new cutoff has Sobolev Laplacian. A harmonic function localized by a further outer cutoff with bounded Laplacian belongs to $D(\Delta)$ by the product rule. On smaller balls its gradient pairings with test gradients are therefore Sobolev. Localizing there by the new cutoff gives a test function, so the improved Bochner inequality \cite[Theorem~3.3]{arXiv-1412.0441} applies on its plateau. Use
\[
       [g]_t=\int \lambda p_t g\,\dm .
\]
Quantities on the harmonic ball may be localized by further cutoffs equal to one on a neighborhood of $\supp\lambda$. An error $O_*(t)$ is bounded by $C\exp(-c/t)$, also after any fixed polynomial loss with a smaller $c$. Terms supported away from $x$ obtained by differentiating $\lambda$ are such errors for all the bounded fields, locally square-integrable derivatives and locally finite measures below. For Hessians of $p_t$ on an annulus use the local integrated Bochner inequality with a cutoff on a slightly larger annulus, using also the Gaussian Laplacian bound. All regularized fields and functions on the harmonic ball in the proof can first be restricted by these cutoffs.

For a harmonic function $v_0$ let $\bB_{v_0}=\frac12\Delta|\dd v_0|^2$ on the harmonic ball, a nonnegative Radon measure dominating $|\Hess v_0|^2\m$. Write $\bB_{v_0,v_1}$ for its polarization. In estimates under integration,
\[
       |\bB_{v_0,v_1}|\le\sqrt{\bB_{v_0}\bB_{v_1}}
\]
means the pointwise inequality for densities with respect to the sum of the two diagonal measures. Put
\[
 T=\sum_j|\Hess f_j|,\qquad
 D(t)=\sum_j\int \lambda p_t\,\dd\bB_{f_j}.
\]
For any fixed $c_0>0$ and small $t_0>0$ we have
\begin{align}
 &\int_0^{t_0} [T^2]_{c_0t}\,\dd t
       \le C\int_0^{t_0}D(c_0 t)\,\dd t <\infty,\label{lastdir:eq:T2}\\
 &\int_0^{t_0}t^{-1/2}[T]_{c_0t}\,\dd t<\infty
                    \quad\text{outside a set of zero capacity}.\label{lastdir:eq:T1}
\end{align}
For the first estimate differentiate $[\tr A]_t$ and integrate by parts, obtaining $2D(t)+O_*(t)$. The quantity being differentiated is bounded. For the second extend a cutoff of $T$ on the harmonic ball by zero to an $L^2$ function $T_0\ge0$. The integral of $s^{-1/2}e^{-s} P_sT_0$ from zero to infinity is a constant multiple of $(1-\Delta)^{-1/2}T_0$. By the spectral theorem the positive-time truncations converge in $W^{1,2}$. They are continuous, so the monotone limit is finite quasi-everywhere. This proves \eqref{lastdir:eq:T1}.

We list heat estimates used in the argument. With $r_t(y)=\dist(x,y)/\sqrt{t}$ one has
\begin{equation}\label{lastdir:eq:heat}
 (1+r_t)^a\big(p_t+\sqrt t|\dd p_t|+t|\Delta p_t|\big)
                        \le C_a p_{ct}
\end{equation}
for any fixed $a>0$ and sufficiently large fixed $c$, by \eqref{density:eq:heat} and doubling. We also use the heat Poincar\'e inequality
\[
             P_t(g^2)-(P_tg)^2\le 2t P_t(|\dd g|^2)
\]
at every center, by differentiating $P_{t-s}((P_sg)^2)$ and using the heat gradient inequality. In the localized version all spatial cutoff terms are $O_*(t)$. Take a smooth cutoff $0\le\chi\le1$ on the bounded range of $A$, equal to one near $A(x)$ and supported where $A\ge\gamma I$ for some $\gamma>0$. Thus $|\dd\chi|\le C T$. In what follows the enlargements $c\ge1$ can take finitely many fixed values.

\subsection{The minimizing residual}\label{lastdir:sec:res}\label{lastdir:S3}
Choose $b=b(t)\in\R^{d-1}$ minimizing
\[
 E(t)=[|V|^2]_t,\qquad z=u-b\cdot f,\qquad V=\grad z .
\]
Thus $U=(\ip{\dd f_j}{V})_j$ satisfies $[U]_t=0$. The coefficients are bounded and continuously differentiable at small positive times by the normal equations and $[A]_t\to A(x)>0$. Below $V_t,U_t,z_t$ indicate the time of choice of the row when needed, and $V,U,z$ use time $t$ by default. Spatial derivatives are taken at fixed row.

\begin{lemma}\label{lastdir:T2}\label{lastdir:le:power}
For small $t$ there are constants $C,a>0$ with
\begin{equation}\label{lastdir:eq:power}
  E(t)\ge C^{-1}t^a,\quad E(ct)\asymp E(t),\quad
     |V_t(y)|^2\le C E(t)(1+r_t(y))^a
\end{equation}
almost everywhere on a neighborhood of $\supp\lambda$, increasing $a$ as needed. Moreover
\begin{align}
 &\frac{[|U|^2]_t}{E(t)}\longrightarrow0,\label{lastdir:eq:U0}\\
 &E'(t)=2\int\lambda p_t\,\dd\bB_{z_t}+O_*(t),\qquad
   |b'(t)|\le C\sqrt{D(t)\int\lambda p_t\,\dd\bB_{z_t}}+O_*(t).
                                      \label{lastdir:eq:env}
\end{align}
\end{lemma}
\begin{proof}
Condition \eqref{lastdir:eq:normalize} and doubling give
$(1-o(1))G_r\le G_{r/2}\le (1+o(1))G_r$ as quadratic forms, also at all intermediate radii. For all rows simultaneously, energy means on concentric balls therefore differ by at most a fixed factor times a fixed power of the ratio of the radii. They are bounded below by a positive power of the radius times the squared row norm. By Gaussian estimates the heat quadratic form is comparable to $G_{\sqrt t}$, and a row realizes its energy on all fixed multiples of $\sqrt t$ up to fixed factors. Taking minima proves the first two estimates in \eqref{lastdir:eq:power}. The interior squared gradient is bounded by a constant times its mean on a fixed enlargement. Indeed apply the harmonic gradient bound of Section~\ref{lastdir:sec:est} after subtracting the mean and use the Poincar\'e inequality. Apply this estimate on successively larger balls for the third bound and use local gradient bounds away from the center.

In fact on every fixed multiple of the scale, the heat Gram forms, normalized using $G_{\sqrt t}$, tend to the identity. The corresponding normalized pointwise Gram matrices tend to the identity in heat mean square. This follows on bounded multiples from \eqref{lastdir:eq:normalize}, and the Gaussian tails are uniform by the polynomial comparison and mean value bound just proved for arbitrary rows. The $f_j$ and $z_t/\sqrt{E(t)}$ have bounded row lengths in this normalization. Their cross entries have mean zero at time $t$, giving \eqref{lastdir:eq:U0}. Lastly differentiate the minimum with the minimizing row held fixed, using the normal equations, and differentiate $[U]_t=0$ including its row change. Integration by parts in both identities gives \eqref{lastdir:eq:env}, by the polarization estimate for $\bB$.
\end{proof}

Define
\[
 L(t)=E(t)^{-1}\int\lambda p_t\,\dd\bB_{z_t},\quad
     I(t)=\frac{[|\dd U|^2]_t}{E(t)},\quad M(t)=\frac{[|U|^2]_t}{E(t)}.
\]
Thus $(\log E)'=2L+O_*(t)$ and $M\to0$.

\begin{lemma}\label{lastdir:T3}\label{lastdir:le:mixed}
For some fixed $c>1$,
\begin{equation}\label{lastdir:eq:mixed}
        M'=2I-2ML+O\left(\sqrt{D(ct)L}\right)+O_*(t).
\end{equation}
\end{lemma}
\begin{proof}
Differentiate $[|U|^2]_t$ and integrate by parts. In addition to $2EI$ this gives
\[
    4\sum_j\int\lambda p_t U_j\,\dd\bB_{f_j,z}-2[U\cdot A b']_t+O_*(t).
\]

The products with measures use precise values. Positive Bochner measures do not charge sets of zero capacity since locally they are Laplacians of Sobolev functions. The bound $|U_j|^2/E\le C(1+r_t)^a$ holds quasi-everywhere by \eqref{lastdir:eq:power}. Put the whole polynomial on the fixed row in Cauchy--Schwarz. By \eqref{lastdir:eq:heat},
\[
 \frac{\left|\int\lambda p_t U_j\,\dd\bB_{f_j,z}\right|}{E}
 \le \left(\int\lambda p_t\frac{|U_j|^2}{E}\,\dd\bB_{f_j}\right)^{1/2}
       L(t)^{1/2}
 \le C\sqrt{D(ct)L(t)}.
\]
The row derivative costs at most $C\sqrt{D(t)L(t)}+O_*(t)$ by \eqref{lastdir:eq:env}. Here both costs include division by $E$. Use $D(t)\le C D(ct)$ and the logarithmic derivative of $E$.

\end{proof}

\subsection{Cancellation in one remaining dimension}\label{lastdir:sec:cancel}\label{lastdir:S4}

Where $A$ is uniformly positive definite let $P$ be the orthogonal projection onto the span of $\dd f$, and $Q=I-P$. In formulas using the cutoff $\chi$, take a second cutoff with positive margin so that all expressions are bounded Sobolev combinations of test gradients there. This is possible by the Gram formula. We have
\begin{align}
 F=PV,\quad Y=QV,\qquad
 |\nabla P|&\le C T,\qquad |h(PD)|\le C T|D|,\nonumber\\
 |F|&\le C|U|,\qquad |\nabla F|\le C\big(|\dd U|+T|V|\big).
                                                  \label{lastdir:eq:proj}
\end{align}
Indeed $F=\sum_j(A^{-1}U)_j\grad f_j$ and $h(\dd f_j)=-\tr\Hess f_j$. We write $\Div$ for measured divergence, so that
$\Div F=\tr\nabla F+h(F)$ by the same formula and the product rule.

\begin{lemma}\label{lastdir:T4}\label{lastdir:le:cancel}
Put $\Phi(t)=[\chi w^2|Y|^2]_t$ and $p=p_t$. In the derivative estimate below one can use $z=u-b\cdot f$ for \emph{any} bounded choice of $b$, writing $H=\Hess z$ and using $U,V$ for that row. One has
\begin{align}
 \Phi(t)&=(1+o(1))\theta_{\sqrt t}^2 E(t),\label{lastdir:eq:scale}\\
 |\Phi'(t)|&\le C\int\lambda w^2
          \left(T|V|^2+|U|\,|H|\right)|\dd p|\,\dm+O_*(t).
                                                  \label{lastdir:eq:cancel}
\end{align}
\end{lemma}
\begin{proof}
Use the minimizing row at $t$ for the first formula. By Lemma~\ref{lastdir:le:power},
$|V|^2/E(t)\to1$ in heat mean square. Also $[|U|^2]_t/E(t)\to0$ and $\chi\to1$ in heat probability by the precise values of $A$. Thus $\chi |Y|^2/E(t)\to1$ in heat probability. The relative density estimate at the beginning of the section, \eqref{lastdir:eq:power} and the Gaussian tails imply \eqref{lastdir:eq:scale}, by uniform integrability of the product.

Since $Y=Q\grad u$ is independent of the minimizing row, only $p_t$ is differentiated in time. With $a=\lambda\chi$, use \eqref{lastdir:eq:density} on $a|Y|^2\grad p$. Up to an error bounded by $C\int\lambda w^2 T|V|^2|\dd p|\,\dm+O_*(t)$ this gives
\[
 -\tfrac12\Phi'(t)=
       \int a w^2\big(H(Y,\grad p)+|Y|^2h(\grad p)\big)\,\dm .
\]
Indeed the derivative of the projection costs at most $CT$.

On the support of $a$,
\[
 \tr_Q H=-h(V)-\Div F+O(T|V|),\qquad
 H(Y,P\grad p)=\ip{\nabla_Y F}{\dd p}+O(T|V|^2|\dd p|),
\]
using $\tr H=-h(V)$ and \eqref{lastdir:eq:proj}. The last line has rank one, so $H(Y,Q\grad p)=(\tr_Q H)Yp$. Also
\[
          a\,h(Y)Yp=a|Y|^2 h(Q\grad p)
\]
by applying $h$ to the equal fields $a(Yp)Y$ and $a|Y|^2 Q\grad p$. Thus the integrand in parentheses reduces, with the indicated errors, to
$-(\Div F)Yp+\ip{\nabla_Y F}{\dd p}$.

Integrate each term by parts, using \eqref{lastdir:eq:density} again. The two copies of $\Hess p(F,Y)$ cancel and the resulting integral is
\begin{align*}
 &\int aw^2\big(\ip{\nabla_F Y}{\dd p}-(\Div Y)Fp\big)\,\dm\\
 &\quad+\int w^2\big((Fa+2a h(F))Yp-(Ya+2a h(Y))Fp\big)\,\dm .
\end{align*}
Here $|F|\le C|U|$, $\Div Y=-\Div F$,
$|\nabla Y|+|\Div F|+|h(Y)|\le C(|H|+T|V|)$ and $|h(F)|\le CT|F|$. This proves \eqref{lastdir:eq:cancel}. Cutoffs on a larger Gram margin justify all the field operations by the explicit formulas for $P,F$ and the product rule for bounded Sobolev coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lastdir:th:main}]
Use \eqref{lastdir:eq:cancel} at time $t/c$ with the row chosen at time $t$, for sufficiently large fixed $c$. Then $[U]_t=0$ gives $[|U|^2]_t\le2t E(t)I(t)+O_*(t)$ by heat Poincar\'e. Bochner gives $[|H|^2]_t\le E(t)L(t)$. By \eqref{lastdir:eq:scale}, \eqref{lastdir:eq:heat} absorbs the polynomial bounds for $w^2/\theta_{\sqrt{t/c}}^2$ and $|V|^2/E(t)$. Thus, by Cauchy--Schwarz and $E(t/c)\asymp E(t)$,
\[
   \left|\frac{\dd}{\dd t}\log\Phi(t/c)\right|
     \le C t^{-1/2}[T]_t+C\sqrt{I(t)L(t)}+O_*(t).
\]
Errors stay exponentially small by \eqref{lastdir:eq:power} and Bishop comparison.

For a large fixed $B$ put
\[
    F(t)=\log\frac{\Phi(t/c)}{\sqrt{E(t)}}-B M(t).
\]
By \eqref{lastdir:eq:mixed}, increasing $c$ if necessary before fixing $B$,
\[
  F'\le Ct^{-1/2}[T]_t+C\sqrt{IL}-L-2BI+2BM L+
       BC\sqrt{D(ct)L}+O_*(t).
\]
Use $C\sqrt{IL}\le L/4+C^2 I$, take $B\ge1+C^2$, then take $t$ small enough that $2BM\le1/4$. Absorbing the last square root with another $L/4$ gives
\[
 F'+L/4+B I \le C_B\big(1+t^{-1/2}[T]_t+D(ct)\big).
\]
The right side is integrable by \eqref{lastdir:eq:T2} and \eqref{lastdir:eq:T1}. Hence $F$ is bounded below near zero. But
\[
           0<c_1\le e^F\le \Phi(t/c)/\sqrt{E(t)}\le C\sqrt{E(t)}
\]
by boundedness of $w$ and $E(t/c)\asymp E(t)$. Thus both energies are bounded away from zero. By \eqref{lastdir:eq:scale} and boundedness of $E$ the density is positive. The existence of the density follows from Proposition~\ref{density:polynomial} in the compact case and from volume convergence in the noncollapsed case. The heat Gram matrix tends to $G(x)$, whose Schur complement relative to $A(x)$ is therefore positive.

\end{proof}

\subsection{Application to dimensions three and five}\label{lastdir:sec:cy}\label{lastdir:S5}
\begin{corollary}\label{lastdir:T5}\label{lastdir:co:rank}
Suppose we are in the setting of Section~\ref{ch:cap}, including the vanishing condition when $d=3$. In a compact limit, quasi-everywhere on the Euclidean $d$-regular set the density is positive, the corrected entropy is finite and one of countably many local harmonic tuples has gradient rank $d$. The rank assertion also holds without compactness for a noncollapsed $\RCD(0,d)$ limit up to a constant factor. In both cases the gradient rank assertion also holds for tuples drawn from the countable family
\begin{equation}\label{lastdir:eq:core}
     \mathcal T=\operatorname{span}_{\mathbb Q}\{p_1(y,\cdot): y\in D\}
\end{equation}
for any fixed countable dense set $D$ of poles.
\end{corollary}
\begin{proof}
Use the countable harmonic tuples of Proposition~\ref{cap:pr:complex}. Each piece in the construction has a fixed tuple with real mean Gram normalizations on concentric balls as in Lemma~\ref{cap:le:dec}. At a center in the intersection of this piece with $\RR_d$, we verify \eqref{lastdir:eq:normalize}. Take an arbitrary sequence of radii tending to zero, and use the normalized functions in the rescaled length units, centered in value at the base point. Successive normalizing matrices and their inverses have norms bounded by \(\theta^{-\epsilon}\) at fixed ratio \(\theta\), with \(\epsilon=10^{-5}\). For intermediate radii the comparison of the real Gram matrices follows by inclusion and doubling, using the two neighboring geometric radii. On every fixed larger ball the harmonic gradient estimate and the normalization bounds thus give a gradient bound and growth at most \(C R^{1+\epsilon}\) to radius \(R\ge1\). A limit is an entire harmonic tuple on Euclidean space of subquadratic growth, hence affine. The gradients converge strongly locally \cite[Theorem~4.4 and Corollary~4.5]{arXiv-1703.04939}, with uniform bounds. The mean normalization forces the limiting Gram matrix to be the identity. This proves \eqref{lastdir:eq:normalize}.

On the same piece the tuple has rank at least $d-1$ quasi-everywhere by Proposition~\ref{cap:pr:complex}. Now apply Theorem~\ref{lastdir:th:main}. In the compact case the resulting positive density gives finite corrected entropy by \eqref{density:eq:every}.

We record why even one fixed positive time suffices. The real span of $p_{1/2}(y,\cdot)$ for $y\in D$ is dense in $L^2$. Indeed a function orthogonal to it has $P_{1/2}f=0$ on $D$, hence everywhere by continuity, so $f=0$ by spectral calculus. Now $P_{1/2}$ maps $L^2$ boundedly into $D(\Delta)$ with its graph norm. Its range contains every bounded spectral truncation of every $u\in D(\Delta)$, since the inverse multiplier is bounded on a bounded spectral interval. These truncations converge in graph norm. The semigroup law and approximation of coefficients give graph density of \eqref{lastdir:eq:core}, also in the noncompact case.

Localize a harmonic function to an interior ball with a cutoff to obtain $u\in D(\Delta)$. If $u_j\to u$ in graph norm, then $|\nabla(u_j-u)|\to0$ in $W^{1,2}$ by integrated Bochner and the norm derivative inequality. For each finite tuple of localized functions $u^a$, choose simultaneous approximations $u_j^a$ from \eqref{lastdir:eq:core} with $\sum_{j,a}\|\,|\nabla(u_j^a-u^a)|\,\|_{W^{1,2}}^2<\infty$. The capacity estimate at each positive rational threshold gives convergence of all these lengths to zero quasi-everywhere. Cauchy--Schwarz for the precise Gram entries then gives entrywise convergence, so a positive determinant stays positive for some approximating tuple at each such point. The index may depend on the point. Take the countable union of the exceptional sets over the harmonic tuples and localization balls. It also shows that any two countable graph cores of heat tests give the same full-rank set up to zero capacity, by approximation in both directions. Mere generation of the tangent module almost everywhere would not justify this transfer.

\end{proof}

The compact assertion also applies to a periodic quotient of a cylinder when the hypotheses on harmonic tuples hold on the unwrapped space. Restrict the local tuples to smaller strips that project isometrically. Capacity-zero exceptions transfer by multiplying cutoffs by an axial cutoff supported in a larger such strip. The Gram estimates and harmonicity are local. Use Theorem~\ref{lastdir:th:main} and the final graph approximation directly on the compact quotient with its own heat kernels and density.

The corollary concerns the Euclidean regular set. The possible contribution of a boundary or another nonregular stratum still requires a separate argument.
\par\endgroup

\part{Limits of real dimension five and four}\label{part:IV}

\section{Rigidity in real dimension five}\label{ch:five}

\begingroup
\newcommand{\GI}{\mathcal I}
\newcommand{\E}{\mathsf E}
\newcommand{\Horz}{\mathsf H}
\newcommand{\D}{\mathsf D}
\newcommand{\Su}{\mathfrak{su}}
\newcommand{\capacity}{\operatorname{Cap}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\II}{\mathsf I}
\newcommand{\dual}{^\flat}

\subsection{Rigidity and the radial equation}\label{five:S1}

All manifolds in the approximating sequence have real dimension six. They are closed, Ricci-flat and K\"ahler, with holonomy contained in $\SU(3)$. Allow arbitrary constant multiples of the volume measures. Let $(X,\dist,\m,o)$ be a pointed measured Gromov--Hausdorff limit, with $\m$ nonzero and locally finite. Use $\RR_5$ for points with all normalized measured tangents equal to Euclidean five-space. Write $\Sigma=X\setminus\RR_5$. Normalize Hausdorff measure to agree with Lebesgue measure in Euclidean space.

\begin{theorem}\label{five:T1}\label{five:th:main}
Assume $X$ compact of essential dimension five. Then
\begin{enumerate}
\item $\m=c\HHH^5$ for some $c>0$, and $(X,\dist,\HHH^5)$ is $\RCD(0,5)$.
\item $\RR_5$ is open and smooth with its length metric locally induced by a Ricci-flat Riemannian metric. It has a parallel line distribution, locally with parallel unit generator $\xi$. The orthogonal four-plane distribution has a local parallel hyperk\"ahler triple. There is a globally defined parallel two-form on $\RR_5$ of rank four given by horizontal restriction of the limiting K\"ahler form, after a subselection.
\item $\dim_{\mathrm H}\Sigma\le2$. Any tangent space splitting three real lines is Euclidean.
\end{enumerate}
\end{theorem}

The parallel line can change sign. More precisely the regular holonomy preserves the horizontal restrictions of the K\"ahler and complex volume forms of an ambient six-dimensional Euclidean bundle with a unit normal defined up to sign. The sign character of the normal is the orientation character of the five-space. This information will matter for using global periods.

Theorem~\ref{five:th:main} applies to limits at the diameter scale without a choice of polarization, a divisor lattice, a bound on topology or an integral curvature bound. Compactness enters in the final integration. The following intermediate result also applies to certain noncompact limits.

\begin{theorem}\label{five:T2}\label{five:th:radial}
Suppose $X$ has essential dimension five and there is a point $p$ for which $u=\dist(p,\cdot)^2/2$ satisfies, locally on $X$,
\begin{equation}\label{five:eq:radial}
                  \Delta u=5,\qquad \Hess u=g .
\end{equation}
The Laplacian is understood distributionally, including at $p$. Then conclusions (1)--(3) of Theorem~\ref{five:th:main} hold. There is a pointed measured neighborhood of Euclidean five-space, with unit ball masses normalized to one, in which every such pointed space $(X,p)$ is Euclidean.
\end{theorem}

Here $g$ is the metric tensor of the tangent module and $\Delta=\Div\grad$. We call a point satisfying \eqref{five:eq:radial} a pole. The proof uses the following three results.
\begin{itemize}
\item In a limit as above, a sequence of full orthonormal frames in the limit in mean square, with covariant derivatives tending to zero locally in mean square and uniformly bounded norms and divergences on expanding balls, gives a flat translation quotient with Haar measure by Proposition~\ref{sheet:T3}.
\item On a compact $\RCD(0,6)$ space of essential dimension five there is the log density identity and the corrected heat entropy inequality of Theorems~\ref{density:T1} and~\ref{density:T2}. Their precise use is in Sections~\ref{five:sec:poles} and~\ref{five:sec:global}.
\item Corollary~\ref{lastdir:co:rank} gives five heat gradients of full rank quasi-everywhere on $\RR_5$ in the compact case. After noncollapse is proved it gives full rank quasi-everywhere on $\RR_5$ also for the pointed limits. Capacity is for the full $W^{1,2}$ norm.
\end{itemize}
The local calculation precedes any estimate on the exceptional set. In the radial case it gives noncollapse without a capacity estimate. Regularity in this noncollapsed setting gives the gap needed to apply the heat entropy inequality on the original space. We can then integrate the local inequality there.

\subsection{The projected connection}\label{five:sec:project}\label{five:S2}

We work in essential dimension five. The calculus used is that of \cite{arXiv-1407.0809,arXiv-1412.0441,arXiv-1605.07908,arXiv-1703.04939,arXiv-1701.03906}. The measured limit is $\RCD(0,6)$. We give details of how we retain the sixth direction in weak derivatives. We use test gradients with bounded local gradient, bounded local Laplacian, and approximants on the smooth sequence with the same bounds and strongly converging Laplacians on interior balls. Use the single-time heat family \eqref{lastdir:eq:core}. It gives a core for $D(\Delta)$ in graph norm, hence generates the tangent module. Products of gradients converge strongly in local $L^2$ by the local Bochner bound, Rellich compactness and the Laplacian product rule. For the heat kernels, strong convergence of the Laplacians follows also by the semigroup identity at an earlier time and spectral convergence, or by local uniform kernel convergence and uniform bounds on the second time derivative from the spectral theorem. Indeed write the kernel as a pairing of two earlier kernels with the semigroup at the remaining time. Their squared norms are on-diagonal values, locally bounded by \eqref{density:eq:heat}. The operator norm of the twice differentiated semigroup is bounded away from time zero. All cutoffs and compactness assertions in this section are local.

One can add a harmonic function of bounded local gradient to any one such calculation by harmonic approximation on smaller balls \cite{arXiv-1703.04939}.

Work on countably many interior balls. The strong convergence of gradients then identifies all extra scalar products. We use test functions on the limit in the usual sense of bounded Lipschitz functions in $D(\Delta)$ with $\Delta f\in W^{1,2}$, with the corresponding local convention.

\subsubsection{Frames and weak coefficients}
Take five such heat gradients $X_a=\grad f_a$, $1\le a\le5$, and let $D_0$ denote their Gram determinant. We use the region where $D_0>\delta>0$, with algebraic expressions cut off below a slightly smaller threshold. The determinant belongs locally to $W^{1,2}$ and is bounded. The region need not be open. We use it for almost everywhere calculations and use quasi-continuous representatives when choosing cutoffs. Gram--Schmidt gives a frame $e_1,\ldots,e_5$ of the horizontal space $\Horz=TX$. Upstairs form the corresponding frame and its unit normal $\nu$ using the ambient orientation. Symbols for approximating fields will often be the same as those for their coefficients in the limit. Smooth functions of the Gram entries, with cutoff at the lower threshold, have locally bounded $W^{1,2}$ norm on the approximants. The same holds for all scalar contractions of the frame, other test gradients and the parallel tensors $J,\Omega$, where $\Omega$ denotes a normalized complex volume form. We take strong $L^2_{\loc}$ limits of the scalar contractions by Rellich. They retain the algebraic identities.

Adjoin a formal last unit vector $\nu$ to obtain $\E=\Horz\oplus\R\nu$. On overlaps the normal changes by the determinant of the orthonormal change of the first five rows. Indeed extra test gradients have zero normal component in the strong scalar limit. This follows from the real Gram matrices, since the tangent module has dimension five and the five gradients are independent on the chosen set. The ambient tensors therefore agree under this orthogonal change of frame. The bounded coefficients of the frame have weak covariant derivatives in the following precise sense. Take weak local $L^2$ limits of the six-by-six connection matrices in all six frame directions. Their entries exist after subselection by the Hessian bounds and the cutoffs. The following rules describe how to use them.
\begin{enumerate}
\item For a bounded scalar sequence with local energy bound and strong local $L^2$ limit, its differentiated components in horizontal directions converge weakly to the derivatives of the limit. Its component in the normal direction converges weakly to zero.
\item For bounded fields or tensors made by the indicated contractions, differentiation of the limiting components uses this scalar rule and the weak connection matrices. In particular $J$ and $\Omega$ are parallel for these rules.
\item The horizontal part of the connection in horizontal directions is the metric connection on $TX$. All three rules concern the region above the threshold.
\end{enumerate}
To prove the first rule, pair a derivative with a bounded test function and integrate by parts against the chosen cutoff frame vector upstairs. The divergence of that vector is bounded in local $L^2$ and its weak limit is the divergence of its horizontal projection, by testing with scalar functions having strongly converging gradients. For the normal use the oriented dual of the wedge of the five gradients times a smooth truncated reciprocal length. Its limiting projection is zero everywhere, including in the cutoff transition, since the wedge vanishes where the limiting gradients are dependent and all additional gradients lie in their span elsewhere. Thus its limiting divergence is zero. Multiplication by the original strongly converging bounded scalar now gives the rule. A dense collection of tests suffices, for instance heat regularizations with spatial cutoffs. In the second rule all undifferentiated coefficients converge strongly and are locally bounded. The horizontal Christoffel coefficients in the third rule are determined by differentiation of the real gradient scalar products and symmetry of the Hessians. Explicitly twice $\Hess f(\grad a,\grad b)$ is
\[
 \grad a\,\ip{\dd f}{\dd b}+
 \grad b\,\ip{\dd f}{\dd a}-
 \grad f\,\ip{\dd a}{\dd b}.
\]
This also proves compatibility of the rules on overlaps. All uses of normalization may be implemented with bounded smooth functions agreeing with the indicated operations above the threshold. The derivative identities on that region follow by locality, or by multiplying throughout by a cutoff supported above the lower threshold. The formulas make no assertion that the full connection coefficients converge strongly.

\subsubsection{The algebra at almost every point}
Write $S$ for the connection in direction $\nu$ on the six-dimensional bundle in the frame above. It has no scalar derivative part. The preceding rules show that $S$ is skew and lies in $\Su(3)$ for the limiting $J,\Omega$. Define
\[
     S\nu=-h,\qquad B X=\nabla_X^{\E}\nu \quad(X\in\Horz).
\]
Here $h$ and $B$ are horizontal, locally in $L^2$ on the frame regions. For test gradients $X_a,X_b$, symmetry of the ambient Hessian gives
\[
         \ip{S X_a}{X_b}=-\ip{X_a}{B X_b}.
\]
Thus $B$ is skew, $S X=B X+\ip{h}{X}\nu$ on $\Horz$, and for any of the above test gradients the limiting six-dimensional Hessian has components
\begin{equation}\label{five:eq:Hess}
\begin{gathered}
 \Hess^{\E} f\big|_{\Horz\times\Horz}=\Hess f,\qquad
 \Hess^{\E} f(\nu,X)=\ip{B\grad f}{X},\\
 \Hess^{\E} f(\nu,\nu)=\ip{h}{\grad f}=\Delta f-\tr\Hess f .
\end{gathered}
\end{equation}
In particular $h$ is independent of the basis and defined almost everywhere. The tensor $B$ has only the sign change of the normal. For the trace formula one uses the convergence of the Laplacians. The formula extends in the limit to all $f\in D(\Delta)$ almost everywhere. Indeed use \eqref{lastdir:eq:core}, continuity of the Hessian in graph norm by integrated Bochner and almost everywhere convergent subsequences of gradients and traces.

Put
\[
       \xi=J\nu,\quad \D=\Horz\cap\xi^\perp,\quad
       h=q\xi+h_0,\qquad R=J|_{\D}\,B_{\D},
\]
where $B_{\D}$ is the $\D$-block. Commuting $S$ with $J$ gives $B\xi=-J h_0$ and $B_{\D}J=JB_{\D}$ on $\D$. Orthogonality of $S$ to $J$ as matrices gives $\tr R=-2q$. Consequently $R$ is symmetric and
\begin{equation}\label{five:eq:shape}
  \nabla_X\xi=R X\ (X\in\D),\quad
  \nabla_\xi\xi=h_0,\qquad
  \tr\nabla\xi+\ip{h}{\xi}=-q,\qquad
  |R|^2\ge q^2.
\end{equation}
The derivatives here are horizontal. For example $\nabla_X\xi$ is the horizontal projection of $J B X$. The divergence expression in \eqref{five:eq:shape} also follows directly from the product formula for the divergence of a combination of gradients, using \eqref{five:eq:Hess}. In particular on multiplying by a bounded Sobolev function supported in a frame region it gives the measured divergence with the ordinary cutoff derivative added.

\subsubsection{The integral inequality}
The following estimate is local, including on pointed limits.
\begin{proposition}\label{five:T3}\label{five:pr:div}
For any bounded $\eta\in W^{1,2}$ supported in a compact region and zero almost everywhere outside one of the regions $D_0>\delta$, one has
\begin{equation}\label{five:eq:div}
       \int \eta^2\big(|R|^2+2|h_0|^2\big)\,\dm
                          \le -2\int\eta\ip{\dd\eta}{h}\,\dm .
\end{equation}
In particular the integrand in parentheses bounds $|h|^2$ from below.
\end{proposition}
\begin{proof}
Write $V=\eta\xi=\sum a_j\grad f_j$ with bounded Sobolev coefficients, extended by zero using the cutoff formulas. Approximate the coefficients on the smooth spaces by uniformly bounded functions strongly converging with their gradients in $L^2$. This is scalar Sobolev recovery under measured convergence \cite{arXiv-1605.07908}, with truncation and, when needed, an outer cutoff. Use $V_i=\sum a_{i,j}\grad f_{i,j}$. The exterior differential and measured divergence have strongly converging squared integrals. In fact the formulas are
\[
         \dd V\dual=\sum\dd a_j\wedge\dd f_j,\qquad
         \Div V=\sum_j \big(\ip{\dd a_j}{\dd f_j}+a_j\Delta f_j\big).
\]
These only involve strongly converging first derivatives paired with bounded test gradients, and the bounded strongly converging Laplacians. Strong convergence of the products follows by approximating the coefficient gradients by bounded test combinations and using the Gram convergence. On the other hand the lower limit of $\int|\nabla V_i|^2$ bounds
\[
 \int\big(|\nabla V|^2+2|B V|^2+\ip{h}{V}^2\big)\,\dm
\]
by the projected components in \eqref{five:eq:Hess}. In this calculation the normal derivatives of the recovering scalars give zero. We may use lower semicontinuity after multiplying the frame by cutoffs identically one above the threshold and bounded by one. Outside the indicated region $V$ and its coefficient derivatives vanish almost everywhere.

Apply the integrated one-form Bochner formula on the smooth spaces. In the limit the preceding lower bound is at most $\int(|\dd V\dual|^2+|\Div V|^2)\,\dm$. We have
\[
 \dd V\dual=\dd\eta\wedge\xi\dual+\eta\xi\dual\wedge h_0\dual,
                       \qquad \Div V=\xi\eta-\eta q.
\]
Expansion using \eqref{five:eq:shape} cancels $|\dd\eta|^2$ and $\eta^2(|h_0|^2+q^2)$ and gives \eqref{five:eq:div}. All operations with Sobolev coefficients on a smooth space follow also by ordinary approximation in $W^{1,2}$.
\end{proof}

\subsection{Radial functions force the missing coefficients to vanish}\label{five:S3}
\begin{proposition}\label{five:T4}\label{five:pr:radial}
Under the hypotheses of Theorem~\ref{five:th:radial} one has $h=B=0$ almost everywhere.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{density:radial} with $j=d=5$. The trace now agrees with the Laplacian, so \eqref{five:eq:Hess} on the generating gradients gives $h=0$. In \eqref{five:eq:div} take spatial cutoffs times smooth determinant cutoffs. The right hand side is zero on every frame, hence $R=0$ almost everywhere by exhaustion. Since $B_{\D}=-J R$ and $B\xi=-J h_0$, this gives $B=0$.

\end{proof}

When $h=0$, \eqref{five:eq:Hess} gives $\Delta f=\tr\Hess f$ for every $f\in D(\Delta)$. By the characterization of noncollapse in \cite[Theorem~2.15]{arXiv-2502.20998}, the measure is proportional to $\HHH^5$ and after this constant change the space is $\RCD(0,5)$. This applies in particular to Proposition~\ref{five:pr:radial}.

\subsection{Noncollapsed limits with zero coefficients}\label{five:sec:NC}\label{five:S4}

We will show that a limit with $h=B=0$ has the claimed regularity. We first recall a useful restriction on splittings, valid even without the five-dimensional hypothesis.

\begin{lemma}\label{five:T5}\label{five:le:flat}
Suppose a pointed limit of the manifolds under consideration has three harmonic functions with constant orthonormal gradient Gram matrix. Then it is a flat translation quotient with Haar measure up to scale. If also the volume of every ball about a fixed point is a fixed positive multiple of the fifth power of its radius, it is Euclidean five-space.
\end{lemma}
\begin{proof}
Subtract their values at the base point. By Sobolev to Lipschitz they have at most linear growth. At each fixed radius approximate them by harmonic functions on a larger ball \cite[Corollary~4.12]{arXiv-1703.04939}. The interior gradient bound \cite[Theorem~2.32]{arXiv-2502.20998}, applied after scaling to unit radius, is uniform by convergence in mean square and the linear growth bound. Use a diagonal subsequence on expanding balls. Local convergence of the gradients and Bochner imply that the Hessians tend to zero in local mean square. For instance use cutoffs with bounded Laplacian \cite[Lemma~3.1]{arXiv-1405.2222} and subtract one from each squared gradient in the Bochner integral. Among the three limit directions two are complex independent in the ambient frame sense. To see this, the pairings with $J$ tend to constants by Poincar\'e and the Hessian estimate, and the limiting algebra can be realized by three orthonormal vectors in $\C^3$. For the independent pair use the two gradients, their $J$ images and the duals of the contractions of the real and imaginary parts of the parallel complex volume form with the pair. Their Gram matrices tend to a constant positive definite matrix by the same argument. Divergences vanish by symmetry of the Hessians. Take constant linear combinations to normalize the frame and apply Proposition~\ref{sheet:T3}. A Euclidean space times a positive-dimensional flat torus has different small and large volume growth exponents, proving the last assertion.
\end{proof}

For a noncollapsed $\RCD(0,5)$ limit every tangent is a metric measure cone, with the stated ball growth and dimension five. Every tangent is again a limit of the original type by diagonalization. If it splits three lines, Lemma~\ref{five:le:flat} applies. Existence of one Euclidean tangent implies all are Euclidean by volume comparison, volume convergence and rigidity \cite{DPG}. Thus the stratification theorem \cite[Theorem~1.8]{DPG} gives $\dim_{\mathrm H}\Sigma\le2$. It follows that $\capacity(\Sigma)=0$. Indeed a radius $r\le1$ ball has a cutoff of squared Sobolev norm $O(r^3)$ by the upper volume bound. Use a covering with arbitrarily small sum of cubed radii and countable subadditivity, locally and then globally.

\paragraph{Harmonic coordinates at small scales.}
We need local coordinates and a consistent orientation on a noncollapsed $\RCD(0,5)$ space $Z$ with measure $\HHH^5$. Compare \cite[Theorem~5.8 and Proposition~5.11]{arXiv-2412.19288}. We bound a matrix and its inverse separately at a sequence of radii. The sum of their operator norms is at least two, so the bound $r^{-\eps}$ for the sum in (5.21) of that preprint cannot hold near $r=1$. We give the local argument below.

Suppose $B_4(p)$ is sufficiently close to the Euclidean ball of radius four. All $B_s(x)$ with $x\in B_1(p)$ and $0<s\le 1/2$ are then uniformly close to Euclidean in their own units, with arbitrarily small error. In fact the volumes of $B_1(x)$ tend uniformly to the Euclidean volume as the initial error goes to zero. Otherwise pass to a pointed limit with converging centers. The initial ball has Euclidean interior in the limit, with $p$ at its center since it is within four of every point. Use noncollapsed volume convergence, Bishop--Gromov at $x$, and volume rigidity at radius $2s$ to control radius $s$ \cite[Theorems~1.2 and~1.6, Corollary~1.7]{DPG}. The center of each smaller ball is identified in the same way.

Take harmonic functions $f=(f_1,\ldots,f_5)$ on $B_3(p)$ arbitrarily close on $B_2(p)$ to Euclidean coordinates, with uniformly bounded gradients there. Their gradient Gram matrix $G$ is arbitrarily close to $I$ in mean square there, and the Hessians are small in mean square. To see this, in any sequence tending to the Euclidean ball approximate its linear coordinates on interior balls by \cite[Corollary~4.12]{arXiv-1703.04939}. The interior gradient estimate \cite[Theorem~2.32]{arXiv-2502.20998} and the local $L^2$ bounds give local uniform convergence. More generally, locally bounded harmonic maps on balls converging to a Euclidean ball have subsequential local uniform convergence to harmonic maps with strong interior $L^1$ convergence of Gram matrices, by Caccioppoli and polarization in \cite[Theorem~4.4 and Corollary~4.5]{arXiv-1703.04939}. The gradient bounds give convergence in mean square. For a component $u$ tending to a unit linear coordinate, test Bochner with a nonnegative interior cutoff $\chi$ of bounded Laplacian \cite[Lemma~3.1]{arXiv-1405.2222}. Then
\[
       2\int\chi|\Hess u|^2\le\int(\Delta\chi)(|\grad u|^2-1)\longrightarrow0 .
\]

Fix $\eps=1/20$. For each $x\in B_1(p)$ put $\rho_j=\theta^j/8$ for $j\ge0$, with a fixed $0<\theta<1/4$ to be chosen. Starting with $T_0=I$, we arrange that
\[
       v_j=T_j(f-f(x))/\rho_j
       \quad\text{on } B_3(x)\text{ in units }\rho_j
\]
is within $\sigma$ uniformly of orthonormal coordinates under a centered Gromov--Hausdorff approximation. Fix a centered approximation at each scale using the preceding volume argument ($3\rho_j\le3/8$). We may postcompose these approximations by orthogonal maps. The initial condition holds uniformly since the first radius is fixed.

In a Euclidean limit at the current step write $v(y)=Oy+e(y)$ with $O$ orthogonal, $e(0)=0$ and $|e|\le\sigma$. Harmonic interior estimates give $|De|+|D^2 e|\le C\sigma$ on $B_1$. For small $\sigma$, the matrix $A=Dv(0)^{-1}$ thus satisfies
\[
 \max\{\|A\|,\|A^{-1}\|\}\le1+C\sigma,\qquad
 \sup_{B_{3\theta}} |Av(y)-y|/\theta\le C\theta\sigma .
\]
First choose $\theta$ with $C\theta<1/4$, then $\sigma$ so small that $1+C\sigma<\theta^{-\eps}$. These strict margins give the step on sufficiently Euclidean balls. Otherwise take counterexamples with approximation errors tending to zero. Use the current approximation to identify the limit. On passing to a subsequence the independently chosen next approximation, viewed in this limit and in its own units, converges on dense nets to a centered Euclidean isometry. Indeed the scale ratio $\theta$ is fixed, and both distortions and density errors tend to zero. Rotate the next approximation to cancel this isometry. The matrix $A$ of the limit then works on all late members, by uniform convergence on the closed smaller ball. This resets the geometric error at every step. Thus $T_{j+1}=A_jT_j$ is admissible with the norms of $A_j$ and $A_j^{-1}$ at most $\theta^{-\eps}$.

Write $r=\rho_j$, $T=T_j$, $w=T(f-f(x))$. With $\theta$ fixed, take $\sigma$ and then the geometric error sufficiently small. We have, simultaneously at the selected radii,
\begin{align*}
 \max\{\|T\|,\|T^{-1}\|\}&\le\theta^{-j\eps}\le r^{-\eps},
 &\fint_{B_r(x)}\|TGT^t-I\|&\le 1/4,\\
 \big||w(y)|-\dist(x,y)\big|&\le\theta r/4\quad(y\in B_r(x)),
 &\dist((r/2)a,w(B_r(x)))&\le r/8\quad(|a|=1).
\end{align*}
The last two inequalities use the centered approximation on the triple ball. For the Gram estimate, failure with $\sigma$ and the geometric error tending to zero would contradict strong interior convergence of the Gram matrices to $I$ on the unit ball.

\paragraph{Open image.}
If $0<\dist(x,y)<1/8$, use $\theta r\le\dist(x,y)<r$. Then
\[
    |f(y)-f(x)|\ge \tfrac34 r^\eps\dist(x,y)
                     \ge\tfrac34\dist(x,y)^{1+\eps}.
\]
Thus $f$ is a homeomorphism onto its image on $U=B_{1/32}(p)$. Fix $x\in U$ and a closed ball $K=\ov B_R(x)\subset U$. If $f(x)$ is not interior to $f(U)$, take $z$ outside $f(U)$ sufficiently close to $f(x)$. By compactness and the lower bound a nearest point in $f(K)$ has the form $f(y)$ with $y\in B_R(x)$. Fix this $z$ and write $z-f(y)=b a$, $b>0$, $|a|=1$. For $B_r(y)\subset K$, comparison of squared distances gives
\[
   \ip{a}{f(q)-f(y)}\le |f(q)-f(y)|^2/(2b)\le C_b r^2
                        \qquad(q\in B_r(y)).
\]
Use the preceding matrices centered at $y$. Since $|T^{-t}a|\ge1/\|T\|$, the component of $T(f(q)-f(y))$ along $T^{-t}a/|T^{-t}a|$ is at most $C_b r^{2-\eps}$. Its supremum is at least $3r/8$ by approximation of the half-radius sphere. Letting $r=\rho_j\to0$ proves openness.

\paragraph{Local orientation.}
Put $\Upsilon=\dd f_1\wedge\cdots\wedge\dd f_5$ and $b=|\Upsilon|=\sqrt{\det G}$. We first show $b^{-1}\in L^4(B_{1/2}(p))$. Since the gradients are locally bounded and the Hessians locally square integrable, $G$ is locally Sobolev. On $B_{1/2}(p)$ put
\[
      M(x)=\sup_{0<t<1/2}\fint_{B_t(x)}|\grad G|^2 .
\]
This is weak $L^1$ by doubling. At a Lebesgue point of $G$ with $M(x)<\infty$, Poincar\'e and summation over successively halved radii give
\[
   \left\|G(x)-\fint_{B_r(x)}G\right\|\le Cr\sqrt{M(x)}\qquad (r\le1/8).
\]
Indeed each difference of consecutive averages is bounded by the current radius times $C\sqrt{M(x)}$ using the double ball. Thus at a selected radius,
\[
   \|TG(x)T^t-I\|\le 1/4+C r^{1-2\eps}\sqrt{M(x)} .
\]
Take the largest $\rho_j$ at most $c(1+M(x))^{-1/(2-4\eps)}$, for a sufficiently small fixed $c<1/8$. It is at least $\theta$ times this bound. The last matrix error is at most $1/2$, so $b(x)\ge 2^{-5/2}r^{5\eps}$ by taking determinants. Hence
\[
       b^{-4}\le C(1+M)^{10\eps/(1-2\eps)}\in L^1(B_{1/2}(p)),
\]
since the exponent is $5/9$ and the ball has finite measure.

Let $\vartheta=\Upsilon/b$ almost everywhere. After interior localization the $f_i$ are test functions by the Laplacian product rule with test cutoffs. The test form calculus \cite{arXiv-1407.0809} gives $b\in W^{1,2}_{\loc}$ and $\nabla\Upsilon=\dd b\otimes\vartheta$ with the derivative slot first. Indeed the top exterior power has rank one and the contraction with $\vartheta$ is $\dd b$ where $b>0$. For a test five-form $\zeta$ use $F_t=\ip{\Upsilon}{\zeta}/(b+t)$, $t>0$. These bounded Sobolev functions satisfy
\[
     \dd F_t=\frac b{b+t}\ip{\vartheta}{\nabla\zeta}
          +\frac{t}{(b+t)^2}\ip{\vartheta}{\zeta}\,\dd b .
\]
The second term tends to zero in local $L^1$ by domination by $C|\dd b|/b$. The first converges in local $L^2$.

For clarity, multiply by a Lipschitz cutoff compactly supported in $B_{1/2}(p)$ and equal to one on $B_{1/4}(p)$. Extended by zero, the products converge in $L^2$ to a function $F$ and their differentials converge in $L^1$ to an $L^2$ form $A$ by the product rule. Integration by parts against $P_{2s}F$ for fixed $0<s<1$ is legitimate since its gradient is bounded by \eqref{density:eq:heat} and doubling. Thus
\[
  \|\dd P_s F\|_2^2=-\int F\Delta P_{2s}F
        =\int\ip{A}{\dd P_{2s}F}\le\|A\|_2\|\dd P_s F\|_2 .
\]
Here we used the spectral theorem for the heat semigroup. Lower semicontinuity gives $F\in W^{1,2}$. On $B_{1/4}(p)$ locality on $\{b>1/k\}$, using $1/\max(b,1/k)$ and then taking the union, gives
\[
    \dd\ip{\vartheta}{\zeta}=\ip{\vartheta}{\nabla\zeta}\quad\text{almost everywhere}.
\]

\subsubsection{Local parallel tensors}
On the smaller ball use the local unit volume form $\vartheta$ just constructed, reversing it if necessary. Use the normal sign in Section~\ref{five:sec:project} for which the orientation of the horizontal frame agrees with $\vartheta$ (with one fixed order convention for the normal). The sign is a Sobolev coefficient after localization to a determinant threshold. It has zero derivative there since it has values in $\{1,-1\}$. If $h=B=0$, the normal is parallel for the projected connection. Consequently we have a local unit parallel vector $\xi=J\nu$ and a parallel quaternionic triple $\II_1,\II_2,\II_3$ on $\D=\xi^\perp$. We extend each by zero on $\xi$. The first is the restriction of $J$ projected horizontally, the others come from the real and imaginary parts of $\iota_\nu\Omega$ with the signs and constant normalization for the quaternion identities. This follows by taking a unitary frame in $\C^3$ with first real direction $\nu$. On reversing the normal, $\xi,\II_2,\II_3$ reverse sign and $\II_1$ is unchanged. Denote the three two-forms by $\omega_j(X,Y)=\ip{\II_j X}{Y}$ and $\xi\dual$ by $\ell$. We choose the Hodge star convention with volume $\ell\wedge\omega_1^2/2$.

We spell out the Sobolev meaning of these parallelism statements. After a bounded Sobolev cutoff supported above a determinant threshold the tensors have expressions in products of local test differentials with bounded Sobolev coefficients. Their covariant derivatives are the derivative of the cutoff times the tensor by Section~\ref{five:sec:project}. These statements extend to arbitrary compactly supported Lipschitz cutoffs in the ball, with convergence in the norms of the tensor and its covariant derivative. We will also use convergence for exterior derivatives and codifferentials of forms. The following elementary localization explains the extension.

\begin{lemma}\label{five:T6}\label{five:le:patch}
Let $K$ be compact and covered, up to zero capacity, by countably many positivity regions $\{\phi_j>0\}$ of bounded quasi-continuous Sobolev functions $\phi_j\ge0$. Given $\epsilon>0$ there is an open set $O$ of capacity less than $\epsilon$, and a finite subfamily whose sum is bounded below by a positive constant on $K\setminus O$. There is $0\le\zeta\le1$ in $W^{1,2}$ with $\zeta=1$ almost everywhere on $O$ and $\|\zeta\|_{W^{1,2}}^2<2\epsilon$.
\end{lemma}
\begin{proof}
Include the exceptional set in a small open set and enlarge it so that all the functions are continuous on its complement, using a summable capacity budget. Take a finite subcover on the remaining compact set and use the minimum of the sum there. The last assertion follows from the definition of capacity and truncation.
\end{proof}

Apply the lemma to determinant cutoffs on the support of a local cutoff. This is possible by Corollary~\ref{lastdir:co:rank} in the noncollapsed case and the capacity bound on $\Sigma$. Multiply by $1-\zeta$ and use a finite Sobolev partition from the $\phi_j$, dividing by their sum truncated below the positive bound. Thus one may use the local expressions on finitely many frame regions. The errors on removing $1-\zeta$ tend to zero in $L^2$ for the tensors and their derivatives since the tensors are bounded. The same argument gives the product rule for contractions with test gradients, including a term from each differentiated test gradient. The latter error tends to zero by dominated convergence after a subsequence. The Sobolev coefficients on a frame region can in turn be approximated in $W^{1,2}$ and almost everywhere with uniform bound by test functions, using heat regularization and interior cutoffs. For forms use $\dd=\Alt\nabla$ and the negative contraction formula for the codifferential $\delta$ on test forms in a noncollapsed space \cite[Lemma~5.7]{arXiv-2412.19288}. Hence all such localized forms belong to the closure of test forms in the joint graph norms. These arguments apply also when a bounded Sobolev cutoff is used in place of a Lipschitz one, by the product rule. In particular the assertions give closedness and parallelism on the entire smaller ball in this sense. This extension is why mere almost everywhere independence of gradients would not have sufficed for our proof.

\subsection{Regularity from the parallel tensors}\label{five:sec:reg}\label{five:S5}

We isolate the analytic argument to describe its uniformity. In this section let $Z$ be a noncollapsed $\RCD(0,5)$ space. On a ball assume that it has $\xi,\ell,\II_j,\omega_j$ satisfying the above algebra and parallelism in the local Sobolev sense just proved. All operations use the metric to identify one-forms with vectors. A one-form $\alpha$ will be called harmonic here if it belongs locally to the closure in the joint graph norms and
\begin{equation}\label{five:eq:hodge}
     \int\big(\ip{\dd\alpha}{\dd\gamma}
                        +(\delta\alpha)(\delta\gamma)\big)=0
\end{equation}
for compactly supported test one-forms $\gamma$. We may test with forms in the same closure with interior support.

\begin{lemma}\label{five:T7}\label{five:le:hodge}
For a harmonic function $f$ on this ball, the one-forms $\II_j\dd f$ are harmonic. Any harmonic one-form $\beta$ satisfies
\begin{equation}\label{five:eq:cacc}
      \int \zeta^2|\nabla\beta|^2\le C\int|\dd\zeta|^2|\beta|^2
\end{equation}
for interior Lipschitz cutoffs $\zeta$.
\end{lemma}
\begin{proof}
Fix $j$, abbreviate $\II_j=I$, $\omega_j=\omega$, and put $\alpha=I\dd f$, $\phi=\xi f$. These have the asserted local regularity by the product rule. We have $\delta\alpha=0$ by symmetry of $\Hess f$. The following equality follows pointwise by linear algebra.
\begin{equation}\label{five:eq:star}
           *\dd\alpha=-\ell\wedge\dd\alpha-\dd\phi\wedge\omega .
\end{equation}
Indeed on $\D$ the two-form $\dd\alpha$ is the action of the symmetric block of $\Hess f$ on both arguments of $\omega$. Its self-dual part in four dimensions is half the trace of that block times $\omega$, as is seen by diagonalizing the block or decomposing symmetric matrices into their trace and trace-free parts. The trace is $-\xi\phi$ since $\Delta f=\tr\Hess f=0$ and $\xi$ is parallel. The mixed part of $\dd\alpha$ is $\ell\wedge I\dd\phi$. Using $*_4(v\wedge\omega)=Iv$ for horizontal four-plane covectors gives \eqref{five:eq:star}.

The right side equals $\dd(\ell\wedge\alpha-\phi\omega)$ weakly. Its wedge with $\dd\gamma$ therefore integrates to zero. Indeed the parallel unit volume form is locally in the joint graph closure and has zero codifferential. Localize it by a cutoff equal to one near the support of $\gamma$ and use adjointness against $(\ell\wedge\alpha-\phi\omega)\wedge\dd\gamma$, first for the test core and then by graph approximation. This proves \eqref{five:eq:hodge}. The exact form $\dd f$ and the parallel form $\ell$ are harmonic as well.

Finally take $\gamma=\zeta^2\beta$ in \eqref{five:eq:hodge}. The product rules give
\[
       \int |\dd(\zeta\beta)|^2+|\delta(\zeta\beta)|^2
                             = \int|\dd\zeta|^2|\beta|^2 .
\]
Use the integrated one-form Bochner inequality \cite{arXiv-1407.0809}, which bounds the squared norm of the covariant derivative by the left side. This yields \eqref{five:eq:cacc}.
\end{proof}

\begin{proposition}\label{five:T8}\label{five:pr:reg}
There is a dimensional $\delta_*>0$ with the following property. Suppose a radius four ball in $Z$ is at Gromov--Hausdorff distance less than $\delta_*$ from the Euclidean ball of radius four, and the indicated parallel tensors are present on a concentric ball of radius $1/4$. On a fixed smaller ball the metric is smooth and Ricci-flat, with the indicated parallel tensors in the smooth sense. In harmonic charts one has uniform interior estimates for the metric and all derivatives. The conclusion is invariant under rescaling, interpreting the tensors with their unit normalizations in the rescaled metrics.
\end{proposition}

\begin{proof}
Use the harmonic coordinates $f=(f_1,\ldots,f_5)$ of Section~\ref{five:sec:NC} on $B_{1/32}(p)$. Their image is open. By taking $\delta_*$ small we may prescribe the initial Gram and Hessian errors on fixed interior balls and the Euclidean approximation at all smaller scales, as proved there. We first prove a uniform scaled Morrey estimate for $\Hess f$.

Write $G$ for the real gradient Gram matrix. We use the four harmonic errors given by
\[
     \beta_j=\dd f_{j+1}-\II_j\dd f_1\quad (1\le j\le3),
                  \qquad \beta_4=\dd f_5-\ell .
\]
The algebra gives
\begin{equation}\label{five:eq:inject}
                    |\Hess f|^2\le C\sum_l|\nabla\beta_l|^2 .
\end{equation}
Indeed the linear map on five symmetric trace-free matrices on the left, taking them to the indicated derivative errors, has trivial kernel. If $A$ is the first matrix, $\II_j A$ must be symmetric for all $j$. This kills the mixed block with $\xi$ and makes the $\D$ block anticommute with all three quaternionic structures. A matrix anticommuting with the first two commutes with the third, so that block is zero. The zero trace kills the remaining entry and the other four matrices then vanish. The constant is uniform by orthogonal change of basis.

At the initial fixed radius we can arrange that the mean squared Gram error from $I$ and the mean squared errors of the four forms are as small as desired. For the forms, apply one fixed orthogonal transformation to the coordinate functions. To justify this, as the balls tend to Euclidean balls the gradients have Gram matrix tending to $I$ and Hessians tending to zero in interior mean square by the initial harmonic approximation. The contractions of the parallel tensors with these gradients have gradients tending to zero in mean square. Poincar\'e shows they converge to constant tensors in the Euclidean coordinates. These have the stated quaternionic algebra, so take an orthogonal basis with the first four directions in quaternionic order and the fifth equal to $\xi$. We may use the same initial normalization at every center in a sufficiently small fixed ball, by inclusion and doubling. All gradients have a uniform upper bound on the working ball.

We give the improvement step. Use units of the current radius with the functions scaled as lengths. Suppose the gradients are bounded by a fixed large dimensional constant on $B_1$, and let
\[
       b_0^2=\fint_{B_1}\sum_l|\beta_l|^2,\qquad
       e_0^2=\fint_{B_1}|G-I|^2 .
\]
For sufficiently small fixed $\theta>0$, if $b_0,e_0$ and the distance error from the Euclidean ball are small enough, there is a change of the last four rows obtained by adding linear combinations of the five functions with coefficients bounded by $C b_0$, such that the new error $b_1$ on $B_\theta$ satisfies
\begin{equation}\label{five:eq:improve}
                              b_1\le\theta^{3/4} b_0 .
\end{equation}
If $b_0=0$, take the identity change. Otherwise argue by contradiction with the errors tending to zero. By \eqref{five:eq:cacc} and \eqref{five:eq:inject}, $\Hess f$ has interior $L^2$ norm of order $b_0$ in normalized measure. The limits of the functions up to constants are orthonormal linear coordinates. For example they are harmonic with constant gradient norms on the Euclidean ball, so this follows by Bochner. Put $\gamma_l=\beta_l/b_0$. The norms $|\gamma_l|$ have uniform interior $W^{1,2}$ bounds, hence converge strongly in interior $L^2$ along a subsequence. The components against the coordinate gradients also converge strongly in $L^2$. Indeed first truncate each form radially at a fixed norm, so that its components are bounded in $W^{1,2}$ by the product rule. Then remove the truncation using uniform integrability of $|\gamma_l|^2$. The same argument with $G\to I$ recovers squared norms in $L^1$ from these components.

The limiting components are harmonic. For $h$ an interior test function, test \eqref{five:eq:hodge} with $h\,\dd f_a$ and integrate once more to obtain
\[
 \int\ip{\gamma_l}{\dd f_a}\Delta h
       =-2\int\Hess f_a(\nabla h,\gamma_l^\sharp).
\]
Indeed $\delta(\dd h\wedge\dd f_a)+\dd(-\ip{\dd h}{\dd f_a})$ equals
$-(\Delta h)\dd f_a-2\Hess f_a(\nabla h,\cdot)$ by the trace and product rules. Take $h$ to be a smooth compactly supported function of the centered coordinates on a smaller limit ball. A spatial cutoff outside the support has the composition zero on its collar by uniform convergence. The Laplacian converges strongly by the Gram bound and harmonicity. The right hand side tends to zero by Cauchy--Schwarz.

The constant terms at the center of these four limiting forms are bounded and subtracting them gives mean squared error at most $C\theta^2$ on $B_\theta$, by the Euclidean interior estimates. The constant terms are removed upstairs in the sequence by changing rows $2,3,4,5$, respectively, by the corresponding coordinate combinations times $-b_0$. This gives $b_1^2/b_0^2\le C\theta^2+o(1)$, proving \eqref{five:eq:improve} by fixing $\theta$ small first.

For iteration one needs no repeated normalization of the Gram matrix. On $B_{1/2}$ the mean squared oscillation of $G$ about its average is at most $C b_0^2$ by \eqref{five:eq:inject}, \eqref{five:eq:cacc} and Poincar\'e, using an interior ball slightly smaller if necessary. Its average there differs from $I$ by at most $C e_0$. More precisely the change of the averages between any two fixed interior radii is at most $C_\theta b_0$. Use the average on the half ball as the quantity to track. After the row change the new half-ball average (at the next scale) still changes by at most $C_\theta b_0$, and the mean squared oscillation on the whole next ball is at most $C_\theta b_0^2$. The sum of the $b_j$ is bounded by $b_0/(1-\theta^{3/4})$. Choosing the initial errors sufficiently small keeps all the hypotheses of the step in force, including the gradient bound since the products of the row changes and their inverses stay uniformly close to the identity. The estimates hold at every center in the indicated smaller ball. Applying \eqref{five:eq:cacc} and returning to the initial functions gives
\begin{equation}\label{five:eq:morrey}
        \int_{B_r(y)}|\Hess f|^2\,\dd\HHH^5\le C r^{3+3/2}.
\end{equation}
By Poincar\'e and the Campanato estimate, the initial Gram matrix has a $C^{0,3/4}$ representative uniformly close to $I$. The same regularity holds for the components of the parallel tensors evaluated on the gradients. For instance the estimate follows by summing the mean oscillations on dyadic balls and comparing overlapping balls at the size of the distance between two centers.

There is a direct distance estimate. Center $f$ at an interior point $p$, normalize by $G(p)^{-1/2}$, and divide by $1+C r^{3/4}$ to get a map $F$ on $B_{8r}(p)$ with gradient Gram matrix between $(1-\epsilon)I$ and $I$, where $\epsilon=O(r^{3/4})$. It is $1$-Lipschitz on $B=B_{2r}(p)$ by local Sobolev to Lipschitz applied to unit linear combinations. Write $s=\dist(p,\cdot)$. Since $\Delta(|F|^2/2)\ge5(1-\epsilon)$, testing with $(2r-s)_+$ gives
\[
  \int_B |F|\ge5(1-\epsilon)\int_B(2r-s)
                       \ge(1-\epsilon)\int_B s .
\]
The last step uses $\int_B(2r-s)=\int_0^{2r}\HHH^5(B_t(p))\,\dd t\ge 2r\HHH^5(B)/6$ by Bishop--Gromov. If $s-|F|=ar$ at a point of $B_r(p)$, this nonnegative difference is at least $ar/2$ on the ball of radius $ar/4$ there. Volume comparison gives $a^6\le C\epsilon$. Undoing the last division gives the uniform infinitesimal distance formula
\[
 |G(p)^{-1/2}(f(x)-f(p))|=(1+o(1))\,\dist(p,x)
 \quad (x\to p)
\]
and hence uniform local bi-Lipschitz bounds.

This implies equality of lengths with the continuous metric of coefficient matrix $g_{ab}=(G^{-1})_{ab}$ in the coordinates. For example subdivide curves or use metric derivatives, and use the chart homeomorphism on interior balls. The charts contain uniform smaller coordinate balls at interior points by the bi-Lipschitz bound and openness. Hausdorff measure there has the usual Riemannian density for this continuous metric by local linear comparison. Gradients and Sobolev spaces agree with the coordinate versions, by approximation and the infinitesimal distance formula. In particular $g$ and the tensor components belong to $W^{1,2}\cap C^{0,3/4}$. Their derivative energies satisfy \eqref{five:eq:morrey} up to constants in coordinate balls. The metric connection agrees with the Christoffel formula almost everywhere by the gradient-product formula of Section~\ref{five:sec:project} in this basis. Thus the parallel tensors are parallel for the Christoffel symbols in $L^2$.

There is a first order elliptic system for $U=(g,\xi,\II_1,\II_2,\II_3)$. Write $A^i(U)\partial_i U=0$ for the parallelism equations and the harmonic gauge $g^{ij}\Gamma^k_{ij}=0$, which holds weakly and hence almost everywhere. To check injectivity of the symbol, take an orthonormal basis at a point with symbol covector $e^1$. Let $H$ be the symmetric metric variation. For $a>1$ the Christoffel symbol in direction $a$ is the skew map
\[
 Z\longmapsto \tfrac12\big(e^1(Z)H(e_a,\cdot)^\sharp-H(e_a,Z)e_1\big).
\]
In the kernel this map kills $\xi$ and commutes with all three $\II_j$. A nonzero such map has rank at least four since its image in $\D$ is quaternionic. The display has rank at most two. Thus $H_{ab}=0$ for $a,b>1$. The gauge gives $H_{1j}=\delta_{1j}\tr H/2$, so $H=0$. The equations in direction one now kill all remaining variations.

In particular $U$ solves
\[
  \partial_i\big((A^i)^t A^j\partial_j U\big)=0
\]
with $C^{0,3/4}$ coefficients and a uniform Legendre--Hadamard bound by compactness. Set $\alpha=3/4$, $C^{ij}=(A^i)^t A^j$. The interior estimate for divergence systems \cite[(3.24) and Theorem~3.17]{ACMnotes} gives $U\in C^{1,\alpha}$ with zero divergence data. We verify the $H^1_{\rm loc}$ requirement on the data at each further step. If $U\in C^{k,\alpha}$, the equation for $D^{k-1}U$ has $C^{1,\alpha}$ divergence data. Freezing the coefficients on a small ball gives coercivity for zero boundary values by Plancherel. Testing the difference equation against the difference quotient times a squared cutoff yields $D^kU\in H^1_{\rm loc}$. In the differentiated system for $D^kU$ each term of the data has the form $D^j(C^{ab}(U))D^{k+1-j}U$ with $1\le j\le k$. Both factors are locally bounded and in $H^1_{\rm loc}\cap C^{0,\alpha}_{\rm loc}$, so their product is too. The same estimate now gives $U\in C^{k+1,\alpha}_{\rm loc}$.

In the smooth metric, $\xi$ splits off a line locally and the triple gives a parallel holomorphic volume form on the four-plane factor. Hence the metric is Ricci-flat.

\end{proof}

\begin{corollary}\label{five:T9}\label{five:co:zero}
For a limit of essential dimension five with $h=B=0$, conclusions (1)--(3) of Theorem~\ref{five:th:main} hold. The smooth estimates of Proposition~\ref{five:pr:reg} apply uniformly on sufficiently Euclidean balls.
\end{corollary}
\begin{proof}
Use the trace characterization, the splitting and capacity arguments of Section~\ref{five:sec:NC}, and Proposition~\ref{five:pr:reg}. The local geometric statements at points of $\RR_5$ give open smooth neighborhoods there. The horizontal restrictions of the ambient parallel forms are intrinsic to the chosen subsequence of scalar contractions. In oriented charts the complex volume restriction is a constant multiple of $\ell\wedge(\omega_2+\mathrm i\omega_3)$ with a fixed choice of signs, as follows in a unitary basis starting with $\nu$. Both factors change sign under reversal. The horizontal two-form from $J$ is $\omega_1$ and has rank four. Thus the restrictions patch, and the normal and the parallel line have the orientation character of the five-space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{five:th:radial}]
Proposition~\ref{five:pr:radial} and Corollary~\ref{five:co:zero} prove all but the gap. Integrating $\Delta u=5$ against radial cutoffs and using $|\dd u|^2=2u$ gives
\begin{equation}\label{five:eq:fifth}
                       \m(B_r(p))=c_p r^5\qquad(r>0).
\end{equation}
Indeed the radial pushforward measure $\sigma$ satisfies $\int (r\psi'+5\psi)\,\dd\sigma=0$ on positive radii, and there is no atom at the origin. When the pointed space is sufficiently close to Euclidean five-space on a fixed large ball, Proposition~\ref{five:pr:reg} applies at $p$. Its density for $\HHH^5$ is then one. By \eqref{five:eq:fifth} it has maximal volume at all radii, so the space is Euclidean by volume rigidity \cite{DPG}. This proves the gap.
\end{proof}

\subsection{Poles from heat entropy}\label{five:sec:poles}\label{five:S6}

We return to the compact space of Theorem~\ref{five:th:main}, before noncollapse is known. Normalize $\m(X)=1$. We state the facts needed from Section~\ref{ch:density}. Write $w$ for the almost everywhere positive finite five-dimensional density, $W=\log w$, $p_t$ for the heat kernel and $P_t$ for the heat semigroup. Let
\begin{align*}
 f&=-\log p_t(x,\cdot),\qquad \GI=\int p_t(x,\cdot)|\dd f|^2\,\dm,\\
 \mm(t,x)&=\int p_t(x,\cdot) f\,\dm-\tfrac52(1+\log(4\pi t))
                   +t\GI-\tfrac52-2P_t W(x).
\end{align*}
We have $W\in L^2$, $\m(B_r(x))\le C_X r^5$ for every center, and $\mm(t,x)$ is continuous in $x$ at positive time. The function $W_*(x)=-\lim_{t\downarrow0}\mm(t,x)$ is upper semicontinuous, possibly $-\infty$, and agrees with $W$ almost everywhere. For $0<a<b$,
\begin{equation}\label{five:eq:md}
 2\int_a^b t\int p_t(x,\cdot)
  \left(\left|\Hess f-\frac{g}{2t}\right|^2+
                    |\Delta f-\tr\Hess f|^2\right)\,\dm\,\dd t
                   \le\mm(a,x)-\mm(b,x).
\end{equation}

\begin{lemma}\label{five:T10}\label{five:le:pole}
Take points $x_i$ and radii $r_i\downarrow0$ such that for all fixed $0<a<b$ the drop in \eqref{five:eq:md} from $a r_i^2$ to $b r_i^2$ at $x_i$ tends to zero. In any measured limit of these rescalings, the limit point $p$ of $x_i$ satisfies \eqref{five:eq:radial}. This holds even if the essential dimension of the new limit is smaller than five.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{density:radial}, using \eqref{five:eq:md}. In particular the five in the Laplacian comes from the trace before passage to the limit.

\end{proof}

We record two elementary dimension observations. Limits of these rescalings have essential dimension at most five. Indeed, approaching a regular point of a higher-dimensional limit by rescalings would give more than five functions with almost orthonormal gradients in mean square on a ball of $X$. Use harmonic approximation and convergence of Gram matrices \cite[Corollary~4.12 and Theorem~4.4]{arXiv-1703.04939}, contradicting the almost everywhere rank bound. The same argument shows that spaces of dimension at most four cannot converge to Euclidean five-space. All iterated limits in this argument are limits of closed smooth six-manifolds of the specified type by diagonalization.

At every point with $W_*>-\infty$ the hypothesis of Lemma~\ref{five:le:pole} holds along every sequence of radii. Thus if one tangent is Euclidean five-space, all are. Indeed any other tangents approaching Euclidean five-space have dimension five and are excluded by the gap in Theorem~\ref{five:th:radial}. The set of normalized tangents is compact and connected, as the nested intersection of the closures of connected tails of the continuous rescaling path. We use pointed measured convergence and normalization by unit ball mass. Sphere boundaries have measure zero by volume comparison.

\begin{proposition}\label{five:T11}\label{five:pr:polar}
The set $\{W_*>-\infty\}\setminus\RR_5$ has Hausdorff dimension at most two and has zero $W^{1,2}$ capacity.
\end{proposition}
\begin{proof}
By the preceding observation no point of this set has any Euclidean five-dimensional tangent. Exhaust the set by countably many pieces on which at all sufficiently small radii the rescalings stay a fixed distance from Euclidean five-space. The pieces can be chosen compact. Impose $W_*\ge -j$ and a distance at least $1/j$ at every scale below $1/j$, using upper semicontinuity and the continuity of rescalings. If the assertion on dimension fails, choose an exponent $s>2$ strictly below the dimension of one such piece. By Frostman's lemma take a finite nonzero measure $\lambda$ carried by it with $\lambda(B_r)\le C r^s$. By Egorov and restriction to a compact subset of positive measure, we can assume $\mm(t,x)$ converges uniformly to its finite limit there. It suffices to use a sequence of times decreasing to zero by monotonicity.

Choose $r_i\downarrow0$ and $x_i$ in the compact set so that
\[
         \lambda(B_r(y))\le 2(r/r_i)^s\lambda(B_{r_i}(x_i))
                   \quad(0<r\le r_i)
\]
for centers $y$ in the set. Indeed take approximate maxima of the mass divided by radius to the power $s$ among balls with radii below a vanishing bound. Restrict to the closed radius $r_i$ ball and divide by the mass of the open ball. The rescaled measures have bounded mass by a finite covering by half-radius balls and doubling of the underlying metric. A subsequential weak limit in the rescaled unit ball has mass at least one and satisfies a bound $C' r^s$ on small balls. Its support has dimension at least $s$.

By uniform convergence and Lemma~\ref{five:le:pole}, every point of this support and the base point are poles in the same limit $Y$. The space stays away from Euclidean five-space. For poles $p,q$ write $u_p=\dist(p,\cdot)^2/2$. The gradient of $u_p-u_q$ is parallel in the sense that its Hessian vanishes. It is harmonic and the squared gradient is constant by the product rule. Its value is $\dist(p,q)^2$, by approaching $q$ and using $|\dd u_p|=\dist(p,\cdot)$ almost everywhere. All pairwise inner products for these differences are likewise constant. Thus the poles embed isometrically into a Euclidean vector space of dimension at most the tangent module rank, by sending each to the gradient difference from one fixed pole and using the constant scalar products. One may first use a countable dense subset. If this span has dimension at least three, Lemma~\ref{five:le:flat} and the volume formula \eqref{five:eq:fifth} give Euclidean five-space. Here the radial test giving that formula needs only $\Delta u_p=5$ and $|\dd u_p|^2=2u_p$, regardless of the new rank, as in Proposition~\ref{density:radial}. This is impossible. A span of dimension at most two contradicts the dimension of the support. This proves the dimension assertion. Since $\m(B_r)\le C_X r^5$, the same cutoff argument as in Section~\ref{five:sec:NC} gives zero capacity.
\end{proof}

\subsection{Renormalization and global integration}\label{five:sec:global}\label{five:S7}

\begin{lemma}\label{five:T12}\label{five:le:chain}
If $\sigma$ is bounded and Sobolev with $\sigma h\in L^2$, then for every bounded $C^1$ function $\chi$ with bounded derivative,
\begin{equation}\label{five:eq:chain}
   \sigma\chi(W)\in W^{1,2},\qquad
   \dd(\sigma\chi(W))=\chi(W)\dd\sigma+\sigma\chi'(W)h\dual .
\end{equation}
\end{lemma}
\begin{proof}
Apply the multiplier rule in Section~\ref{density:direction} to $Z=\sigma h\dual$ using \eqref{five:eq:Hess}. In particular this works when $\sigma$ vanishes outside a fixed frame margin.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{five:th:main}]
Fix $k>0$. Let $\chi$ be a smooth nondecreasing function, zero up to $-k-1$, one from $-k$ on, with values in $[0,1]$. The set
\[
                         K=\{W_*\ge-k-1\}
\]
is compact. By Proposition~\ref{five:pr:polar} and Corollary~\ref{lastdir:co:rank} it is covered quasi-everywhere by the determinant regions. Apply Lemma~\ref{five:le:patch} to bounded Sobolev cutoffs supported above determinant thresholds and use $\zeta$ from that lemma. Normalize the finite subfamily to functions $\sigma_j$ with $\sum_j\sigma_j^2=1$ on $K\setminus O$ and at most one elsewhere. For example divide by the square root of the sum of squares truncated below a small positive constant. Put $\lambda=1-\zeta$.

Apply Proposition~\ref{five:pr:div} to $\eta_j=\sigma_j\lambda\chi(W)$ and sum. These functions are allowed by Lemma~\ref{five:le:chain}. The derivatives of the normalization cancel where $\lambda\chi(W)$ is nonzero, by locality. We use $W=W_*$ almost everywhere. The derivatives of $\chi$ give the nonpositive term $-2\lambda^2\chi\chi'|h|^2$. Writing $A=|R|^2+2|h_0|^2\ge|h|^2$, we obtain
\[
   \int\lambda^2\chi(W)^2 A\,\dm
     \le -2\int\lambda\chi(W)^2\ip{\dd\lambda}{h}\,\dm
     \le \tfrac12\int\lambda^2\chi(W)^2 A\,\dm
                                 +2\int|\dd\zeta|^2\,\dm .
\]
All integrands with $\chi(W)\lambda$ are supported up to null sets in the selected finite union, so there is no global integrability assumption here. Let the capacity budget tend to zero, using an almost everywhere converging subsequence and Fatou. Then $A=0$ almost everywhere on $\{W\ge-k\}$. Let $k\to\infty$. Since $W$ is finite almost everywhere, $h=0$, $R=0$ and hence $B=0$. Corollary~\ref{five:co:zero} proves the theorem.
\end{proof}
\par\endgroup

\section{A three-class from a five-dimensional limit}\label{ch:fivep}

\begingroup
\newcommand{\HHaus}{\mathcal H}

\subsection{The third Hodge minimum}\label{fivep:S1}

Let $(M_i,g_i)$ be closed connected Ricci-flat K\"ahler threefolds carrying unit parallel complex volume forms. Write $L_i=\diam(M_i,g_i)$, $V_i=\vol(M_i,g_i)$ and
\[
         \lambda_3(g_i)=\min\big\{\|\alpha\|_{L^2(g_i)}:
       \alpha\ne0\text{ harmonic},\
       [\alpha]\in\operatorname{im}\big(H^3(M_i,\Z)\to H^3(M_i,\R)\big)
                      \big\},
\]
with the empty minimum equal to infinity. We normalize measures to probability. The metric in diameter units is $h_i=L_i^{-2}g_i$.

\begin{theorem}\label{fivep:T1}\label{fivep:th:main}
Suppose $(M_i,h_i)$ have a measured Gromov--Hausdorff limit $X$ of essential dimension five. Then for all sufficiently large $i$ there exist closed real three-forms on $M_i$ representing nonzero integral classes in real cohomology, with norms pointwise bounded in $h_i$ by a constant independent of $i$. In particular
\begin{equation}\label{fivep:eq:final}
                         \lambda_3(g_i)\le C V_i^{1/2} L_i^{-3}.
\end{equation}
\end{theorem}

By \eqref{fivep:eq:final}, for fixed volume a positive lower bound for the ordinary third Hodge minimum excludes this dimension when $L_i\to\infty$.

Work under the hypotheses of Theorem~\ref{fivep:th:main}. We use Theorem~\ref{five:T1}, Lemma~\ref{five:T5}, Proposition~\ref{five:T8} and the proof of Corollary~\ref{five:T9}. To specify the inputs, $X$ is a noncollapsed $\RCD(0,5)$ space after changing the normalization of its measure. Use $m=\HHaus^5$ with Euclidean normalization and $U=\RR_5(X)$ for the points with only Euclidean tangents. The set $U$ is smooth, open, Ricci-flat and has full measure. On $U$ there is a parallel two-form $\omega$ of rank four obtained by horizontal restriction of the limiting K\"ahler form. At each point the tangent five-space is the hyperplane perpendicular to a unit vector $\nu$ in a six-space with $\SU(3)$ structure. The line of $\nu$ is parallel with sign character given by the orientation character of $U$. There is a local parallel unit vector $\xi=J\nu$. Its orthogonal complement has the local parallel hyperk\"ahler triple given by that structure, the first form being $\omega$. The other two and $\xi$ change sign with $\nu$. The following two uniform facts are important.
\begin{enumerate}
\item On sufficiently Euclidean balls there are smooth interior harmonic charts with all metric estimates in the rescaled units. The proof of Proposition~\ref{five:T8} applies to any noncollapsed $\RCD(0,5)$ ball carrying the same parallel tensors locally in the indicated Sobolev sense. On $X$ the conclusion applies with no additional assumption on the ball beyond Euclidean approximation.
\item Any pointed iterated limit of the original manifolds with a splitting by three lines is a flat translation quotient by Lemma~\ref{five:T5}. In particular a metric measure cone with this splitting and fifth-power volume growth is Euclidean.
\end{enumerate}
We will obtain all the needed charts on the completed orientation cover by translating charts from the base.

\subsection{Blowups and the size of the singular set}\label{fivep:sec:blow}\label{fivep:S2}

We use the standard volume convergence, Bishop comparison, stratification and volume cone rigidity for noncollapsed $\RCD$ spaces \cite{DPG,arXiv-1512.03113}. For $S=X\setminus U$ one has $\dim_{\mathrm H}S\le2$. At small radii $m(B_r(x))$ is between $v r^5$ and $\omega_5 r^5$ for some $v>0$, where $\omega_5$ is the Euclidean unit ball volume. The lower bound follows by comparison with a ball containing $X$. A blowup with radii tending to zero and possibly varying centers is noncollapsed of dimension five, with the same volume bounds in the limit. It is a diagonal limit of the original type. A regular point in the blowup has arbitrarily Euclidean balls, hence convergence from $X$ is smooth locally there by the uniform estimates, after choice of harmonic charts. Indeed smooth compactness of the coefficients on a smaller chart yields its limit metric, and the distances identify that chart with an open subset of the pointed limit. Such charts also imply smooth convergence on compact subsets of the regular set in the usual local manifold sense. One can pass from finitely many converging charts to embeddings on smaller subsets by embedding with cutoff coordinate functions and projecting the resulting nearby graphs in a tubular neighborhood. The chart transitions have uniform interior derivative bounds since they are isometries between the controlled metrics. The parallel tensors converge locally after subselection, in the case of signed tensors with a local orientation choice. Limits of singular points stay singular. The same statements hold on iterated blowups. Three-line splitting and the noncollapsed stratification theorem again give a singular set of Hausdorff dimension at most two.

The intrinsic distance on $U$ agrees with that of $X$, and likewise on the regular parts of these blowups. Indeed almost every pair of endpoints can be joined in the regular part by a minimizing geodesic \cite[Theorem~6.5]{arXiv-2009.07956}. Approximate given regular endpoints and add short connections in their smooth charts.

\paragraph{The first singular hit.}
We give the common avoidance argument for the next two lemmas. Consider a random smooth family of trajectories $x(s,t)$, $0\le s\le1$, $0\le t\le T$, in the smooth part of a proper completion. Up to the first stop anywhere in the family, assume both parameter speeds are uniformly bounded. Start in a fixed compact subset of the smooth part. Use a flow with open domain of existence, stopping only upon reaching the closed singular set. Suppose at fixed $(s,t)$ the law on the surviving domain has mass at most $Cr^5$ on any radius $r$ ball centered on the singular set, which has zero $\HHaus^3$ measure.

Almost surely no trajectory stops. Otherwise take the earliest stop $\tau\le T$ at some $s_0$. It is attained by compactness and lower semicontinuity of lifetime. It is bounded away from zero by the initial separation. Cover the reachable singular set by balls of arbitrarily small radii $r_j$ with $\sum r_j^3$ arbitrarily small. If the hit lies in the $j$-th ball, for $|s-s_0|<a r_j$ and $\tau-a r_j<t<\tau$ all points are in the doubled ball, for fixed small $a>0$. Both speed bounds apply since the whole family is still defined. The area of this parameter region is at least $a^2r_j^2$, even at an endpoint. By Fubini the expected area of all surviving parameters mapping into the doubled ball is at most $C_T r_j^5$. The probability of any stop is therefore at most $C'\sum r_j^3$.

\subsection{Flat quotient cones}\label{fivep:sec:cones}\label{fivep:S3}

Suppose $Y$ is one of the blowups with a volume cone vertex $o$, at all positive radii. Write $Y^*$ for its smooth regular part. On $Y^*$ the function $u_o=\dist(o,\cdot)^2/2$ satisfies $\Delta u_o=5$ by equality in Laplacian comparison \cite[Proposition~3.7]{arXiv-1512.03113} on arbitrarily large balls. Thus $u_o$ is smooth with $\Hess u_o=g$ by Bochner and $|\dd u_o|^2=2u_o$. Consequently the curvature annihilates the radial vector $\grad u_o$ and the parallel line. These vectors are independent on a dense open subset. Otherwise on a nonempty open set the derivative of the radial vector would take values in the parallel line, contrary to $\Hess u_o=g$. There remain only three dimensions, and a curvature tensor in three dimensions with zero Ricci contraction vanishes. By continuity $Y^*$ is flat.

\begin{lemma}\label{fivep:T2}\label{fivep:le:quot}
The cone $Y$ is isometric to $\R^5/G$ with $G$ finite orthogonal fixing the chosen origin. In suitable coordinates $(s,w)\in\R\oplus\C^2$ each $g\in G$ has the form
\begin{equation}\label{fivep:eq:G}
          (s,w)\longmapsto (\epsilon_g s,A_g w),
     \qquad A_g\in\mathrm U(2),\quad \det_\C A_g=\epsilon_g=\pm1.
\end{equation}
The subgroup $G^+$ preserving orientation acts freely on the unit sphere in $\C^2$, apart from the identity.
\end{lemma}
\begin{proof}
Sample $p$ by volume in a relatively compact smooth ball, and independently given $p$ sample $v_0,v_1$ uniformly in the radius $D$ ball of $T_pY^*$, $D$ a positive integer. Use the geodesics with initial velocities $(1-s)v_0+sv_1$ up to time one. At fixed $s$ the initial phase density is bounded since one coefficient is at least $1/2$. Liouville preservation on the smooth domain and the speed bound $D$ give the required ball estimate after integration in velocity. Flatness gives variation speed $t|v_1-v_0|\le2D$ by the Jacobi equation. Thus by the first-hit argument and Fubini we can fix $p$ such that almost every pair in $T_pY^*=\R^5$ has its whole segment in the domain of $\exp_p$, taking all $D$.

This open domain is dense and has Euclidean intrinsic distance. Indeed perturb both endpoints inside small interior balls and use a surviving segment. This works also within every ball and for the intersection of the domain with any Euclidean motion of itself, since each segment exclusion is null in the endpoint pair. The exponential is locally isometric by flatness, so extends to a one-Lipschitz map $P:\R^5\to Y$.

It is a local isometry wherever its value is regular. In fact on a small ball mapping into a flat chart the map on the surviving vectors is a single Euclidean motion in that chart by connectedness, and it extends by continuity. Every finite piecewise smooth path in $Y^*$ lifts starting at any preimage, since the local isometric lift has a limit at a finite endpoint and the image there is regular. Thus all regular values occur.

Two preimages of a regular value are related by a Euclidean motion $g$ with $P g=P$. First obtain the motion on a small ball. Equality extends on the common surviving domain by connectedness and local isometric continuation, then everywhere by density. The group of such motions is closed and discrete by local injectivity near any preimage of a regular point, and acts properly. The quotient distance on regular values coincides with the given distance by path lifting and the length approximation from Section~\ref{fivep:sec:blow}. The quotient is complete and the regular values are dense, so it gives all of $Y$.

The function $u_o\circ P$ has Euclidean Hessian $I$ on the connected surviving domain. It is therefore a single quadratic with that Hessian on all of $\R^5$ by continuity. All group elements fix its unique minimum, which projects to $o$. By properness the group is finite.

Finally lift the parallel tensors on the regular set. The preimage of this set is connected since it contains the dense connected domain of the exponential. The parallel line is a constant line, say the real coordinate $s$, and the horizontal two-form gives a constant complex structure on its orthogonal complement. The unit complex two-form on this complement, obtained by choosing the normal sign, transforms by the same sign as the line. This gives \eqref{fivep:eq:G}. In particular $G^+$ acts through $\SU(2)$ on the four-plane. A nonidentity element of $\SU(2)$ has no nonzero fixed vector. This proves the last assertion.
\end{proof}

\subsection{Lifting the geometry by the parallel flow}\label{fivep:S4}

Let $Z$ be the completion, for the intrinsic length metric, of a connected component $U'$ of the orientation cover of $U$. If $U$ is orientable we simply take one copy and $Z=X$. Otherwise there is an involution $\iota$ on $Z$ interchanging the two orientations. Write $\pi:Z\to X$ for the projection. In the latter case
\begin{equation}\label{fivep:eq:distquot}
    d_X(\pi x,\pi y)=\min\{d_Z(x,y),d_Z(x,\iota y)\}.
\end{equation}
It follows first on $U'$ from length approximation on $U$ and path lifting. The preimage of a ball about a regular point is covered by the two balls of the same radius about its lifts, up to an arbitrarily small enlargement. This gives total boundedness and proves the assertions on completion, including surjectivity. The completion is a compact geodesic space. Points above $U$ still have ordinary covering neighborhoods. Use the measure $m'$ given by smooth volume on $U'$ and zero on $S'=\pi^{-1}S$. The measure of a ball is between the measure of its projected ball and twice this measure, by \eqref{fivep:eq:distquot} and symmetry. Thus $Z$ is Ahlfors five-regular at bounded scales. Each ball covering $S$ lifts into at most two balls of the same radius. Thus $\dim_{\mathrm H} S'\le 2$ and $m'=\HHaus^5$.

\begin{lemma}\label{fivep:T3}\label{fivep:le:flow}
The signed unit parallel field $\xi$ on $U'$ generates a one-parameter group $\Phi_t$ of isometries of $Z$, of speed at most one, agreeing with the smooth flow where it exists in $U'$. In the double cover case $\iota\Phi_t=\Phi_{-t}\iota$.
\end{lemma}
\begin{proof}
In a relatively compact smooth chart use a convex coordinate ball with closure in the chart. Start the flow on the coordinate segment between two independent uniform points there. At every segment parameter the initial density is bounded as in Lemma~\ref{fivep:le:quot}. Since the smooth flow is locally isometric, this gives the same ball estimate and a uniform bound on variation speed. Apply the first-hit argument to both directions and all integer time bounds. Almost every such segment consists entirely of complete trajectories.

The complete initial points form a dense invariant set of full measure by a countable cover. Paths between two of them can be approximated in length by coordinate polygons. Perturb the vertices independently in arbitrarily small neighborhoods inside the participating charts, including the endpoints. Almost surely all edges now consist of complete trajectories, so their lengths are preserved. Let the perturbations tend to zero using smooth dependence at the original complete endpoints for each fixed time. This gives distance nonincrease, hence equality by the inverse. Extension by continuity gives the group on $Z$ with the same speed bound and reversal identity. On any open smooth flow domain the two flows agree by density.

\end{proof}

For $r_i\downarrow0$ take pointed limits at $z\in Z$ and $\pi z\in X$ in units of $r_i$, using the covering bounds. Write $P:Y\to C=\R^5/G$ for the limiting projection. It is onto by \eqref{fivep:eq:distquot}. The same formula holds on $Y$ with the limiting involution if $\iota z=z$. Otherwise $P$ is an isometry since the other lift separates to infinity, or we started with one copy. Over the regular part of $C$ the projection is locally isometric with smooth convergence. Indeed contractible smooth charts there persist in the base, and a path exiting such a chart costs a definite length in a smaller chart. There is no mass over the singular part by the projected volume bound. The flows $\Phi_{r_i t}$ converge after extraction to a group $F_t$ of isometries on $Y$ by the speed bound. They agree with the lifted parallel flow as long as its projection stays regular. The limiting involution, when present, reverses this flow.

\begin{proposition}\label{fivep:T4}\label{fivep:pr:lift}
Every such pointed limit on $Z$ is isometric to $\R^5/G^+$ with its natural volume, and the limiting flow translates the real coordinate. In particular the singular set of a non-Euclidean tangent of $Z$ is exactly its real axis.
\end{proposition}
\begin{proof}
Work first over the dense set of $[s,w]$ for which $w$ is fixed by no nonidentity $A_g$. Its preimage is dense by the quotient formula. Through each such $x$ the entire trajectory stays over regular points and
\[
                 P F_t x=[s_x+\epsilon_x t,w_x],\qquad \epsilon_x=\pm1,
\]
by smooth convergence along each finite segment. When $G=G^+$ the signs must all agree, since opposite signs would give projected distances diverging under simultaneous translation. Reverse the common axis if necessary. When $G\ne G^+$ choose representatives with positive sign, uniquely modulo $G^+$.

For any two of these points we have for all sufficiently large $t$
\[
 d_Y(x,y)=d_C(P F_t x,P F_t y)
          =d_{\R^5/G^+}([s_x,w_x],[s_y,w_y]).
\]
Indeed in the first equality the other candidate distance in the quotient, when present, is
\[
 d_Y(F_t x,\iota F_t y)=d_Y(F_{2t}x,\iota y)
                 \ge d_C(P F_{2t}x,Py)\longrightarrow\infty .
\]
In the second, every sign-reversing element costs at least $|2t+s_x+s_y|$.

This isometry of dense subsets extends by completeness. To see density in the target, the image on this open set is relatively closed by completeness and continuity of projection. It is open by the smooth local isometries. The target region is connected since we removed finitely many real subspaces of codimension at least two before quotienting. The flow becomes translation, and volume agrees on the regular lifts. The assertion on the axis follows from Lemma~\ref{fivep:le:quot}.

\end{proof}

\subsection{Smooth charts by translation}\label{fivep:sec:cover}\label{fivep:S5}
Define the invariant open set
\[
                 Z^*=\bigcup_{t\in\R}\Phi_t(U'),\qquad T=Z\setminus Z^* .
\]
\begin{proposition}\label{fivep:T5}\label{fivep:pr:RCD}
The metric is smooth on $Z^*$, the flow is generated there by a parallel unit field, and bounded parallel tensors on $U'$ extend to parallel tensors on $Z^*$. Every tangent at $q\in T$ is of the form $\R\times(\R^4/H)$ with $1\ne H\subset\SU(2)$ finite and free on $S^3$. The convergence to the tangent is smooth on compact sets off its axis, with the fields, and the images of these sets have neighborhoods in $Z^*$.
\end{proposition}
\begin{proof}
Translated Riemannian charts are compatible since their changes are local isometries. In a translated chart the flow for small times is conjugate by the translation to the original smooth flow, by the group law. For a bounded parallel tensor on $U'$ use the weak parallel equation in any new chart. An interior compact part of $S'$ has covers by finitely many balls with $\sum_j r_j^3$ arbitrarily small. The maximum of their linear cutoffs in doubled balls costs $O(\sum_j r_j^4)$ in gradient $L^1$ and tends to zero in $L^1$. Thus the equation holds distributionally in the whole chart. It gives all local weak derivatives successively from smooth connection coefficients, hence smoothness. Uniqueness follows by density.

Now take a tangent from Proposition~\ref{fivep:pr:lift}, writing $H=G^+$. In this model a point $y=[s,w]$ with $w\ne0$ can be translated into the lift of $C^*$. Indeed choose any $\tau$ with $s+\tau\ne0$. A sign-reversing element cannot fix $(s+\tau,w)$, and an element of $H$ fixing $w\ne0$ is the identity. When $H$ is trivial the same holds even for $w=0$.

For any points $y_i$ converging in the rescaled spaces to $y$, the points $\Phi_{r_i\tau} y_i$ converge to the indicated translate. A small ball there projects into a contractible smooth chart of $C^*$ with a larger collar. Smooth convergence on the base and ordinary lifting give uniformly controlled smooth balls about $\Phi_{r_i\tau} y_i$ inside $U'$ in rescaled units. Translate these balls back. They now lie in $Z^*$ and converge smoothly around $y$ with the same estimates. Their identifications agree with metric convergence because the rescaled flows converge to translation. The parallel fields converge in every derivative after choosing the sign fixed by the flow. Finitely many smaller charts and the embedding argument of Section~\ref{fivep:sec:blow} give the compact-set assertion.

If $H$ were trivial one could take $y_i=q$ and $y$ the vertex. This would give $q\in Z^*$, a contradiction.
\end{proof}

\subsection{A nonzero period on the ordinary orientation cover}\label{fivep:S6}
Write $\ell=\xi^\flat$ on $Z^*$. We construct a primitive only for a form containing this parallel factor.

\begin{lemma}\label{fivep:band}
If $T\ne\varnothing$, it is a finite union of disjoint circular orbits. If $\beta$ is a parallel two-form on $Z^*$, for every sufficiently small $r$ there is a smooth primitive $D_r$ of $\ell\wedge\beta$ on
\[
                 r<\rho<2r,\qquad \rho=\dist_Z(\cdot,T),
                 \qquad |D_r|\le C_\beta r .
\]
\end{lemma}
\begin{proof}
At $q\in T$, $d_Z(q,\Phi_t q)/|t|\to1$ by the tangent with flow in Proposition~\ref{fivep:pr:lift}. Thus the local orbit is bi-Lipschitz in time. It is open in $T$. Otherwise take points of $T$ converging to $q$ off a small closed orbit segment, and translate nearest points of this segment back to $q$. The minimizing times tend to zero. Rescale by the minimum distances. We obtain in a tangent a singular point at distance one from the origin minimizing its distance to the limiting axis at the origin. It must lie on that axis by Proposition~\ref{fivep:pr:RCD}, a contradiction. Thus each orbit is open in $T$ and closed there. By compactness there are finitely many and they are circles, since the local orbit parametrizations are homeomorphisms onto relative neighborhoods.

At a fixed point of each circle, rescale by $r^{-1}$ along any sequence $r\downarrow0$. After extraction the orbit times $rt$ give the limiting axis with coordinate $t$. Every bounded sequence from $T$ limits along subsequences into that axis by Proposition~\ref{fivep:pr:RCD}. Thus $\rho/r$ tends to distance $s$ to the axis. Work in a smooth product chart given by that proposition on a neighborhood of
\[
                [-6,6]\times[1/2,3]\times S^3/H
\]
in coordinates $(t,s,w)$. Its interior covers the portion of the band within $3r$ of the chosen point, for all sufficiently small $r$ along the subsequence. The first and second real cohomologies of this product vanish by the finite cover. Thus $\ell/r=\dd t_j$ with $t_j\to t$ smoothly after adjusting a constant. There is also $\dd A_j=\beta$ with $|A_j|\le C_\beta r$ in the original units. Indeed the pullback of $\beta$ is $O(r^2)$ in smooth norms by parallelism. Take a Hodge primitive on one fixed middle link and use the homotopy formula in the two interval variables.

By flow translations we have these charts at every point of the circle, with uniform bounds. Take a finite $r$-net of centers on $T$. On the band use smooth nonnegative cutoffs of $t_j$, one for $|t_j|\le 4$ and zero for $|t_j|\ge 5$. Extension by zero is smooth there since the $s$-faces miss the band. The cutoffs cover by the $3r$ inclusion. Normalizing by their sum gives a partition $\lambda_j$ with $\dd\lambda_j\wedge\ell=0$. Hence
\[
          D_r=-\sum_j\lambda_j\,\ell\wedge A_j,\qquad
          \dd D_r=\ell\wedge\beta,\qquad |D_r|\le C_\beta r .
\]
This proves the uniform assertion since any contrary sequence admits such a subsequence.

\end{proof}

Use the orientation on $U'$ and denote the lift of the horizontal real part of the complex volume form by $\Psi$. Write $\beta=*\Psi$. In a unitary frame, $\Psi$ is the product of $\ell=\xi^\flat$ with one of the two other hyperk\"ahler forms, up to sign. Consequently $\beta$ has rank four, and
\[
                       *\beta=\pm\ell\wedge\beta .
\]
All these tensors extend as parallel tensors on $Z^*$ by Proposition~\ref{fivep:pr:RCD}, including the volume giving the star.

\begin{proposition}\label{fivep:pair}
Let $B$ be a parallel two-form on $U'$ with $\ip{B}{\beta}>0$. Then $[B]\ne0$ in $H^2(U',\R)$.
\end{proposition}
\begin{proof}
Extend $B$ to $Z^*$. If it is exact on $U'$, it is exact on $Z^*$. Indeed every finite smooth two-cycle in $Z^*$ can be moved into $U'$ by a small isotopy. The removed set has Hausdorff dimension at most two. To see the avoidance, use small compositions of compactly supported smooth flows whose parameter derivatives span on a neighborhood of the cycle. For each simplex the map from parameters and the simplex to the manifold is a submersion there. The preimage of the removed set has dimension at most the parameter dimension minus one, by local product charts. Its projection has measure zero. Thus all periods vanish and the assertion follows by de Rham's theorem.

Yet $*\beta$ is an $L^2$ limit of compactly supported closed three-forms on $Z^*$. This is immediate when $T$ is empty. Otherwise take $\dd D_r=*\beta$ on the band by Lemma~\ref{fivep:band}, adjusting the sign. Choose a smooth cutoff $\chi$ rising from zero to one inside the band, constant near its ends and with $|\dd\chi|\le C/r$, by smooth approximation of a distance cutoff. Then
\[
                  \chi\,{*}\beta+\dd\chi\wedge D_r
\]
is closed and uniformly bounded. It equals $*\beta$ outside $N_{2r}T$, whose volume tends to zero. Exactness of $B$ would force its wedge integral against each such form to vanish, contradicting the strictly positive limit.

\end{proof}

\subsection{Testing with compact supports}\label{fivep:S7}
Let $V$ be an open smooth Riemannian five-dimensional region of a measured limit of the closed threefolds, with its distances locally induced by the metric and its measure a positive constant multiple of smooth volume. Assume the horizontal real part of the complex volume form on $V$ is smooth. We work on the subsequence defining this restriction. This formulation also permits bounded supports on an unwrapped cylinder.

\begin{lemma}\label{fivep:compacttransfer}
Suppose $*\Psi$ has nonzero ordinary real cohomology class on one oriented copy of $V$ or its connected orientation cover, where $\Psi$ is the lift of the horizontal real part of the complex volume form. Then a compactly supported smooth closed three-form on $V$ with integral compactly supported class has nonzero integral inner product with that real part. It gives closed integral three-classes on the approximating manifolds, nonzero in real cohomology, with representatives supported in a fixed ball in the chosen units and of uniformly bounded norm there.
\end{lemma}
\begin{proof}
On the oriented cover choose an integral two-cycle with nonzero period, by the universal coefficient theorem. The dual compactly supported three-class is integral by Poincar\'e duality \cite[Theorem~3.35]{Hatcher}. Represent its real image by a smooth compactly supported form. Its integral inner product with $\Psi$ is the given period up to sign. Sum over the sheets to get a form $\theta$ downstairs, using just one oriented copy in the orientable case. This preserves the integral of the inner product against the unlifted form and gives an integral class by the cochain transfer, which sums the lifts of each test simplex. The cover is finite.

We give the pullback details as there is no assumed fibration by smooth manifolds. Enlarge the support to a compact set $D\subset V$ so that the relative real class of $\theta$ in $H^3(V,V\setminus D)$ is integral. This is possible by the direct limit definition of compact supports. Take a relatively compact smooth neighborhood of $D$ and embed a larger neighborhood of its closure in Euclidean space. Cut off the coordinate functions outside a still larger regular region. They are Lipschitz for the ambient distance, by compactness and smooth inner charts. Use uniformly Lipschitz smooth lifts converging uniformly and strongly in gradient on a fixed region of the approximants as in Section~\ref{sweep:sec:limit}. This elementary approximation uses heat regularization only.

On the regions corresponding to the chosen neighborhood, compose the lifted maps with a smooth tubular projection and the inverse embedding. This gives smooth maps into $V$ with uniform gradient bounds, converging to the identity in the common realization. More precisely take open neighborhoods of the approximating points of $D$ with an exterior collar whose limit points stay in the coordinate region and miss $D$. Such neighborhoods may be defined by a small fixed distance to $D$ in that realization. For large indices the preimages of $D$ are compact in the interiors. The pulled-back forms extend by zero, representing integral classes by pullback on pairs followed by excision and forgetting supports.

The pairings converge to the nonzero integral on the limit, using the volume normalization of measured convergence. Indeed write the pullback by the tubular projection in Euclidean coordinates. Its coefficients converge uniformly and one has convergence of the bounded contractions of the three differentials with the parallel form by the strong gradient approximation and Section~\ref{sweep:sec:limit}. A continuous cutoff inside the outer collar can be used for integration. Since the complex volume forms are parallel, an exact three-form would pair to zero. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fivep:th:main}]
Take $B=\beta$ in Proposition~\ref{fivep:pair}. Lemma~\ref{fivep:compacttransfer} applies to $V=U$. The norm in original units gains the factor $L_i^{-3}$, and orthogonal harmonic projection does not increase the ordinary $L^2$ norm. The uniform bound follows by contradiction on any subsequence with the infimum of representative norms tending to infinity, making the tensor selections on a further subsequence.
\end{proof}
\par\endgroup

\section{Local period tests and a five-dimensional cylinder}\label{ch:cyl}

\begingroup
\newcommand{\dual}{^{\flat}}

\subsection{The period bound}\label{cyl:S1}
Let $(M_i,g_i)$ be closed connected Ricci-flat K\"ahler threefolds with parallel complex volume forms, normalized in unitary frames. Take $s_i>0$ and set
\[
 h_i=s_i^{-2}g_i,\qquad
 B_i=\vol_{g_i} B_{s_i}(p_i),\qquad
 \m_i=B_i^{-1}\dvol_{g_i}.
\]
Assume pointed measured Gromov--Hausdorff convergence
\begin{equation}\label{cyl:eq:cyl}
 (M_i,h_i,\m_i,p_i)\longrightarrow
              (\R\times K,\dd r\,\dd\nu,(0,q)),
\end{equation}
where $K$ is compact. Let $\lambda_{j,i}$ denote the least harmonic $L^2(g_i)$ norm among nonzero images in real cohomology of integral classes of degree $j$, with value $+\infty$ for the zero lattice.
\begin{theorem}\label{cyl:T1}\label{cyl:th:cyl}
Suppose $K$ has essential dimension four. Then with $j=3$ we have for all sufficiently large $i$
\begin{equation}\label{cyl:eq:out}
                 \lambda_{j,i}\le C B_i^{1/2}s_i^{-j}.
\end{equation}
One can use a smooth representative supported in a fixed ball in the $h_i$ units and of bounded pointwise norm in those units, with nonzero pairing against a parallel form. Constants may depend on the sequence.
\end{theorem}

\subsection{Translation and a circle test}\label{cyl:S2}
The following argument also applies when $K$ has essential dimension two.
Use $T=\partial_r$ and $H$ for the tangent module of the limit. We use the ambient tensor description of Section~\ref{five:S2}. After extraction the evaluations of $\omega_i,\Omega_i$ in the $h_i$ normalization on lifted test gradients converge strongly on compact regions. Almost everywhere they give the restrictions $\omega_H,\Omega_H$ of the standard $\SU(3)$ tensors to $H$ in a real six-space. Here and below we use a real component of a complex form when testing against a real form. We record why the restriction tensors are translation invariant.

Use as tests finite products of smooth functions in the line coordinate and eigenfunctions on $K$, with axial cutoffs. The approximations of Lemma~\ref{frame:T2} have $L^\infty$ bounds for the gradients, bounded local $L^2$ Hessians, and in the case of the linear coordinate $r$ have Hessians tending to zero in local $L^2$. For a test $f$ independent of $r$ on the region in question, write $U_i=\nabla r_i$. Then
\[
 \nabla_{U_i}\nabla f_i
   =\nabla\ip{U_i}{\nabla f_i}
          -(\Hess r_i)(\nabla f_i,\cdot)^\sharp.
\]
The scalar being differentiated tends strongly to zero. To test the first term against the vector given by all other slots of a parallel tensor, multiply by a compactly supported scalar cutoff test and integrate by parts. The divergence is bounded in local $L^2$ by the gradient and Hessian bounds. Thus the derivatives of the evaluations in the axial direction vanish distributionally in the limit. Product tests generate the module. The same argument by approximation applies to bounded Lipschitz functions on smaller strips. In particular $\iota_T\omega_H$ is a one-form on $K$.

\begin{lemma}\label{cyl:T3}\label{cyl:le:test}
Let $u:K\to\R/\Z$ be Lipschitz, with $\dd u$ defined using local lifts. If
\[
                         \int_K\ip{\dd u}{\iota_T\omega_H}\,\dd\nu\ne0,
\]
then \eqref{cyl:eq:out} holds on this subsequence for the square-zero minimum $\lambda^0_{2,i}$ with $j=2$.
\end{lemma}
\begin{proof}
Take a smooth map $Q:\R\times(\R/\Z)\to S^2$ constant off $(-2,2)\times(\R/\Z)$ pulling the normalized area form back to $\rho(r)\,\dd r\wedge\dd\theta$ with $\int\rho=1$. Sweep from north to south with longitude $2\pi\theta$ and colatitude increasing smoothly from $0$ to $\pi$ on $(-1,0)$, constant near the ends. Return north along one fixed meridian on $(0,1)$.

The map $Q(r,u)$ is constant on an exterior collar of a fixed ball. Lift $r$ and the two circle components of $u$ to smooth functions with uniform Lipschitz bounds, converging uniformly and strongly in gradient on this ball as in Section~\ref{sweep:sec:limit}. Normalize the latter pair to unit length. The composite extends smoothly by the constant, giving an integral two-class with zero cup square by pullback. Pairing its area representative with the parallel K\"ahler form in $h_i$ units against $\m_i$ gives the displayed integral in the limit by the product rule and strong convergence. Thus the class is nonzero. The representative is uniformly bounded in these units and the original volume of the ball is at most $C B_i$ by comparison. Scaling and harmonic projection give the estimate.
\end{proof}

\subsection{Local inputs on the periodic product}\label{cyl:sec:transfer}\label{cyl:S3}
Put $N=(\R/\Z)\times K$. The circle is used only on the limit. We give the details of applying compact arguments on this periodic product. The smooth spaces used in the argument still approximate the original cylinder. The cylinder is $\RCD(0,6)$. Splitting its given line shows that $K$ is $\RCD(0,5)$ \cite[Theorem~1.4]{arXiv-1302.5555}. Tensorization with the flat circle gives the compact $\RCD(0,6)$ product \cite[Theorem~3.23]{arXiv-1303.4382}, with the product measure, normalized to probability when necessary. The circle one-form $\dd r$ is globally parallel. The horizontal restrictions $\omega_H,\Omega_H$ descend by axial invariance.

\begin{lemma}\label{cyl:T4}\label{cyl:le:transfer}
In essential dimensions three and five the horizontal evaluations on test gradients descend to $N$ and the restricted forms $\omega_H,\Omega_H$ are weakly coclosed there. In dimension three no periodicity of the normal connection is asserted. In dimension five the localized Hodge estimate, the conclusions of Theorem~\ref{five:T1} and the local estimates used in Section~\ref{fivep:S1} also hold on $N$.
\end{lemma}
\begin{proof}
We spell out the localization by type of input.
\begin{enumerate}
\item Every open arc times $K$ of length less than $1/3$ is isometric to a substrip of \eqref{cyl:eq:cyl}, preserving measure up to a constant. On smaller arcs the local frame estimates apply. One may multiply test functions by a smooth axial cutoff equal to one on the working region and use the strip lifts. In particular the heat functions of $N$ used for frame generation restrict to admissible functions. Indeed a positive-time kernel is a product of circle and $K$ kernels. After the axial cutoff both it and its Laplacian are bounded Lipschitz with bounded support. On $K$ apply positive-time heat smoothing also to the $L^2$ Laplacian at an earlier time. Thus Lemma~\ref{frame:le:lift} applies. The local scalar contraction identities on overlapping strips coincide, first on product gradients by translation invariance and then by approximation. In building the ambient frames on nondegenerate pieces the remaining slots use $J$ and volume contractions on two complex independent gradients. Thus changing the strip leaves all algebraic transition formulas unchanged. The horizontal metric connection is intrinsic. In dimension five $h$ is fixed by the trace defect in \eqref{five:eq:Hess}. In a local frame the signed vector $\xi$ is determined by the horizontal K\"ahler form and the orientation, up to a fixed convention. Its horizontal derivative determines $R$ by \eqref{five:eq:shape}, and then $B$ is recovered up to normal sign. These determinations are on determinant margins. In particular the quadratic terms of Proposition~\ref{five:pr:div} agree on overlaps. Weak derivative identities may be tested with interior cutoffs. The divergence identities of the parallel tensors in particular give
\[
             \int_N\ip{\omega_H}{\dd A}\,\dm=0,\qquad
             \int_N\ip{\Omega_H}{\dd B}\,\dm=0
\]
for elementary tests of degrees one and two (sums of products of Lipschitz functions and their differentials), by smooth approximation on a strip and summing partitions.
\item For the rest of the proof take dimension five. To obtain the localized Hodge inequality on the periodic product, multiply by a smooth axial partition of squares $\sum_j\chi_j^2=1$ supported in strips, and sum the local inequalities. The cross terms vanish by $\sum_j\chi_j\,\dd\chi_j=0$, and the extra diagonal terms cancel by
\[
 |\dd\chi\wedge V\dual|^2+|\dd\chi(V)|^2
                  =|\dd\chi|^2|V|^2 .
\]
The additional normal terms are tensorial in the field. This also explains the use of the inequality after graph closure.
\item For the rank argument use Proposition~\ref{cap:pr:complex} on the unwrapped cylinder and transfer the local tuples to $N$ as explained after Corollary~\ref{lastdir:co:rank}. The corollary gives the last gradient quasi-everywhere on the Euclidean regular set of $N$. The pointed noncollapsed blowups use it directly.
\item For a sequence of blowups of $N$ at shrinking radii with moving centers, lift each center to an interior strip before rescaling. Use a diagonal sequence from the original smooth manifolds on expanding balls, retaining any prescribed finite list of scalar test evaluations in local mean at each step. The strip boundary goes to infinity. Hence the pole, splitting and regularity arguments of Section~\ref{ch:five} apply to these blowups.
\item Finally the global applications of cutoffs and the compact integrations use the preceding inequalities and identities on $N$. Thus the compact conclusions have the stated form.
\end{enumerate}
\end{proof}

\subsection{A four-dimensional compact factor}\label{cyl:S4}
\begin{proof}[Proof of Theorem~\ref{cyl:th:cyl}]
By Lemma~\ref{cyl:le:transfer}, apply the geometry of Section~\ref{ch:fivep} to $N=(\R/\Z)\times K$. All blowups there use local strips. Its regular part is the product of the circle with an open smooth four-manifold $V_0$. Indeed Euclidean regularity splits off the circle direction, and the local axial coordinate has unit gradient and zero Hessian, hence is smooth in regular charts. The Riemannian volume is proportional to the given measure. The ordinary orientation cover is the product with the orientation cover of $V_0$, taking one copy when orientable.

On this cover put $\beta=*\Psi$ as in Section~\ref{ch:fivep} and let
\[
                   B=\beta-\dd r\wedge\iota_T\beta .
\]
This is parallel, and $\ip{B}{\beta}=|B|^2>0$ since $\beta$ has rank four. Thus $B$ has nonzero class by Proposition~\ref{fivep:pair}. It is pulled back from the oriented four-manifold by translation invariance, so its restriction to a slice has nonzero class. The same restriction of $\beta$ occurs on the unwrapped cylinder. Consequently $\beta$ there has nonzero class on the orientation cover of $\R\times V_0$. Lemma~\ref{fivep:compacttransfer} now gives a three-class supported in a fixed ball in the scaled units. The original volume of the ball is at most $C B_i$ by measured convergence and comparison. Rescaling and harmonic projection prove \eqref{cyl:eq:out}, again by the subsequence criterion.
\end{proof}
\par\endgroup

\section{Moving a ball in dimensions three and four}\label{ch:sweep}

\begingroup
\newcommand{\Hor}{\mathcal H}
\newcommand{\bF}{\mathcal F}
\newcommand{\Dist}{\mathfrak d}
\newcommand{\ipvol}{\mathrm{vol}}

\subsection{Two period tests}\label{sweep:S1}
Consider closed connected Ricci-flat K\"ahler threefolds with parallel complex volume forms. For $R_i,B_i>0$ set
\[
 h_i=R_i^{-2}g_i,\qquad \m_i=B_i^{-1}\dvol_{g_i},
 \qquad \Lambda_{k,i}=R_i^k\lambda_{k,i}/\sqrt{B_i}.
\]
Here $\lambda_{k,i}$ is the ordinary integral Hodge minimum for $g_i$. Thus $\Lambda_{k,i}$ is the same minimum with lengths in $h_i$ and integration against $\m_i$. Use K\"ahler forms $\omega_i$ and parallel complex volume forms $\Omega_i$ in $h_i$ units, with the unitary normalization. Suppose these measured spaces converge to a limit $(X,\dist,\m)$ of essential dimension $d\in\{3,4\}$. Allow compact convergence in both dimensions and also pointed convergence to $\R\times K$ with product measure $\dd t\,\dd\nu$ and compact $K$ in dimension four. Write $\Hor$ for the horizontal $d$-plane and $w$ for the density relative to $\HHH^d$.

\begin{theorem}\label{sweep:T1}\label{sweep:th:main}
Use any subsequence giving limiting tensors. Write $\Lambda^0_{2,i}=R_i^2\lambda^0_{2,i}/\sqrt{B_i}$ for the normalized square-zero minimum.
\begin{enumerate}
\item If $d=4$ and $\Lambda_{3,i}\to\infty$, the plane $\Hor$ is complex almost everywhere for either type of limit. Equivalently,
\[
         \Omega_{\Hor}=0,\qquad |\omega_{\Hor}^2/2|=1
                           \quad\m\text{-almost everywhere}.
\]
\item If $d=3$ and $\Lambda^0_{2,i}\to\infty$, there is a nonnegative Lipschitz function $f$ on $X$ with
\[
             \dd f(Y)=\pm w\,\ip{\omega_{\Hor}}{\iota_Y\ipvol_{\Hor}}
\]
almost everywhere, up to an orientation choice. The minimum is restricted to nonzero integral classes modulo torsion with zero real cup square.
\end{enumerate}
\end{theorem}

Use $\Theta_i=\Omega_i$ for $d=4$ and $\Theta_i=\omega_i$ for $d=3$. Assume the corresponding divergence hypothesis of Theorem~\ref{sweep:th:main}, namely $\Lambda_{3,i}\to\infty$ for $d=4$ or $\Lambda^0_{2,i}\to\infty$ for $d=3$. A closed integral $(d-1)$-form supported in a fixed ball with uniformly bounded pointwise norm, and with zero real cup square when $d=3$, then has zero real class for large $i$. Indeed the ball has uniformly bounded $\m_i$-mass, so the harmonic representative has bounded measured $L^2$ norm. A nonzero real class would violate the indicated lower bound. We apply this to fixed finite diagrams before decreasing the radii.

\subsection{Preliminaries on the limit}\label{sweep:sec:limit}\label{sweep:S2}
We use the calculus and convergence of finite-dimensional $\RCD$ spaces \cite{arXiv-1605.07908,arXiv-1407.0809,arXiv-1405.2222,arXiv-1701.03906,arXiv-1804.07128}. Our spaces have synthetic Ricci curvature at least zero and dimension bound six. In the cylindrical case $K$ has essential dimension three and is also a compact finite-dimensional $\RCD$ space, by splitting. With the Euclidean normalization of Hausdorff measure we have
\begin{equation}\label{sweep:eq:mass}
   \m(B_r(x))\le C r^d\quad(0<r\le1),\qquad
    w(x)=\lim_{r\downarrow0}\frac{\m(B_r(x))}{\omega_d r^d}
                            \in(0,\infty)\quad\m\text{-a.e.}
\end{equation}
Here $\omega_d$ is the volume of the Euclidean unit $d$-ball. The upper estimate uses Section~\ref{ch:density}, applied to $K$ in the product case. The density and Euclidean tangents almost everywhere are the usual rectifiability and dimension results. In the product case $w$ equals the three-dimensional density of $\nu$ on $K$ almost everywhere, by integrating in $t$.

We recall the details of the tensor limit needed in this argument. This construction works for any pointed measured limit of the closed Ricci-flat K\"ahler threefolds with unitary parallel forms and nonzero locally finite limit measure, also in essential dimension five. It uses neither a lattice bound nor a density upper bound. Take a countable family of test functions with bounded gradients, generating the tangent module on bounded regions, for instance heat regularizations. They admit lifts converging locally uniformly with strongly converging gradients, locally bounded gradients and locally bounded $L^2$ Hessians on the approximants. For global bounded Lipschitz functions with compact support one can first approximate uniformly and in energy by heat regularizations of positive fixed times. Lift the initial functions with bounded Lipschitz constants using finite nets and a common support bound. Use heat convergence \cite[Theorem~5.4]{arXiv-1605.07908}, local kernel convergence \cite[Theorem~3.3]{arXiv-1701.03906} and the heat gradient estimate, then take a diagonal sequence of times tending to zero. At fixed positive time convergence in energy follows by uniform approximation of the spectral multiplier $\xi e^{-2t\xi}$, $\xi\ge0$, by polynomials in $e^{-\xi}$ with zero constant term. This gives smooth local lifts with bounded gradients and strong gradient convergence, including for any finite list. In this last statement no Hessian estimate is required. One may use Lipschitz extensions and outer cutoffs beforehand. To keep a lift supported in a fixed larger neighborhood, multiply by a smooth cutoff with bounded gradient across a collar where the limit is zero. The gradient error tends to zero there by local strong convergence. For a fixed positive time the Hessian bound follows from Bochner and the semigroup bound on the Laplacian.

Gram entries of the original test gradients and their contractions with $\omega_i,\Omega_i$ have locally bounded Sobolev norms by parallelism, hence have strong local $L^2$ limits after extraction. Indeed use the product rule and the preceding uniform bounds on gradients. At almost every point they are the evaluations of the standard pair on vectors in $\R^6$ with the prescribed Gram entries. This follows by compactness of the possible evaluations on every finite list, then by the consistency of Gram relations and a diagonal argument. A rank-$d$ tuple determines the restrictions, since its Gram data determine the coefficients of every other horizontal vector. These statements extend to any fixed finite list of Lipschitz functions with strong smooth lifts as above. For instance approximate their differentials in $L^2$ on bounded regions by bounded combinations of the generating gradients. These combinations lift with converging norms and pairings by strong convergence, so the same error bound holds upstairs. Approximate one slot at a time. This proves convergence of integrals of the bounded contractions, also with uniformly converging scalar factors. The tensors $\omega_{\Hor},\Omega_{\Hor}$ are thus well defined after one subsequence.

In particular, for real locally Lipschitz functions with at least one compactly supported in the noncompact case,
\begin{equation}\label{sweep:eq:stokes}
             \int_X\omega_{\Hor}(\grad u,\grad v)\,\dm=0 .
\end{equation}
This is Stokes on $M_i$ since $\omega_i$ is parallel, using outer cutoffs when necessary. Likewise $\Omega_{\Hor}$ is coclosed when tested on elementary forms with compact support. For a complex form paired against a real form we extend the real inner product linearly in the complex slot.

\subsection{Equations on coordinate balls}\label{sweep:S3}
Fix a smooth degree-one map $q:\R^d\to S^d$ constant outside the unit ball. Use
\[
 q(v)=\big(\sin\theta(|v|)\,v/|v|,\cos\theta(|v|)\big)
\]
with $\theta$ increasing from zero to $\pi$, linear near zero and constant near one. With the corresponding orientation and normalized round volume $\rho$, the pullback is a radial bump of integral one. For $A\in\mathrm O(d)$ the transform of $q$ by $A$ multiplies the volume form by $\det A$.

A vertex consists of a radius $0<r<1/100$, a center $x$ and a Lipschitz map $f$ into $\R^d$ near $\overline B_{10r}(x)$ with $|f|>3/2$ outside $B_{2r}(x)$ in this ball. For an arrow from $f$ to $g$ take radii with ratio at most two and centers within $r/8$ for $r$ the smaller radius. On the ball of radius $6r$ about the center of the smaller chart take
\[
      F_\theta=(1-\theta)f+\theta A g,\qquad
                A\in\mathrm O(d),\quad s_F=\det A .
\]
Require $|F_\theta|>3/2$ on an outer collar and $|\partial_\theta F|<18$. Write $q_f=q\circ f$ and extend all sphere maps by the constant. Set
\begin{equation}\label{sweep:eq:arrow}
 \begin{split}
    \beta_F&=\int_0^1
           \iota_{\partial_\theta}(q\circ F)^*\rho\,\dd\theta,\\
        I_F&=\int_X\ip{\Theta_{\Hor}}{\beta_F}\,\dm .
 \end{split}
\end{equation}
Here the spatial form uses the parameter derivative and $d-1$ spatial differentials, and vanishes in the collar.

We impose one more restriction. For a cell $a$ (vertex or arrow) let $F_a$ be its coordinate map, with point parameter at a vertex. At every parameter require
\[
  \frac{\dist(x,y)}{20 r_a}-\epsilon
   \le |F_a(x)-F_a(y)|\le
            \frac{20\dist(x,y)}{r_a}+\epsilon
\]
on its domain, with $r_a$ the vertex radius or the smaller radius. We verify below that the required arrows satisfy these bounds, with arbitrarily small fixed $\epsilon>0$. On any fixed list the smooth lifts of Section~\ref{sweep:sec:limit} have these bounds with $2\epsilon$, collar margin $5/4$ and speed at most $20$ after a slight interior shrinkage. Each arrow domain contains the two endpoint regions of norm at most $5/4$, since $2(2r)+r/8<6r$.

\begin{lemma}\label{sweep:T2}\label{sweep:le:graph}
For sufficiently small fixed $\epsilon>0$ there are complex values $\bF(f)$ on all vertices satisfying for every such arrow
\[
                      s_F \bF(g)-\bF(f)= I_F .
\]
\end{lemma}
\begin{proof}
Consider first a finite list of arrows and a linear relation on their left sides with integral coefficients $n_F$. Lift all coordinates of the vertices to the smooth manifolds as in Section~\ref{sweep:sec:limit}, using the same lifts in every occurrence. First extend the individual coordinates spatially, using cutoffs outside slightly larger regions. The required equalities of the coordinate expressions on the common regions use just the two endpoint tuples. For the interpolation use the linear formula on these lifts. It is harmless if they satisfy a limiting translation or dilation relation only approximately. Compact convergence on the finitely many collars ensures the same constant extensions for large $i$. The lifted $(d-1)$-form $\beta_{F,i}$ is smooth and
\[
            \dd\beta_{F,i}=s_F q_{g,i}^*\rho-q_{f,i}^*\rho .
\]
Hence $\sum n_F\beta_{F,i}$ is closed.

For a smooth singular integral $(d-1)$-cycle $Z$ on $M_i$, the trace of $Z$ under the homotopy is a $d$-chain on $S^d$. Choose a cap for each endpoint cycle $(q_{f,i})_*Z$ once and for all, using $H_{d-1}(S^d,\Z)=0$. Add the starting cap and subtract the transformed arriving cap to obtain a cycle. Its integral of $\rho$ is an integer, and the integral on the transformed cap is $s_F$ times the original integral. The cap terms therefore cancel in the sum. This proves integrality, including orientation changes.

\paragraph{Cup products in three coordinates.}
For $d=3$ we prove that the class of this sum has zero real square. Take two copies of the finite graph and work on their product. In a cell $P=a\times b$ of parameter dimension $k\le2$ write $\Phi_P(p,x)$ for the pair of lifted coordinates on their common domain. We choose a piecewise affine offset $u_P(p)$ in $D=\overline B_{1/8}^3\times\overline B_{1/8}^3$ so that
\[
            \|\Phi_P(p,x)-u_P(p)\|_{\max}>h_k
\]
for fixed $h_0>h_1>h_2>2\epsilon$. On taking a face use its offset, rotated in the corresponding factor by the endpoint matrix at a terminal face. The corner rules commute.

At a fixed parameter the fraction of offsets within $h\ge 2\epsilon$ of the image of $\Phi_P(p,\cdot)$ is at most $C h^3$. Indeed fix the offset in the smaller scale. Points within $h$ of it in those coordinates have diameter at most $60 h$ times that scale, so their other coordinates lie within $C h$ of one another. Apply Fubini. This gives the vertex choices for small $h_0$.

Induct on $k=1,2$. Extend the prescribed boundary offsets by linear interpolation along radii to a single random uniform value in $D$ at the cell center. The Lipschitz bound is uniform by induction and the fixed shapes of the simplices obtained by coning the faces. In a fixed thin boundary collar the preceding separation persists with half its margin by the speed bound, since the domain of an arrow lies in both end domains. Off that collar the offset at each parameter has uniformly bounded density, as its center weight is bounded below. A net of mesh $c h_k$ there has $O(h_k^{-k})$ points. Failure gives a collision within $2h_k$ at a net point for small fixed $c$. The probability is at most $C_k h_k^{3-k}<1$ on choosing $h_k$ sufficiently small. Choose $\epsilon$ last. No bound depends on the number of cells.

For each pair of arrows take the product of the two sphere maps and pull back $\rho\boxtimes\rho$. Homotope by subtracting the two components of $u_P$ and shrinking the bump radii to $h_2/2$, both changes linear in the homotopy parameter. Extension by the constant in each factor works throughout by the margins. The final product vanishes since one factor is locally constant. Integrate over the parameter square times a smooth integral four-cycle and sum with weights $n_F n_{F'}$. This sum is unchanged by Stokes on the homotopy. Indeed the faces in the first parameter cancel by the signed relation with the second arrow fixed, and conversely for the other parameter. Internal faces of an affine subdivision cancel in pairs. Initially this computes the period of the wedge square. Thus the real cup square vanishes. Allowing both offsets to depend on both parameters is essential here, even for an arrow paired with itself.

\paragraph{The signed equations.}
The pointwise $h_i$ norm of the sum is bounded on a fixed ball containing its support, independently of $i$ for this finite list. Consequently its real class is zero for large $i$. Pair against $\Theta_i$ with $\m_i$. The integral vanishes since $\Theta_i$ is coclosed and $\m_i$ is a constant multiple of Riemannian volume. Passing to the limit gives $\sum n_F I_F=0$. The passage in \eqref{sweep:eq:arrow} follows from the scalar and gradient convergence of Section~\ref{sweep:sec:limit}, dominated in the parameter integral.

All dependencies on a finite list are spanned by integral ones since the matrix has integer entries. Therefore the assignment of $I_F$ to the row $s_F e_g-e_f$ is linear on the span of all those rows in the free real vector space on the vertices. Extend it to the entire vector space. Evaluation on the basis gives the lemma, with no measurability assertion for this linear extension. For $d=3$ take real parts to obtain real values.

\end{proof}

\subsection{A Lipschitz function up to sign}\label{sweep:sec:sign}\label{sweep:S4}
On $\C/\{\pm1\}$ use the distance
$\Dist([u],[v])=\min(|u-v|,|u+v|)$. It is complete. We now use charts that are sufficiently accurate Euclidean approximations. Call a tuple at $(x,r)$ admissible if it has distortion at most $\delta$ in the metric divided by $r$ on $B_{10r}(x)$, satisfies $|f(x)|<\delta$, has Lipschitz constant at most $C_0/r$, and approximates the corresponding Euclidean ball within $\delta$ on its inner ball of radius nine. Fix $C_0$ sufficiently large dimensionally and take $\delta$ small depending on $\epsilon$. All sufficiently Euclidean balls at a regular point admit such coordinates, for instance by taking the distances to $d$ points at large coordinate distances and subtracting their center values. For this construction one requires Euclidean approximation on a sufficiently large \emph{fixed} enlargement. Lipschitz extensions handle the collar. One may use a prescribed larger Lipschitz bound in individual comparisons.

\Needspace{5\baselineskip}
\begin{lemma}\label{sweep:T3}\label{sweep:le:value}
For sufficiently small $\delta$, the limit
\[
                 z(x)=\lim_{r\to0}[\bF(f_{x,r})]
\]
exists at each Euclidean regular point, is independent of admissible coordinates, and agrees almost everywhere with a Lipschitz map $X\to\C/\{\pm1\}$. The global Lipschitz bound is uniform along the cylinder.
\end{lemma}
\begin{proof}
At two admissible centers of distance at most $r/8$ and radii $r,r'$ with $1\le r'/r\le2$, there is an arrow with
\begin{equation}\label{sweep:eq:close}
                     |I_F|\le C r .
\end{equation}
Indeed, up to an orthogonal change the two coordinate systems in common units differ on $B_{6r}(x)$ by a translation of length less than $1/4$ and a uniformly small error. Otherwise pass to the limit with errors tending to zero. Two distance-preserving coordinates there differ by a rigid motion, determined by the distances to an affine basis, and the translation bound follows by evaluation at the centers. In units of $r$, interpolation to the rotated second tuple thus reproduces distances up to arbitrarily small additive error and a factor $(1-\theta)+\theta r/r^\prime$ between $1/2$ and one. Its speed is below $16$ and its norm near the outer boundary is above two. This gives all arrow restrictions. The spatial derivatives are bounded by $C/r$, the parameter derivative by $C$, and \eqref{sweep:eq:mass} proves \eqref{sweep:eq:close}. This also applies if the coordinates only have the required distortion on a slightly larger common ball with the specified constant margins. For charts with a shared oriented approximation no sign change is needed.

Apply Lemma~\ref{sweep:le:graph} and sum \eqref{sweep:eq:close} at dyadic scales at a regular point. The same comparison at intermediate scales gives the claimed independence. The error in the distance $\Dist$ is bounded by $Cr$ for all sufficiently small $r$ at that center. These statements are compatible with any fixed larger Lipschitz bound by comparison to the original coordinates.

For almost every independent pair the entire minimizing segment has admissible charts at every sufficiently small common radius. Indeed apply Proposition~\ref{lengths:profile} to Euclidean $d$-balls at all radii at most $h$. The score $q$ tends to zero almost everywhere as $h\downarrow0$, so its supremum on the segment tends to zero almost surely by monotonicity and the proposition, using any fixed positive tolerance. In the cylinder apply this on an exhaustion by bounded closed product strips, which are geodesically convex.

Chain the charts at common radius $r$ at steps at most $r/8$ along such a segment of length $l$. Summing \eqref{sweep:eq:close} gives a distance at most $C(l+r)$. Letting $r$ tend to zero gives the Lipschitz estimate for almost all pairs. To avoid any measurability issue for the extension in Lemma~\ref{sweep:le:graph}, choose a countable dense set of regular points with the preceding pair property and with the same property against almost every other point. Such a set exists by independent sampling, using a full-support probability equivalent to $\m$. Extend from these points by completeness. The extension agrees with $z$ on a full-measure set, as required.
\end{proof}

\subsection{Computing the differential}\label{sweep:sec:diff}\label{sweep:S5}
At a regular point with an oriented orthonormal basis of $\Hor$ set
\[
      \eta_x(Y)=-w(x)
       \ip{\Theta_{\Hor}}{\iota_Y\ipvol_{\Hor}}.
\]
Changing orientation changes its sign. With the Lipschitz representative from Lemma~\ref{sweep:le:value}, put
\[
               U_1+\mathrm i U_2=\Psi(z),\qquad \Psi(u)=u^2 .
\]
The square is independent of the lift from $\C/\{\pm1\}$. The $U_j$ are locally Lipschitz, of at most quadratic growth.

\begin{proposition}\label{sweep:T4}\label{sweep:pr:diff}
At almost every point with $z\ne[0]$,
\begin{equation}\label{sweep:eq:deriv}
   \dd(U_1+\mathrm i U_2)=D\Psi_u\circ\eta_x
\end{equation}
for a lift $u$ of $z(x)$ and a choice of orientation. On the zero set $\eta=0$ almost everywhere.
\end{proposition}

\begin{proof}
Choose a $d$-tuple $a$ from a countable generating family of bounded Lipschitz heat tests with locally bounded Laplacian. At a Lebesgue point of its Gram matrix $G$ with $G(x)$ invertible put
\[
   A_x=G(x)^{-1/2},\qquad f_{x,r}=A_x(a-a(x))/r .
\]
Use the orientation induced by $\dd(A_x a)$ at $x$. At a Euclidean regular point the scaled functions converge up to orthogonal transformations to Euclidean coordinates. Indeed they have bounded gradients, scaled Laplacians tending to zero and Gram matrix tending in mean to the identity on every fixed rescaled ball. Hence limits are harmonic with constant unit gradients by local energy convergence \cite[Theorem~4.4]{arXiv-1703.04939}, and linear by Bochner. We impose the same Lebesgue conditions on the tensor contractions, and the density condition \eqref{sweep:eq:mass}.

Work on countably many bounded measurable pieces covering almost every such point, with $A_x$ continuous by Lusin, uniform scaled Lipschitz bound, and admissibility for all radii below a fixed threshold. For the last condition impose a slightly smaller distortion bound at rational radii and use continuity. Retain only points where $[u_x]=z(x)$, with $u_x=\lim_{r\downarrow0}\bF(f_{x,r})$ in $\C$. This oriented limit exists by the dyadic comparison with identity rotation.

Take $y\to x$ in the piece and take $r=16\dist(x,y)$. Use identity rotation for the arrow at radius $r$. On the scale of $f_{x,r}$ the arrow converges along subsequences to $v\mapsto v-\theta b$, where $b$ is a limit of $A_x(a(y)-a(x))/r$, since $A_y A_x^{-1}\to I$. In the integral divided by $r$ the measure becomes $w(x)$ times Lebesgue measure and the contractions of the tuple differentials tend in local mean to their values at $x$. At each time the bump integrates to one and the parameter derivative is $-b$.

Replacing either endpoint value by its oriented limit costs $o(r)$. Indeed for each \emph{fixed} $k\ge0$ the dilation arrow from $2^{-k}r$ to $2^{-k-1}r$ at either center gives zero in the same limit, by oddness about its own center. All these fixed comparisons use just the Lebesgue conditions at $x$. The bounds $C2^{-k}$ after division by $r$ from \eqref{sweep:eq:close} allow summation. Thus
\begin{equation}\label{sweep:eq:linear}
    u_y-u_x
        =\eta_x\left((A_x\dd a_x)^{-1}
                         A_x(a(y)-a(x))\right)+o(\dist(x,y)).
\end{equation}

Here $A_x\dd a_x$ denotes the orthogonal identification with $\R^d$. The error formula follows for every sequence in the piece since every subsequential translation vector gives this same first-order comparison.

At a density point of the piece, squaring in \eqref{sweep:eq:linear} gives an expansion of each $U_j$ with a real row $c_x$ acting on $a(y)-a(x)$. It holds for all $y\to x$ since doubling puts a point of the piece within $o(\dist(x,y))$ of $y$, and $U_j,a$ are locally Lipschitz. For every rational row $c$, the norm of $\dd(U_j-ca)$ is almost everywhere bounded by the pointwise slope of $U_j-ca$, hence at such points by $|c-c_x|\operatorname{Lip}(a)$. Intersect these full-measure sets before taking $c\to c_x$. This gives $\dd U_j=c_x\dd a$ and proves \eqref{sweep:eq:deriv} at nonzero values. At a density point in the intersection of the piece with the zero set, apply \eqref{sweep:eq:linear} itself. The increments on the left vanish there, and the same doubling argument makes the rescaled images of this intersection dense in the limiting Euclidean ball. Thus the linear map on the right vanishes. This proves the last assertion. Countably many tuples and pieces suffice.
\end{proof}

\subsection{The period bounds in dimensions three and four}\label{sweep:S6}
\begin{proof}[Proof of Theorem~\ref{sweep:T1} in dimension three]
The values are real up to sign. Take $f=|z|$. The formula follows by differentiating $f^2$ on $\{f>0\}$ in Proposition~\ref{sweep:pr:diff}, then using its zero-set conclusion and locality.
\end{proof}

For $d=4$ let $L$ be a complex line contained in $\Hor$, which exists by dimension. Write $\Hor=L\oplus P$ with $P$ a real two-plane. Let $e,Je$ be an orthonormal pair in $L$, and $b,c$ an orthonormal pair in $P$. Set $\sigma=|\Omega(e,b,c)|$. The formula in unitary coordinates gives
\[
       \sigma^2=1-\omega(b,c)^2,\qquad
       \eta(Je)=\mathrm i\,\eta(e),\qquad
       |\eta(e)|=w\sigma,\qquad \eta|_P=0 .
\]
For example decompose $c$ into its $Jb$ component and its component orthogonal to $b,Jb$ in $L^\perp$. Only the second contributes to the complex determinant. These formulas show that $\sigma=0$ exactly when $\Hor$ is complex.

\begin{proof}[Proof of Theorem~\ref{sweep:th:main} in dimension four]
The square map has complex linear differential. By Proposition~\ref{sweep:pr:diff}, almost everywhere
\[
            \grad U_1,\grad U_2\in L,\qquad
            \grad U_2=J\grad U_1,\qquad \grad U_1=-J\grad U_2 .
\]
On the zero set use locality. By \eqref{sweep:eq:stokes} both functions are weakly harmonic. For instance for a compactly supported Lipschitz test $\phi$,
\[
      \int_X \ip{\grad U_2}{\grad\phi}\,\dm
         =\int_X\omega_{\Hor}(\grad U_1,\grad\phi)\,\dm=0 .
\]
On a compact space they are constant. On $\R\times K$, take an orthonormal basis of real eigenfunctions $h$ of $-\Delta_K$, with eigenvalues $\lambda\ge0$. The coefficient
\[
                   b(t)=\int_K U_j(t,y)h(y)\,\dd\nu(y)
\]
has at most quadratic growth and satisfies $b''=\lambda b$ in distributions, by testing against products of $h$ with smooth compactly supported axial functions. The eigenfunctions are Lipschitz by heat regularization. If $\lambda>0$ both exponential terms vanish by the growth bound at the two ends. As $K$ is connected, the zero mode consists of constants, so the $U_j$ are affine functions of the same real coordinate. Their gradients are perpendicular with equal norm. Hence both are constant here too.

Away from $z=0$ the square has invertible differential, so $\eta=0$ almost everywhere there. Proposition~\ref{sweep:pr:diff} gives the same conclusion on the zero set. Since $w>0$ almost everywhere, $\sigma=0$, proving the theorem.
\end{proof}
\par\endgroup

\part{The vertical space in real dimension three}\label{part:V}

\section{Heat kernels and vertical brackets}\label{ch:nil}

\begingroup
\newcommand{\E}{\mathcal E}
\newcommand{\Hor}{\mathcal H}
\newcommand{\Nor}{\mathcal V}
\newcommand{\sym}{\operatorname{sym}}

\subsection{Frames and the vertical bracket}\label{nil:S1}

Let $M_i$ be smooth connected closed Ricci-flat $n$-manifolds of diameter one with volume probabilities $\m_i$, converging in measured Gromov--Hausdorff sense to $(X,\dist,\m)$ of essential dimension $d<n$. We use smooth fields $E_{i,1},\ldots,E_{i,n}$ with
\begin{equation}\label{nil:eq:frame}
       \|E_{i,j}\|_\infty+\|\Div E_{i,j}\|_\infty+
                       \|\nabla E_{i,j}\|_2\le C .
\end{equation}
Use countably many such tuples as needed. For a given tuple we work above positive thresholds on the determinant of the limiting Gram matrix, and with smooth cutoffs of the Gram entries. These subsets need not be open. The Gram entries have strong $L^2$ limits by scalar compactness after subselection. We assume $d$ members of the tuple are gradients of smooth functions with uniformly bounded gradients and Laplacians and strongly converging gradient Gram entries giving a basis of $TX$ on the regions in use. Local data suffice with cutoffs if the properties hold on slightly larger domains. The other fields have horizontal components given by their limiting pairings with gradients. More precisely we take gradient lifts from a countable generating set of tests with bounded gradients and Laplacians. The projections are compatible by the Gram matrices and the dimension $d$ of the limit tangent module \cite{arXiv-1605.07908,arXiv-1703.04939}. These assumptions apply to the frames in Section~\ref{nil:sec:CY}.

On each such region use the real $n$-space $\E_x$ given by the frame and its limiting Gram matrix. Denote its frame by $E$ so $Ea=\sum a_j E_j$ and set $\Hor_x=T_xX$, $\Nor_x=\Hor_x^\perp\subset\E_x$. As in Section~\ref{five:S2} one uses the weak limits of connection entries in the frame with cutoffs. In detail, on each determinant threshold the quantities
\[
             \ip{\nabla_{E_{i,j}} E_{i,k}}{E_{i,l}}
\]
have weak $L^2$ limits. For fields made from the $E_{i,j}$ by smooth changes of frame with bounded coefficients and bounded derivatives of the changes as functions of the Gram entries, use the analogous limits. The metric rule is valid by the product rule. For a bounded scalar with local Sobolev bounds and strong convergence, limiting derivatives along a field are its derivatives along the horizontal projection. Indeed integrate by parts moving the derivative onto a test and the divergence of the field, which is bounded in $L^2$. This also gives the usual rule for changes of frame. All computations are after cutoffs. Derivatives of scalar coefficients along normal directions vanish.

In particular the vertical connection has no scalar part. For vertical vectors $v,w$ define
\begin{equation}\label{nil:eq:bracket}
               [v,w]=\nabla^\E_v w-\nabla^\E_w v .
\end{equation}
This lies in $\Nor$ by symmetry of the Hessians of horizontal gradient lifts. Moreover $\tr(w\mapsto[v,w])=0$ on $\Nor$. Indeed the divergence of a normal field limits weakly to zero and the horizontal trace of its covariant derivative is zero, since its horizontal block is skew by symmetry of the mixed Hessians and the metric rule, as in Section~\ref{five:S2}. For clarity if $v$ is normal and $X,Y$ are gradient lifts, the entries $\ip{\nabla_X v}{Y}$ equal $-\ip{\nabla_v Y}{X}$, since $\ip{v}{Y}=0$ in the limit, and symmetry gives the identity. The latter matrix is skew by vertical differentiation of $\ip{Y}{X}$. The ordinary vertical connection along $v$ is skew as well. Together these facts give the trace assertion, without using a Jacobi identity.

\begin{theorem}\label{nil:T1}\label{nil:th:main}
Under these assumptions and the fine scale results specified below, there is a nonzero vector in the center of \eqref{nil:eq:bracket} at almost every point of the frame regions. In vertical dimension three, write
\[
                        [v,w]=A(v\times w)
\]
using either normal orientation. Then $A$ is symmetric of rank at most one. In particular the bracket satisfies the Jacobi identity, and it is zero or isomorphic to the three-dimensional Heisenberg bracket.
\end{theorem}

The fine scale inputs are Proposition~\ref{sheet:T3} and the volume estimates of Section~\ref{ch:lengths}. We will recover both a closed subgroup and its first variation. A bound on the symmetric derivative alone can miss infinitesimal rotations.

\subsection{Heat kernels with separated derivatives}\label{nil:sec:finer}\label{nil:S2}
Let $P_t=\exp(t\Delta)$ have kernel $p_t$. For $b_i\downarrow0$, even $m\ge2$, $s=1/(2m+1)$, $t=s b_i^2$ and $a\in\R^n$, use
\begin{equation}\label{nil:eq:ratio}
 F_{i,m,s}(a;y)=\frac{[P_t(\sqrt t\,E_i(a)P_{2t})^m](y,y)}
                                {p_{(2m+1)t}(y,y)} .
\end{equation}
The $E_i(a)$ act by differentiation. Splitting each $P_{2t}=P_t P_t$ leaves an undifferentiated kernel immediately before every derivative. The initial $P_t$ keeps these derivatives off the marked point. Thus the total heat time in every cycle is $b_i^2$.

\paragraph{The commutator.}
Suppress $i$. For a vector field $V$ put $S=\sym\nabla V$, $d=\Div V$, $g=p_{t-u}(x,w)$ and $f=p_u(w,z)$. In the next formula brackets $[\,\cdot\,]_w$ mean integration in $w$, and $\Delta$ and gradients act there. We claim
\begin{align}
 [V,P_t](x,z)&=p_t(x,z)d(z)-[g d f]_{w,\,u=t/2}\label{nil:comm}\\
 &+\int_0^t\!\big[2S(\nabla f,\nabla g)
      -d\ip{\nabla f}{\nabla g}-d\,R_u\big]_w\,\dd u,\nonumber\\
 R_u&=\begin{cases}f\Delta g&u<t/2,\\ g\Delta f&u>t/2.\end{cases}\nonumber
\end{align}
Indeed $[V,\Delta]h=-\Div(2S\nabla h)+\ip{\dd d}{\dd h}$ by the metric variation formula. Differentiate $P_{t-u}V P_u$ and integrate by parts in $w$. This gives the integrand above with $g\Delta f$ on the entire interval. On the first half integrate $-dg\partial_u f$ by parts in time, using $\partial_u g=-\Delta g$. The lower boundary gives the term at $z$. For fixed smooth spaces this follows by taking the endpoint limit in the heat semigroup. The Laplacian is now always on a long kernel.

\paragraph{Bounds at the marked point.}
Use \eqref{density:eq:heat} on the diameter-one manifolds, with either endpoint in the volume factor. Convolving the Gaussian upper bounds gives a bound at the sum time, enlarging $C$. Indeed reserve half the exponents for the total distance and integrate the shorter kernel.

To differentiate \eqref{nil:eq:ratio}, commute $V$ through the numerator and denominator operators. The extra diagonal terms $d(y)$ cancel by the quotient rule. Each commutator with a field gives the bracket $[V,E(a)]$. For a commutator with a heat operator immediately after a derivative, first integrate that derivative by parts onto the preceding undifferentiated kernel. Its variable is internal. The extra divergence $\sqrt t\,\Div E(a)$ is uniformly $O(\sqrt t)$, by \eqref{nil:eq:frame}. All remaining kernels have at most one differentiated end. One may expand the denominator using the same $2m+1$ slots.

Here is a uniform bound, also for local use. Regard each term as a cyclic integral, with one coefficient $S$, $d$ or $[V,E(a)]$ at a vertex $w$. For a fixed time ratio replace all kernels by their Gaussian majorants. With one inverse diagonal in the cycle, the resulting kernel from $w$ to $y$ has bounded integrals in either variable, after factoring out the time weights in \eqref{nil:comm}. Indeed the two paths between the vertices convolve separately. One has length comparable to $t$, so its bound cancels the inverse diagonal and the other integrates to a constant. This also holds with coincident marked vertices, giving a multiplication operator. Doubling moves volume factors between vertices at polynomial cost in normalized distance, absorbed by the exponent. The other normalized cycle in a denominator correction is bounded by the same argument.

The time weight is bounded by $C(\{u(t-u)\}^{-1/2}+t^{-1})$, besides the displayed endpoint and midpoint terms. Thus by Schur's test, for fixed $m,s,a$, $F$ is bounded and
\begin{equation}\label{nil:eq:tail}
 \|V F\|_2\le C(\|\nabla V\|_2+\|[V,E(a)]\|_2).
\end{equation}
For the integral terms on the two end intervals of relative length $\delta<1/4$, the bound is $C\sqrt\delta\,\|\nabla V\|_2$. If any vertex is at distance $>R\sqrt t$ from $y$, the same estimates gain $C e^{-R^2/C}$ by retaining half the exponents. Taking $V$ successively among the frame fields and inverting the Gram matrix gives uniform $W^{1,2}$ bounds after determinant cutoffs. The cutoff derivatives are bounded in $L^2$ by \eqref{nil:eq:frame}. Polynomial interpolation gives the same conclusion for all coefficients.

\subsection{Recovery of the translation subgroup}\label{nil:sec:cycles}\label{nil:S3}

\begin{lemma}\label{nil:T2}\label{nil:le:read}
After subselection the polynomial coefficients with determinant cutoffs converge strongly in $L^2$ and weakly in $W^{1,2}$. At almost every point $x$ of a frame region there is a closed additive subgroup $G_x\subset\Nor_x$ such that their limits without the cutoff are the corresponding values of
\begin{equation}\label{nil:eq:moment}
        F_{m,s}(a;x)=s^{m/2}
           \frac{\partial_{Ea}^m p^{G_x}_{(2m+1)s}(0,0)}
                {p^{G_x}_{(2m+1)s}(0,0)},\qquad
               p^G_t(0,z)=p_t^{\E/G}(0,[z]).
\end{equation}
In \eqref{nil:eq:moment} derivatives can be taken in the displacement variable, since the odd derivatives vanish. Write
\[
                 G_x=K_x+\Lambda_x,\quad
        \Lambda_x\subset K_x^\perp\text{ a lattice in its span }Q_x .
\]
If $b_i$ is the smallest length of Theorem~\ref{lengths:T2}, then $K_x=0$ and $Q_x\ne0$ almost everywhere in these regions.
\end{lemma}

\begin{proof}
Use the bounds above, Rellich and diagonal selection over the determinants and even degrees.

Couple random centers $x_i\sim\m_i$ and $x\sim\m$ so $x_i\to x$ almost surely in a common realization. For each $s>0$ the law of a further point uniform in $B_s(x_i)$ relative to $\m_i$ has density
\begin{equation*}
 D_{i,s}(z)=\int_{B_s(z)}\frac{\dd\m_i(y)}{\m_i(B_s(y))},
                    \qquad C^{-1}\le D_{i,s}\le C
\end{equation*}
by doubling. For $u_i\to u$ strongly in $L^2$ and $s_i\to0$, the mean of $|u_i(z)-u(x)|^2$ on $B_{s_i}(x_i)$ tends to zero in expectation. Approximate by a common continuous function and use the upper bound. Locally sample in a larger ball of converging mass, retaining both bounds on smaller balls.

Use $s_i=R b_i$ for positive integers $R$. Apply this to the Gram entries, the moments with cutoffs and any fixed countable family of bounded, strongly converging scalar tests. The means of $b_i^2|\nabla E_{i,j}|^2$ also tend to zero in expectation. From any subsequence extract one with all these local mean conclusions almost surely. Where the limiting Gram is positive, the fields rescaled by $b_i$ become orthonormal in the limit after a fixed linear change. By Proposition~\ref{sheet:T3} every finer limit is a translation quotient of $\E_x$. The centered potentials divided by $b_i$ give affine functions with the prescribed derivatives, so the subgroup is perpendicular to $\Hor_x$.

The local mean convergence below identifies the moment limits by \eqref{nil:eq:moment}, since constant fields commute with Euclidean heat flow on the quotient. The even degrees at total time one recover the Taylor series of the normalized displacement kernel. The constant is one and the linear term vanishes. The kernel is analytic with maximum set $G_x$ by the Euclidean Gaussian and positive Fourier weights. This also gives measurability by taking maxima on compact balls using countably many evaluations.

\paragraph{Convergence on the finer balls.}
Use fixed positive times in units $b_i^2$, with at most one scaled gradient or scaled Laplacian on each kernel, one inverse diagonal per cycle and bounded scalar tests with strongly converging lifts. Two cycles may meet at a single vertex. In units $b_i$ divide the measure by the mass of $B_{b_i}(x_i)$ and multiply the kernels by that mass. The factors cancel in a cycle integrated in all but one vertex, also for two cycles joined at a vertex.

Fix a converging sequence of these rescalings realizing the frame and translation action of Proposition~\ref{sheet:T3}. For $z_i\to z$ and fixed $s>0$ in these units, $f_i=p_s^i(z_i,\cdot)$ converges to $f=p_s^G(z,\cdot)$ locally uniformly by \cite[Theorem~3.3]{arXiv-1701.03906} and strongly in $H^{1,2}$ by \cite[Theorem~2.19]{arXiv-1812.03712}. Indeed the rescaled spaces are $\RCD(0,n)$ with unit ball normalization. The energy measures converge locally by lower semicontinuity on open sets and convergence of the total energies. The gradients are uniformly bounded on each fixed ball by \eqref{density:eq:heat} and doubling. Thus the last paragraph of the proof of Proposition~\ref{sheet:T3} gives
\[
              Y_{i,a}f_i\longrightarrow D_a f
                 \qquad\text{strongly in local }L^2 ,
\]
where $D_a$ is the translation derivative.

The limiting components are continuous in both variables on the flat quotient. Extend them continuously from a larger compact product to a common compact realization of these balls. The squared $L^2$ errors in the differentiated variable, measured against this extension, tend to zero uniformly over poles in the smaller closed ball. Otherwise offending poles have a convergent subsequence contradicting the preceding argument. Fubini now gives strong convergence on bounded products. To contract gradients use the inverse Gram matrix where it stays uniformly invertible. The omitted set has vanishing relative mass and the original contractions are bounded. Write a Laplacian as the negative integral of a gradient pairing at half time by the semigroup identity. Split a differentiated edge with coincident ends before taking the limit, so no restriction of an $L^2$ limit to a diagonal is needed.

On fixed products all these factors are bounded, including the inverse diagonals. Telescoping the products and applying Cauchy--Schwarz in the integrated variables give mean square convergence in the remaining vertex. For the continuous limiting factors the integrals converge by measured convergence, using continuous spatial cutoffs. The Gaussian tail estimate after \eqref{nil:eq:tail} removes these cutoffs. The flat value is constant by translation invariance.

For $b_i=\ell_{i,n}$, at tolerance $1/j$ the centers belong to the comparison sets of Theorem~\ref{lengths:T1} infinitely often with probability at least $1-1/j$. Thus almost surely this holds for some $j$. On that further subsequence the volume relative to the unit ball is comparable to $r^n$ for $r\le1$ and bounded by $C_j r^{n-1}$ for $r\ge1$ since the last length has saturated. On the flat quotient the first bound forces $K_x=0$ and the second gives $\Lambda_x\ne0$. The subgroup has already been uniquely determined.

\end{proof}

\begin{lemma}\label{nil:T3}\label{nil:le:coeff}
After determinant cutoffs at the marked vertex, the normalized cyclic integrals described in the proof of Lemma~\ref{nil:le:read} converge strongly in local $L^2$ to their flat values at $x$, with constant frame and frozen tests. Here the times in the finer units can be arbitrary fixed positive numbers.
\end{lemma}
\begin{proof}
Fix one coefficient $A_i$, including its times and tests, and let $A$ be its flat value including the cutoff. Take bounded lifts $a_i\to A$ strongly in $L^2$ by continuous approximation, possible by measurability of the flat heat sums. Include these lifts and the tests of this coefficient in the preceding countable family. On the extracted subsequence $A_i$ and $a_i$ both converge to $A(x)$ in mean square on $B_{b_i}(x_i)$ almost surely, the former by uniqueness of the subgroup and convergence on finer balls. Where the cutoff vanishes use its own convergence and the uniform bounds. Take expectations of the means of $|A_i-a_i|^2$. By the lower bound on $D_{i,b_i}$ this gives $\|A_i-a_i\|_2\to0$. This works starting from every subsequence, with the same measurable subgroup already determined by the moments.

\end{proof}

\subsection{The first variation}\label{nil:sec:var}\label{nil:S4}

Let $V_i$ be smooth fields with $\sup_i(\|V_i\|_\infty+\|\nabla V_i\|_2)<\infty$ whose pairings against frame fields and test gradients converge strongly in $L^2$. Multiplication by a fixed smooth cutoff in the Gram entries preserves these conditions by \eqref{nil:eq:frame} and strong convergence of the Gram entries. For each fixed $a$ we have
\[
 \|[V_i,E_i(a)]\|_2
 \le \|V_i\|_\infty\|\nabla E_i(a)\|_2
      +\|E_i(a)\|_\infty\|\nabla V_i\|_2 .
\]
After passage to a common subsequence we therefore have weak $L^2$ convergence of all frame contractions,
\[
  S_i=\sym\nabla V_i\rightharpoonup S,\qquad
  d_i=\Div V_i\rightharpoonup d_0,\qquad
  [V_i,E_i(a)]\rightharpoonup D(a).
\]
It suffices to extract for a basis of coefficient vectors and use linearity. Write $\hat V$ for the horizontal projection of the limit. On each determinant margin $D$ maps coefficient vectors to $\E_x$, and the metric derivative rule gives
\begin{equation}\label{nil:eq:Gram}
  \hat V\ip{Ea}{Ea}=2\ip{D(a)}{Ea}+2S(Ea,Ea).
\end{equation}

\begin{proposition}\label{nil:T4}\label{nil:pr:var}
For $V_i$ as above, fix any joint weak limit $S,d_0,D$. Denote the limiting moments of Lemma~\ref{nil:le:read} by $F_{m,s}$. At almost every point of the frame region where the limiting Gram matrix is positive definite, their derivative along $\hat V$ is the following ordinary derivative of flat data. Keep the vector space and subgroup $G_x$ fixed, change its Euclidean metric by $2\epsilon S$ and the probe $Ea$ by $\epsilon D(a)$, and differentiate the normalized moments at $\epsilon=0$. The metric change on a quotient with a vector kernel is by the quotient metric. In particular if $\hat V=0$ identically then on the same region, almost everywhere,
\begin{equation}\label{nil:eq:sub}
                     (D E^{-1})(G_x)\subset K_x .
\end{equation}
\end{proposition}

\begin{proof}
Differentiate \eqref{nil:eq:ratio} as above and integrate against a bounded lifted test. Localize $V_i$ to a positive Gram threshold, keeping a wider threshold for the moments. The derivative on the left converges in distributions by integration by parts, strong convergence of the moment and weak convergence of $d_i$ to $\Div_\m\hat V$. The latter follows by testing the divergence on gradient lifts. The resulting left side is $\hat V F_{m,s}$.

On the right mark the vertex $w$ of the one coefficient known only weakly. For a field commutator this is $[V_i,E_i(a)]$ at the derivative slot. For \eqref{nil:comm} it is $d_i$ at the endpoint or midpoint, or $S_i,d_i$ at the integration point. In the numerator, if the commuted heat slot follows a derivative, move that derivative to the preceding undifferentiated slot before expanding the commutator. The extra term with $\sqrt t\,\Div E_i(a)$ tends to zero by the same bounds and \eqref{nil:eq:frame}. In the denominator correction the original normalized numerator cycle remains attached at the old vertex $y$. This lists all insertions, including $w=y$.

Integrate all other variables first. Resolve the weak coefficient in the frame at $w$, with the inverse Gram cut off on a wider threshold than the support of $V_i$ and its derivative. For a heat slot of duration $T$ put $u=rT$. The factor $T$ from integration gives either two $\sqrt T$-scaled gradients or one $T$-scaled Laplacian. For fixed $0<r<1$ the resulting coefficient at $w$ converges strongly in local $L^2$ by Lemma~\ref{nil:le:coeff}. The endpoint and midpoint terms use the same lemma without a time integral. Hence each pairing passes to the limit with just one weak $L^2$ factor.

For example put $T=(2m+1)t$, $F_i(y)=F_{i,m,s}(a;y)$, and let $\phi_i$ denote the scalar test. The $S_i$ term from commuting through the \emph{denominator}, at $u=rT$, is integrated in $r$ as
\[
 -2\int S_i(w):\left[
   \int\frac{\phi_i(y)F_i(y)}{p_T(y,y)}
      \sqrt T\nabla_w p_{rT}(w,y)\otimes
      \sqrt T\nabla_w p_{(1-r)T}(y,w)\,\dd\m_i(y)
                  \right]\dd\m_i(w).
\]
Here $:$ is contraction in both slots. The bracket, with a wider determinant cutoff at $w$, has strongly converging frame components for each $0<r<1$ by Lemma~\ref{nil:le:coeff}. Its two normalized cycles share only $y$. For all the integrated terms the Schur estimate giving \eqref{nil:eq:tail} bounds the absolute scalar pairings at $r$ by $C(1+[r(1-r)]^{-1/2})$, with the test norm and the uniform bounds for the inserted fields included in $C$. Use dominated convergence first on $[\delta,1-\delta]$. The two end intervals cost $O(\sqrt\delta)$ uniformly in $i$. This argument needs convergence of the scalar pairings for each fixed $r$ and no simultaneous pointwise extraction in $r$. For local use take the fields cut off in a larger collar and the test in the interior. Terms traversing the collar have vanishing Gaussian tails.

On the flat quotient a common translation trades fixing the insertion vertex for fixing the old vertex $y$ since Haar measure and the frozen data are invariant. We have thus inserted $D(a)$ at a differentiated field. In \eqref{nil:comm} the two terms outside the time integral cancel since $d_0$ is constant. The two terms involving $d_0$ inside also cancel by integration by parts in $w$. What remains is precisely differentiation of the heat operator under the constant metric change $2S$. Indeed the variation of the Laplacian is $-2S:\nabla^2$, compressed to the orthogonal complement of $K_x$ on invariant functions. This is the first variation of the quotient metric, since the correcting vertical lift is stationary for squared length. A constant change in Haar normalization cancels in the ratio. This proves the first assertion for all the countably many moments simultaneously.
Suppose now $\hat V=0$. Put $B_0=D E^{-1}$ as an endomorphism of $\E_x$. By \eqref{nil:eq:Gram}, $S=-\sym B_0$. To first order the perturbed metric is the pullback by $I-\epsilon B_0$ of the original Euclidean metric. This change of variables fixes the perturbed probes to first order. The subgroup becomes $(I-\epsilon B_0)G_x$. Consequently all the normalized flat heat derivatives have zero variation for deformation of this subgroup alone. We give the general reason that this determines the subgroup to first order. On a fixed-rank patch use the vector kernel $K$ and a basis of the lattice in $K^\perp$ as parameters. The normalized displacement kernel at time one is analytic in displacement, also after one parameter derivative, by local uniform convergence of the Gaussian sums and their first variations on complex compact sets. Vanishing variation of every even moment forces zero variation of this entire function.

At each moving period $g_\epsilon$, including any moving vector in the kernel, differentiate the equation that the displacement gradient vanishes. The Hessian annihilates $g'_0$. Its kernel is exactly $K$, since Euclidean factors give a negative definite block and the torus contributes a negative sum of squares of all dual lattice covectors with strictly positive coefficients. Thus $g'_0\in K$. This proves \eqref{nil:eq:sub} by taking $g_\epsilon=(I-\epsilon B_0)g$.

It also proves that the moment differential is injective on every fixed-rank stratum. Indeed $K$ has zero variation by the assertion for its vectors. The chosen basis then varies in $K^\perp$ to first order, hence has zero variation too. In particular finitely many moments give a smooth local inverse on each sufficiently small parameter patch.

\end{proof}

\subsection{The center of the vertical bracket}\label{nil:sec:main}\label{nil:S5}

\begin{proof}[Proof of Theorem~\ref{nil:th:main}]
Use the smallest length in Lemma~\ref{nil:le:read}. Take $V_i$ to be any of the fields projected off the $d$ horizontal gradients with Gram cutoffs, so their limit has zero horizontal projection everywhere. Their coefficients are smooth functions of the bounded Gram entries with bounded first derivatives after cutoff, so \eqref{nil:eq:frame} gives the required uniform $L^\infty$ and derivative bounds. At an interior threshold they span $\Nor$ in the limit. For $w\in\Nor_x$, $D E^{-1}w=[v,w]$ where $v$ is the value of the chosen normal field. Indeed any vertical field with this value has the same limiting derivative in the direction $v$, since derivatives of its scalar frame coefficients in that direction are zero. Apply \eqref{nil:eq:sub} with $K_x=0$. Each element of the nontrivial lattice in Lemma~\ref{nil:le:read} commutes with the whole vertical space. Countably many nested cutoffs suffice.

In three dimensions the trace condition in Section~\ref{nil:S1} applied to the three coordinate vectors gives $A=A^*$. A nonzero central vector $n_0$ implies that $A$ kills $n_0^\perp$, since this is the image of $n_0\times(\cdot)$. Thus $A$ is a multiple of orthogonal projection on the line of $n_0$. Its image is central, proving the remaining assertions.
\end{proof}

For later use, the normal Hessian block of a horizontal field $X$ is
\[
                    H(X)v=(\nabla^\E_v X)_{\Nor},\qquad v\in\Nor.
\]
This is independent of the horizontal extension since normal derivatives of scalar coefficients vanish. It is symmetric by the Hessian symmetry of gradient lifts.

\subsection{A three-dimensional limit with a complex line}\label{nil:sec:CY}\label{nil:S6}

We record pointwise consequences for the intended application. Suppose $n=6$, $d=3$, the smooth spaces are Ricci-flat K\"ahler threefolds with parallel complex volume forms of standard norm, and the horizontal three-space contains a complex line $\LL$ almost everywhere. Equivalently, the horizontal restriction of the complex volume form vanishes. Indeed three real independent vectors have zero complex determinant precisely when their complex span has real dimension four, so their real span meets its $J$-image in a plane. Sections~\ref{ch:cyl3} and~\ref{ch:ang} obtain the vanishing from local periods in the cases where it is used.

The required frame tuples are available by lifting heat gradients and adjoining their $J$ rotations and contractions of $\Re\Omega,\Im\Omega$ against pairs of gradients. Each of the additional fields has zero divergence by skewness and Hessian symmetry, and bounded $L^2$ covariant derivative by Bochner. A real three-frame contains a complex independent pair. Its complex span and the volume contractions give a full six-frame, from which a tuple containing the original three gradients can be selected. As in Section~\ref{ch:five}, in vertical directions the connection operators $S_a$ on the six-space belong to $\mathfrak{su}(3)$ in adapted orthonormal frames, since they differentiate only frame entries, with zero scalar derivative.

Take a local unit vector $\xi$ in $\Hor$ perpendicular to $\LL$ and put $\nu=-J\xi$. Complete $\nu$ by $B,C=JB$ in the vertical space. All frames and formulas may be interpreted on countably many determinant and sign patches. For $a,b\in\{\nu,B,C\}$ and horizontal $X$ write
\[
 \begin{split}
        S_a X &= B_aX+\sum_b\ip{H_{ab}}{X}b,\qquad
              S_a b=-H_{ab}+D_a b,\\
        h&=\sum_a H_{aa}=h_L+h_z\xi,\qquad
          t_{ab}=\ip{H_{ab}}{\xi},\quad T=t_{BB}+t_{CC}.
 \end{split}
\]
Thus $H_{ab}=H_{ba}$ are horizontal, $B_a$ and $D_a$ are skew on the horizontal and vertical spaces respectively. The horizontal block of $\nabla_X^\E a$ is $B_aX$, by symmetry of mixed Hessians. Let $p$ denote the projection of $H_{\nu B}$ onto $\LL$. Use the convention $[v,w]=A(v\times w)$ from the statement of Theorem~\ref{nil:th:main}, with orientation $\nu,B,C$. The local calculation does not require the center assertion. Put $k=\tr A/2$ and $q=h_z-k$.

\begin{corollary}\label{nil:T6}\label{nil:co:CY}
The intrinsic horizontal derivative and the measured divergence on frame margins satisfy
\begin{equation}\label{nil:eq:t}
       \nabla_X\xi=-q X\quad(X\in\LL),\qquad \nabla_\xi\xi=h_L,\qquad
       \Div_{\m}\xi=2k-h_z.
\end{equation}
If $\operatorname{im}A\subset\R\nu$, then $t$ has diagonal entries $h_z-2k,k,k$ and all off-diagonal entries zero.
\end{corollary}
\begin{proof}
Comparing $S_aC=JS_aB$ gives $(H_{aC})_L=J(H_{aB})_L$, so $(H_{\nu\nu})_L=h_L$. Comparing $S_a\xi=JS_a\nu$ and using skewness gives
\[
 \begin{split}
          B_a\xi&=-J(H_{a\nu})_L,\qquad D_a\nu=t_{aC} B-t_{aB} C,\\
          D_aB&=-t_{aC}\nu+d_a C,\qquad D_a C=t_{aB}\nu-d_a B .
 \end{split}
\]
The vertical divergence identities give $d_B=t_{\nu B},d_C=t_{\nu C}$. The complex trace of $S_a$ gives $(B_a|_{\LL})_{\LL}=(t_{a\nu}-d_a)J$. From the defining brackets one obtains
\[
        A=\begin{pmatrix}
                 T&-t_{\nu B}&-t_{\nu C}\\
                 -t_{\nu B}&t_{CC}+d_\nu&-t_{BC}\\
                 -t_{\nu C}&-t_{BC}&t_{BB}+d_\nu
            \end{pmatrix}.
\]
Hence $k=T+d_\nu$ and $q=t_{\nu\nu}-d_\nu$. Differentiate $\xi=J\nu$ horizontally. The normal block of the derivative of $\nu$ lies in the $B,C$ plane and contributes nothing to the horizontal derivative of $\xi$. Projection gives the first two formulas of \eqref{nil:eq:t}. Adding $\ip{h}{\xi}$ to the horizontal trace gives the measured divergence, as in Section~\ref{five:S2}.

If $\operatorname{im} A\subset\R\nu$, symmetry gives $A=2k\,\nu\otimes\nu$. Reading the entries above gives $T=2k$ and $d_\nu=-k$, hence the asserted diagonal form.
\end{proof}

\begin{corollary}\label{localvol:T4}\label{localvol:co:bracket}
The conclusion of Theorem~\ref{nil:th:main} holds on frame regions of arbitrary pointed limits under the same local estimates in unit ball normalization.
\end{corollary}
\begin{proof}
For a nonpoint limit work on nested balls with the larger radius $R$ strictly below the lower limit of the diameters. Such interior balls suffice by recentering. Use the last length in Corollary~\ref{localvol:th:lengths} on the larger ball. It tends to zero since $d<n$. For a point limit the diameters tend to zero by connectedness, so unit ball normalization is probability normalization. Use the global lengths of Theorem~\ref{lengths:T1} instead, with $b_i=\ell_{i,n}\le\diam M_i\to0$. In this case the horizontal space is zero. The heat and frame estimates above use only the Ricci bound, doubling and the stated field bounds at these small times, with no lower diameter bound. The positive-density selection of Lemma~\ref{nil:le:read} again gives zero vector kernel and a nonzero lattice. In the local case cut off the frame on a wider ball and the test on the interior one. For example use a bounded-Lipschitz distance cutoff smoothed on the individual smooth manifolds with a uniform gradient bound, so that the frame divergences remain bounded. The local lower bound on $D_{i,b_i}$ used in Lemma~\ref{nil:le:coeff} follows on every strictly interior ball by sampling the centers on the larger ball. The Gaussian tail after \eqref{nil:eq:tail} controls terms reaching the collar. Proposition~\ref{nil:pr:var} then kills the lattice under each vertical bracket operator. Use a countable covering.
\end{proof}
\par\endgroup

\section{A cylinder with a surface factor}\label{ch:cyl3}

\begingroup
\newcommand{\dual}{^{\flat}}
\newcommand{\HHv}{\mathcal H}
\newcommand{\BB}{\mathcal B}

\subsection{Splitting over a compact surface}\label{cyl3:S1}
Take closed connected Ricci-flat K\"ahler threefolds $(M_i,g_i)$ with parallel complex volume forms, and measure lengths in units $s_i>0$. Set
\[
          h_i=s_i^{-2}g_i,\qquad B_i=\vol_{g_i} B_{s_i}(p_i),
               \qquad \m_i=B_i^{-1}\dvol_{g_i}.
\]
Assume pointed measured convergence to
\[
                      \R\times K,\qquad \dd r\,\dd\nu,
\]
where $K$ is compact of essential dimension two. As usual $\lambda_{j,i}$ denotes the first minimum of the integral lattice modulo torsion in the $L^2(g_i)$ norm of harmonic forms of real degree $j$, with empty minimum $+\infty$. For the first minimum restricted to classes of zero real cup square write $\lambda^0_{2,i}$. We suppose
\begin{equation}\label{cyl3:eq:latt}
             \lambda^0_{2,i}s_i^2/\sqrt{B_i}\longrightarrow\infty,\qquad
             \lambda_{3,i}s_i^3/\sqrt{B_i}\longrightarrow\infty .
\end{equation}

Use the horizontal space $H=\R T\oplus TK$ with $T=\partial_r$ as a real three-plane in the ambient $\SU(3)$ space almost everywhere, in the sense of Section~\ref{cyl:S2}. The K\"ahler form is $\omega$ and the complex volume form $\Omega$. Limit tensors use subselection.
\begin{theorem}\label{cyl3:T1}\label{cyl3:th:main}

\begin{enumerate}
\item $TK$ is a complex line and $JT$ is normal to $H$ almost everywhere.
\item The normal bracket is zero. The normal direction $JT$ is parallel in the localized ambient connection.
\item $\nu$ is proportional to $\HHH^2$. The space $K$ is a nonnegatively curved Alexandrov surface homeomorphic to the sphere, or a flat two-torus.
\end{enumerate}
\end{theorem}

\subsection{Inputs and the axial rotation}\label{cyl3:sec:input}\label{cyl3:S2}
First, $\Omega_H=0$ almost everywhere. Indeed at a regular Lebesgue point with nonzero evaluation, a degree-one bump in three almost Euclidean coordinates has nonzero pairing with a component of the parallel complex volume form after passing first to the limit and then to the tangent. At each fixed small radius the bump gives an integral three-class of norm $O(\sqrt{B_i}s_i^{-3})$, which contradicts \eqref{cyl3:eq:latt}. For clarity, use only the local normalization at the start of the proof of Proposition~\ref{sweep:pr:diff} and the degree-one map of Section~\ref{sweep:S3}. The normalized tuple converges after rescaling to orthogonal coordinates. The contractions at the center are Lebesgue values, so the limiting integral is, up to sign, the selected nonzero unit-frame evaluation times the positive density. Choose a component and a fixed radius giving nonzero pairing before lifting the three functions with a common exterior collar. No compactness of the cylinder or signed potential on it is required. Consequently the real three-plane $H$ contains a complex line, by the determinant criterion. We also use the circle test of Lemma~\ref{cyl:T3}. Writing
\[
                   Y=(JT)_H,\qquad t=|Y|\le1 ,
\]
we have $\int_K\dd u(Y)\,\dd\nu=0$ for every Lipschitz $u:K\to\R/\Z$, by \eqref{cyl3:eq:latt}. Since $Y\dual=\iota_T\omega_H$, testing with real functions modulo one gives $\Div Y=0$.

We list the analytic inputs used below.
\begin{enumerate}
\item We use the standard $\RCD$ calculus and scalar approximation results \cite{arXiv-1407.0809,arXiv-1605.07908}. By splitting $K$ is $\RCD(0,5)$. The upper mass bound of Theorem~\ref{density:T1} gives $\nu(B_a(y))\le C_K a^2$ for small $a$ at every point.
\item We use the localized ambient connection in Section~\ref{nil:S6} and Section~\ref{five:S2}. For the vertical space $\VV=H^\perp$ the operators $S_v=\nabla^E_v$ in adapted frames belong to $\mathfrak{su}(3)$, with no scalar part. For vertical $v,w$ and horizontal $X$ write
\begin{equation}\label{cyl3:eq:conn}
 (S_vX)_H=\BB_v X=(\nabla^E_X v)_H,\qquad
          \HHv_{vw}=-(S_v w)_H=\HHv_{wv}.
\end{equation}
The $\BB_v$ are skew. The trace defect $\Delta f-\tr\Hess f$ for a scalar test equals $\ip{\sum_a\HHv_{aa}}{\nabla f}$ in an orthonormal vertical basis. Since the axial coordinate has lifts with Hessians tending to zero in local $L^2$, $T$ and $JT$ are parallel for the ambient connection. By Corollary~\ref{localvol:T4} the vertical bracket $[v,w]=S_vw-S_wv$ has image of dimension at most one. In particular we are using the fine-scale heat variation in Section~\ref{ch:nil}, in its local form.
\item For any local harmonic function $v$ on $K$ we will use
\begin{equation}\label{cyl3:eq:hod}
 \frac12\Delta_K |\dd v|^2\ge
 \left(|\Hess_K v|^2+\sum_{a,b}|\ip{\HHv_{ab}}{\nabla v}|^2\right)\nu
\end{equation}
in the measure sense. When the normal coefficients can depend on the axial variable, read the inequality on the product, multiplying the left measure by axial Lebesgue measure and using the product measure on the right. Lift $v$ independently of the axial coordinate, and use local harmonic approximations on the original manifolds \cite{arXiv-1703.04939}. The approximants converge strongly in local $W^{1,2}$ and their gradients are uniformly bounded on smaller balls. To pass $\Delta|\dd v_i|^2/2=|\Hess v_i|^2$ to the limit, test against nonnegative compactly supported Lipschitz functions with uniformly converging, nonnegative strong Sobolev lifts supported in an interior collar, as in Section~\ref{sweep:sec:limit}. Integrate the Laplacian once by parts, pairing the weak gradients of the squared lengths against the strongly converging test gradients. Indeed the gradient squares converge strongly and have locally bounded Sobolev norms by the smooth identity and interior estimates. The limiting horizontal block is the intrinsic Hessian by the gradient product rule. The normal block is the pairing in \eqref{cyl3:eq:hod}. Use lower semicontinuity in the components, testing the squared norm against bounded combinations of frame tensors with Gram cutoffs, and exhaust the frame regions. The singular part of the limit measure is nonnegative.
\end{enumerate}

\begin{lemma}\label{cyl3:T2}\label{cyl3:le:flow}
The field $Y$ generates a continuous one-parameter group of measure-preserving isometries of $K$. Its orbits have speed at most one.
\end{lemma}
\begin{proof}
For real Laplace eigenfunctions $f,g$ on $K$ we have
\[
                   \int_K (Yf)\Delta g+(Yg)\Delta f\,\dd\nu=0 .
\]
To verify this use the smooth divergence-free fields $J_i\nabla r_i$ on a strip, where $r_i$ are the approximations in Lemma~\ref{frame:T2}. Their derivatives tend to zero in local mean square. Test with lifts of $f,g$ times the same smooth axial cutoff. On the smooth spaces integration by parts leaves just the symmetric derivative of the field applied to the gradients, up to the common factor $-2$. The cutoff can be implemented by smooth composition with $r_i$ and an outer collar. Use strong convergence of the lifted gradients and Laplacians. In the limit the terms with second axial derivative of the cutoff integrate to zero by $\int_K Y(fg)=0$. This proves the claim.

The derivation $Y$ therefore acts by a skew matrix on each eigenspace. In fact it is skew by zero divergence, and distinct eigenvalues give zero cross terms by the displayed identity. Evaluate a real orthonormal eigenbasis on $K$ and push the measure forward to the product of the compact coordinate ranges, viewed inside a countable product of lines. Exponentiating the matrices preserves this law. For finitely many whole eigenspaces, the integral of the derivative of any smooth function of the coordinates along the matrix field is zero by the chain rule and $\Div Y=0$. Apply this also after the finite matrix flow and differentiate the integral. This proves invariance in the product, hence invariance of the support. Since eigenfunctions separate points by uniform heat approximation, the evaluation map is a homeomorphism onto the support. This gives a continuous action on $K$.

The pullbacks commute with the heat semigroup and are multiplicative. They preserve squared gradient lengths by the semigroup formula for the energy density, or by polarization and testing the Dirichlet energy of products. Hence they preserve the metric by Sobolev-to-Lipschitz and the same assertion for inverses. Finite spectral sums approximate one-Lipschitz functions uniformly with Lipschitz constants at most $1+o(1)$ by heat smoothing and then truncation at fixed positive time. The derivative bound $|Yf|\le\Lip(f)$ holds everywhere for finite sums by continuity. Apply it to these approximations to get the speed assertion. The generator on Lipschitz functions agrees in $L^2$ with $Y$ by approximation in $W^{1,2}$ and closedness of the generator.
\end{proof}

\subsection{The orbit space}\label{cyl3:S3}
Assume $Y$ is nonzero in $L^2$. Its flow has closure a positive-dimensional torus $G$ by the Lie group theorem \cite[Corollary~1.2]{arXiv-1609.02098}. The quotient $Q=K/G$ is $\RCD(0,5)$ for the pushforward of $\nu$, and almost every stabilizer is trivial. Apply \cite[Theorems~1.1 and~4.7]{arXiv-1704.05428}. For each of countably many fixed orbits through a dense set, the stabilizer at almost every point is contained in a conjugate of the stabilizer of the chosen orbit representative. Since $G$ is abelian, intersecting these full-measure sets shows that almost every stabilizer fixes a dense set and hence is trivial by effectiveness. We recall the elementary dimension and coordinate details, so a Lipschitz orbit bound in all torus directions is unnecessary.

Near a free orbit there are Lipschitz equivariant functions into $G$ with $G$ acting by translation. For each basis character take the same character on the orbit, approximate uniformly there by Lipschitz functions, extend the approximants and average with the character to obtain an equivariant complex function nonzero on this orbit. Divide by the modulus on a smaller invariant neighborhood. The orbit is homeomorphic to $G$ by compactness. If $Q$ is a point, a character nonconstant along the flow thus gives a Lipschitz circle-valued function with constant nonzero angular derivative on $Y$. Its angle differential contradicts Section~\ref{cyl3:sec:input}.

Otherwise, writing $k$ for the essential dimension of $Q$, on such a neighborhood the map consisting of the equivariant function and the quotient map is Lipschitz into $G\times Q$. The image measure is the product of Haar probability and the quotient measure there, by invariance. By rectifiability and density \cite[Theorem~1.1]{arXiv-1405.2222}, \cite[Theorem~4.1]{arXiv-1701.03906}, on the rectifiable pieces of $Q$ this product is absolutely continuous in dimension $\dim G+k$. Since $\nu$ is concentrated on countably many two-dimensional rectifiable pieces, $\dim G+k\le2$. Thus $G$ is a circle and $Q$ is a circle or compact interval \cite[Theorem~1.1]{arXiv-1505.00420}. Use the flow parameter as the group coordinate, of period $P>0$. In an interior length coordinate $x$ on $Q$ the quotient measure is $\rho(x)\,\dd x$, with $\rho$ positive and locally Lipschitz by the one-dimensional curvature-dimension inequality.

Every interior orbit is free. To see this, take a short minimizing segment of $Q$ with the given point in its interior and free orbits at the two ends. Lift to a minimizing geodesic between the end orbits realizing their quotient distance. Any stabilizer at the intermediate point can be applied to the second part. The resulting concatenation still realizes the quotient distance, so nonbranching \cite[Theorem~1.3]{arXiv-2009.07956} forces the second part to be fixed. This proves the assertion.

If there is no fixed orbit, there is a global Lipschitz circle-valued function transforming by a nonzero character. In fact over an interval take a geodesic realizing the distance of the end orbits as a continuous section. Over a circle take local sections on consecutive arcs and match at the endpoints by rotations, allowing a continuous interpolating rotation on the last arc. In the interval case take a positive multiple of both finite stabilizer orders at the ends. The corresponding character on orbits based at the section gives a continuous equivariant function, by the compact quotient description from the section times $G$. In the circle case use the first character. Approximate by a Lipschitz equivariant function and normalize as above. This again contradicts Section~\ref{cyl3:sec:input}. It suffices to rule out an interval with a fixed point over $x=0$.

\Needspace{5\baselineskip}
\subsection{Coordinates over the interior}\label{cyl3:S4}
Write $Q=[0,a]$ and use the letter $x$ also for the quotient coordinate on $K$. Then $|\dd x|=1$ almost everywhere in the interior by the distance function property since $x$ is the distance to the initial orbit. In a local equivariant circle coordinate $z_0$ the measure is $\rho(x)\,\dd x\,\dd z_0/P$ by invariance.

On any sufficiently small open subinterval in the interior choose $z_0$ Lipschitz equivariant of period $P$, using local real lifts in differential expressions. We have
\[
                 Yx=0,\qquad Yz_0=1,\qquad t\ge 1/\Lip(z_0)
\]
almost everywhere, with the last bound using the circle metric of period $P$. These identities follow by differentiation of the action, using Lemma~\ref{cyl3:le:flow} in local charts. The scalars $t$ and $\alpha=\ip{\dd z_0}{\dd x}$ are invariant, hence measurable functions of $x$. Replace $z_0$ by
\[
                   z=z_0-\int_{x_*}^{x}\alpha(u)\,\dd u
                           \pmod P .
\]
Then
\begin{equation}\label{cyl3:eq:z}
          \dd z=t^{-2}Y\dual,\qquad
            |\dd z|=1/t,\qquad \Delta z=0 .
\end{equation}
The first two follow from the two-dimensional tangent space. For the third use the divergence-free field $Y$ and invariance of $t$, testing first on local lifts with compact supports and integrating along orbits. The corrected coordinates from different subintervals differ by constants on overlaps by the vanishing derivative. Thus they patch, after adding constants, on the interval $0<x<a$ to a locally Lipschitz circle coordinate, equivariant for the first character.

Cover each compact substrip by small angular charts. On each chart a real lift of $z$ is Lipschitz harmonic with locally square-integrable Hessian. Differences of lifts are locally constant multiples of $P$, so the differentials agree on overlaps. Thus $t^2=|\dd z|^{-2}$ is locally Sobolev, and $Y=t^2\nabla z$ has its intrinsic derivative by the product rule. An invariant Sobolev function corresponds locally to an ordinary one-dimensional Sobolev function of $x$, with the same derivative norm. To see this, approximate by Lipschitz functions and average over the circle. Use $|\dd x|=1$ and the locally positive continuous density. In particular $Yt=0$.

\subsection{Superharmonicity of the squared speed}\label{cyl3:S5}
\begin{lemma}\label{cyl3:T3}\label{cyl3:le:normal}
On the interior strips $\nabla Y$ is skew and
\begin{equation}\label{cyl3:eq:norm}
                    \sum_{a,b}|\ip{\HHv_{ab}}{Y}|^2
                                  \ge |\nabla Y|^2
\end{equation}
almost everywhere.
\end{lemma}
\begin{proof}
All operations are on the determinant regions of Section~\ref{cyl3:sec:input}. Set $s=(1-t^2)^{1/2}$. On $s=0$, $JT$ is horizontal, so $\nabla Y=0$ there by locality in the parallel equation. On $0<t<1$ write
\[
          X=Y/t=t JT+s w,\qquad n=s JT-t w ,
\]
where $w$ is a unit vector in the complex orthogonal complement of $T,JT$. The remaining horizontal direction in $TK$ is $e=Jw$ up to sign. Indeed it is perpendicular to $JT,w$ and $\Omega(T,X,\cdot)$ vanishes on it, so it belongs to the complex span of $T,w$. Complete the frame of the four-dimensional orthogonal complement by $B,C=JB$ with the volume normalization. Then $n,B,C$ are the vertical directions. Use additional positive thresholds for $s,t$ when making the frame changes.

Each $S_a$ fixes $T,JT$ infinitesimally and acts by $\mathfrak{su}(2)$ on the complement. In the indicated frame its action is
\begin{align*}
  S_a w&=A_a e+D_a B+E_a C,&
  S_a e&=-A_a w-E_a B+D_a C,\\
  S_a B&=-D_a w+E_a e-A_a C,&
  S_a C&=-E_a w-D_a e+A_a B .
\end{align*}
This follows by complex linearity, skewness and zero complex trace. Thus
\[
   \HHv_{an}=t A_a e,\qquad
   \HHv_{aB}=sD_a X-E_a e,\qquad
   \HHv_{aC}=sE_a X+D_a e .
\]
By symmetry,
\begin{equation}\label{cyl3:eq:sym}
 D_n=E_n=A_B=A_C=0,\qquad E_B=D_C,\qquad D_B=-E_C .
\end{equation}
Now $[B,C]=0$ and on the plane of $B,C$ the two columns $[n,B],[n,C]$ are the columns of
\[
               \begin{pmatrix}
                     tD_B&A_n+tE_B\\
                     -A_n+tE_B&-tD_B
               \end{pmatrix}.
\]
This is where the bracket estimate enters. It gives zero determinant, so
\begin{equation}\label{cyl3:eq:zero}
                       A_n^2=t^2(D_B^2+E_B^2).
\end{equation}
Since $JT=Y+s n$ is parallel, $\nabla Y=-s\BB_n$. The block $\BB_n$ rotates $X,e$ infinitesimally with coefficient $s A_n$. This proves skewness and gives
\[
   |\nabla Y|^2=2s^4 A_n^2,\qquad
   \sum_{a,b}|\ip{\HHv_{ab}}{Y}|^2
              =2s^2 t^2(D_B^2+E_B^2)=2s^2 A_n^2 .
\]
This proves \eqref{cyl3:eq:norm}.
\end{proof}

\begin{proposition}\label{cyl3:T4}\label{cyl3:pr:fixed}
There can be no fixed orbit over $x=0$.
\end{proposition}
\begin{proof}
On each such chart use a real lift of $z$ and write $l=|\dd z|=t^{-1}\ge1$. The two-dimensional Hessian has squared norm at least $2|\dd l|^2$. In fact its column along the unit gradient is $\dd l$ and is perpendicular to this gradient by $Yt=0$. Symmetry therefore counts its squared norm twice. Similarly the skew endomorphism $\nabla Y$ has squared norm $2|\dd t|^2$. By \eqref{cyl3:eq:z} and Lemma~\ref{cyl3:le:normal}, the normal term in \eqref{cyl3:eq:hod} is at least $2t^{-4}|\dd t|^2=2|\dd l|^2$. Dropping all other nonnegative terms, and testing with an axial bump if necessary, gives
\[
         \tfrac12\Delta_K l^2\ge4|\dd l|^2\nu .
\]
Test with $\phi l^{-4}$ for a nonnegative Lipschitz function $\phi$ of compact support. This bounded Sobolev test is allowed by bounded nonnegative approximation in energy and almost everywhere, since only the integrable lower bound is being tested. The product rule cancels both terms in $\phi l^{-4}|\dd l|^2$, leaving
\[
              \int \ip{\dd(t^2)}{\dd\phi}\,\dd\nu\ge0 .
\]

The inequalities patch on the entire open strip since $l,t$ are independent of the lift. There $l$ is locally bounded and bounded below. Testing by nonnegative functions of $x$ shows that $\rho(t^2)'$ has a nonincreasing representative there.

If the initial orbit is a fixed point $p$, its distance coordinate is $x$, hence
\[
                     \int_0^b \rho(x)\,\dd x\le C b^2 .
\]
On $(b/2,b)$ Cauchy--Schwarz gives a fixed positive lower bound for the integral of $1/\rho$. Consequently $\int_0^b 1/\rho=\infty$. A positive value of $\rho(t^2)'$ anywhere in the interior at a Lebesgue point now contradicts boundedness of $t^2$ by integration toward zero. Thus $t^2$ is nonincreasing. It is bounded below near $x=0$ by a positive number, since it is bounded below on inner strips.

The circle-valued function $\exp(2\pi\sqrt{-1}\,z/P)$ therefore has bounded gradient in a punctured neighborhood of $p$. It extends as a Sobolev function with bounded gradient across $p$. Indeed multiply its real and imaginary parts by cutoffs vanishing on $B_b(p)$ and equal to one outside $B_{2b}(p)$, with gradient $O(b^{-1})$. The volume bound gives bounded energy, hence weak Sobolev compactness, and the gradient is identified off the null point by locality. Local Sobolev-to-Lipschitz gives a continuous extension. The modulus is one and equivariance persists at $p$ by continuity, impossible at a fixed point. This proves the proposition.
\end{proof}

It follows that $Y=0$. Since the three-plane contains a complex line, and $JT$ is vertical, the complex line is precisely $TK$.

\subsection{The complex surface directions}\label{cyl3:S6}
We finish the proof of Theorem~\ref{cyl3:th:main}. Take $n=JT$, $w=X$ any unit vector of $TK$, $e=Jw$, and $B,C$ as before. The same matrix formulas apply with $s=1,t=0$. Symmetry gives
\[
                D_n=E_n=0,\qquad E_B=D_C,\qquad D_B=-E_C .
\]
Also $A_n=0$ since $n$ is parallel and $\BB_n=0$. Thus $[n,B]=[n,C]=0$ and $[B,C]=A_B B+A_C C$. Centrality of the image gives $A_B=A_C=0$. The vertical bracket vanishes. Furthermore $\sum_a\HHv_{aa}=0$ by the displayed identities. In particular
\[
                         \Delta_K u=\tr\Hess_K u
\]
for Laplacian tests on $K$, using the product and interior cutoffs. The trace identity extends by approximation in graph norm. The improved Bochner inequality \cite{arXiv-1412.0441} therefore gives $\RCD(0,2)$, using $|\Hess u|^2\ge(\Delta u)^2/2$ and the Bochner characterization. Since the essential dimension is two, $\nu$ is proportional to $\HHH^2$ by rectifiability and the noncollapse theorem \cite{arXiv-2110.02420}. The theorem of Lytchak and Stadler \cite{arXiv-1812.08225} makes $K$ a nonnegatively curved Alexandrov surface, possibly at this stage with boundary.

For the topology, $\sigma=\omega_H|_{TK}$ is a unit two-form almost everywhere with
\[
                   \int_K\ip{\sigma}{\dd A}\,\dd\nu=0
\]
for every elementary Lipschitz one-form $A$. This follows from the horizontal coclosedness in Lemma~\ref{cyl:T4}, or directly by testing on a strip. Choose two heat tests with independent gradients at a common Euclidean Lebesgue point of the Gram entries and the evaluation of $\sigma$. Normalize the pair there and rescale as at the start of the proof of Proposition~\ref{sweep:pr:diff}. The scaled maps converge up to rotation or reflection to Euclidean coordinates. Compose with the degree-one bump of Section~\ref{sweep:S3} in dimension two, extending by the constant on a collar. The pairing of $\sigma$ with the pullback of normalized area tends to a nonzero number. Indeed the normalized evaluation tends in mean to $1$ or $-1$, the factor $r^{-2}$ is absorbed by volume scaling, and the Euclidean bump has integral one. Fix such a Lipschitz map $F:K\to S^2$ with nonzero pairing.

If $H^2(K,\R)=0$, every complex line bundle on $K$ has a trivial positive tensor power by triangulability and the first Chern class \cite[Proposition~3.10]{HatchVB}. Identify $S^2=\mathbb{CP}^1$ and take a unit section $v$ of such a trivial power of the pulled-back tautological line. We may take $v$ Lipschitz by uniform Lipschitz approximation in the ambient tensor space, orthogonal projection onto the line power and normalization. Then $(2\pi\mathrm i)^{-1}\langle v,\dd v\rangle$ is elementary and its differential is, up to sign, that positive multiple of the pulled-back normalized area form. This follows from the Hopf connection formula in local unit frames, since the change of phase adds a locally exact differential. This contradicts the pairing.

Thus $K$ is closed and orientable. A closed orientable surface of nonnegative Alexandrov curvature is either a topological sphere or a flat torus. For instance, if the fundamental group is infinite the complete universal cover contains a line by cocompactness. Indeed recenter midpoints of arbitrarily long minimizing segments in a compact fundamental set and pass to a limit. The lifted length metric is complete and locally of curvature at least zero. Globalization, splitting and one-dimensional classification \cite[Theorems~8.30, 16.21 and~15.18]{AKP} give a transverse line, since the cover is a simply connected surface without boundary. The resulting orientable compact flat quotient is a torus. In the finite fundamental group case use the classification of surfaces. This completes the proof.
\par\endgroup

\part{Angular periods and the fourth length}\label{part:VI}

\section{Angular data and periods on polygons}\label{ch:ang}

\begingroup
\newcommand{\MF}{\mathcal M}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Hor}{\mathcal U}
\newcommand{\Lin}{\mathcal L}
\newcommand{\Bun}{\mathcal B}
\newcommand{\volor}{\mathrm{or}}
\newcommand{\RZ}{\mathbb R/\mathbb Z}
\newcommand{\HessA}{\mathsf H}

\subsection{The angular space in a three-dimensional limit}\label{ang:S1}

Let $M_i$ be closed connected Ricci-flat K\"ahler threefolds of diameter one. We use parallel complex volume forms $\Omega_i$ normalized to be products of three unitary coordinate differentials, with each real coordinate differential of norm one. Write $\omega_i$ for the K\"ahler forms and $\m_i$ for the volume probabilities. Assume that the third Betti numbers are bounded and that
\[
          (M_i,\dist_i,\m_i)\ \longrightarrow\ (X,\dist,\m)
\]
in measured Gromov--Hausdorff sense, with essential dimension three. Define $\Lambda_{3,i}$ to be the shortest nonzero length in integral cohomology of degree three modulo torsion, using harmonic representatives in $L^2(\m_i)$. With unscaled diameter $D_i$, volume $V_i$ and ordinary integral Hodge minimum $\lambda_{3,i}$ this length is $D_i^3\lambda_{3,i}/\sqrt{V_i}$.

Write $a_i$ for the fourth of the six typical lengths of Section~\ref{ch:lengths}, in diameter units. We have $a_i\to0$. Suppose
\begin{equation}\label{ang:eq:min}
                         a_i\Lambda_{3,i}\longrightarrow\infty .
\end{equation}
For example, this holds for $D_i\to\infty$, $V_i$ fixed, and ordinary $\lambda_{3,i}$ bounded below. In fact $a_i^3\gtrsim V_i D_i^{-6}$ by the product of the typical lengths.

We use the measured real six-space $\EE$ over the limit and the horizontal tangent three-space $\Hor$ of Sections~\ref{ch:five} and~\ref{ch:nil}. A statement about these spaces is almost everywhere, after subsequence extraction. Write $\Ver=\Hor^\perp$. By the degree-three test, $\Omega$ vanishes on $\Hor$ and
\[
    \Hor=\Lin\oplus\R\xi,\qquad
    \Ver=\R J\xi\oplus\WW,\qquad
    \WW=(\Hor+J\Hor)^\perp .
\]
Here $\Lin,\WW$ are complex lines and $\xi$ is a unit vector up to sign. To recall the test, at a Euclidean Lebesgue point of nonzero horizontal evaluation, use a smooth degree-one bump to $S^3$ in three approximate Euclidean coordinates. On the approximants take a fixed sufficiently small radius with an outer collar. The pulled-back integral volume form has bounded pointwise norm at this radius and pairs nontrivially with the parallel form by convergence of the contractions and then Euclidean rescaling. This contradicts \eqref{ang:eq:min}.

In the product $\R^3\times T_x$ at scale $a_i$ from Section~\ref{ang:sec:fields}, $\Ang_x\subset\Ver_x$ denotes the tangent space of the flat torus. Its dimension $m_0$ is the number of lengths comparable to $a_i$ after extraction.

\begin{theorem}\label{ang:T1}\label{gap4:T1}\label{gap4:th:angle}\label{ang:th:single}
For one or two leading circles the angular space satisfies
\[
               m_0=1\ \Longrightarrow\ \Ang=\R J\xi,\qquad
               m_0=2\ \Longrightarrow\ \Ang=\WW
\]
almost everywhere.
\end{theorem}

We treat all three ranks until the last step. No degree-two minimum enters the proof.

\subsection{Frames, angular data and the normalization of measure}\label{ang:sec:fields}\label{ang:S2}

Take the countable heat family $\mathcal T$ of \eqref{lastdir:eq:core} on $X$. On frame thresholds use three independent gradients and complete to a six-frame with rotations by $J_i$ and contractions of the real and imaginary parts of $\Omega_i$ on two gradients. We choose from the resulting list to keep the original three gradients. A complex independent pair exists in a real three-space. The approximating fields $E_{i,j}$ are uniformly bounded for each tuple, with bounded $L^2$ covariant derivatives, bounded divergences and bounded gradients of the divergences. Indeed for heat gradients these bounds follow by fixed positive time smoothing and Bochner, and the other divergences are zero by skew symmetry. Use the original fields before any Gram normalization in these bounds. All references to a frame with margin allow a smaller positive lower threshold for its Gram determinant. Gram entries and parallel tensor evaluations converge strongly in $L^2$ and weakly in $W^{1,2}$ on subsequences. The Gram entries of horizontal gradients agree with the intrinsic ones. We use the frame-independent identifications on overlaps as in Section~\ref{five:S2}.

For a heat potential $v$ let $\HessA(v)$ denote the weak ambient limit of its lifted Hessians, in the measured frames. The trace is $\Delta v$, its horizontal block is the intrinsic Hessian, and
\begin{equation}\label{ang:eq:budget}
                   \|\HessA(v)\|_2\le\|\Delta v\|_2 .
\end{equation}
This follows from strong convergence of the Laplacians, the smooth integrated Bochner identity and lower semicontinuity, exhausting by determinant thresholds. The horizontal block can be tested on pairs of heat gradients by the first derivative formula for Gram entries. The graph density in the proof of Corollary~\ref{lastdir:co:rank} gives the extension to $D(\Delta)$. Put $h(v)=\tr_{\Ver}\HessA(v)$. In particular the trace convention of Section~\ref{ch:density} gives
\begin{equation}\label{ang:eq:W}
     \int W\Delta v\,\dm=-\int h(v)\,\dm,\qquad
       W=\log w,\qquad w=\frac{\dd\m}{\dd\HHH^3},\qquad 0<w\le C_X
\end{equation}
almost everywhere. Hausdorff measure has the Euclidean normalization.

\subsubsection{The torus and its mass factor}

At scale $a_i$ use the cycles \eqref{nil:eq:ratio} for $s=1/(2m+1)$, even $m\ge2$ and the given frame. After determinant cutoffs their coefficients have uniform $W^{1,2}$ bounds and converge strongly in $L^2$. Lemma~\ref{nil:T2} identifies them on a flat quotient and recovers the subgroup from the maximum set of the normalized translation heat kernel. This works also in moving orthonormal frames by polynomial substitution.

At a typical center a pointed rescaling by $a_i$ in length therefore gives a flat translation quotient. The typical volume comparisons are
\begin{equation}\label{ang:eq:typical}
         \m_i(B_r(y))\asymp_\epsilon
                       \prod_{j=1}^6 \min(1,r/\ell_{i,j})
\end{equation}
at all radii outside a set of probability $\epsilon$, with $\ell_{i,1},\ell_{i,2},\ell_{i,3}\asymp1$. In particular the limit with measure divided by $a_i^3$ has positive locally finite mass, with large radius exponent three and small radius exponent $3+m_0$ for the comparison block of size $m_0$. Thus its real factor has dimension three, exhausted by the three horizontal gradient directions, and its torus has dimension $m_0$. This gives
\begin{equation}\label{ang:eq:product}
      \big(\R^3\times T_x,\ w_0(x)\,\dd y\,\dd\mu_{T_x}\big),
      \qquad T_x=\Ang_x/\Lambda_x,\qquad
                          0<w_0(x)<\infty
\end{equation}
where $\mu_{T_x}$ is Haar probability. We reserve $\Lambda_x$ for the angular period lattice.

Take random points with uniformly bounded densities relative to $\m_i$ and pass to joint limits. At each fixed positive rational $s$ include
\[
             Z_{i,s}(x)=-\log\big(a_i^3 p_{s a_i^2}(x,x)\big).
\]
These variables are tight by \eqref{ang:eq:typical}, the heat estimates and fixed $s$. For $s a_i^2\le1$ their centered $L^2$ norms are bounded uniformly in $s,i$ by \eqref{lengths:eq:expvol} on the diameter-one manifolds and the diagonal Gaussian bounds. Their smooth bounded truncations with frame cutoffs have bounded Sobolev norm. To see this write $D=E_{i,j}$ and $b=\Div D$. The endpoint calculation for the commutator gives
\begin{equation}\label{ang:eq:comm}
 D\log p_t(x,x)+b(x)=
 \frac{\displaystyle\int_0^t\!\!\int
     \left(2\Sym\nabla D(\nabla p_u,\nabla p_{t-u})
                  +p_{t-u}\ip{\dd b}{\dd p_u}\right)\,\dm_i\,\dd u}
      {p_t(x,x)} .
\end{equation}
All kernels on the right have first variable $x$ and derivatives in the other variable. The left derivative acts on the diagonal function. Indeed on the smooth approximant $[D,P_t](x,x)=D[p_t(x,x)]+b(x)p_t(x,x)$ by integration by parts. As in \eqref{nil:comm}, integrate the derivative of $P_{t-u}DP_u$, now keeping the $\dd b$ term and integrating the divergence term of $[D,\Delta]$ by parts once in space. By the Gaussian and gradient bounds, the first term is bounded by $C\MF|\nabla D|(x)$ and the second by $C\sqrt t\,\|\dd b\|_\infty$. Indeed on $0<u\le t/2$ use the Gaussian at time $u$ times $C/\sqrt{ut}$ for the derivative product after division by the diagonal, and interchange the two times on the other half. Inverting the Gram matrix on a margin proves the assertion. Compactness and exhaustion thus identify each $Z_{i,s}$ in measure with a function on $X$.

Take joint laws of the sampled points $x_i$ in a common compact realization, the scalars above, the cut-off cycles, Gram entries, tensor evaluations and the tight comparison constants in \eqref{ang:eq:typical}. Include the centered maximal functions $(\MF F_i)(x_i)$ for $F_i=|\nabla E_{i,j}|^2$ and $F_i=|\dd b_i|^2$, with $b_i$ any smooth cut-off scalar observable. These too are tight. Indeed doubling, the weak $(1,1)$ inequality and bounded sampling densities give $\Pr\{(\MF F_i)(x_i)>L\}\le C\|F_i\|_1/L\le C'/L$.

After extraction, Skorokhod's theorem gives a coupling in which the countable arrays converge almost surely. The limiting point determines the limits of the strongly convergent observables. Each maximal function stays bounded along almost every sample, so for $r=R a_i$ with $R>0$ fixed
\[
 r^2\fint_{B_r(x_i)}|\nabla E_{i,j}|^2\,\dm_i
   +\fint_{B_r(x_i)}|b_i-b_i(x_i)|^2\,\dm_i=O(r^2).
\]
The first term uses the maximal bound directly. For the second, Poincar\'e gives mean square oscillation $O(\rho^2)$ on every concentric ball of radius $\rho\le r$. By doubling, successive averages at radii $2^{-k}r$ differ by $O(2^{-k}r)$. Summing these differences bounds the deviation of the first average from $b_i(x_i)$ by $O(r)$. Pointed compactness, Lemma~\ref{nil:T2} and heat convergence \cite{arXiv-1701.03906} give \eqref{ang:eq:product} at almost every sample. The scalar limits determine the angular lattice and the diagonal heat kernel determines $w_0$. In fact
\begin{equation}\label{ang:exactmass}
                             w_0=w\quad\text{almost everywhere}.
\end{equation}
Apply Proposition~\ref{lengths:mass} with $s_i=a_i$. The measures in \eqref{ang:eq:product} have precisely its normalization and are nonzero. The same identification holds on every further subsequence in the coupling.

\subsection{Two traces and a covolume}\label{ang:sec:traces}\label{ang:S3}
Let $r=m_0$, $j=3+r$, $A$ the Euclidean covolume of the period lattice, and $e(v)=\tr_{\Ang}\HessA(v)$. Put
\[
             W_3=\log w_0,\qquad W_j=\log(w_0/A).
\]

\begin{lemma}\label{ang:T2}\label{gap4:T2}\label{ang:le:chain}
The functions $W_3,W_j$ are in $L^2(\m)$, and $W_3=W$. For any bounded smooth $\Phi$ with bounded first derivatives and any $v\in D(\Delta)$,
\begin{equation}\label{ang:eq:chain}
  \int\Phi(W_3,W_j)\Delta v\,\dm
     =-\int \Big(\Phi_3 h(v)+\Phi_j\big(h(v)-e(v)\big)\Big)\,\dm ,
\end{equation}
where subscripts refer to the two arguments. The separate linear identities hold as well.
\end{lemma}
\begin{proof}
Use two heat times before taking any derivatives on the limit. For fixed rational $s>0$ the limit in measure of $Z_{i,s}$ is
\[
       Z_s=W+\tfrac32\log(4\pi s)
                       -\log\sum_{\lambda\in\Lambda_x^*}
                                  e^{-4\pi^2s|\lambda|^2}
\]
by \eqref{ang:eq:product}. Subtracting $\tfrac32\log(4\pi s)$ at $s\to\infty$ gives $W_3$. Subtracting $\tfrac j2\log(4\pi s)$ at $s\downarrow0$ gives $W_j$ since the sum is asymptotic to $A/(4\pi s)^{r/2}$. Each passage is weak in $L^2$ as the uniform centered bound and convergence in probability to finite values bound the means.

For a lifted heat test $v_i$, \eqref{ang:eq:comm} gives
\begin{equation}\label{ang:heat-trace}
 \nabla v_i\cdot\nabla Z_{i,s}
       \ \rightharpoonup\ \Delta v-\HessA(v):B_s,\qquad
 B_s=-2s\,\frac{\nabla^2 p_s^{G_x}(0,0)}{p_s^{G_x}(0,0)}
\end{equation}
in $L^2$, with the Hessian in the displacement variable and zero extension on the vector kernel. Indeed the divergence-gradient term costs $O_v(a_i\sqrt s)$. Test the first term as in the denominator calculation of Proposition~\ref{nil:pr:var}. At the Hessian insertion the other factors converge strongly by Lemma~\ref{nil:le:coeff}. One can exhaust by finite unions of frame margins there, since the missed integral is bounded by a constant times the square root of the missed mass by the heat bounds and the uniform Hessian estimate. On the flat product the convolution of the two gradients gives the negative displacement Hessian, independently of the inner time. This proves \eqref{ang:heat-trace}.

On $\Hor$ the tensor $B_s$ is the identity. Its angular block has the two formulas
\[
     8\pi^2 s\,\mathbb E(\lambda\otimes\lambda)
          =I_{\Ang}-(2s)^{-1}\mathbb E(\gamma\otimes\gamma),
\]
with normalized weights $e^{-4\pi^2s|\lambda|^2}$ on frequencies and $e^{-|\gamma|^2/(4s)}$ on periods. Differentiate the two heat series at zero displacement. These expressions bound the block between zero and the identity and give those limits at infinity and at zero, respectively. Thus the right side of \eqref{ang:heat-trace} tends in $L^2$ to $h(v)$ and $h(v)-e(v)$, respectively.

Apply the ordinary chain rule on $M_i$ to $\Phi$ of the two diagonals at parameters $s^{-1},s$ with the respective constants subtracted. Integrate by parts against $v_i$. Send $i\to\infty$ first and then $s\downarrow0$. The partial derivatives of $\Phi$ converge strongly by boundedness and convergence in measure. This proves \eqref{ang:eq:chain}. The linear identities follow by the same calculation, and graph approximation gives the assertion for $D(\Delta)$ by \eqref{ang:eq:budget}.

\end{proof}

\paragraph{A common truncation test.}\label{ang:absorb}
On a compact probability space with a self-adjoint Laplacian, constants as kernel and a positive spectral gap, let $0\le F_N\le F$ be bounded approximations converging almost everywhere to the finite function $F$. Suppose for all tests in a graph core that
\[
 \left|\int F_N\Delta v\,\dm\right|
     \le \theta\|F_N\|_2\|\Delta v\|_2+D\|\dd v\|_2,
                         \qquad 0\le\theta<1.
\]
Then $F\in L^2$. Indeed extend to $D(\Delta)$ and solve $\Delta v=F_N-\int F_N\,\dm$. Poincar\'e gives
$\|F_N-\int F_N\,\dm\|_2\le\theta\|F_N\|_2+C_XD$.
Thus
\[
   \big(1-\theta-\m(F>R)^{1/2}\big)\|F_N\|_2\le R+C_XD
\]
by splitting the mean at $R$. Fix a large $R$ and apply Fatou.

\begin{proposition}\label{ang:T3}\label{gap4:le:ratio}\label{ang:pr:integrate}
The mass per unit torus volume $Q=w_0/A$ belongs to $L^2(\m)$.
\end{proposition}
\begin{proof}
Let $P$ project onto $\Ver\ominus\Ang$. Thus $h(v)-e(v)=P:\HessA(v)$. Put
\[
 f=\chi_N(W_j),\quad g=\chi_N'(W_j),\qquad
                       \chi_N(t)=\frac{e^t}{1+e^t/N}.
\]
Then $0\le g\le f\le Q$ and $2f+g\to3Q$. By \eqref{ang:eq:chain} and $\tr\HessA(v)=\Delta v$,
\[
 \int(2f+g)\Delta v\,\dm
              =\int g\,(I-2P):\HessA(v)\,\dm .
\]
The reflection has Hilbert--Schmidt norm $\sqrt6$ in every rank. Since $3g\le2f+g$, the common test applies by \eqref{ang:eq:budget} with $\theta=\sqrt6/3<1$ and $D=0$.
\end{proof}

\subsection{Geodesics with angular data}\label{ang:sec:paths}\label{ang:S4}

This section and the next allow $m_0\ge1$. We use a finite number of independent samples from $\m$ as vertices, and the constant-speed minimizing geodesics between them. Almost surely each is uniquely defined. Use the corresponding construction on $M_i$.

\begin{lemma}\label{ang:T4}\label{ang:le:paths}
On subsequences one can couple the samples and edges so that the following statements hold almost surely.
\begin{enumerate}
\item Every limiting edge is covered by finitely many parameter intervals with a heat gradient frame with margin on each interval. The Gram entries and tensor contractions for these frames are continuous on the intervals. Convergence of their lifts along the approximating edges is uniform.
\item If $t_i\to t$ on an edge, the limits in units $a_i$ at $\gamma_i(t_i)$ have the form \eqref{ang:eq:product}, with angular lattice and mass factor continuous along the limiting edge in the measured frames. They agree almost everywhere in time and at the vertices with the data on $X$. Along the edge the period lengths in local bases and the norms of the inverse bases stay bounded, and the measures of balls of radius $C_1 a_i$ are at most $C_2(C_1)a_i^3$. Constants here may depend on the sample.
\item On each frame interval and on fixed bounded balls in the rescaled units the horizontal coordinates can be taken from the original three heat potentials with their Gram matrix normalized at the center. One can choose smooth circle-valued lifts of each basis character with uniformly bounded scaled gradients converging in frame components in local mean square to its covector in $\Ang$. Local bases of the angular character lattice can be transported continuously along the edge. The changes of charts on the approximants between centers a bounded distance apart in $a_i$ units induce this same transport in the limit.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a common metric realization and the joint laws of positions and paths. Tightness of the paths and convergence to the limit geodesics follow from compactness and uniqueness for almost every pair. For each fixed time the position laws have bounded densities with respect to volume probabilities, uniformly in time. For $t\le1/2$ hold the final vertex fixed and contract the initial one towards it by the fraction $t$, with density cost at most $(1-t)^{-6}$. Interchange the vertices on the other half. This works also in the limit. In particular the paths have bounded compression. For a Sobolev function on the limit its continuous representative along almost every path agrees everywhere there with its quasi-continuous representative. To see this, approximate by Lipschitz functions, using bounded compression, the uniform speed bound and the one-dimensional Sobolev bound along paths. A capacity-zero exception is avoided by almost every path by the same estimate on cutoffs of open neighborhoods.

We give one estimate for all centers and small radii at once. For any $F\ge0$ on an approximant or on the limit, writing $\m_i$ for the corresponding measure, bounded speed and bounded compression give
\begin{equation}\label{ang:eq:energy}
   \Pr\left\{\sup_{t,\,0<r\le1}
              r\fint_{B_r(\gamma_i(t))} F\,\dm_i>\lambda\right\}
                      \le C\|F\|_1/\lambda .
\end{equation}
Indeed choose disjoint offending balls whose fivefold dilations cover all possible offending centers. To hit $5B_r$ the path must spend at least $c r$ time in $6B_r$, including at an endpoint. The probability of the hit is at most $C\m_i(B_r)/r\le C\int_{B_r} F\,\dm_i/\lambda$. Sum over the disjoint balls. Local versions use a larger collar.

Here is a direct rank argument along paths. Apply \eqref{ang:eq:energy} on $X$ with $F=|\dd b|^2$ for a Sobolev scalar $b$. Poincar\'e and concentric telescoping give mean square deviation at most $Cr$ from a precise value at every path point on balls of small radius $r$. Indeed the successive differences of averages are bounded by $C(2^{-j}r)^{1/2}$. The values are continuous along the path by comparison of overlapping balls, so agree with the path representative by bounded compression.

Almost surely every point on the path is Euclidean regular by Corollary~\ref{density:paths}. Use the countable local harmonic tuples in Lemma~\ref{cap:le:dec} and the paragraph following its proof. At such a point the mean Gram matrix of the corresponding tuple on the balls of radii $r=\theta^j r_0$ is bounded below by $c r^{2\epsilon}I$ by \eqref{cap:eq:transport}. Each entry differs from its precise value in mean by at most $C\sqrt r$. Since $2\epsilon<1/2$, the precise Gram matrix has no null vector. The graph norm approximation at the end of the proof of Corollary~\ref{lastdir:co:rank} transfers this rank to the countable heat family. This uses only the approximation and avoidance of its capacity-zero exceptions. Thus finitely many frame intervals with margin cover the edge.

For the approximants include in the joint laws the restrictions to the paths of the countable bounded Sobolev observables in Section~\ref{ang:sec:fields}. Their expected squared derivative integrals are bounded, giving tightness in the uniform topology. Their limits are the specified representatives by strong convergence, bounded compression and continuous approximation.

Apply this with $F=G_i^2+\sum|\dd b_i|^2$, where $G_i=\sum_j|\nabla E_{i,j}|$ for a fixed tuple and the $b_i$ are any finite list of smooth cut-off observables, including Gram entries and tensor evaluations. Also let $H_i$ be the sum of the norms of an orthonormal harmonic three-basis in $L^2(\m_i)$. By the Betti bound, doubling and bounded compression, for each positive integer $R$ the following variables have bounded expectation.
\begin{equation}\label{ang:eq:cost}
         \int_0^1\fint_{B_{R a_i}(\gamma_i(t))} H_i\,\dm_i\,\dd t .
\end{equation}
Indeed the ball averaging operator has bounded $L^1$ norm as in Lemma~\ref{nil:le:read}.

Include these variables, the suprema in \eqref{ang:eq:energy} and the typical constants at the vertices in the countable joint laws. By Corollary~\ref{lengths:whole} include also the tight constants comparing equal-radius volumes everywhere along each edge. Realize convergence on a subsequence, including the reversed paths by reversal. Thus \eqref{ang:eq:typical} holds at every center on every edge with a finite sample-dependent constant.

At any edge time $t$ and small $r$, putting $B=B_r(\gamma_i(t))$, we now have
\[
    r^2\fint_B G_i^2\,\dm_i+
          \fint_B |b_i-b_i(\gamma_i(t))|^2\,\dm_i\le C r .
\]
For the second term use the same concentric argument as on $X$. At radius $R a_i$ the right side tends to zero uniformly in time. On each closed frame interval, for every choice $t_i\to t$ this gives mean square convergence of $b_i$ on these balls to the continuous path value $b(t)$. Indeed the center values converge uniformly along the paths. The bounds hold on a single event for the countable observables and all positive integers $R$. Thus the times may be chosen after the sample, even at a maximum of a step error.

Now Proposition~\ref{sheet:T3} gives a flat translation quotient. For the horizontal heat gradients the centered potentials divided by $a_i$ have bounded scaled gradients and vanishing scaled Laplacians. They limit to the linear coordinates by harmonicity and linear growth on the product. The volume bounds fix the product dimensions and give uniform upper and lower bounds for the successive minima of the angular lattices. For instance, in reduced period bases the mass of a ball of radius $R$ divided by the mass of the unit ball is comparable to
\[
         R^3\prod_j\frac{\min(1,R/r_j)}{\min(1,1/r_j)}
\]
for the successive minima $r_j$. Loss of an upper or lower bound would contradict one of the two growth exponents in a further limit.

For the marked angular space, fix a converging sequence of these pointed rescalings. Use the original frame multiplied by $a_i$ and a \emph{constant} change of basis for its limiting Gram matrix, so that Proposition~\ref{sheet:T3} applies. Take a basis character $\theta:T\to\R/\Z$ on the limiting torus. Lift the real and imaginary parts of $\exp(2\pi\sqrt{-1}\,\theta)$ by Lemma~\ref{frame:le:lift}, with a cutoff in the Euclidean variables equal to one on a larger region. Call the pair $U_i=(u_i,v_i)$. Uniform convergence keeps $|U_i|$ above $1/2$ on the inner region. The lifts have bounded gradients and Laplacians and their energy measures converge, so their gradient components converge strongly in local $L^2$ by the last paragraph of the proof of Proposition~\ref{sheet:T3}. Thus the phase $\theta_i$ of $U_i$ in turns has
\[
            \dd\theta_i=\frac{u_i\,\dd v_i-v_i\,\dd u_i}
                                     {2\pi |U_i|^2}
\]
converging there in components in mean square to the constant angular covector. The formula agrees on overlapping real branches. No Hessian of a sine or cosine is required to tend to zero.

The heat derivative cycles have the flat product values also in this argument. As in Lemma~\ref{nil:T2}, use convergence of kernel gradients on fixed rescaled balls, now with the preceding constant components. For an integrated version one can average the marked point over an inner ball, since the cut-off cycles have mean deviation tending to zero there. With the time parameters away from zero and infinity in rescaled units, truncate to larger balls by the Gaussian bounds and apply the argument for cyclic integrals on finer balls in Lemma~\ref{nil:le:read} to the factors. This identifies the average. The same argument for the diagonal uses local uniform heat kernel convergence. For any such sequence of times, every further flat limit therefore has the same normalized moments in the limiting frame at $t$. By Lemma~\ref{nil:le:read} these determine the marked subgroup, and one heat diagonal in the given measure normalization determines its mass factor. We use all bounded truncations of that diagonal in logarithmic coordinates. The comparability bounds keep the logarithms bounded along this edge for each fixed time parameter of the kernel. Compactness of the lattice data in local frames and uniqueness give continuity on the interval. Bounded compression identifies the continuous path data with the prescribed measurable data at almost every time and at the sampled vertices.

Finally a continuous family of lattices in their spans has continuous local bases. In a neighborhood of a chosen basis follow the unique nearby lattice vectors, using the bounds on the inverse bases. They remain a basis by discreteness and convergence of covolumes. These lifts can be chosen with errors tending uniformly to zero over the step centers of a closed frame interval. Indeed measure the uniform coordinate error in the pointed approximation and the mean square error of the components of the basis differentials on a larger fixed ball. For the latter use the prescribed covectors at the center in the continuously varying frame. Impose a fixed gradient bound, available by Lemma~\ref{frame:le:lift} and the bounded basis lengths and inverse lengths. The infimum of the maximum error tends uniformly to zero. Otherwise take offending times tending to a limit. The preceding construction on the converging rescalings, with the limiting basis and the converging Gram matrices, contradicts the positive lower bound. One may use any fixed larger radius, leaving a collar.

For neighboring centers a bounded distance apart in the scaled units, use a fixed ball $B$ containing the supports with $2B$ in the overlap. For a transported character let $u=\exp(2\pi\sqrt{-1}(\theta'_i-\theta_i))$. Its gradient tends to zero in mean square on $2B$ by the preceding component convergence, continuity of the covectors and doubling. Indeed the Gram matrix is uniformly invertible except on a set of vanishing relative mass, where the gradient bound suffices. For different tuples insert the convergent Gram transition on the overlap. Poincar\'e gives $\fint_B |u-u_B|^2=o(1)$. Hence $|u_B|\to1$, and $u-u_B/|u_B|\to0$ uniformly on a smaller ball by the Lipschitz bound and doubling. Only a constant phase and a uniformly small real error remain. The real coordinates differ after recentering by the orthogonal change fixed by the heat gradients, by the same argument. Its determinant gives the change of orientation. These estimates hold uniformly since a failure again gives neighboring step times converging to the same time on the edge.

This proves part 3.
\end{proof}

All pathwise convergence assertions in the proof concern fixed finite polygons. In particular extraction may depend on the number of sampled vertices. The data on the limiting edges are measurable in the endpoints. Indeed use rational time evaluations and continuous representatives of the countably many scalar functions on the edges, recover the lattice from its kernel, and transport bases by successive nearest choices on sufficiently fine subdivisions. The choices of frames with margins can be made by a countable enumeration. No additional random data on an edge enter its integrals.

\begin{lemma}[Variation of characters]\label{ang:transport}
On the segments of Lemma~\ref{ang:T4} use the metric normal connection $\nabla^\perp$ on $\Ver$. For a transported angular character $\lambda$ regarded as a normal vector, one has
\begin{equation}\label{ang:transport-eq}
          \nabla^\perp_X\lambda=-H(X)\lambda,\qquad
          H(X)v=(\nabla^{\EE}_v X)_{\Ver},
          \qquad X=\dot\gamma .
\end{equation}
Here $X$ in the definition of $H$ is extended horizontally using the gradient frame. The formula holds also in bounded regions with the local frame, convergence, and path conclusions of that lemma and the local first variation of Proposition~\ref{nil:pr:var}. Any real combination with constant coefficients in a transported basis obeys the same equation. For a transported subspace the equation projects to the induced metric connection and the compression of $H$.
\end{lemma}
\begin{proof}
On a determinant margin use smooth Gram changes to obtain an orthonormal frame adapted to $\Hor,\Ver$. Let $X$ be a horizontal heat gradient. Its lifts satisfy the bounds in Proposition~\ref{nil:pr:var} by Section~\ref{ang:S2}. The matrix $D$ with columns $[X,E]$ for frame fields $E$ preserves $\Ver$. Indeed for $v$ normal and $Y$ a horizontal gradient,
\[
 \ip{\nabla^{\EE}_X v}{Y}
 =-\ip{v}{\nabla^{\EE}_X Y}
 =-\ip{\nabla^{\EE}_v Y}{X}
 = \ip{\nabla^{\EE}_v X}{Y}.
\]
Here we used the metric rule, Hessian symmetry and the vanishing of normal scalar derivatives. Thus $D_\perp:=D|_{\Ver}=\Gamma_X-H(X)$ with $\Gamma_X$ the skew normal connection matrix. The normal Hessian block $H(X)$ is symmetric and depends only on the value of $X$.

For a Gram change $E\mapsto EU$ the substitution $a\mapsto Ua$ in the moments adds $E(XU)a$ to $[X,E](Ua)$ by the Sobolev chain rule, giving $[X,EUa]$. In the orthonormal frame the Gram derivative vanishes. Hence by \eqref{nil:eq:Gram} and Proposition~\ref{nil:pr:var} the metric and probe variations are $-2\Sym D$ and $D$. The map $I-\epsilon D$ restores both to first order and sends $G$ to $(I-\epsilon D_\perp)G$.

A character $\lambda$ is a covector on $\Ver$ taking integral values on $G$, hence vanishing on its vector kernel. For $g\in G$, continuity and integrality give $\lambda_\epsilon((I-\epsilon D_\perp)g)=\lambda(g)$. Since $G$ spans $\Ver$, differentiation gives
\[
 \dot\lambda=D_\perp^{\mathsf t}\lambda
              =-\Gamma_X\lambda-H(X)\lambda .
\]
Adding the connection term $\Gamma_X\lambda$ gives \eqref{ang:transport-eq}.

To recover local bases from the moments as in the proof of Proposition~\ref{nil:pr:var}, first bound the successive minima away from zero and infinity. The unmarked subgroups then range over compact sets and the full list of observations separates them. The integral basis ambiguity is discrete and disappears near a chosen basis. Use countably many inverse patches and smaller thresholds. The smooth inverse functions extend on neighborhoods of the selected observation values, and their localized derivatives are determined by the scalar Sobolev chain rule. Taking the finitely many horizontal gradient directions gives the differential on the whole tangent space by linearity. On almost every segment the countable scalar rules hold with absolutely continuous representatives and velocity derivatives. Continuity of the subgroup and the bounds on the minima in Lemma~\ref{ang:T4} give a finite subdivision in such patches, with locally constant integral basis changes on overlaps. This proves the formula along the segment without any global choice of basis.
\end{proof}

\subsection{An integral identity on polygons}\label{ang:sec:polygon}\label{ang:S5}

At a point $x$ with marked angular data put
\[
                      \Bun_x=\volor(\Hor_x)\otimes_\Z\Lambda_x^* ,
\]
where $\volor$ is the rank-one integral orientation system and $\Lambda_x^*$ is the lattice of angular characters, viewed as constant covectors. Along an edge one transports both the orientation and a character by Lemma~\ref{ang:le:paths}. Denote the resulting map by $\tau_{xy}:\Bun_x\to\Bun_y$. The real vector spaces obtained by extending scalars are given the metric of angular covectors. Transport need not be isometric for this metric.

For $b\in\Bun_x$, write $b=o\otimes\lambda$, where $o$ is a choice of orientation. Define the complex one-form on $\Hor_x$
\begin{equation}\label{ang:eq:eta}
     \eta_b(Y)=w_0(x)\ip{\Omega}
                {(\iota_Y\vol_{\Hor,o})\wedge\lambda} .
\end{equation}
Here $\vol_{\Hor,o}$ is unit horizontal volume with orientation $o$, the real covectors are extended by zero in orthogonal directions, and the contraction is complex linear in the first argument. Both signs reverse when the orientation is changed. Along an oriented edge define
\[
           I_{xy}(b)=\int_0^1\eta_{\tau_{x,\gamma(t)}b}
                                      (\dot\gamma(t))\,\dd t .
\]
The meaning of the velocity here is its action on the three heat coordinates, using the inverse Gram matrix. These derivatives exist almost everywhere on almost every edge. The definitions extend by linearity. In particular $I_{yx}(\tau_{xy} b)=-I_{xy}(b)$.

\begin{proposition}\label{ang:T5}\label{ang:pr:cycle}
With probability one on each finite sample the following holds for every integral assignment $b_{xy}\in\Bun_x$ to directed edges, allowing repetitions. If the sum of incoming transported assignments equals the sum of outgoing assignments at each vertex, then
\begin{equation}\label{ang:eq:cycle}
                            \sum_{xy} I_{xy}(b_{xy})=0 .
\end{equation}
\end{proposition}

\subsubsection{A convenient integral representative}

Take a smooth volume bump $A$ of integral one supported in the interior of the unit ball of $\R^3$, radial up to orientation. On a product chart with scaled real coordinates $z$ and angular character $\theta$ with values in $\RZ$ use the closed four-form
\[
                         A(z)\wedge \dd\theta .
\]
The notation includes pullback of the three real differentials in $A$. The chart covers a whole torus over the support, with an outer collar of constancy for the bump construction. More precisely on the approximants use a ball large enough in $a_i$ units that on a collar its real coordinates have norm larger than two, and extend the form by zero. This works by the product convergence and the bound on the diameters of the tori. Reverse the sign of the form for a reversal of real orientation. Use a basis of angular maps at each vertex and take integral combinations by addition in $\RZ$.

We record the integrality for motions of such forms. On an interval of motion use the same formula on the product of the interval with $M_i$, including the time derivatives. The slant form is the time integral of contraction by $\partial_t$. Its exterior derivative is the final four-form minus the initial four-form. For a collection of motions with balanced endpoints, add their slant forms. This is closed and has integral periods provided the endpoint real charts agree at each vertex and the signed sums of the angular maps agree there modulo one. Constant phase shifts must be accounted for by including their motions. The same assertion allows fixed orthogonal changes of real coordinates with the indicated sign.

Here is a relative chain proof which accounts for several angular characters at once. For any torus $T$ with origin, use the smooth pair
\[
       (P,Q)=\big(\R^3\times T,\ \{|z|>1\}\times T\big).
\]
Write $\alpha$ for any translation-invariant integral one-form on $T$. The relative form $A\wedge\alpha$ has integral periods by the cross product. The group $H_3(P,Q;\Z)$ is infinite cyclic, generated by a large oriented three-ball at angular coordinate zero. Use a fixed smooth singular representative $G$ in that slice. For a smooth relative integral three-cycle $D$ set
\[
       h_\alpha(D)=\int_L A\wedge\alpha\pmod{\Z},\qquad
                   \partial L=D-kG\pmod{C_3(Q)}
\]
where $k$ is the relative class of $D$. Such a smooth filling exists by smooth singular homology, and the result is independent of it by integrality. The choice of representative in the slice does not matter, since a change there bounds in that slice modulo $Q$, where the integrand vanishes. The assignment is additive in $D$ and in $\alpha$. It is natural under torus homomorphisms by pushing forward fillings (the slice at zero maps to the slice at zero), and a real orthogonal change multiplies it by the determinant since $A$ is radial up to orientation. Finally $h_\alpha(\partial L)$ is the integral over $L$ modulo one for every relative four-chain $L$.

Test the sum of the slant forms on any smooth integral three-cycle $Z$. Push the interval times $Z$ forward on each moving chart to a relative four-chain in this pair. To do this, subdivide finely enough that each simplex lies in the chart domain or in the complement of the closed inner region $|z|\le1$. Omit simplices of the second kind outside the chart. The omitted faces along the cut map into $Q$ by the collar. One may use common subdivisions at the endpoints, or the usual subdivision homotopy, which on an endpoint three-simplex integrates a four-form to zero. Consequently the integral for the motion modulo one is the difference of the two endpoint values of $h_\alpha$. At a shared endpoint use the full list of basis angles as a map into a torus. Each integer combination acts by a torus homomorphism. Equivalently, take one circle coordinate per incidence, repeating coordinates for multiplicities. The signed sum relation puts their joint map in the kernel of a primitive character, a connected torus on which the signed sum of the invariant one-forms is zero. Naturality and additivity, with the determinant rule for the real charts, give cancellation modulo one. This proves integrality.

\subsubsection{Moving the charts}
\begin{proof}[Proof of Proposition~\ref{ang:pr:cycle}]
Use the coupling of Lemma~\ref{ang:le:paths} and work on a sample with all its conclusions. Orient an edge continuously in the horizontal three-space and transport the prescribed angular character. Divide the edge into a fixed finite number of frame intervals and then into steps of parameter size comparable to $a_i$. On each interval use centered heat coordinates divided by $a_i$ with the normalizing real matrix at the start of a step. Use smooth circle-valued lifts of the character on a ball of fixed sufficiently large radius in these units. Choose the chart radii with a margin for neighboring centers. All needed estimates are uniform over the steps of this fixed edge. Indeed failure gives a sequence of times converging to an edge time, contradicting the lemma and the lift construction there. One can make the approximation errors tend uniformly to zero by diagonal selection. At each vertex choose the chart and a set of basis lifts just once. Use integer combinations of those circle maps on all incident edges. In these common vertex coordinates the incoming and outgoing sums are equal as circle-valued maps, using the orientation signs and the integral change of basis. Their differentials give exact cancellation of the endpoint four-forms. For integrality, apply the relative character $h_\alpha$ above to the single vertex chart with its full torus of basis angles. Each incident angle is the composition with an integral homomorphism, so the same balance cancels the endpoint values modulo $\Z$.

Starting with the prescribed angle at the initial vertex, translate each next angular lift by a constant so that the discrepancy on the overlap is $o(1)$ after transporting signs. This is possible by Lemma~\ref{ang:T4}. Only the last lift has to be returned to its prescribed phase. Include that motion, of at most half a turn, at the final vertex.

For each step translate the starting real coordinates to the next center while holding the angle fixed. Interpolate the remaining real and angular errors using the small real lift of the phase difference. The horizontal displacements are bounded in scaled units. The errors are uniformly $o(1)$ by part 3 of Lemma~\ref{ang:T4} and continuity of the normalizing matrices. During interpolation the time derivatives on a unit time interval are $o(1)$ and spatial derivatives are $O(1/a_i)$. The overlap contains the moving support with a collar. At the fixed finite number of tuple changes and endpoint alignments use bounded rotations, incorporating reflections into the character sign by the determinant rule above. All motions may be piecewise smooth in time.

Denote by $\beta_i$ the sum of the resulting three-dimensional slant forms. It is closed with integral class by the endpoint balance, using the exact integer changes of character bases. These changes are fixed on the limiting edge and are implemented by the specified combinations on the approximants. For a single piece $\beta_{i,j}$ the pointwise norm is at most $C a_i^{-3}$, with support in a ball of radius $C a_i$ along the edge. Thus
\[
   \sum_j\int|\beta_{i,j}|H_i\,\dm_i
       \le \frac C{a_i}\sum_{\rm edges}
                           \int_0^1\fint_{B_{R a_i}(\gamma_i(t))}H_i\,\dm_i\,\dd t .
\]
Indeed for a sufficiently large fixed integer $R$ each support lies in the indicated ball about each center of its step, of mass at most $C a_i^3$. There are boundedly many motions per step. The finitely many extra changes at joins can use the neighboring step. Each coefficient of the harmonic projection is bounded by this sum of absolute integrals, and the number of coefficients is bounded by the Betti hypothesis. The harmonic representative of the sum has $L^2(\m_i)$ norm $O(1/a_i)$ by \eqref{ang:eq:cost}. Hence \eqref{ang:eq:min} forces its real cohomology class to vanish. In particular
\begin{equation}\label{ang:eq:vanperiod}
                   a_i\int\ip{\Omega_i}{\beta_i}\,\dm_i=0 .
\end{equation}

We evaluate the left side step by step. The integral with its factor $a_i$ changes by $o(a_i)$ per small interpolation by the time derivative bound. The finitely many changes at joins and final phase corrections cost $O(a_i)$ each. Indeed their time derivatives are bounded, and the product of the spatial derivative bound $C a_i^{-3}$ with the mass bound $C a_i^3$ is bounded. In a translation step write $\delta z$ for the displacement in real coordinates in scaled units. Its contribution equals
\begin{equation}\label{ang:eq:step}
             -a_i\,w_0(\gamma(t))\ip{\Omega}
              {(\iota_{\delta z}\vol_{\Hor,o})\wedge\lambda}
                 +o(a_i)
\end{equation}
at the starting time $t$, interpreting the real components in that orthonormal frame and using the transported character. Indeed in the three spatial slots the derivatives cost $a_i^{-3}$, and the measure contributes $a_i^3$ times that of \eqref{ang:eq:product}. The real translated bump integrates to one and the angular measure has mass one. To see uniformity, on a fixed closed frame interval choose steps maximizing the absolute error in \eqref{ang:eq:step} divided by $a_i$. Pass to a subsequence on which their starting times and bounded displacements converge. Lemma~\ref{ang:le:paths} identifies the product, frame, mass and transported character at the limiting time. On a common ball with a collar the translated bump converges uniformly throughout the motion. Its differential factors and the angular differential converge in mean square in the frame and are uniformly bounded in scaled units. The same mean convergence holds for the tensor components of $\Omega_i$. Thus the normalized integrals converge to the displayed product calculation, so the maximal normalized error tends to zero. No pointwise limit of the path velocities is used.

Take $\epsilon_i\to0$ bounding these normalized errors and the time derivative errors for the small interpolations on the finitely many intervals. The $O(a_i^{-1})$ steps and the bounded number of joins and final phase corrections give total error at most $C(\epsilon_i+a_i)$.

Finally $a_i\delta z$ is the increment of the heat potentials on the path with the normalizing matrix at the start. These potentials converge uniformly along the edge, with uniformly bounded speeds. Use the normalizing matrices evaluated on the approximating edge, including the Gram entries at the step centers. They converge uniformly in each fixed frame interval. The limiting coefficient of each heat increment, involving the transported character and $w_0$, is continuous on that interval. Thus its left-endpoint step approximations converge uniformly as the mesh tends to zero. The sums in \eqref{ang:eq:step} therefore converge to the negative of the integral on the edge, for example by weak convergence of the path derivatives against continuous functions. Summing in \eqref{ang:eq:vanperiod} gives \eqref{ang:eq:cycle}. The integral assignments are countable in any fixed vertex bases, so the assertion is simultaneous. The identity is determined by the limiting vertices, and the coupling proves it for their original joint law.
\end{proof}

\subsection{Developing the periods}\label{ang:sec:develop}\label{ang:S6}

\begin{lemma}\label{ang:T6}\label{ang:le:develop}
There is a measurable assignment of real-linear maps $F_x:\Bun_x\otimes\R\to\C$, such that for almost every pair and every $b$,
\begin{equation}\label{ang:eq:dev}
                F_y(\tau_{xy} b)-F_x(b)=I_{xy}(b).
\end{equation}
\end{lemma}
\begin{proof}
Use measurable integral bases. For any finite sample the equations form a finite linear system with integer left-hand matrix. All its dependencies over the reals are spanned by integral ones, which are exactly the balanced assignments of Proposition~\ref{ang:pr:cycle}. Thus the system is consistent almost surely.

By Fubini fix a first vertex for which this holds after sampling $m_0+1$ further independent pairs. Its unknown value $c\in\C^{m_0}$ determines all the others by the edges from it. Each additional pair imposes affine equations on $c$. Let $L\subset\C^{m_0+1}$ be the smallest linear subspace containing all augmented rows of a random pair almost surely. With positive probability the sampled rows span $L$. Indeed until the span is full the next independent pair has positive conditional probability to enlarge it by minimality. Choose such a consistent sample. Any solution satisfies the rows throughout $L$, hence the equations for almost every pair. The formula from the first vertex gives the required measurable assignment.

\end{proof}

We will differentiate \eqref{ang:eq:dev} first on edges and then in the weak sense.
\begin{lemma}\label{ang:T7}\label{ang:le:acl}
On almost every edge, in a continuously transported basis, $F$ has an absolutely continuous version with derivative $\eta(\dot\gamma)$, agreeing at both endpoints with the chosen values.
\end{lemma}
\begin{proof}
Fix $0<t<1$ and put $z=\gamma_{xy}(t)$. For fixed $x$ the map from $y$ to $z$ is contraction toward $x$ with ratio $t$. Measure contraction gives the conditional density bound $t^{-6}$ for $z$ given $x$. Thus in fact the pair $(x,z)$ already has absolutely continuous law with a bound depending on $t$. The same is true for $(z,y)$ by conditioning on $y$. Uniqueness of geodesics and continuity of the representatives along the edges identify the transport on each subedge. Applying \eqref{ang:eq:dev} and Fubini in $t$ proves the lemma, since the integral from the initial point is absolutely continuous and \eqref{ang:eq:dev} holds for the original endpoints.
\end{proof}

\begin{lemma}\label{ang:T8}\label{ang:le:scalar}
Suppose a finite measurable scalar $u$ has along almost every edge an absolutely continuous representative agreeing at the endpoints, with derivative bounded by $G(\gamma)|\dot\gamma|$ for $G\in L^2(\m)$. Then $u\in W^{1,2}(X)$. If that derivative equals $\zeta(\dot\gamma)$ for a measurable one-form $\zeta\in L^2$, then $\dd u=\zeta$.
\end{lemma}
\begin{proof}
First integrate the endpoint inequality squared over pairs, using bounded compression and the bounded diameter. This gives $u\in L^2$ by fixing a suitable endpoint. On balls integrate the first-power inequality to get
\[
           \fint_{B_r}|u-u_{B_r}|\,\dm
                    \le C r\fint_{B_{3r}}G\,\dm
\]
by the segment inequality. Telescoping at Lebesgue points gives
\[
          |u(x)-u(y)|\le C\dist(x,y)
                          \big(\MF G(x)+\MF G(y)\big).
\]
For clarity, extend $u$ from the set $\MF G\le j$ by a $Cj$-Lipschitz extension, changing $C$ as needed. The extension is bounded by $C'(1+j)$ by using one fixed point of the increasing sets. On the set $\MF G\le j$ its differential has norm at most $C\MF G$ almost everywhere by locality and comparison with extensions from dyadic sublevels. On the complement its squared norm integrates to $o(1)$ by the $L^2$ maximal bound. Thus these extensions converge to $u$ in $L^2$ with bounded energy, proving the first assertion.

For the second assertion take a decreasing sequence $r\downarrow0$. In the telescoping argument for pairs at distance below $r/20$ the maximal function may be restricted to radii below $r$. On balls of radius $r/50$, use the same Lipschitz extensions on rational sublevels of this restricted maximal function. Locality for $u$ itself now gives $|\dd u|\le C\MF_r G$ almost everywhere. Use a countable cover and let $r\downarrow0$. Differentiation of integrals gives $|\dd u|\le CG$ almost everywhere.

Apply this bound to $u-v$ for every rational combination $v$ of the countable heat functions, taking $G=|\zeta-\dd v|$. Indeed path velocities in the frames have norm at most the metric speed. This follows from the upper gradient bound for those same combinations and inversion of the Gram matrix. At almost every point the differentials of the combinations are dense in the cotangent space. Approximating $\zeta$ pointwise now gives $\dd u=\zeta$.

\end{proof}

\paragraph{Weak divergence on a frame region.}
Here is a local consequence used in both geometries. On a positive Gram margin of a test gradient frame write
$\Delta v=\tr\Hess v+h\cdot\nabla v$ for the frame functions. Suppose an $L^2$ tangent field $Z$ has absolutely continuous components on the portions of almost all edges in these frame regions, agreeing with the field almost everywhere in time and at sampled endpoints, with intrinsic derivative $D_XZ$ at velocity $X$, and
\[
       |DZ|\le G|Z|+L,\qquad h,G,L\in L^2
\]
on each margin. Then against bounded Sobolev tests localized on the margin,
\begin{equation}\label{ang:eq:weakdiv}
                  \Div_{\m} Z=\tr DZ+h\cdot Z .
\end{equation}
Indeed set $Z_j=\psi(|Z|/j)Z$ with $\psi$ smooth, one on $[0,1]$ and zero on $[2,\infty)$. Use a frame cutoff supported strictly above the lower threshold, equal to one with room on the working margin. Along a good edge the truncated components times this cutoff extend by zero from the open time intervals above the lower threshold. They are continuous at the ends of these intervals by boundedness and have an integrable total derivative bound by bounded compression. Summing the fundamental theorem of calculus over the intervals proves absolute continuity on the whole edge. After this cutoff, the scalar products of $Z_j$ with the frame gradients have the Sobolev derivatives given by the metric rule and Lemma~\ref{ang:T8}. The derivative bounds for fixed $j$ are in $L^2$ by the displayed estimate and the frame Hessian bounds. Invert the Gram matrix and apply the product rule for divergence to this bounded expansion of $Z_j$. It gives \eqref{ang:eq:weakdiv} for $Z_j$, with the cutoff on the test. Now $Z_j\to Z$ in $L^2$, and $DZ_j\to DZ$ in $L^1$ by domination by $C(G|Z|+L)$.

\subsection{A signed character}\label{ang:S7}
Orient $\Hor$ by $(e,Je,\xi)$, $e$ unit in $\Lin$, and put $\nu=-J\xi$. For a character with orientation $b=o\otimes\lambda$ put
\[
       j_x(b)=w_0(x)\ip{\omega^2/2}{\vol_{\Hor,o}\wedge\lambda}
                       =\pm w_0(x)\ip{\nu}{\lambda}.
\]
\begin{lemma}\label{gap4:T3}\label{gap4:le:j}
The functional $j$ is preserved under the transport of Lemma~\ref{ang:T4} in every rank.
\end{lemma}
\begin{proof}
The moving representative in Section~\ref{ang:S5} is a closed four-form on each motion interval times $M_i$, with compact support in the moving coordinate region. Its end classes coincide by the homotopy formula. The compatible lifts at joins include both the small interpolations and phase motions. Pair each end with $\omega_i$, multiply by $a_i$ and divide by total volume. Each scaled differential costs $a_i^{-1}$, while probability in these units contributes $a_i^3$ times the model measure. The real volume bump and Haar probability have integral one. Thus the limit is $j_x(b)$ since $*\omega_i=\omega_i^2/2$ and the gradient contractions converge strongly in mean. Apply the same argument to subsegments as in Lemma~\ref{ang:T7}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ang:th:single}]
For $r=1$ take either generator $b^*$ of $\Bun_x$. For $r=2$ and any integral basis of $\Bun_x$ put
\[
             b^*=j_x(b_1)b_2-j_x(b_2)b_1 .
\]
Both choices are transported up to sign. For the angular covector $\lambda^*$ of $b^*$, in rank one $|\lambda^*|=1/A$. In rank two
\[
      \lambda^*\in\WW,\qquad
          |\lambda^*|=(w_0/A)|\Pi_{\Ang}\nu| ,
\]
by contraction of a parallelogram of area $1/A$ with the projection of $w_0\nu$.

Thus $z=F_x(b^*)$ is defined up to sign. In transported signs the form $\eta$ giving its derivative on edges satisfies
\begin{equation}\label{ang:eq:phase}
      \eta(Je)=\mathrm i\,\eta(e),\qquad
      \eta(\xi)=0,\qquad |\eta(e)|=w_0|\pr_{\WW}\lambda^*|.
\end{equation}
Indeed these follow by evaluating $\Omega$ on $(Je,\xi,\lambda^*)$ and $-(e,\xi,\lambda^*)$. The norm belongs to $L^2$ in both cases by Proposition~\ref{ang:pr:integrate} and boundedness of $w_0$. Use the map
\[
       \Psi(z)=
        \begin{cases}
                z^2/|z|& z\ne0,\\
                0&z=0 .
        \end{cases}
\]
This even Lipschitz map has real Jacobian determinant two away from zero. Write $U_1+\mathrm i U_2=\Psi(z)$. Lemma~\ref{ang:le:acl} and the bound just proved give the hypothesis of Lemma~\ref{ang:le:scalar} for these two functions. Their differential on $\{z\ne0\}$ is $D\Psi_z\circ\eta$, independent of the sign. On the zero set the derivative along almost every edge is zero by one-dimensional locality. Also $\eta$ vanishes almost everywhere on this set. Indeed on each edge the signed absolutely continuous version has derivative zero almost everywhere on its zero set. Thus the measurable one-form $1_{\{z=0\}}\eta$ in a measurable sign choice evaluates to zero almost everywhere on almost every edge. Apply the last assertion of Lemma~\ref{ang:le:scalar} to the identically zero function and each real component. This proves the claim.

Consequently almost everywhere
\[
            \omega_H(\nabla U_1,\nabla U_2)
                         =2w_0^2|\pr_{\WW}\lambda^*|^2 .
\]
The integral vanishes by \eqref{sweep:eq:stokes}, extended to $W^{1,2}$ by density since $\omega_H$ is bounded. Thus $\pr_{\WW}\lambda^*=0$ almost everywhere. The unique circle is normal to $\WW$ in rank one. In rank two $\lambda^*=0$ implies $\Pi_{\Ang}\nu=0$, so $\Ang=\WW$.
\end{proof}
\par\endgroup

\section{Angular periods on a cylinder}\label{ch:sph}

\begingroup
\newcommand{\Hor}{\mathcal U}
\newcommand{\HHv}{\mathsf H}

\subsection{The cylinder}\label{sph:S1}
Take closed connected Ricci-flat K\"ahler threefolds $M_i$ with parallel complex volume forms of standard norm and bounded third Betti numbers. Write $g_i$ for the original metrics and use units $s_i>0$. Set
\[
 h_i=s_i^{-2}g_i,\qquad B_i=\vol_{g_i}B_{s_i}(p_i),\qquad
           \m_i=B_i^{-1}\dvol_{g_i}.
\]
Suppose there is pointed measured Gromov--Hausdorff convergence to
\[
                    Y=\R\times K,\qquad\dm=\dd r\,\dd\nu,
\]
where $K$ is compact of essential dimension two. With ordinary Hodge minima $\lambda_{j,i}$ on integral cohomology modulo torsion for $g_i$ and the square-zero minimum $\lambda^0_{2,i}$ of Section~\ref{ch:frame}, assume
\begin{equation}\label{sph:eq:min}
           \Lambda^0_{2,i}=\frac{s_i^2\lambda^0_{2,i}}{\sqrt{B_i}}\to\infty,
           \qquad \Lambda_{3,i}=\frac{s_i^3\lambda_{3,i}}{\sqrt{B_i}}\to\infty .
\end{equation}
Use the local comparison lengths of Corollary~\ref{localvol:th:lengths} on balls of fixed size in $h_i$, with the first three directions of size comparable to one on bounded regions. Write $a_i\to0$ for the fourth length in these units and assume
\begin{equation}\label{sph:eq:rate}
                           a_i\Lambda_{3,i}\to\infty .
\end{equation}
More explicitly, the estimates on the three short lengths $a_i\ge b_i\ge c_i$ used here are
\begin{equation}\label{sph:eq:volume}
   \m_i(B^{h_i}_t(z))\asymp_{R,\epsilon}
           t^3\prod_{u\in\{a_i,b_i,c_i\}}\min(1,t/u),
                          \qquad 0<t\le1 ,
\end{equation}
outside sets of mass at most $\epsilon$ in each fixed $R$-ball, with factors counted with multiplicity. One may use these estimates as the definition of the comparison lengths. Estimates from different fixed balls centered at $p_i$ agree up to constants by testing on their common part. For the application to globally selected centers we check these estimates directly below.

Use the conclusions of Theorem~\ref{cyl3:T1}. Thus the axial unit field $T=\partial_r$ and its rotation $n=JT$ are parallel in the measured real six-space $\EE$ of the limit. The horizontal tangent space $\Hor=\R T\oplus TK$ contains the complex line $TK$. The normal space is
\[
       \Ver=\R n\oplus\WW,\qquad
                 \WW=(\Hor+J\Hor)^\perp .
\]
The space $K$ is an oriented closed nonnegatively curved Alexandrov surface, with $\nu$ proportional to $\HHH^2$. Its orientation is given by the horizontal K\"ahler form. The assumption on the square-zero minimum in \eqref{sph:eq:min} is used in this input.

At the first short scale $a_i$, the typical products are $\R^3\times T_y$ with $T_y$ a flat torus. We use the period lattice $\Lambda_y$ and angular subspace $\Ang_y\subset\Ver_y$ of Section~\ref{ang:S2}. The rank is the size of the first block of comparable short lengths, after extraction.
\begin{theorem}\label{sph:T1}\label{sph:th:main}
Under the above assumptions, we have
\[
                        \Ang_y=\R n_y
                           \qquad\text{almost everywhere}.
\]
In particular $b_i=o(a_i)$.
\end{theorem}

We localize the polygon construction of Sections~\ref{ang:S4}--\ref{ang:S6} to a strip. In higher rank the resulting periods give a tangent field on the surface with constant positive divergence.

\subsection{The normal derivative on test gradients}\label{sph:sec:H}\label{sph:S2}
We describe the coefficients of the ambient Hessian. For a horizontal vector $X$ denote the normal-normal Hessian block by $\HHv(X)$, a self-adjoint endomorphism of $\Ver$. In the notation of Section~\ref{nil:S6} it has entries $\ip{H_{ab}}{X}$. The horizontal-to-normal mixed terms of a lifted Hessian vanish in the limiting connection. In fact $T,n$ are parallel, the normal bracket is zero, and the matrix formulas in Section~\ref{cyl3:S6} give the following form. For a unit $B\in\WW$, $C=JB$,
\begin{equation}\label{sph:eq:H}
 \HHv(T)=0,\qquad \HHv(X)n=0,\qquad
 \HHv(X)|_{\WW}=
        \begin{pmatrix} P\cdot X& JP\cdot X\\
                         JP\cdot X&-P\cdot X\end{pmatrix}
                       \quad (X\in TK).
\end{equation}
Here $P\in TK$ depends on the unit frame but $|P|$ does not. To check the formulas, the horizontal skew parts $B_a$ kill $T$, so only their rotations of $TK$ remain. The $\mathfrak{su}(3)$ trace and the vanishing bracket matrix of Corollary~\ref{nil:T6} make all these rotations zero since $\HHv(T)=0$. Symmetry of $H_{ab}$ and $S_a C=JS_aB$ give \eqref{sph:eq:H}. In particular the horizontal and normal bundles are preserved by horizontal differentiation, and the tangent connection on $K$ is the ordinary intrinsic one. We use these statements with determinant cutoffs in frames as in Section~\ref{ch:five}. The ambient tensors $J,\Omega$ have their parallel derivative rules there.

\begin{lemma}\label{sph:T2}\label{sph:le:energy}
On bounded open strips use the gradient frames of \eqref{lastdir:eq:core}, which cover quasi-every point. On $K$ take the same choice of heat family with its own dense set of poles. For a heat test $v$ on $K$, regarded as a function on the strip, put $X=\nabla v$. Then
\begin{equation}\label{sph:bound}
     2|P|^2|X|^2+\tfrac12(\Delta_K v)^2
                  \le \Gamma_{2,K}^{\rm ac}(v) ,
    \qquad
    \int_K\Gamma_{2,K}^{\rm ac}(v)\,\dd\nu\le\int_K(\Delta_K v)^2\,\dd\nu .
\end{equation}
Here $\Gamma_{2,K}^{\rm ac}$ is the density of the absolutely continuous part of the Bochner measure relative to $\nu$. The first inequality holds $\dd r\,\dd\nu$-almost everywhere on the strip, with the surface quantities pulled back from $K$. The coefficient $|P|$ may depend on both variables.
\end{lemma}
\begin{proof}
The cylinder is noncollapsed $\RCD(0,3)$ up to a constant normalization by Theorem~\ref{cyl3:T1} and its proof. Use Corollary~\ref{lastdir:co:rank} with $d=3$ on this pointed limit. Normalize the surface measure to $\HHH^2$ for the density calculation. At every point $x$ of the closed Alexandrov surface the tangent cone is over a circle. Its length divided by $2\pi$ is the area density $b(x)$. If $x_j\ne x$ tends to $x$, then $b(x_j)\to1$ by the argument of \cite[Corollary~2.2 and proof of Lemma~2.3]{arXiv-1812.08225}. Indeed rescale by $\dist(x_j,x)$ and use lower semicontinuity at a point of the cone at distance one from the vertex, where the density is one. Hence for every $\delta>0$ only finitely many points have $b\le1-\delta$. The nonregular points form a countable set. Their products with bounded axial intervals have zero capacity. For each point use a surface cutoff equal to one up to radius $\rho^2$, linear in log distance up to $\rho$ and zero beyond, times a fixed axial cutoff. The bound $\nu(B_t)\le C t^2$ gives energy $O(1/|\log\rho|)$ by summing over dyadic annuli.

For \eqref{sph:bound} use \eqref{sph:eq:H} and the ambient Bochner inequality as in \eqref{cyl3:eq:hod}. For heat tests in place of harmonic functions, multiply by a smooth axial cutoff equal to one on a wider strip. The cutoff product $f$ has $f-\Delta f$ bounded Lipschitz of bounded support, so Lemma~\ref{frame:le:lift} applies. For each nonnegative weight one can first use $\phi=\psi^2$ with $\psi$ a smooth axial cutoff times a heat test on $K$, supported inside the wider strip. Square the corresponding lift of $\psi$ on the approximants. Its gradient and Laplacian converge strongly in $L^2$ by the product rule and the bounds of that lemma. The integrated expression on the inner region is
\[
 \tfrac12\int|\dd v|^2\Delta\phi\,\dm+
 \int(\phi\Delta v+\ip{\dd\phi}{\dd v})\Delta v\,\dm .
\]
The displayed expression passes to the limit by the strong convergences and the uniform bounds. In this test one can use all positive heat times on the surface, so the squares approximate nonnegative continuous product weights uniformly by smoothing their square roots. Finite sums of these weights suffice by a partition in the axial variable. Retain both the normal and the intrinsic blocks in lower semicontinuity. The first has squared norm $2|P|^2|X|^2$. The second has trace $\Delta_K v$ on the two-dimensional surface, by noncollapse, and squared norm at least $(\Delta_K v)^2/2$. The Bochner measure on the inner strip is $\dd r$ times the surface Bochner measure. Taking its absolutely continuous part gives the first inequality. On the compact surface the full measure is nonnegative and has mass $\int_K(\Delta_K v)^2\,\dd\nu$ by testing with $1$. This gives the second inequality.
\end{proof}

\subsection{Transport on a strip}\label{sph:sec:transport}\label{sph:S3}

Use open bounded strips $(-R,R)\times K$ and allow larger strips for the constructions. The horizontal space is oriented using $T$ and the K\"ahler orientation of the surface. All measures and norms on the approximating spaces here are in $h_i,\m_i$ unless specified otherwise.

We apply the construction of Sections~\ref{ang:S2} and~\ref{ang:S4}--\ref{ang:S6}. We detail the local version. At scale $a_i$ the typical product with measure divided by $a_i^3$ is
\[
    \R^3\times\Ang_y/\Lambda_y,\qquad
                            w_0(y)\,\dd x\,\dd\mu_y ,
\]
where $\mu_y$ is Haar probability and $0<w_0<\infty$. This follows from \eqref{sph:eq:volume} and the local frame argument. Local weak limits and strong convergence of the bounded coefficient data use the same compactness on fixed balls as Corollary~\ref{localvol:T4}. For heat kernels on the noncompact limit use fixed positive times with poles in bounded regions. On larger strips the lifts have the usual uniform gradient and Laplacian bounds, including gradients of the Laplacians. These bounds follow by semigroup splitting, the local Gaussian estimates and doubling. The scalar observations for the diagonal logarithms are used only with bounded smooth truncations, for which the local derivative estimates of Section~\ref{ang:S2} suffice. For instance the commutator estimate uses local maximal functions, with the contribution from outside a larger fixed ball exponentially small in $1/a_i^2$. One can use the heat fields globally in this estimate, since they and their derivatives of the orders entering the integral have global bounded or $L^2$ bounds at fixed time with poles in the bounded region. No global bound on the centered logarithms on a long cylinder is required.

Sample vertices in the strip with normalized restricted measure, using the approximating laws on a bounded region converging to that strip with bounded densities. These can be obtained by restricting the measures in a common realization since the strip has null boundary. All segments stay in a larger bounded region and the limiting segments stay in the original strip by the product structure. Bounded compression has constants depending on the strip. Lemma~\ref{sph:le:energy} supplies full frames along almost every segment without any assumption about the rest of the limit. The finite frame cover, uniform ball estimates and small-scale transport of Lemma~\ref{ang:T4} therefore apply. The six-fields with angular data have continuous Gram and tensor values in the chosen frames along the paths. Orientations agree with the one just specified, since the axial gradient and the surface K\"ahler form give that orientation along the full-rank paths.

In the polygon argument use an orthonormal harmonic three-basis for the whole $M_i$ with $L^2(\m_i)$ norms one in $h_i$ units. Their ball averages integrated along the polygons are bounded as in \eqref{ang:eq:cost}. The closed integral three-class constructed in Proposition~\ref{ang:T5} has harmonic norm $O(1/a_i)$ in these units, which is $o(\Lambda_{3,i})$ by \eqref{sph:eq:rate}. This proves the same polygon identity, including at vertices with multiple incident edges. We obtain measurable real-linear maps
\[
                  F_y:\Lambda_y^*\otimes\R\longrightarrow\C .
\]
In what follows we identify angular covectors with vectors by the metric. If $\lambda$ is a continuously transported dual lattice vector along an edge, then
\begin{equation}\label{sph:eq:dev}
      \frac{\dd}{\dd t}F_{\gamma(t)}(\lambda(t))=
              w_0\ip{\Omega}{(\iota_{\dot\gamma}\vol_{\Hor})\wedge\lambda}.
\end{equation}
The values are absolutely continuous along almost every edge, including the endpoints, in these bases by Lemmas~\ref{ang:T6} and~\ref{ang:T7}. For the restriction to a strip one uses the same conditional measure contraction argument for a fixed interior subdivision time. The conclusion extends along each such edge to all real constant combinations in a transported basis. We will also use the scalar assertion of Lemma~\ref{ang:T8}: an integrable squared bound on the derivative along these edges, by a scalar function times speed, gives local $W^{1,2}$ regularity and identifies the weak differential when the derivative is specified by a one-form. This follows on interior balls by exactly the segment argument there. The initial $L^2$ bound uses bounded compression and bounded diameter on the strip.

\begin{lemma}\label{sph:T3}\label{sph:le:var}
In the normal metric connection, the transport of any angular covector along almost every such edge obeys
\begin{equation}\label{sph:eq:dual}
                \nabla^\perp_{\dot\gamma}\lambda
                               =-\HHv(\dot\gamma)\lambda .
\end{equation}
The mass factor $w_0$ is almost everywhere a positive constant.
\end{lemma}
\begin{proof}
Apply the local assertion of Lemma~\ref{ang:transport} on the bounded strips just considered. The first variation is local here since the marked-point test is supported in the strip, the ends of the time integral have the uniform estimates following \eqref{nil:eq:tail}, and the remaining Gaussian tails outside a slightly larger strip vanish. For the endpoint estimate in this localization integrate the insertion coefficient only on the larger strip. Farther away the same majorant carries a factor $C\exp(-c/a_i^2)$, which absorbs the polynomial volume growth bound from doubling on annuli. The fixed-time heat fields with poles in a bounded region and their first derivatives have bounded $L^2$ norms by smoothing and Bochner. Thus no uniform bound on the total mass of the smooth spaces in strip units is needed. With $H=\HHv$ this proves \eqref{sph:eq:dual}.

For the mass use Proposition~\ref{lengths:mass} on any enclosing ball with $s_i=a_i$. The product measures just obtained are nonzero. Thus $w_0$ is the rectifiable density on the cylinder, constant by Theorem~\ref{cyl3:T1} and its proof.

\end{proof}

\subsection{A scalar estimate on the strip}\label{sph:S4}
Work on one bounded open strip.
\begin{lemma}\label{sph:scalar}
Suppose $y\ge0$ is measurable and finite almost everywhere. In the sense of Section~\ref{sph:sec:transport} suppose $y_N=\min(y,N)$ for each positive integer $N$ is absolutely continuous on almost all segments with derivative given by a measurable one-form $\zeta_N$, and
\[
        \zeta_N(T)=0,\qquad
        |\zeta_N|\le c y_N |P|+M,\qquad
        0\le c<2,\quad M\in L^2 .
\]
Then $y$ is a function of the surface variable and belongs to $L^2(K,\nu)$.
\end{lemma}
\begin{proof}
On each frame margin $|P|$ is square integrable, by the local Hessian bounds of a spanning family with bounded inverse. Apply the scalar criterion of Lemma~\ref{ang:T8} after multiplication by a frame cutoff. This gives the local Sobolev rule for $y_N$ with differential $\zeta_N$. In the axial direction the rule holds globally in distributions. Indeed on compact substrips remove a set of arbitrarily small capacity and use a finite partition on frame margins by Lemma~\ref{sph:le:energy}, as in Section~\ref{five:sec:NC}. Derivatives of the partition cancel. The capacity cost tends to zero by $|y_N|\le N$. This proves $\partial_r y_N=0$, hence the assertion about dependence by testing with products.

For a heat test $v$ on $K$ put $X=\nabla v$. Choose a nonnegative smooth axial bump $\chi$ of integral one supported inside the strip and set $\dd\mu=\chi\,\dd r\,\dd\nu/\nu(K)$. Integrate the first inequality of \eqref{sph:bound} against $\mu$ and apply the second to obtain
\[
  2\int |P|^2|X|^2\,\dd\mu\le\tfrac12\int(\Delta_K v)^2\,\dd\mu,
  \qquad \|\,|P|\,|X|\,\|_{2,\mu}\le\tfrac12\|\Delta_K v\|_{2,\mu}.
\]
We can therefore integrate by parts to get
\[
              \int y_N\Delta_K v\,\dd\mu=-\int\zeta_N(X)\,\dd\mu .
\]
Indeed the same partition applies to $\chi X$, whose divergence is $\chi\Delta_K v$. The product $y_N|P||X|$ is integrable for $\mu$ by the preceding bound, so the cutoffs can be removed. Cauchy--Schwarz now gives
\[
 \left|\int y_N\Delta_K v\,\dd\mu\right|
    \le \frac c2\|y_N\|_{2,\mu}\|\Delta_K v\|_{2,\mu}
                      +\|M\|_{2,\mu}\|\dd v\|_{2,\mu}.
\]
The truncation test in Section~\ref{ang:S3} on $K$ applies with $\theta=c/2$. This gives the claimed integrability.

\end{proof}

\subsection{The angular ranks}\label{sph:S5}
Let $A$ be the covolume of the period lattice. Along the edges the logarithmic derivative of $A$ is the trace of $\HHv$ on $\Ang$, by \eqref{sph:eq:dual} applied to the exterior product of a basis of the dual lattice. For a velocity $X$ the eigenvalues of $\HHv(X)$ are $0,\pm |P||X_K|$ by \eqref{sph:eq:H}, so the trace on any subspace has absolute value at most $|P||X_K|$. Apply Lemma~\ref{sph:scalar} to $y=A^{-1}$ with $c=1$ and $M=0$. Thus $w_0/A$ and $w_0/\sqrt A$ are square integrable on bounded strips since $w_0$ is constant.

Repeat the signed character calculation in the proof of Theorem~\ref{ang:th:single} on the strip, with the orientation given by the surface and the axis. We use its local computation in Section~\ref{ang:S7}, with the preceding estimate replacing the compact integrability result. The proof of Lemma~\ref{gap4:le:j} uses the same endpoint pairing in local units, that is, with $\m_i$ in place of the probability measure. For ranks one and two, the two scalar functions obtained using $\Psi$ on the strip are locally Sobolev by the edge criterion, since the derivative bound is a constant times $w_0/A$. The same zero-set argument applies to the prescribed signed form on interior balls. The axial derivatives vanish since $\xi=T$ in the notation of Section~\ref{ch:ang}. Hence the functions descend to $W^{1,2}(K)$ by product slicing. The last integral in that calculation is taken over $K$ and vanishes by the coclosedness in Section~\ref{cyl3:S6}. We obtain
\[
    \dim\Ang=1\ \Longrightarrow\ \Ang=\R n,\qquad
    \dim\Ang=2\ \Longrightarrow\ \Ang=\WW .
\]

\begin{proof}[Completion of the proof of Theorem~\ref{sph:th:main}]
In rank two the whole angular plane is $\WW$. In rank three $\WW$ is the transported real kernel of $j$. Hence \eqref{sph:eq:dev} holds on $\WW$ in either case, even without an integral basis of that plane. Define $R:TK\to\WW$ and a tangent field $Z\in TK$ by
\[
       \ip{RE}{\lambda}=\Re\Omega(JE,T,\lambda),\qquad
       \ip{RZ}{\lambda}=\Re F(\lambda)\qquad(\lambda\in\WW).
\]
The unitary normalization gives an isometry with $RJ=-JR$. It is parallel by Section~\ref{sph:sec:H}. In the orientation $(e,Je,T)$ the real part on the right of \eqref{sph:eq:dev} is $w_0\ip{RX_K}{\lambda}$ at velocity $X$. Differentiating along edges and using \eqref{sph:eq:dual} gives
\[
          \nabla_X Z=R^{-1}\HHv(X)RZ+w_0 X_K .
\]
By \eqref{sph:eq:H} the length $|Z|$ satisfies Lemma~\ref{sph:scalar} with $c=1$ and $M=w_0$, so $Z\in L^2$. For $B=Re$ and $C=JB=-R(Je)$ the same matrix gives $\HHv(e)B-\HHv(Je)C=0$. Thus the first term contributes zero to the trace. By \eqref{ang:eq:weakdiv} with $h=0$ and $|P|\in L^2$ on frame margins, $\Div_{\m}Z=2w_0$ there.

Test against a nonzero nonnegative smooth axial bump. The frame partition and capacity cutoffs of Lemma~\ref{sph:scalar} apply since $Z\in L^2$. The bump gradient is perpendicular to $Z$, contradicting $w_0>0$.
\end{proof}
\par\endgroup

\section{Tangents and the transverse trace}\label{ch:bmo}

\begingroup
\subsection{Tangents at points of approximate continuity}\label{bmo:S2}
Use the notation of Section~\ref{ch:density} on a compact $\RCD(0,N)$ space of diameter and mass one.

\begin{proposition}\label{bmo:T3}\label{bmo:pr:tan}
Suppose $d\ge2$ and $W$ has a finite approximate limit $b$ at $x$. Thus on $B_r(x)$ the fraction where $|W-b|>\epsilon$ tends to zero for each $\epsilon>0$. Then every pointed limit of
\[
                      (X,r^{-1}\dist,r^{-d}\m,x)
\]
is a metric cone with measure $e^b\HHH^d$ and, on dividing the measure by $e^b$, is noncollapsed $\RCD(0,d)$. Moreover
\begin{equation}\label{bmo:eq:ratio}
  \lim_{r\downarrow0}\frac{\m(B_r(x))}{\omega_d r^d}
                  =\exp\big(\mm(0+,x)+2b\big).
\end{equation}
\end{proposition}

\begin{proof}
On shrinking balls centered at $x$ the means of $W$ stay bounded, by the square mean oscillation bound of Section~\ref{density:S5} and convergence in measure to $b$. Hence $W\to b$ in mean there by uniform integrability. Gaussian summation as in that section gives $G(r^2,x)\to b$.

By \eqref{density:eq:comparison}, $\Ent(r^2,x)$ is bounded below. Together with \eqref{density:eq:ball} and $r^2 I(r^2,x)\le C$ this gives $\m(B_r(x))\asymp_x r^d$ and $\mm(0+,x)<\infty$. Every limit is therefore an $\RCD(0,d)$ cone by Proposition~\ref{density:radial}. Its essential dimension is at least $d$ by rectifiable density and the inherited upper bound \eqref{density:eq:ball}, hence equals $d$. The limiting measure is proportional to $\HHH^d$ by the same proposition. In our scaling $W$ is unchanged, so Proposition~\ref{lengths:mass} identifies the constant as $e^b$.

Write the limiting mass on radius $R$ balls at the vertex as $\Theta\omega_d R^d$. The heat formula in Proposition~\ref{density:radial} and conservation of mass give kernel
$\Theta^{-1}(4\pi t)^{-d/2}\exp(-\dist(o,\cdot)^2/(4t))$.

Thus at every fixed positive rescaled time the normalized Nash entropies tend to $\log\Theta$ by kernel convergence and Gaussian tails. The Fisher terms $t I$ tend to $d/2$ by the adjacent interval argument of Section~\ref{density:S4}. With measure scaled by $r^{-d}$ these quantities equal the original ones at time $r^2t$. Hence $\mm(0+,x)=\log\Theta-2b$, independent of subsequence, proving \eqref{bmo:eq:ratio}.

\end{proof}
\subsection{A transverse component in real dimension three}\label{bmo:S3}
Suppose $X$ is a diameter-one measured limit of closed Ricci-flat K\"ahler threefolds with parallel complex volume forms and volume probabilities, of essential dimension three. Use the six-dimensional frames of Section~\ref{ang:S2}. Assume in addition that the restriction of the complex volume form to the horizontal three-space vanishes almost everywhere. Section~\ref{ang:S1} gives this assumption under \eqref{ang:eq:min}. Thus the horizontal space is $\LL\oplus\R\xi$ with $\LL$ a complex line and $\xi$ a unit vector defined up to sign. Fix the countable heat family $\mathcal T$ in \eqref{lastdir:eq:core}. Its span is dense in $D(\Delta)$ for the graph norm. Define $\mathcal U$ by the full gradient frame regions of this same family, using quasi-continuous Gram entries for its triples. All capacities use the full $W^{1,2}$ norm.

For $T=\nabla v$ from this family put $s=|\ip{T}{\xi}|$. Suppose $s\in W^{1,2}$ and
\begin{equation}\label{bmo:eq:sg}
                         s\,|h|\in L^2,
\end{equation}
where $h$ is the trace of the normal block, so $h\cdot\nabla u=\Delta u-\tr\Hess u$ for every heat test by the measured frame calculation. The bounded heat gradients give bounded $s$.

\begin{theorem}\label{bmo:T4}\label{bmo:th:trace}
Under these assumptions,
\[
                      s=0\qquad\text{quasi-everywhere on }X\setminus\mathcal U.
\]
\end{theorem}

\begin{proof}
The multiplier rule in Section~\ref{density:direction} with $b=s$, $Z=s h^\flat$ gives a finite approximate limit of $W$ at quasi-every point with $s(x)>0$. Hence Proposition~\ref{bmo:pr:tan} applies there. Use the same precise value theorem for the bounded Sobolev functions $|T|$ and $s$ and their squares. We can take a common exceptional set for those tests in the countable family for which the two conditions on $s$ hold.

Take any sequence of rescalings at such a center. The functions
$(v-v(x))/r$ in units $r$ have uniformly bounded gradients and Laplacians tending uniformly to zero. Their limiting function on a tangent is harmonic with constant gradient norm $|T|(x)>0$, by energy convergence and the precise mean property. After division by $|T|(x)$ it is a splitting coordinate by the unit-gradient argument in the proof of Lemma~\ref{lengths:le:split}.

By measured splitting and Proposition~\ref{bmo:pr:tan} the remaining factor is $\RCD(0,2)$ of essential dimension two. Subtract half the squared splitting coordinate from half the squared distance to the pole. In the product calculus this gives the half squared distance on the factor, with Laplacian two and Hessian the factor metric, including at its pole. Thus Proposition~\ref{density:radial} gives a noncollapsed cone up to measure normalization. In detail, \cite[Theorem~1.1]{arXiv-1512.03113} applies on balls of every radius, and \cite[Theorem~1.2]{arXiv-1311.1307} with link parameter one gives a link of diameter at most $\pi$ satisfying $\RCD(0,1)$. By \cite[Corollary~1.2]{arXiv-1505.00420} it is a circle of length at most $2\pi$ or an interval of length at most $\pi$. Equivalently one can apply \cite[Corollary~2.2]{arXiv-1812.08225} at the vertex of the two-dimensional cone, which is its own tangent. Thus the model is $\R\times C(S)$ for one of these links $S$.

Suppose $S$ is an interval. Take a flat half-ball about a point in the relative interior of one face. On its open interior the horizontal K\"ahler form limits to a single constant two-form of norm one. To see this, lift affine coordinates on smaller interior balls by harmonic approximation \cite[Corollary~4.12]{arXiv-1703.04939}, first to the rescalings of $X$ and then to the smooth spaces for each fixed scale. Take a diagonal sequence retaining the scalar pairings in local mean, as in Section~\ref{sweep:sec:limit}. The coordinate gradients have limiting Gram matrix $I$ and vanishing inner Hessian energy by Bochner with a cutoff of bounded Laplacian. Their K\"ahler pairings therefore have derivatives tending to zero in $L^2$. The norm in the limit is one by the complex line assumption on $X$ and Gram convergence on the sets of invertibility. Use the same affine axes on a countable connected cover. The constants agree on overlaps by strong gradient convergence.

For a tangential linear coordinate $g$ and a smooth $h$ supported away from the spherical boundary, the limiting form satisfies
\[
                  \int \omega_H(\dd g,\dd h)\,\dd\mathcal H^3=0
\]
on the half-ball. Indeed cut off $g$ outside a neighborhood of the support of $h$. Lift both Lipschitz functions from the tangent to the rescaled spaces $X$, with uniform Lipschitz bounds, compact support in the chart and strong gradient convergence as in Section~\ref{sweep:sec:limit}. Apply \eqref{sweep:eq:stokes} there. On compact interior subsets the gradient components converge strongly against the affine coordinates, and a thin strip at the face has vanishing limiting mass. This proves the display since the density is constant.

Hence $\omega_H$ kills the face normal by ordinary integration by parts with arbitrary boundary values of $h$. Its plane contains the splitting gradient, which is tangent to this face. On any interior ball strong gradient convergence and $s^2=|T|^2-|\iota_T\omega_H|^2$ give vanishing limit for the mean of $s^2$, contrary to $s(x)>0$ and the precise value property.

For a circle of length $\alpha$ the ratio in \eqref{bmo:eq:ratio} is $e^b\alpha/(2\pi)$, independent of the sequence. If $\alpha=2\pi$ the point is Euclidean regular with finite corrected entropy. Corollary~\ref{lastdir:co:rank} gives full rank quasi-everywhere for the very family \eqref{lastdir:eq:core} defining $\mathcal U$.

For $0<\alpha<2\pi$ use $v$ itself as a coordinate. Use a fixed lower bound $b_0>0$ for $|T|(x)$ and let the angle $\alpha$ range over any fixed compact subinterval of $(0,2\pi)$. At each remaining center and at all sufficiently small radii, the pointed space in these units together with $(v-v(x))/r$ is arbitrarily close on balls of radius four to $\R\times C_\alpha$ with its axial coordinate multiplied by $|T|(x)$, up to sign. Indeed this follows by taking subsequences, since the only Euclidean factor is the axis. Use ordinary metric approximations with uniform function error. Group points by this common approximation condition with error at most $\eta$ on all radii below $r_0$.

For a sufficiently small fixed $\eta>0$ depending on $b_0$, the angle interval and the Lipschitz bound of $v$, any pair in one group with $0<r=\dist(x,y)<r_0/2$ satisfies
\begin{equation}\label{bmo:eq:axis}
                         |v(y)-v(x)|\ge (b_0/2) r .
\end{equation}
Otherwise take errors tending to zero, use units $r$ and let the first centers and functions converge to the indicated model. The second points limit to a point at distance one with a singular pointed neighborhood, since the second angles also have a subsequential limit strictly between zero and $2\pi$, by the same approximation at scale $r$ there. That point lies on the axis, so the limiting difference in the functions has absolute value at least $b_0$. This proves \eqref{bmo:eq:axis}.

Taking countably many $b_0,r_0$ and angle intervals and cutting the groups into smaller diameter pieces, each piece has a Lipschitz inverse from a bounded subset of $\R$ under $v$. It has finite $\HHH^1$ measure and hence zero capacity by the uniform cubic upper volume bound of Theorem~\ref{density:th:upper}. For the last fact cover the piece at radii tending uniformly to zero with bounded sum of radii. The supremum of the doubled-ball Lipschitz cutoffs has bounded $W^{1,2}$ norm by the cubic estimate and tends to zero in $L^2$. Finite convex combinations of tails tend to zero strongly in $W^{1,2}$ and still equal one on neighborhoods of the piece. This completes the proof.
\end{proof}
\par\endgroup

\section{A Poisson equation and a divergence identity}\label{ch:flux3}

\begingroup
\newcommand{\dc}{\mathrm d^c}
\newcommand{\Hor}{\mathcal H}
\newcommand{\Lt}{\widehat L}

\subsection{The dimension of the first torus}\label{flux3:S1}
Let $(M_i,g_i)$ be connected closed Ricci-flat K\"ahler threefolds with parallel complex volume forms, of diameter one and with volume probabilities $\m_i$. Suppose the third Betti numbers are bounded. Let $\Lambda_{j,i}$ be the minimum $L^2(\m_i)$ norm of harmonic representatives of nonzero integral classes modulo torsion in degree $j$, allowing infinity. Use $\Lambda^0_{2,i}$ for the restriction to classes with zero real cup square. Suppose there is measured Gromov--Hausdorff convergence to $(X,\m)$ of essential dimension three. With the fourth typical length $a_i$ from Section~\ref{ch:lengths}, suppose
\[
                  \Lambda^0_{2,i}\longrightarrow\infty,\qquad
                  a_i\Lambda_{3,i}\longrightarrow\infty .
\]
\begin{theorem}\label{flux3:T1}\label{flux3:th:main}
The first torus in units $a_i$ has dimension one. Equivalently the fifth typical length is of smaller order than the fourth.
\end{theorem}
This proves the rank restriction used in Corollary~\ref{gap4:T4}.

Suppose the number of angular directions is $m=2$ or $3$. We list the inputs used below.
\begin{enumerate}
\item Use the measured frame construction, the signed angular transport on almost all geodesic segments, and the scalar derivative criterion of Sections~\ref{ang:S1}--\ref{ang:S7}. The horizontal three-space $\Hor$ in the measured real six-space contains a complex line $\LL$. Locally orient it by $(e,Je,\xi)$ with $e$ unit in $\LL$. Write $\nu=-J\xi$. The normal space is $\VV=\R\nu\oplus\WW$ with $\WW$ a complex line. These identifications involve the parallel forms $\omega,\Omega$, with $\Omega$ normalized as the product of three unitary coordinate differentials.
\item Write $w_0$ for the mass in the product model in Section~\ref{ang:S2}, using Haar probability, and $w=\dd\m/\dd\HHH^3$. In both ranks we have a transported real plane of angular covectors equal to $\WW$ under the metric identification. There is a scalar $A>0$ such that
\begin{equation}\label{flux3:eq:ratio}
    w_0=w,\quad 0<w\le C_X,\quad w_0/A\in L^2(\m),\quad
                          Q=w_0/\sqrt A\in L^2(\m).
\end{equation}
For $m=2$ take the whole angular covector space and let $A$ be the area of the period lattice, using Theorem~\ref{ang:T1}. Then \eqref{flux3:eq:ratio} follows from Lemma~\ref{ang:T2} and Proposition~\ref{ang:T3}. For $m=3$ take $A=1$ and the kernel of the parallel real functional $j$ of Lemma~\ref{gap4:le:j}. This kernel is $\WW$ and need not have an integral basis. Restrict the real-linear extension of the angular potential to this plane. All statements apply along almost every segment in the sense of Lemma~\ref{ang:T7}.
\item By Proposition~\ref{nil:T4} the bracket of two vertical directions has image in the vector kernel of the translation subgroup at this scale. For the first vector use the Gram-cutoff projections in the proof of Theorem~\ref{nil:th:main}. Here the observation scale is $a_i$. The second vector can be a period or belong to the vector kernel, and these span the whole normal space since the real factor is three-dimensional. The vector kernel is $\R\nu$ when $m=2$ and zero when $m=3$. We use the resulting local connection identities of Corollary~\ref{nil:T6}. For transport of angular covectors we use Lemma~\ref{ang:transport}.
\item Since $\omega_{\Hor}$ is the area form of $\LL$ and $\Lambda^0_{2,i}\to\infty$, Theorem~\ref{sweep:T1} gives a Lipschitz function $f$ with $\dd f=\pm w\xi^\flat$ almost everywhere. It is nonconstant since $w>0$ almost everywhere. We will verify the hypotheses of Theorem~\ref{bmo:T4} for the transverse trace.
\end{enumerate}

All norms and integrals below are on $(X,\m)$ unless indicated. We use $\Delta=\Div_{\m}\nabla$ and the second order calculus of \cite{arXiv-1407.0809,arXiv-1605.07908}. A test is an element of the same $\mathcal T$ of \eqref{lastdir:eq:core} used in Sections~\ref{ch:ang} and~\ref{ch:bmo}. These potentials form a core for $D(\Delta)$ in graph norm. Frame regions are positive thresholds in the Gram determinants of triples of test gradients, with room for a larger region at a smaller threshold. Local scalar Sobolev formulas are understood after multiplication by bounded Sobolev cutoffs on those regions. Capacity refers to the full $W^{1,2}$ norm.

\subsection{The gradient along the line}\label{flux3:S2}
For a test gradient $T=\nabla v$, write $T=\beta+\sigma\xi$ with $\beta\in\LL$. Let $S$ be the weak limit of the lifted Hessians in \eqref{ang:eq:budget} and put $A_v=|S|_{\HS}$. The horizontal block of $S$ is the intrinsic Hessian $\nabla T$. Its mixed and normal blocks are $B_\alpha T$ and $H(T)$, where $\alpha$ ranges over the normal frame $\nu,B,C=JB$ of Section~\ref{nil:S6}. Orthogonal decomposition gives
\[
  A_v^2=|\nabla T|_{\HS}^2+2\sum_\alpha |B_\alpha T|^2+|H(T)|_{\HS}^2 .
\]
In particular \eqref{ang:eq:budget} bounds the $L^2$ norm of each block by $\|\Delta v\|_2$.

Put $h\cdot T=\tr H(T)$, $h=a+h_z\xi$ with $a\in\LL$, $q=h_z-k$, $r=k-q$, where $k$ is half the trace of the vertical bracket matrix. By Section~\ref{nil:S6} and the image condition one has
\begin{align}
 \nabla_E\xi&=-qE\ (E\in\LL),\quad
 \nabla_\xi\xi=a,\quad \Div_{\m}\xi=r,
                                                          \label{flux3:eq:line}\\
 H(\xi)&=\diag(-r,k,k),\nonumber\\
 H(E)&=\begin{pmatrix}
        a\cdot E&p\cdot E&Jp\cdot E\\
        p\cdot E&P\cdot E&JP\cdot E\\
        Jp\cdot E&JP\cdot E&-P\cdot E
        \end{pmatrix} ,\qquad p,P\in\LL .\label{flux3:eq:normal}
\end{align}
Here $E\in\LL$. For the density, take a bounded Sobolev determinant cutoff $b$ supported in a larger positive margin and equal to one on the working margin. There $h$ is square integrable by the trace formula on a spanning family with bounded inverse. The multiplier rule of Section~\ref{density:direction} gives
\[
       \dd\big(b\chi(\log w)\big)
           =\chi(\log w)\dd b+b\chi'(\log w)h^\flat
\]
for bounded $C^1$ functions $\chi$ with bounded derivative. In particular $\dd(w^2)=2w^2h^\flat$ on the working margin since $w$ is bounded above. Only the cutoff statement is used. Write $K(X)$ for the trace-free part of the $\WW$ block of $H(X)$. Thus
\begin{equation}\label{flux3:eq:budget}
 K(\xi)=0,\qquad
 |K(T)|_{\rm op}=|P||\beta|\le |H(T)|_{\HS}/\sqrt2,\qquad
                  \|H(T)\|_{2,\HS}\le\|\Delta v\|_2 .
\end{equation}

We first show that
\begin{equation}\label{flux3:eq:est}
 |\sigma|,\ |\beta|\in W^{1,2},\quad
 (|a|+|q|)|T|+|k\sigma|+|\dd\sigma|+|P||\beta|\le C A_v,
 \qquad \|A_v\|_2\le\|\Delta v\|_2 .
\end{equation}
Indeed $2k\sigma=\tr_{\WW} S$, and by \eqref{flux3:eq:normal} and the proof of Corollary~\ref{nil:T6},
\[
 S(\nu,\nu)+k\sigma=a\cdot\beta+q\sigma,\qquad
 B_\nu T=J(q\beta-\sigma a)+\ip{Ja}{\beta}\xi .
\]
The bound for $(|a|+|q|)|T|$ follows without division from the plane identity
\[
  (a\cdot\beta+q\sigma)^2+|q\beta-\sigma a|^2+(Ja\cdot\beta)^2
                       =(|a|^2+q^2)|T|^2.
\]
Equation~\eqref{flux3:eq:line} gives $|\nabla\xi|^2=2q^2+|a|^2$. Differentiating $\sigma=\ip{T}{\xi}$ and $\beta=T-\sigma\xi$ on a frame thus gives
$|\dd\sigma|+|\nabla\beta|\le C(|\nabla T|+|T||\nabla\xi|)\le C A_v$.
In an oriented horizontal frame $\xi^\flat$ is the Hodge dual of $\omega_{\Hor}$, so its components have the local Sobolev calculus of the frame contractions. Along almost every segment, $|\sigma|$ and $|\beta|$ are therefore absolutely continuous on the finitely many frame intervals of Lemma~\ref{ang:T4}, with derivatives bounded by $C A_v$ times the speed. The lengths agree on overlaps even if the orientation changes. Lemma~\ref{ang:T8} gives the global Sobolev assertions.

We next establish the trace property
\begin{equation}\label{flux3:eq:trace}
    |\sigma|=0\quad\text{quasi-everywhere off the union of frame regions}.
\end{equation}
Indeed \eqref{flux3:eq:est} gives $|\sigma||h|\le C A_v$ since $h_z=q+k$. Thus Theorem~\ref{bmo:T4} applies directly. Its proof uses the split tangent calculation and full rank at regular points. It is independent of the Poisson equation below.

We record a cutoff convention. For $g=|\sigma|$ one may localize a bounded field proportional to $g$ to finitely many frames by first cutting off at $g=\delta,2\delta$ with slope at most $2/\delta$, then using \eqref{flux3:eq:trace}. Indeed outside an open set of arbitrarily small capacity, take the Gram functions and $g$ continuous in the relative topology and remove the exceptional set. The compact remainder where $g\ge\delta$ has a finite covering by frame thresholds with margins. Use the corresponding Sobolev cutoffs divided by their sum truncated below a small positive number, and multiply by one minus a capacity cutoff for the open set. The frame partition derivatives cancel in a sum of intrinsic expressions. The capacity derivative cost vanishes for bounded coefficients paired with a fixed $L^2$ field. The cost of the initial cutoff is controlled by $4|\dd g|$ on a shrinking band when the factor $g$ is present. In particular the global measured divergences for tests are
\begin{equation}\label{flux3:eq:split}
   L v=\Div_{\m}\beta,\qquad Z v=\Div_{\m}(\sigma\xi)
           =\xi\sigma+r\sigma,\qquad L v+Z v=\Delta v .
\end{equation}

Indeed the formula for $Z$ follows by applying the cutoffs to $\sigma\xi$ and differentiating in the frames, using \eqref{flux3:eq:est} also for the term $r\sigma$. Subtraction gives $L$ globally. In a frame $L v$ is just the plane trace of $\nabla\beta$, since the remaining trace $-a\cdot\beta$ cancels the density term.

\subsection{A Poisson equation with gradient in the distinguished line}\label{flux3:S3}
\begin{lemma}\label{flux3:T2}\label{flux3:le:poisson}
There is a nonconstant $u\in D(\Delta)$ with $\nabla u$ in the line $\R\xi$ almost everywhere. Its gradient length $s$ belongs to $W^{1,2}$, vanishes quasi-everywhere off the frames, and satisfies
\[
                      (\nabla s)_{\LL}=s a .
\]
\end{lemma}
\begin{proof}
Put $\Lt v=L v+2a\cdot\beta$. We prove the inequality
\begin{equation}\label{flux3:eq:plane}
                \int \Delta v\,\Lt v\,\dm\ \ge\
                                 \tfrac12\int |\Lt v|^2\,\dm+2\int|P|^2|\beta|^2\,\dm .
\end{equation}

For a test use its limiting ambient Hessian $S$ and put $S^\pm=(S\pm J^*S)/2$ where $J^*S(U,V)=S(JU,JV)$. By \eqref{flux3:eq:line} and \eqref{flux3:eq:normal},
\begin{align*}
  \tr_{\LL}S &= L v-2q\sigma,\quad
  S(\nu,\nu)=a\cdot\beta+(q-k)\sigma,\quad
  \tr_{\WW} S=2k\sigma,\\
  \Lt v &=\Delta v+S(\nu,\nu)-S(\xi,\xi) .
\end{align*}
In fact $\tr S=\Delta v$. The last difference has square at most twice the squared norm of the restriction of $S^-$ to the complex line of $\xi$, since $\nu=-J\xi$. On the orthogonal complex line $\WW$ the restriction of $S^-$ is precisely $K(T)$, of squared norm $2|P|^2|\beta|^2$.

On each smooth approximant with Hessian $S_i$ of the lifted test $v_i$ we have
\[
           2\int |S_i^-|^2\,\dm_i=\int(\Delta v_i)^2\,\dm_i .
\]
To see this put $\theta=\dd\dc v_i$ with $\dc v_i=-\dd v_i\circ J$. It has K\"ahler trace $\Delta v_i$ and squared two-form norm $2|S_i^+|^2$. In a unitary eigenbasis,
\[
  \theta\wedge\theta\wedge\omega_i=
         \big((\Delta v_i)^2-|\theta|^2\big)\,\omega_i^3/6 .
\]
The left side is exact. Subtract the resulting identity for $S_i^+$ from the integrated Ricci-flat Bochner formula for $S_i$. By weak lower semicontinuity in the six-frames and exhaustion of the margins we obtain
\[
           \|\Lt v-\Delta v\|_2^2+4\|\,|P|\,|\beta|\,\|_2^2\le 2\|S^-\|_2^2\le\|\Delta v\|_2^2.
\]
Here $J$ has strongly converging components on each margin and the lifted Laplacians converge strongly. Cancel $\|\Delta v\|_2^2$ after expansion and divide by two to obtain \eqref{flux3:eq:plane}. By \eqref{flux3:eq:est} and graph norm density it holds throughout $D(\Delta)$.

There is also the global identity
\begin{equation}\label{flux3:eq:wt}
                   \Div_{\m}(w^2\beta)=w^2\Lt v .
\end{equation}
Here is a verification avoiding any trace condition on the plane component. For a test, the scalar $w^2$ obeys the global directional formula
\[
        \int w^2(\phi\,\Delta v+\ip{\dd\phi}{T})\,\dm
                   =-2\int \phi w^2 h\cdot T\,\dm
\]
for bounded Sobolev $\phi$, by \eqref{density:dirwt}.

On each margin the product rule gives
\[
            \Div_{\m}(w^2\sigma\xi)
                       =w^2(Zv+2\sigma h_z).
\]
This extends globally by \eqref{flux3:eq:trace} and its cutoffs. The small-$|\sigma|$ band costs at most a constant times $|\dd|\sigma||$ there, and $|\sigma h|\le C A_v$ controls the density term. Subtracting from the directional formula for $T$ proves \eqref{flux3:eq:wt}. For general $v\in D(\Delta)$ take graph approximations. Both $\beta$ and $\Lt v$ converge in $L^2$ by the projection bound and \eqref{flux3:eq:est} applied to differences, and $w^2$ is bounded.

Let $c$ be the mean of $f$ for the measure $w^2\m$ after normalization, and solve
\[
                              \Delta u=w^2(f-c).
\]
The right side is bounded, of mean zero and nonzero. Compactness and the spectral gap give a solution. By \eqref{flux3:eq:wt} tested against $f-c$ we get $\int\Delta u\,\Lt u\,\dm=0$ since $\nabla f$ is in the line. Now \eqref{flux3:eq:plane} gives $\Lt u=0$. Testing \eqref{flux3:eq:wt} against $u$ proves $\beta=0$ for this solution. Approximate $u$ in graph norm by tests. Their line component lengths are bounded in $W^{1,2}$ by \eqref{flux3:eq:est} and converge in $L^2$ to $s=|\nabla u|$. The subspace of Sobolev functions vanishing quasi-everywhere off the frames is weakly closed, since norm convergence admits a quasi-everywhere convergent subsequence. This gives the trace assertion.
On oriented margins write $\nabla u=\sigma\xi$. For $E\in\LL$, symmetry gives
\[
        E\sigma=\Hess u(E,\xi)=\Hess u(\xi,E)=\sigma\,a\cdot E .
\]
These product rules can first be used where $|\nabla u|<j$ by a smooth length cutoff equal to one there and vanishing above $2j$. Indeed $\nabla u$ has square integrable covariant derivative and the truncated field is bounded, so the scalar product with the local Sobolev field $\xi$ obeys the metric rule. Exhaust in $j$ and take the absolute value, using locality at zero. This gives $(\nabla s)_{\LL}=sa$.
\end{proof}

\subsection{The field from angular periods}\label{flux3:sec:field}\label{flux3:S4}
On almost every minimizing segment between independent samples from $\m$, use the transported orientation and angular character basis of Sections~\ref{ang:S4}--\ref{ang:S6}. We briefly recall the differential interpretation. If $\lambda$ is a transported real angular covector in the distinguished plane $\WW$, regarded as a vector there, then along such a segment with velocity $X$,
\begin{equation}\label{flux3:eq:parallel}
            \nabla^{\WW}_X\lambda=-H_{\WW}(X)\lambda .
\end{equation}
The connection is the projection of the ambient metric connection onto $\WW$. This is \eqref{ang:transport-eq} projected to the transported real plane. The sign from the horizontal orientation is locally constant in each oriented patch and does not change the equation. All coefficients of this derivative are square integrable on each fixed frame margin.

Use the real part of the linear angular potential of Lemmas~\ref{ang:T6}--\ref{ang:T7}, evaluated on the oriented angular covectors and restricted to the transported real plane $\WW$. Denote its metric representing vector by $U\in\WW$. Along almost all these segments its evaluations at the endpoints and almost everywhere in time are related by
\[
       \frac{\dd}{\dd t}\ip{U}{\lambda}
                  =w_0\ip{R X_{\LL}}{\lambda},\qquad
       \ip{R E}{\lambda}=\Re\Omega(JE,\xi,\lambda)
                  \quad(E\in\LL).
\]
Here $R:\LL\to\WW$ is an isometry with $RJ=-JR$. Both $R$ and $U$ change sign upon reversal of orientation. In particular
\[
                 Y=A^{-1/2}R^{-1}U,\qquad y=|Y|
\]
are independent of all basis choices. The transport equation and symmetry of $H_{\WW}$ give
\[
 \nabla^{\WW}_X U=H_{\WW}(X)U+w_0 R X_{\LL},\qquad
 X(\log A)=\tr H_{\WW}(X)=2k\ip{X}{\xi}.
\]
For the second identity in rank two, the wedge of a transported dual lattice basis has norm $A^{-1}$. By \eqref{flux3:eq:parallel} its logarithmic derivative is $-\tr H_{\WW}(X)$. In rank three $A=1$ by choice and the vertical bracket vanishes, so $k=0$. The trace formula follows from \eqref{flux3:eq:normal} and the displayed $H(\xi)$ above it. Thus differentiation of $A^{-1/2}$ cancels the scalar part of $H_{\WW}(X)$ in both ranks.

We give the connection term explicitly. The ambient derivative of $\xi$ paired with $\nu$ is $\ip{B_\nu\xi}{X}=-\ip{Ja}{X}$ by Section~\ref{nil:S6}. Thus its component in the complex line of $\xi$ is $\ip{Ja}{X}J\xi$. Differentiating $R$ using the projected connections of the other two complex lines gives $\nabla_X R=\ip{Ja}{X}RJ$. Indeed the off-diagonal terms between complex lines have zero evaluation in the alternating complex volume form. Consequently
\begin{equation}\label{flux3:eq:Y}
    \nabla^{\LL}_X Y
       = R^{-1}K(X)R\,Y+Q X_{\LL}-\ip{Ja}{X}JY .
\end{equation}
The sign of the first term follows by moving the derivative of $\lambda$ in \eqref{flux3:eq:parallel} to the other side. The equation is first a derivative along almost all segments in frames. Its right side has zero value on $\xi$.

In particular along the segments $y$ is absolutely continuous, with derivative the evaluation of a form $\zeta$ given, for $y>0$, by
\begin{equation}\label{flux3:eq:zeta}
       \zeta(X)=y\,\ip{K(X)\widehat U}{\widehat U}
                         +Q\ip{X}{\widehat Y},\qquad
           \widehat U=U/|U|,\quad \widehat Y=Y/|Y|.
\end{equation}
Set $\zeta=0$ when $y=0$ by one-dimensional locality. In particular $\zeta(\xi)=0$. For $y_N=\min(y,N)$ use $\zeta_N=1_{\{y<N\}}\zeta$ as its derivative along segments. On each frame margin $y_N$ is locally Sobolev with differential $\zeta_N$. This follows by using a frame cutoff and Lemma~\ref{ang:T8}, since $|P|$ is in $L^2$ on the margin and $Q$ is in $L^2$ globally. There is no assertion that $P$ has finite global energy.

\subsection{An integral estimate for the norm}\label{flux3:S5}
\begin{lemma}\label{flux3:T3}\label{flux3:le:norm}
The field $Y$ belongs to $L^2(X,\m)$.
\end{lemma}
\begin{proof}
For each test $v$ we claim
\begin{equation}\label{flux3:eq:dir}
                    \int y_N\Delta v\,\dm
                       =-\int\zeta_N(\nabla v)\,\dm .
\end{equation}
For the contribution $Z v$ of \eqref{flux3:eq:split}, use the frame margins and the $|\sigma|$ and capacity cutoffs following \eqref{flux3:eq:trace}. The integrand on the right vanishes since $\zeta_N(\xi)=0$. The cutoff costs tend to zero using boundedness of $y_N$ and $\sigma$ and \eqref{flux3:eq:est}.

For the contribution $L v$ use $\chi_\delta$ equal to zero for $|\beta|\le\delta$, one for $|\beta|\ge2\delta$ with slope at most $2/\delta$ in $|\beta|$. The product $\chi_\delta y_N$ is globally Sobolev, with differential
\[
                    y_N\dd\chi_\delta+\chi_\delta\zeta_N .
\]
Indeed along almost all segments the derivative is given by this product rule, and its norm is bounded by $N|\dd\chi_\delta|+CN A_v/\delta+Q$, using \eqref{flux3:eq:est}. Apply the scalar criterion Lemma~\ref{ang:T8}. Test $\Div_{\m}\beta=L v$ against that product, then let $\delta$ decrease to zero. The cutoff term costs at most $4N|\dd|\beta||$ on a shrinking band. The omitted set $\{\beta=0\}$ has $L v=0$ almost everywhere by the frame formula and locality. This proves \eqref{flux3:eq:dir} without a global frame assumption for $\beta$.

By \eqref{flux3:eq:zeta} and the two orthogonal blocks in the proof of \eqref{flux3:eq:plane},
\begin{equation}\label{flux3:eq:sharp}
 \left|\int y_N\Delta v\,\dm\right|
       \le \tfrac12\|y_N\|_2\|\Delta v\|_2+\|Q\|_2\|\dd v\|_2 .
\end{equation}
Apply the truncation test of Section~\ref{ang:S3} with $\theta=1/2$ and $D=\|Q\|_2$.

\end{proof}

\subsection{The sign of the divergence}\label{flux3:divsec}\label{flux3:S6}
On frame margins \eqref{flux3:eq:Y} gives the local identity
\begin{equation}\label{flux3:eq:divY}
                   \Div_{\m}Y=2Q-a\cdot Y .
\end{equation}
Indeed the normal-to-plane contribution in the intrinsic trace is
$\ip{\nabla_\xi Y}{\xi}=-a\cdot Y$ and the density adds $a\cdot Y$. In the plane trace of \eqref{flux3:eq:Y} the final term contributes $-a\cdot Y$. The $K$ term has zero trace in this contraction. Take $B=Re$, $C=JB$, so $R(Je)=-C$. Then
$K(e)B-K(Je)C=0$ by \eqref{flux3:eq:normal}. This gives \eqref{flux3:eq:divY}.

This trace is the weak divergence by \eqref{ang:eq:weakdiv}. Indeed $Y\in L^2$ by Lemma~\ref{flux3:le:norm}. For the full intrinsic derivative, recover the $\xi$ component from \eqref{flux3:eq:line}. Together with \eqref{flux3:eq:Y} this gives the required bound with $G=C(|P|+|a|+|q|)$ and $L=CQ$. These functions and $h$ are square integrable on each frame margin.

Use now $s$ from Lemma~\ref{flux3:le:poisson}. Multiplication by $s$ cancels the last term in \eqref{flux3:eq:divY}. To justify the global conclusion take first $s_M=\min(s,M)$, and test with $s_M$ times the cutoffs following \eqref{flux3:eq:trace}, using $s$ in place of $|\sigma|$. At fixed $M$ the capacity cost tends to zero by $Y\in L^2$. The cutoff at small $s$ costs at most $4y|\dd s|$ on a shrinking band. In the other terms one has $s_M|a|\le s|a|\le|\dd s|$, so they are integrable by Lemma~\ref{flux3:le:norm}. The trace property used here is that of $s$ itself. After removal of both cutoffs,
\[
       2\int s_M Q\,\dm
            =\int\big(s_M a\cdot Y-\ip{\dd s_M}{Y}\big)\,\dm .
\]
As $M\to\infty$ the right side tends to zero by $(\nabla s)_{\LL}=s a$. The left side tends to a strictly positive number since $Q>0$ almost everywhere and $u$ is nonconstant. This proves Theorem~\ref{flux3:th:main}.

\medskip
The argument needs a transported real plane. When all three angular directions occur, its definition uses only the kernel of a parallel real functional. In both cases the anti-invariant part of the Hessian gives the factor $1/2$ in \eqref{flux3:eq:sharp}.
\par\endgroup

\section{Separation of the fourth length}\label{ch:fourth}

\begingroup
\newcommand{\avint}{\mathop{\textstyle\int}\nolimits\!\!\!\!\!\!-\,}
\newcommand{\HHor}{\mathcal H}
\newcommand{\AAng}{\mathcal A}

\begin{corollary}\label{gap4:T4}\label{gap4:co:compact}
Use the closed connected Ricci-flat K\"ahler threefolds with parallel complex volume forms of Theorem~\ref{flux3:T1}, with volume probabilities in diameter units. Write $a_i$ for the fourth length in these units and $\nu=-J\xi$ as in the one-circle case. Suppose the diameter-one limit is compact of essential dimension three, $b_3$ is bounded, $\Lambda^0_{2,i}\to\infty$, and $a_i\Lambda_{3,i}\to\infty$. We allow any relative sizes of the last three lengths. One has
\[
           \ell_{i,4}\gg\ell_{i,5}
               \quad\text{and}\quad \AAng_x=\R\nu
                 \quad\text{almost everywhere}.
\]
\end{corollary}
\begin{proof}
The alternatives with two or three comparable largest short lengths are excluded by Theorem~\ref{flux3:T1}. The position of the single circle follows from Theorem~\ref{ang:T1}.
\end{proof}

\subsection{The fourth length}\label{gap4:S4}
Return to original units on closed connected Ricci-flat K\"ahler threefolds with parallel complex volume forms. Let $g_i$ be the original metric, $\omega_i$ its K\"ahler form, $L_i$ its diameter and $V_i$ its volume. Use the intrinsic lengths of Corollary~\ref{lengths:co:tails} in these units. Write $\lambda^0_{2,i}$ for the square-zero minimum and $\lambda_{3,i}$ for the full degree-three minimum in the original harmonic norms. Suppose
\begin{equation}\label{gap4:eq:global}
 \begin{gathered}
       V_i=V>0,\quad L_i\to\infty,\qquad
       b_3(M_i)\le C,\qquad
      \\
                       \lambda^0_{2,i} L_i^{1/5}\to\infty,\qquad
                       \inf_i\lambda_{3,i}>0 .
 \end{gathered}
\end{equation}
Write $p_{4,i}=\ell_{i,5}\ell_{i,6}$. A negligible set means a sequence of sets of volume tending to zero. Conclusions about choices of centers below are subsequential, and may be applied to any subsequence.

\begin{theorem}\label{gap4:T5}\label{gap4:th:gap}
Under \eqref{gap4:eq:global},
\[
                \ell_{i,4}\gg\ell_{i,5},\qquad p_{4,i}\to0 .
\]
Let $I_i=[r_i^-,r_i^+]$ satisfy $\ell_{i,5}\ll r_i^-\le r_i^+\ll\ell_{i,4}$. At random centers the pointed limit is $\R^4$ in probability, uniformly over scales in $I_i$. Given any sets of uniformly positive volume one can, after extraction, choose centers in these sets such that for every $s_i\in I_i$ the four limiting directions in units $s_i$ form a complex plane in the ambient six-space and the compactly supported coordinate period satisfies \eqref{gap4:eq:period}.
\end{theorem}

We use centered coordinate maps converging locally uniformly to linear isometries on Euclidean balls, with uniformly bounded gradients and Laplacians and gradient Gram matrices converging in local mean to $I_4$. We use arclength in circle charts. The complex plane assertion means that the evaluation of the scaled K\"ahler square divided by two on the four coordinate gradients differs in local mean by $o(1)$ from a sign $\epsilon_i\in\{-1,1\}$. This sign may depend on $i$. For two coordinate approximations, align by an orthogonal transformation and translation at each index. The aligned difference tends to zero uniformly on common interior balls by rigidity of Euclidean isometries and compactness. Integrating by parts with an interior cutoff and using the gradient and Laplacian bounds gives convergence of its differential to zero in local mean square. The signed evaluation thus changes by the determinant of the aligning matrix up to $o(1)$. One can keep a fixed sign by orienting the tuples accordingly. The period below is taken in absolute value.

\begin{proof}
The only conditions on the metrics besides Ricci-flatness and the parallel structures are those in \eqref{gap4:eq:global}. In particular we will allow the third length to tend to zero. Here are the scale estimates in detail. We omit the sequence index inside the proof. Pass to a subsequence and group consecutive lengths of comparable size into blocks. The first block gives the dimension of the compact diameter limit. A later block starting after $k$ lengths gives a limit $\R^k\times K$ at that block scale, with $K$ compact and of essential dimension the size of the block. For each of these steps we use the volume formula and the choice of centers in Theorems~\ref{lengths:T1}--\ref{lengths:T2}. One can make the selections inside any fixed positive fraction of the manifolds, with comparison constants allowed to depend on that fraction.

At a block ending with the $j$-th length put $R=\ell_j$. Let $B$ be the volume of a typical $R$-ball, or $V$ in the first block if diameter units are used, allowing bounded scale changes. Set
\[
                         \Lambda^0_2(R)=R^2\lambda^0_2/\sqrt B,\qquad \Lambda_3(R)=R^3\lambda_3/\sqrt B .
\]
Uniformly in the choice of scale $\Lambda^0_2(R)\to\infty$, by Lemma~\ref{reallat:T3} and \eqref{gap4:eq:global}. If $j<6$, then
\begin{equation}\label{gap4:eq:local}
 B\asymp R^j\prod_{t>j}\ell_t,\qquad
 \Lambda_3(R)\ \gtrsim\ \prod_{t>j}(R/\ell_t)^{1/2}
                      \longrightarrow\infty .
\end{equation}
In particular if $j=3$, putting $d=\ell_4$, we have the stronger estimate
\begin{equation}\label{gap4:eq:gain}
        \frac{d}{R}\Lambda_3(R)\ \gtrsim\
              \sqrt{\frac{Rd}{\ell_5\ell_6}}\ \ge\ \sqrt{R/d}
                            \longrightarrow\infty .
\end{equation}
These formulas are the reason no lower bound for $R$ and no curvature energy estimate enter the argument.

Choose the unique block containing $\ell_3$, and denote its final index by $j$. The number $k$ of preceding lengths is $0,1$ or $2$.

\smallskip\noindent
\emph{Two preceding lengths.} Apply Theorem~\ref{frame:T1}(1) at scale $R$. Here the number of lines is $k=2$, whereas the total dimension is $j$. The theorem uses only \eqref{gap4:eq:global}, so even $j=6$ need not be excluded in advance. The compact factor is a flat torus tangent to a subspace of the $J$-rotation of the isotropic splitting plane. Thus $j=3$ or $4$. For $j=4$ the four directions already span a complex plane.

For $j=3$ we give a direct use of the angular polygon identity, so that the same argument applies at the prescribed length $d=\ell_4$ with no lower bound for $R$. Write the limit in $R$ units as
\[
          \R^2\times(\R/c\Z),\qquad u_1,u_2,u_3
\]
with the standard parallel orthonormal directions, $u_3$ tangent to the circle of length $c$. Work in a bounded square in the first factor times the whole circle, allowing larger regions for cutoffs. Sample vertices with normalized restricted measure. The local application of Sections~\ref{ang:S2}, \ref{ang:S4}--\ref{ang:S5} to the next length $d/R$ is exactly that of Section~\ref{sph:S3}, with the square in place of a bounded interval. The numerical bound required for the polygon identity is \eqref{gap4:eq:gain}. The local typical-volume condition is checked below. The two axial coordinates and the local real lifts of the angular coordinate are harmonic with constant Gram matrix. Thus the frame condition on segments is automatic. One may use a smooth cutoff outside a larger patch, or the heat gradients of the limiting flat product, which span everywhere. Use cutoff affine coordinates on each of a finite collection of patches, taking real lifts of the circle coordinate with the same orientation. These functions have bounded Lipschitz resolvent data, so Lemma~\ref{frame:T2} gives the lift bounds. Its last Bochner calculation applies with an inner cutoff also in the circle patch, since the limiting gradient norms are constant and the lifted Laplacians tend uniformly to zero there. Thus the lifted affine coordinates have zero limiting ambient Hessian on the inner patches. On overlaps the circle lifts differ by constants in the limit and the gradient difference tends to zero in local mean square. The first two coordinate gradients and the parallel tensors give a single six-frame. The circle gradients in that frame have constant limiting components by Poincar\'e and the vanishing Hessian energies.

In the global parallel six-frame obtained from $u_1,u_2,J,\Omega$, the marked angular lattice in units $d/R$ is constant, and transport around the circle has no linear monodromy. Indeed the frame is obtained from the two isotropic axial directions and the parallel tensors alone, so has zero covariant derivative in the ambient connection. The tensor of normal Hessian blocks $H$ vanishes by the preceding coordinate observation. Use the local variation in Lemma~\ref{ang:transport} as in the proof of Lemma~\ref{sph:T3}, with this flat frame in place of the single-axis strip frame. The frame lifts meet the same bounds by the resolvent construction and parallelism. This gives the constant transport equation $\lambda'=0$ for each angular covector in that frame. This uses only the local variation of the lattice and holds along almost every segment. Thus the lattice agrees at almost every pair of vertices, and its transported basis agrees also along the edges. In particular no possibly varying identification of an abstract flat torus is used to compare its characters.

Let $\lambda$ be any character of this fixed lattice, viewed as a vector in the normal space. Fix the product orientation and assign it to each of the three successive edges of a triangle. By Proposition~\ref{ang:T5} the sum of the integrals of
\[
         w_0(x)\ip{\Omega}
                 {(\iota_{\dot\gamma}\vol_{\HHor})\wedge\lambda}
\]
is zero almost surely. Here $w_0>0$ almost everywhere along each edge. If $\Omega(u_1,u_2,\lambda)\ne0$, choose a real linear functional on $\C$ positive at this number. Take the ordered vertices in small open sets around $(0,0,0)$, $(0,0,c/3)$ and $(0,0,2c/3)$, respectively. This event has positive probability. On each of the three edges the constant velocity is as close to $(c/3)u_3$ as desired, including on the last edge, by the shortest-arc choice. The real functional is therefore positive on each integral, a contradiction. It follows that $\Omega(u_1,u_2,V)=0$ for the new torus directions $V$. The first circle already occupies a line in $J\operatorname{span}(u_1,u_2)$. The orthogonal complement of that line within this rotated plane is the only possible new angular direction. Hence the block at $d$ has size one and the four directions at $d$ span a complex plane.

\smallskip\noindent
\emph{Zero or one preceding length.} If $k=0$ the case $j=6$ is impossible since $L\to\infty$ and $\prod_t\ell_t\asymp V$. If $k=1$ and $j=6$ then $B/R^6\asymp1$. This contradicts Theorem~\ref{frame:T1}(2). In both cases $j=5$ is excluded by Theorem~\ref{fivep:T1} for the compact limit and Theorem~\ref{cyl:T1}, dimension five for the cylinder. Indeed \eqref{gap4:eq:local} in degree three excludes both conclusions.

If $j=4$, use Theorem~\ref{sweep:T1} with \eqref{gap4:eq:local}. The horizontal four-space is complex almost everywhere on the limit. This is enough. We use no exclusion for this dimension. The passage to intermediate scales is recalled below.

Suppose $j=3$. For the compact limit use Corollary~\ref{gap4:co:compact} above, with \eqref{gap4:eq:gain} in diameter units. For the cylinder apply Theorem~\ref{cyl3:T1} and Theorem~\ref{sph:T1} in $R$ units. All the numerical assumptions hold by \eqref{gap4:eq:local}, \eqref{gap4:eq:gain} and the degree-two bound. In both cases this gives a single angular direction at $d$, the rotation of the distinguished real line in the horizontal three-space. Hence $\ell_4\gg\ell_5$, and the four directions at $d$ give a complex plane.

For the local volume hypotheses at $j=3$, impose at the initial centers small maximal functions of the indicators of the exceptional sets in the global volume estimate. For example choose $\delta_l=2^{-l}$ and exceptional sets of global volume probability at most $\zeta\,\delta_l^2$ for the corresponding comparison constants. The weak maximal estimate at threshold $\delta_l$ loses at most $C\zeta\,\delta_l$ of the possible initial centers. Take $\zeta$ small enough for the prescribed fraction, also keeping a fixed typical bound at the initial center. On each fixed $A R$-ball about a retained center the exceptional set for index $l$ has mass at most $C(A)\delta_l B$ by doubling, where $B$ is the reference ball volume. Division by $B$ on fixed balls gives \eqref{sph:eq:volume} for the lengths $\ell_t/R$, $t=4,5,6$, also for two preceding lines. This proves $\ell_4\gg\ell_5$ in every case.

By ordering, $L p_4^{5/2}\le L\ell_4^3p_4\le\prod_j\ell_j\asymp V$, so $p_4\to0$. At each fixed observation radius the pointed ball comparison, with mass normalized on the unit ball, is continuous in center and scale by truncation of geodesics and nullity of spheres. Its supremum over $I_i$ is measurable. If this supremum stayed above a fixed tolerance on a positive fraction, choose centers in that fraction by Theorem~\ref{lengths:T2}, then offending scales. This contradicts the Euclidean conclusion of that theorem between separated blocks.

\paragraph{Retaining a prescribed set.}
Starting with any prescribed sets of volume probability at least $2\beta>0$, retain subsets $E_i$ of probability at least $\beta$ with uniform convergence to $\R^4$ on $I_i$, by a slow diagonal over the integer observation radii. Only two fixed-radius averages are needed. Write $T_t f(x)=\avint_{B_t(x)}f\,\dd\mu_i$ for volume probability $\mu_i$. For any $f\ge0$,
\[
           2^{-6}\int f\,\dd\mu_i
          \le\int T_t f\,\dd\mu_i\le 2^6\int f\,\dd\mu_i ,
\]
by Fubini, since the two ball volumes are comparable by this factor when their centers are within $t$. Put $d=\ell_4$, $c=\beta/128$ and $c'=c/128$. The sets
\[
 E_i'=\{T_d1_{E_i}\ge c\},\qquad E_i''=\{T_R1_{E_i'}\ge c'\}
\]
have probabilities at least $c,c'$ respectively, since each average is at most one and its mean at least twice its threshold. Repeat the block selection inside $E_i'$ for $j=4$ and $E_i''$ for $j=3$. The maximal-function losses above may be taken below $c'/2$.

If $j=4$, the chosen center already gives a transition in $\ell_4$ units of dimension four and with complex horizontal space almost everywhere. If $j=3$, the unit ball in $R$ units contains a fixed positive fraction of $E_i'$. Sample a vertex as in Lemma~\ref{ang:le:paths} on the compact limit or on a bounded product region containing that ball. Retain the upstairs vertices in the joint coupling. The sampling region has mass at most a fixed multiple of that of the unit ball by doubling. Thus the events $A_i$ of visiting $E_i'$ have $\Pr(\limsup_i A_i)\ge\limsup_i\Pr(A_i)>0$. Intersect with the almost sure marking conclusions and extract along the visits. In $\ell_4$ units we have $\R^3$ times a circle. By Lemma~\ref{ang:le:paths}(3), the first three gradients and the lifted angular covector converge in frame components in local mean square. This uses the energy convergence argument at the end of the proof of Proposition~\ref{sheet:T3}. Thus the complex plane just identified is the entire horizontal space on this flat transition. In either case the transition center belongs to $E_i'$.

Normalize at the transition by its unit ball mass. The restrictions of the measures to $E_i$ in this ball have a nonzero weak limit along a subsequence, dominated by the limit measure. Take a regular point of positive density of this submeasure where four heat gradients are independent and the Gram entries and the signed evaluation of $\omega^2/2$ have Lebesgue values. The required points have full measure for the submeasure when one allows countably many tuples. Normalize the tuple there. The gradients and Laplacians of its lifts are bounded on a smaller ball. Here we use the strong convergence of parallel tensor contractions in Section~\ref{sweep:sec:limit}. In the flat transition case the three real coordinates and the lifted local circle coordinate already give the four-frame with the required evaluation. The strong gradient comparison on each circle patch identifies the same horizontal tensor for the heat tests.

In $d$ units choose balls of radii $\rho_i\downarrow0$ so slowly that $r_i^+/d\ll\rho_i$, the concentric half-balls contain $E_i$ in a fixed positive proportion of the larger balls, and the mean $\delta_i$ of the sum of Gram and signed evaluation errors tends to zero. This uses density and strong scalar convergence. Extend the sum by zero outside each ball. The maximal inequality at threshold $\sqrt{\delta_i}+1/i$ loses at most $C\sqrt{\delta_i}$ of its mass fraction. Fix $x_i\in E_i$ in the remaining half-ball. For every fixed $A$, all balls of radii $A s/d$, $s\in I_i$, about this same point are eventually inside the larger ball, so the mean errors tend to zero uniformly in $s$.

Now take any $s_i\in I_i$. Recenter the potentials and rescale as lengths. Their Laplacians tend to zero and their gradients stay bounded. On each fixed interior ball the rescaled functions have a locally uniform subsequential limit. By \cite[Theorem~4.4]{arXiv-1703.04939} their Laplacians converge weakly and their gradient pairings converge strongly in local $L^1$ by polarization. Thus the limiting four functions on $\R^4$ are harmonic with orthonormal gradients, hence affine by Bochner. The signed K\"ahler square has the required evaluation.

At such centers $x_i$ use a smooth nonnegative unit-integral volume bump on $\R^4$ supported in its unit ball. Pull it back by the four functions in $s_i$ units to a ball of radius five in those units. The real coordinates stay outside the support near its outer boundary. Extend by zero, obtaining an integral class $\sigma_i$ by the compact support construction. Let $\omega_4$ denote the volume of the Euclidean unit four-ball. Then
\begin{equation}\label{gap4:eq:period}
              \frac{s_i^4}{\vol B_{s_i}(x_i)}
                  \left|\int_{M_i}\sigma_i\wedge\omega_i\right|
                                  \longrightarrow\frac1{\omega_4}.
\end{equation}
Indeed the integrand relative to Riemannian volume is $s_i^{-4}$ times the bump density and the scaled evaluation of the K\"ahler square divided by two. The rescaled measures divided by the original ball volume converge to Euclidean volume divided by $\omega_4$. This proves the formula.
\end{proof}

The last step is to identify periods from different centers and from different metrics. This will use the connectedness of the high-minimum region only along small segments, and the integral lattice will be the fixed lattice dual to divisor classes.
\par\endgroup

\part{The integral functional}\label{part:VII}

\section{A common integral period across flops}\label{ch:dominant}

\begingroup
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\pGH}{\mathrm{pGH}}

\subsection{The class of a Euclidean chart}\label{dominant:S1}
For a closed connected Riemannian manifold $M$ and $s>0$ use the distance divided by $s$ for the following construction. We allow $1\le k\le\dim M$. At a point $x$ with a sufficiently accurate pointed Euclidean approximation on a ball of radius $20$ in these units take continuous real coordinates $z$ on the ball of radius $12$, approximately preserving distances with $z(x)$ close to zero. They can be obtained by taking an approximation on a finite net and a partition of unity at slightly larger mesh. Fix a degree-one map $q:\R^k\to S^k$ constant off the unit ball, understood on the one-point compactification. The map $q\circ z$ extends by the constant outside the coordinate ball. It gives a class by pullback of the fundamental cohomology class of $S^k$. We use its image
\[
                  [\sigma(x,s)]_\pm\in
                   \big(H^k(M,\Z)/\mathrm{torsion}\big)/\{\pm1\}.
\]
Zero is allowed.

\begin{lemma}\label{dominant:T1}\label{dominant:le:chart}
Write $D_s(x)=d_{\pGH}((\ov B_{20s}(x),x)/s,(\ov B_{20}(0)\subset\R^k,0))$. There is a tolerance $\eta_k>0$ for which the class is well defined and locally constant on $U_s(M)=\{x:D_s(x)<\eta_k\}$.
In fact the choices agree up to sign at two centers in this set at distance below $s$. The comparison also holds for a chart at $x$ in $M$ and the pullback of a chart at $y$ in a compact length space $N$, possibly singular. Require that the scales $s,s'$ have ratio sufficiently close to one, that the continuous map $F:M\to N$ has sufficiently small additive distortion in units $s$ on the entire space, and that $\dist_N(F(x),y)<s'$. For two metrics on $M$ one can use the identity map.
\end{lemma}
\begin{proof}
Use ball distances induced from the ambient spaces. The map giving the coordinates can be required to have arbitrarily small distortion and centering error by first choosing the tolerance small. For two such choices the coordinates differ on the common inner ball of radius seven by an orthogonal transformation and a translation of size at most two, up to an error less than $1/4$. If this failed at arbitrarily small errors, take Euclidean limits on the first ball. Distance distortion tending to zero gives two distance preserving maps on its inner ball into $\R^k$. Each is the restriction of a rigid motion, as follows by comparison with the distances to an affine basis. The bound on the translation follows by evaluation at the centers. The same compactness argument allows the metric errors and pullbacks in the statement. Indeed $F(B_{7s}(x))\subset B_{12s'}(y)$ and the preimage of $B_{2s'}(y)$ is inside $B_{4s}(x)$ by the center condition and the distortion bound.

Translate the second coordinates and apply the orthogonal change. Translation is a homotopy on the composite with the constant collar retained. An orthogonal change has the indicated degree on the one-point compactification. Linear interpolation of the two aligned coordinates on the inner ball keeps the outer collar of that ball outside the unit ball. This proves the comparison. Choose the chart and distance tolerances with a margin for these changes. In particular one may use any finer continuous coordinate approximation on the same ball, or coordinates on a smaller ball with an adequate collar, by making the comparison on a common inner region. Openness of $U_s$ follows from continuity of centered balls in a length space.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}\label{dominant:T2}\label{dominant:th:common}
On a closed connected Riemannian $n$-manifold with $\Ric\ge0$ and volume probability $\mu$, let $I\subset(0,\infty)$ be a nonempty compact interval, possibly a singleton. Set
\[
   D_I(x)=\max_{s\in I}D_s(x),\qquad p=\mu\{D_I\ge\eta_k/2\}.
\]
If $1-C(n,k)p>0$, some connected component $G$ of $\{D_I<\eta_k\}$ has mass at least $1-C(n,k)p$. A single class $[\sigma]_\pm$ represents all charts on $G\times I$.
\end{theorem}
\begin{proof}
The maximum is continuous by continuity of centered balls in the center and radius. In Proposition~\ref{lengths:profile} use all radii $20s$ for $s\in I$ and the corresponding Euclidean balls as targets. Then $q=D_I/20$. Take $b=\eta_k/40$ and $\eta=\eta_k/80$. With probability at least $1-C(n,k)p$, the entire segment between two independent samples has $D_I\le3\eta_k/4$. Its endpoints belong to one component. These components are disjoint open sets, so
\[
       1-C(n,k)p\le\sum_H\mu(H)^2\le\max_H\mu(H).
\]
A positive supremum is attained by summability. Lemma~\ref{dominant:le:chart} for the identity map gives local constancy in both variables, hence constancy on $G\times I$.
\end{proof}

\subsection{A continuous scale and the K\"ahler pairing}\label{dominant:S2}

\begin{lemma}\label{dominant:T3}\label{dominant:le:scale}
The lengths of Corollary~\ref{lengths:co:tails} vary continuously under compact measured Gromov--Hausdorff convergence with fixed total volume $V$. In dimension six we use the scale
\[
                 s=\sqrt{\ell_4\ell_5}=\sqrt{M_3/M_5}.
\]
\end{lemma}
\begin{proof}
Here $M_0=V$ and $M_n=\omega_n$ by Bishop comparison and the smooth small-ball limit. Use these endpoints also on the limit. For $0<k<n$ the bound
\[
          V_x(t)/t^k\le\min\{\omega_n t^{n-k},V t^{-k}\}
\]
makes both tails uniformly negligible. At corresponding centers and radii tending to a positive radius the volumes converge since spheres are null. Thus $A_k$ converges at corresponding centers by compactness of the remaining interval. It is bounded away from zero by taking a common radius larger than all diameters. This proves convergence of the logarithmic means, and diameters converge as well.
\end{proof}

\begin{proposition}\label{dominant:T4}\label{dominant:pr:dual}
Under the hypotheses of Theorem~\ref{gap4:T5} let $P_i$ be the K\"ahler classes. For $k=4$ and the scale of Lemma~\ref{dominant:le:scale} the common class of Theorem~\ref{dominant:th:common} exists for all large $i$. Its absolute pairing $\tau_i$ with $P_i$ satisfies $\tau_i\asymp\ell_{i,5}\ell_{i,6}=o(L_i^{-2/5})$ and
\begin{equation}\label{dominant:eq:size}
 \frac{V s_i^2}{2\omega_4 L_i^6}\le\tau_i,\qquad
 \tau_i^5 L_i^2\le (2/\omega_4)^5\omega_6^3(24 V)^2 .
\end{equation}
For every interval $I_i$ as in Theorem~\ref{gap4:T5}, with $x$ sampled from volume probability,
\begin{equation}\label{dominant:eq:uniform}
   \sup_{r\in I_i}\left|
      \frac{\vol_{g_i} B_r(x)}{\omega_4 r^4\tau_i}-1
                 \right|\longrightarrow0
                      \qquad\text{in probability}.
\end{equation}
\end{proposition}
\begin{proof}
Since $\ell_{i,5}\ll s_i\ll\ell_{i,4}$, enlarge $I_i$ to include $s_i$. By Theorems~\ref{gap4:T5} and~\ref{dominant:th:common} a single class represents all charts on $G_i\times I_i$ with $\mu_i(G_i)\to1$. This is the unique majority class at $s_i$, independent of the enlargement.

Apply the selection in Theorem~\ref{gap4:T5} to any subsets of $G_i$ of uniformly positive mass. At the selected centers $x_i$, for every subsequent choice $r_i\in I_i$, the bump represents the majority class up to sign by Lemma~\ref{dominant:le:chart}. Thus \eqref{gap4:eq:period} gives
\[
               \frac{\omega_4 r_i^4\tau_i}{\vol B_{r_i}(x_i)}\to1 .
\]
In particular $\tau_i>0$ eventually. Failure of \eqref{dominant:eq:uniform} would allow the subsets to be chosen where the supremum exceeds a fixed positive threshold. Choosing offending radii after selection contradicts the display.

In particular we can take $r=s_i$ and choose centers where this ratio lies between $1/2$ and $2$ and the typical volume bounds of Theorem~\ref{lengths:T1} hold with fixed constants. Thus $\tau_i\asymp\ell_{i,5}\ell_{i,6}$. Since
\[
   L_i\ell_{i,4}^3\ell_{i,5}\ell_{i,6}\lesssim V,\qquad
   \ell_{i,5}\ell_{i,6}/\ell_{i,4}^2\longrightarrow0 ,
\]
we get
\[
 L_i^2\tau_i^5\lesssim
  (L_i\ell_{i,4}^3\ell_{i,5}\ell_{i,6})^2
    \left(\frac{\ell_{i,5}\ell_{i,6}}{\ell_{i,4}^2}\right)^3
       \longrightarrow0 .
\] For the explicit estimates use $B_i=\vol_{g_i}B_{s_i}(x_i)\ge V(s_i/L_i)^6$ by relative comparison, and Lemma~\ref{reallat:le:small} for the upper bound on $B_i/s_i^4$.

\end{proof}

\subsection{Comparison on a marked chamber and across one wall}\label{dominant:S4}
Return to the marked models and notation of Section~\ref{ch:intro}. The Ricci-flat metric in each ample $P\in\mathcal M$ has volume $1/6$. Its volume probability is fixed across all markings by the holomorphic volume form. At the scale of Lemma~\ref{dominant:le:scale}, take the class up to sign carried by a set of centers of probability greater than $9/10$, whenever it exists. If its pairing with $P$ is nonzero, choose the positive sign and let $\alpha(P)\in\Lambda^\vee$ be the resulting functional on marked divisors. Put $\tau(P)=\alpha(P)(P)$.

\begin{lemma}\label{dominant:T5}\label{dominant:le:uniform}
For sufficiently large $b(P)$ on ample chambers the assignment is defined, with $\tau(P)=\alpha(P)(P)$ satisfying \eqref{dominant:eq:size}.

The class up to sign may also be required to occur with chart tolerance smaller than any fixed positive multiple of the initial tolerance, after increasing the minimum threshold.
\end{lemma}
\begin{proof}
Along every sequence with $b\to\infty$, the diameter diverges and the degree-two minimum restricted to square-zero classes tends to infinity by Proposition~\ref{reallat:high}. The third Hodge lattice is fixed by Section~\ref{core:sec:compact}. In particular $b_3$ is fixed and every nonzero integral three-class modulo torsion has harmonic norm bounded below by a fixed positive number. The holomorphic volume forms are parallel. With $V=1/6$ this verifies \eqref{gap4:eq:global}, including the divergence after multiplying the degree-two minimum by the fifth root of the diameter. Thus Proposition~\ref{dominant:pr:dual} applies. If a claimed uniform assertion failed for arbitrarily large minima we could take a sequence with the failure, contradicting these conclusions. The scale $s_i$ lies strictly between the separated lengths in the sense of Theorem~\ref{gap4:th:gap}. For any fixed finer tolerance the chart condition there has probability tending to one. On its intersection with the original set of probability tending to one the class is unchanged by the comparison of charts.
\end{proof}

\begin{lemma}\label{dominant:T6}\label{dominant:le:transport}
Above a fixed threshold the assignment on ample points extends to a locally constant assignment on the high-minimum region of the entire normalized movable interior. The extensions are positive on the normalized points.
\end{lemma}
\begin{proof}
First consider an ample point. Ricci-flat metrics vary smoothly with the class there by the implicit function theorem and $s$ is continuous by Lemma~\ref{dominant:le:scale}. Use a smaller fixed tolerance in Lemma~\ref{dominant:le:uniform}. For any sufficiently close ample class in the chamber there is a center in both sets of probability greater than $9/10$ since the volume probability stays fixed. Lemma~\ref{dominant:le:chart} compares their classes on this common manifold up to sign. The sign chosen by positive evaluation agrees by continuity at the given point. This proves local constancy.

Next fix a rational ray in the relative interior of a common facet of two chambers above the threshold. Use normalized straight segments from nearby ample points in the two chambers tending to the wall point $P_0$. Let $\pi_\pm:Y_\pm\to Z$ be the corresponding small contractions. The wall metric $d_0$ on $Z$ is the completion of the Ricci-flat metric on its regular locus. After a fixed rescaling, the limiting class is the pullback of an ample integral class. The target is normal. A nowhere vanishing canonical form on either model gives a canonical divisor zero on $Z$ by smallness. Thus the contractions are crepant resolutions and $Z$ has canonical singularities. They are isomorphisms over the smooth locus, since a relatively ample divisor would descend there by smallness and local factoriality. We use the smooth convergence on compact subsets of the common regular locus and the identification of its completion with $Z$ by the natural map, by \cite[Theorem~1.1]{arXiv-0710.4579} and \cite[Theorem~1.1 and Corollary~1.1]{arXiv-1404.0445}. For the topology see also \cite[Definition~2 and Theorem~4]{arXiv-2408.10747}. The approximation there can use the Ricci-flat metrics in the class of the pulled-back polarization plus $\epsilon$ times a fixed ample class. Use the pullback of a smooth projective form plus $\epsilon$ times a fixed K\"ahler form as background. The metric volume forms are multiples of a fixed smooth positive volume form with factors uniformly bounded above and away from zero. The normalized potentials are uniformly bounded as in \cite{arXiv-0710.4579,arXiv-1404.0445}.

We give a direct distance comparison for the \emph{actual} maps $\pi_\pm$. On one side write $d_i$ for the distances along any sequence approaching the wall, $D_i$ for the diameters and $\pi$ for the contraction. We claim
\begin{equation}\label{dominant:eq:dist}
                 \sup_{x,y}|d_i(x,y)-d_0(\pi x,\pi y)|\to 0 .
\end{equation}
The exceptional image is a finite set of points in this threefold problem. Enclose them in disjoint open neighborhoods with disjoint closures of total $d_0$-diameter less than $\delta$. Their inverse images have total probability at most $\epsilon$, where $\delta,\epsilon$ can be arbitrarily small. In fact the volume probability on the resolution is independent of $i$ and the exceptional fibers are null. Denote the inverse image of the closed complement by $F$, identified with a compact subset of the regular locus.

Uniformly for $x,y\in F$ we have $d_i(x,y)\le d_0(\pi x,\pi y)+o(1)$ for these fixed neighborhoods. This follows by approximating the limiting distance by lengths in the regular locus. Uniformity follows by compactness, since nearby endpoints in $F$ can be joined by short paths in fixed smooth charts. Conversely take a minimizing path upstairs. From the first encounter with one of the closed neighborhoods downstairs to its last visit to that neighborhood, replace the entire part by a jump of cost at most the diameter of the neighborhood. Repeat in chronological order on the remaining tail. Each neighborhood is charged at most once. Smooth convergence on $F$ bounds the lengths of the retained parts from above in the limit metric by $1+o(1)$ times their lengths upstairs. Hence
\[
           d_0(\pi x,\pi y)\le(1+o(1))d_i(x,y)+\delta .
\]
For an arbitrary point upstairs, its distance to $F$ is at most $D_i\epsilon^{1/6}$ by Bishop comparison. A shortest path to $F$ projects into a single closed neighborhood until it reaches $F$. First fix $\epsilon$ so that $2\epsilon^{1/6}<1/2$. The upper comparison on $F$ bounds $D_i$ uniformly by the triangle inequality. We may now take $\epsilon,\delta$ arbitrarily small and use both comparisons on $F$ to obtain \eqref{dominant:eq:dist}. This proves the needed convergence on either side. The downstairs probability is the same by the holomorphic volume form. In particular $s$ has the same strictly positive limit $s_0$ on the two sides, and the diameters converge to $\diam(Z,d_0)>0$.

For detail on the common pullback, choose classes on the two segments sufficiently close to the wall. Use the common open set, of full probability, to choose a center carrying both classes with the smaller chart tolerance. At its image on $Z$ the ball of radius $20s_0$ in the limiting scale $s_0$ has a sufficiently accurate four-dimensional approximation. Indeed the approximation errors upstairs have a fixed margin and the distance distortions of the contractions divided by $s_0$ tend to zero. The contractions are surjective, and an outer radius error can be absorbed by moving points radially along minimizing segments. Take the continuous coordinate construction there and the associated map $Z\to S^4$. The two center errors in Lemma~\ref{dominant:le:chart} are zero. The pullbacks to either side represent the common classes upstairs up to sign, by Lemma~\ref{dominant:le:chart}. On a graph resolution of the two models the pulled-back divisors for the same marked class differ by exceptional divisors mapping to points in $Z$. A pulled-back four-class from $Z$ has zero pairing with each such divisor, since the map on the divisor is constant. Thus the two functionals on the marked lattice agree up to sign.

Each side has a fixed functional on its segment near the wall by the ample assertion. Its limit evaluation on $P_0$ is positive by the lower estimate in \eqref{dominant:eq:size} and the limits of the scale and diameter at this fixed wall. Thus the signs agree.

Finally work in a small convex affine neighborhood of the ray of any high point, entirely above the threshold after normalization, meeting only finitely many chambers. Each chamber interior in this neighborhood is connected. Any two incident chamber interiors can be joined by a general segment crossing facets, avoiding the remaining lower dimensional faces. At each crossing one can use a rational ray in the relative interior of that facet inside the neighborhood, by local rational polyhedrality. Hence all the ample assignments in the neighborhood coincide. They determine a unique locally constant extension by density. The fixed nonzero linear form is positive on a dense subset of an open cone and hence positive everywhere in it. No assertion of convergence at irrational walls is needed.
\end{proof}

\subsection{The cone conjecture in the smooth simply connected case}\label{dominant:S5}
\begin{theorem}\label{dominant:T7}\label{dominant:th:threefold}
Let $X$ be a smooth simply connected projective threefold over $\C$ with $K_X\sim0$. Then $b$ is bounded on the normalized movable interior. The effective and effective movable cone conjectures hold for $X$, and the effective nef cone conjecture holds on its smooth projective minimal models.
\end{theorem}
\begin{proof}
Lemma~\ref{flat:lem:eff} and Theorem~\ref{fc:th:main} give A and B of Theorem~\ref{core:th:main}. For C, increase the threshold so that Proposition~\ref{reallat:high} and Lemmas~\ref{dominant:le:uniform} and~\ref{dominant:le:transport} apply. The lemmas give a locally constant integral covector with positive evaluation $\tau$ on ample classes. If $\tau\ge\eta>0$, the upper bound in \eqref{dominant:eq:size} bounds the diameter in terms of $\eta$. The proposition then gives a big integral class of bounded degree. This proves C and hence the minimum and cone assertions.

\end{proof}

\begin{corollary}\label{dominant:fpi}
The conclusions of Theorem~\ref{dominant:th:threefold} hold for a smooth projective complex threefold with finite fundamental group and numerically trivial canonical class.
\end{corollary}
\begin{proof}
The universal cover $p:\widetilde X\to X$ is projective, finite \'etale of degree $d$, and has holonomy $\SU(3)$ by \cite{Yau,Bea}. Thus $K_{\widetilde X}\sim0$ and $h^1(\OO_X)=h^2(\OO_X)=0$. Riemann--Roch gives $\chi(\OO_X)=0$, so duality gives a nonzero canonical section. Its divisor is numerically trivial, hence zero. Thus $K_X\sim0$.

For any marked smooth flop model $Y$ let $p_Y:\widetilde Y\to Y$ be its universal cover. Removing a closed subset of complex codimension at least two preserves the fundamental group by general position for paths and disks. Hence the covers agree over the common open set by the correspondence for finite \'etale covers, and $\widetilde Y$ is a marked small modification of $\widetilde X$. For $P$ ample on $Y$ with $P^3=1$ put $Q=d^{-1/3}p_Y^*P$. Then $Q^3=1$. If $F$ attains the minimum upstairs, $(p_Y)_*F$ is integral and pseudo-effective, and
\[
    0<P^2(p_Y)_*F=d^{2/3}Q^2F,\qquad
    b_Y(P)\le d^{2/3} b_{\widetilde Y}(Q).
\]
Here pushforward is well defined numerically by the projection formula, and strict positivity follows from ampleness upstairs. Theorem~\ref{dominant:th:threefold} on the fixed $\widetilde X$ gives a uniform bound, which extends to walls by continuity. For input A, pull back a pseudo-effective integral class $D$ to the universal cover. By Lemma~\ref{flat:lem:eff} there is an effective representative of $mp^*D$ for some $m>0$. Its pushforward divided by $md$ represents $D$. Section~\ref{core:sec:hull} now gives the cone assertions.
\end{proof}
\par\endgroup

\endgroup

\part{Reduction to threefold pairs}\label{part:VIII}

\section{From smooth threefolds to klt pairs}\label{ch:R}

\begingroup
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\cL}{\mathcal L}
\newcommand{\Psef}{\operatorname{Psef}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Eff}{\operatorname{Eff}}
\newcommand{\Mov}{\overline{\operatorname{Mov}}}
\newcommand{\PsAut}{\operatorname{PsAut}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\XX}{\mathcal X}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\BB}{\mathcal B}
\newcommand{\DD}{\mathcal D}
\newcommand{\MM}{\mathcal M}

\subsection{The reduction and the specialization inequality}\label{R:setup}
We use the conventions of the introduction in arbitrary dimension. Let $(X,\Delta)$ be a complex projective $\Q$-factorial klt pair with $\Delta\ge0$ a real divisor and $K_X+\Delta\equiv0$. Write $\Psef(X)$ for the closure of $\Eff(X)$ and $\Mov(X)$ for the closed movable cone. The \emph{nef assertion} asks for a rational polyhedral fundamental domain for $\Aut(X,\Delta)$ on $\operatorname{Nef}(X)\cap\Eff(X)$. The \emph{movable} and \emph{effective assertions} ask for such domains for $\PsAut(X,\Delta)$ on $\Mov(X)\cap\Eff(X)$ and $\Eff(X)$, respectively. Both groups preserve the boundary with its coefficients. Distinct elements of the numerical image must give translates with disjoint interiors.

In dimension $n\ge2$ the classes of integral Weil divisors generate an invariant lattice on any of the $\Q$-factorial varieties under consideration, with numerical strict transform as in \cite[\S2.2]{arXiv-2406.07307}. Indeed for a very ample $A$ and a basis of Cartier classes $B_j$, the integral tests $A^{n-2}B_j$ separate divisor classes. If a class $D$ annihilates them, cut down to an integral surface through an arbitrary curve by general high multiples of $A$ containing that curve. Bertini applies away from the curve since these systems embed its complement. On a resolution of the surface the restriction of $D$ has square zero and is orthogonal to the big and nef pullback of $A$. The surface index theorem gives degree zero even on a curve dominating the prescribed curve. This proves separation. In dimension one use degree. Testing against small ample perturbations of $A$ now shows that $A^{n-1}$ is strictly positive on the nonzero pseudo-effective classes. All three cones are therefore pointed, with nonempty interior since they contain the ample cone.

The groups in \cite[Definition~1.2 and the preceding conventions]{arXiv-2406.07307} preserve the support. The subgroup fixing each component has finite index in either convention. For a finite-index subgroup, sum a covering cone over representatives of the right cosets $H g$ to get a rational polyhedral covering cone for $H$. For a larger group keep the original covering cone. In each case a covering by rational polyhedral translates inside the cone implies equality with the rational hull of its closure and gives a fundamental domain by \cite[Propositions~3.1 and~3.3]{arXiv-2406.07307}. Thus in dimension three the last two assertions are equivalent and imply the first by \cite[Theorems~1.4 and~6.1, Definition~2.4(4) and the paragraph following it]{arXiv-2406.07307}, using good minimal models for threefolds.

\begin{theorem}[Conditional reduction]\label{R:smooth:main}
If the movable assertion holds for every smooth simply connected projective threefold $Y$ with $K_Y\sim0$, then all three assertions hold for every pair as above in dimension three.
\end{theorem}

The step from a terminal threefold to a smooth one will be quantitative. For \(K_X\sim0\), \(X\) projective, \(\Q\)-factorial and terminal of dimension three, set
\begin{equation}\label{R:smooth:bound}
 \BB(X)=\sup_{(X',P)}\ \inf_{E\text{ prime on } X'} P^2 E .
\end{equation}
Here \(X'\) runs over the marked projective \(\Q\)-factorial small modifications of \(X\), and \(P\) over ample classes on rational rays of \(X'\) with \(P^3=1\). These models are terminal with linearly trivial canonical class, and are connected by projective flops \cite[Theorem~1]{arXiv-0704.1013}. Indeed, a rational top form of divisor zero on \(X\) has divisor zero on the other model. Discrepancies on a common resolution agree, and the exceptional primes for the two projections are the same.

\Needspace{9\baselineskip}
\begin{theorem}\label{R:smooth:T2}\label{R:smooth:special}
Suppose \(X\) is as in \eqref{R:smooth:bound} and \(H^1(X,\OO_X)=0\). Let \(\XX\) be a projective flat smoothing over \(\C[[t]]\), with smooth geometric generic fiber \(Y\). Identify the algebraic closure of the fraction field abstractly with \(\C\). Then
\[
                              \BB(X)\le\BB(Y).
\]
In particular the effective movable assertion for \(Y\) implies it for \(X\).
\end{theorem}

Such smoothings exist for the indicated $H^1=0$ threefolds. Their terminal Gorenstein singularities are isolated hypersurface singularities \cite[(3.12)--(3.14)]{Reid}. Apply the smoothing theorem for \(\Q\)-factorial Calabi--Yau threefolds \cite[Theorem~1.3]{NS}, also recorded in \cite[Theorem~0.3]{Min}. A hypersurface admits smoothing by changing the constant term and has unobstructed local deformations. Complete a smoothing arc. On the successive infinitesimal thickenings an ample line bundle lifts since $H^2(\OO_X)=0$ by duality, and a sufficiently high power gives compatible embeddings by the vanishing of first cohomology. For an analytic smoothing apply GAGA to the embedded thickenings. Algebraization of the polarized formal family gives the required projective smoothing \cite[III, Theorem~5.4.5]{EGA}. Indeed the relative singular scheme is killed locally along the special fiber by a power of the parameter, as can be tested on the completed Fitting ideals. Properness excludes a nonsmooth point on the generic fiber. The field identification is possible by algebraic closedness, characteristic zero and transcendence degree.

For a smooth threefold we may take the constant family. Theorem~\ref{R:smooth:main} allows the numerical bound to depend on the smooth birational type. Theorem~\ref{R:smooth:special} uses a single deformation for all small modifications of the special fiber.

\paragraph{Polarized finiteness.}
A flopping curve on the special fiber may disappear under smoothing. We therefore lift the marked models over one fixed base. In Section~\ref{R:sec:pol} the polarized finiteness theorem of Szendr\H oi and separatedness for polarized klt Calabi--Yau varieties replace the constructibility argument of \cite[Theorem~4.3]{SerCY}. Neither result presupposes the cone conjecture.

\subsection{Lifting flops over one fixed smoothing}\label{R:smooth:S3}

Write \(R=\C[[t]]\) and \(T=\Spec R\). For the moment let \(\XX/T\) be a projective flat family with special fiber \(X\) as in Theorem~\ref{R:smooth:special} and smooth geometric generic fiber. We allow \(X\) smooth as well. It has isolated hypersurface singularities at worst by the structure of terminal Gorenstein threefold points \cite[(3.12)--(3.14)]{Reid}, see also \cite[proof of Theorem~2.4]{Kollar}. The geometric generic fiber is connected by semicontinuity of $h^0(\OO)$ and hence integral by smoothness. The family is Gorenstein, by flatness and the fiber criterion, and normal by the same criterion for normality. By duality and the hypotheses,
\[
             H^1(X,\OO_X)=H^2(X,\OO_X)=0 .
\]
Every line bundle on \(X\) extends uniquely up to isomorphism to \(\XX\). The two groups give uniqueness and existence on infinitesimal thickenings, then one applies Grothendieck existence over the complete base \cite[III, Theorem~5.1.4]{EGA}. In particular the relative dualizing bundle is trivial. An extension of an ample bundle is relatively ample by openness.

We also record the local lifting calculation for a flat family over this trait with hypersurface special germ. Its completed local ring is a quotient of a power series ring over $R$ by one relation. Lift the special parameters to obtain a surjection by completeness. Flatness identifies the reduction of the kernel with the special principal ideal, so the kernel is principal by Nakayama's lemma.

\begin{lemma}\label{R:smooth:T5}\label{R:smooth:contraction}
Let \(f:X\to Z\) be a small flopping contraction onto a normal projective variety \(Z\). There is a projective morphism \(F:\XX\to\ZZ\) over \(T\), with \(\ZZ/T\) projective flat and normal, inducing \(f\) on the special fiber. It is birational and small on both fibers, allowing an isomorphism. The non-isomorphism locus in \(\ZZ\) is finite over \(T\).
\end{lemma}
\begin{proof}
Let \(L=f^*A\) for a sufficiently ample Cartier divisor \(A\) on the normal \(Z\). Extend to \(\cL\) on \(\XX\). Every positive power of \(L\) has vanishing higher cohomology by Kawamata--Viehweg, so sections lift and commute with reduction. The lifted sections generate \(\cL\) by properness. Take
\[
             \ZZ=\Proj_T\bigoplus_{m\ge0} H^0(\XX,\cL^m).
\]
The algebra is finitely generated by semiampleness. It is torsion free over \(R\), and modulo \(t\) is the section algebra on \(Z\). Thus the target is flat with special fiber \(Z\) and the central map is \(f\). The generic map is birational since the bundle there is generated and big by constancy of the positive cube, and we use the full section algebra. The fibers of the target are normal by the section ring construction, hence so is the target. In either fiber the non-isomorphism locus on the target is precisely the locus of positive-dimensional fibers of \(F\) by normality and connectedness. This closed locus is proper with finite special fiber, hence finite over \(T\). The locus with fibers of dimension at least two is empty, again by properness. This proves smallness on each fiber and also on the total space.
\end{proof}

\begin{lemma}\label{R:smooth:T6}\label{R:smooth:flop}
In the setting of Lemma~\ref{R:smooth:contraction}, let \(X^+\to Z\) be the elementary flop of \(f\). Over this same \(T\) there is a projective flat family \(\XX^+\to T\) with central map \(X^+\to Z\) and a small birational morphism \(F^+:\XX^+\to\ZZ\). The geometric generic fiber of \(\XX^+\) is smooth, related to that of \(\XX\) by an isomorphism in codimension one.
\end{lemma}
\begin{proof}
Take a relatively very ample Cartier divisor \(H\) for \(F\), and consider the graded algebras on \(\ZZ\)
\[
        \mathcal A_\pm=\bigoplus_{j\ge0} F_*\OO_\XX(\pm jH).
\]
The positive algebra is finitely generated with relative Proj equal to \(\XX\). Since \(F\) is small, the degree \(j\) sheaves are \(\OO_\ZZ(\pm jD)\) for \(D=F_*H\), with their divisorial multiplications. This follows by extension across codimension at least two on the normal source. We check the negative algebra at the finitely many points \(p\) of \(Z\) over which \(f\) contracts curves.

The threefold \(Z\) has \(K_Z\sim0\) by smallness and is terminal by discrepancy comparison. Such a \(p\) cannot be smooth, since a projective small contraction over a locally factorial germ would force its relatively ample divisor to be pulled back. Thus it is a hypersurface double point by \cite[(3.12)--(3.14)]{Reid}. Set \(B=\widehat{\OO}_{\ZZ,p}\). Then
\begin{equation}\label{R:smooth:double}
             B\simeq R[[x,y,z,w]]/(x^2+g(y,z,w,t)).
\end{equation}
Apply the lifting calculation above to the flat target. Choose a direction of order two in the special equation, use Weierstrass preparation and complete the square.

The involution \(\iota:x\mapsto-x\) over \(R\) acts by \(-1\) on \(\Cl(B)\) as in \cite[Example~2.3]{Kollar}. For the quotient \(q\) onto a regular formal power series ring, \(D_B+\iota D_B=q^*q_*D_B\) is principal for every Weil divisor \(D_B\). Here \(B\) is normal by excellence. Flat completion takes the divisorial sheaves to reflexive modules, since flat base change commutes with the double dual of a finite module in this setting. The completed graded modules are the reflexive powers of the degree-one module with their natural products, by the same observation. Consequently
\begin{equation}\label{R:smooth:alg}
           \mathcal A_-\otimes B\simeq
                          \iota^*(\mathcal A_+\otimes B)
\end{equation}
as graded algebras. A principal equivalence in degree one is used to its \(j\)-th power in degree \(j\), so that the identifications respect multiplication.

This proves finite generation globally. Take an upper bound for the generating degrees after these finitely many completions and include degree one. In each degree the cokernel of the multiplication maps from those degrees is coherent. Its support is in the non-isomorphism locus, and misses all its special points by faithful flatness. Thus it is empty by properness over \(T\). Put
\[
                         \XX^+=\Proj_{\ZZ}\mathcal A_- .
\]
It agrees with the original family off the non-isomorphism locus. The graded pieces are \(R\)-torsion free, which proves flatness of \(\XX^+\) over \(T\) on homogeneous charts. At each completed target \eqref{R:smooth:alg} identifies its morphism with the twist of the original morphism by the involution over \(T\). It follows that its special and geometric generic contractions are small. Indeed any locus with larger fiber dimension is closed and would meet a completed special neighborhood. The target locus in question is finite over \(T\).

For clarity we check that this gives the prescribed central flop. The special fiber is normal, since after completion over the specified points it is the involution twist of the corresponding base change of \(X\), and it is unchanged elsewhere. Here completion of an excellent local ring is a regular morphism. Normality is preserved by this base change and descends by faithful flatness. The same statement about regularity shows smoothness of the generic fiber in characteristic zero. More explicitly, any point in the non-isomorphism locus specializes to one of the specified points, and admits a lift over the faithfully flat completion there. Over the generic point of \(T\) these lifts are regular by \eqref{R:smooth:alg}. Regularity descends to the original local rings. Elsewhere the generic fiber was already smooth. The birational identifications are the ones over the common open subset of the target.

A sufficiently divisible twisting bundle of the negative Proj is relatively ample. On the central fiber it agrees off the small locus with the strict transform of \(-jH|_X\) for the corresponding \(j>0\), hence on the entire normal fiber as a divisorial sheaf. Its relative section algebra on the central target is determined by that common open set by smallness. This identifies the special contraction with \(X^+\to Z\) by uniqueness of the ample model. In particular we have not assumed cohomology and base change for negative powers of \(H\).
\end{proof}

\subsection{Specialization and bounded polarizations}\label{R:sec:pol}
Here and in the degree criterion $X$ is projective, $\Q$-factorial and terminal of dimension three, $K_X\sim0$ and $H^1(X,\mathcal O_X)=0$. Fix one smoothing as in Theorem~\ref{R:smooth:special}, with the constant family allowed.

\begin{lemma}[Lifting marked models]\label{R:liftall}
Every marked projective $\Q$-factorial small modification $X'$ of $X$ occurs as the special fiber of a projective flat family over the same $T$, with trivial relative dualizing sheaf and smooth geometric generic fiber $Y'$ isomorphic in codimension one to $Y$. The birational map of families is an isomorphism on opens with complements of codimension at least two in each fiber and induces the given marking on the central fiber. Every ample line bundle on $X'$ extends to a relatively ample bundle in this family.
\end{lemma}
\begin{proof}
Use the factorization of the marking by the minimal model program over a point \cite[Theorem~1]{arXiv-0704.1013}. On each projective model a semiample supporting divisor gives the contraction of the flopping ray. Its Stein factorization has normal projective target, as required by Lemma~\ref{R:smooth:contraction}. The special fiber remains terminal with trivial canonical class throughout. Its irregularity vanishes by rational singularities and birational invariance on resolutions. Apply Lemmas~\ref{R:smooth:contraction} and~\ref{R:smooth:flop} successively. The common opens at each step contain the generic points of every prime in both fibers, a property preserved by composition. Use the final isomorphism to mark the special fiber. The extension of line bundles and the triviality of the relative dualizing sheaf follow as at the start of Section~\ref{R:smooth:S3}. No base change depending on the chain is needed.
\end{proof}

\begin{lemma}[Specialization on common opens]\label{R:opens}
Consider two such smoothings, possibly of different special fibers. A birational map of their geometric generic fibers, after a finite extension over which it is defined, induces an isomorphism between open neighborhoods of the generic points of the special fibers. If the generic map identifies the numerical classes of two relative polarizations, it extends to an isomorphism of the polarized families up to a common positive power.
\end{lemma}
\begin{proof}
Work first over the local ring of a smooth complex curve. The total spaces are normal and Gorenstein by the fiber criteria. Their relative dualizing bundles are trivial by cohomology and base change since the two fibers in each family have trivial canonical bundle. Inversion of adjunction \cite[Theorem~5.50]{KM} gives a purely log terminal pair with the normal Cartier special fiber. Each exceptional divisor centered in that fiber thus has discrepancy greater than $-1+\operatorname{ord}_E(t)\ge0$ for the total space.

On a common resolution compare canonical generators as rational forms. On the generic fiber they agree up to a scalar by birational invariance of top forms. Their ratio is a unit times $t^b$ for an integer $b$. If the two special valuations differ, each is exceptional over the other total space since the special fibers are irreducible and reduced. The two orders on the opposite special divisors would then be strictly positive, yet they are $b$ and $-b$. Thus the valuations agree.

To pass to a complete trait, close the generic graph in the product. For each projection its inverse extends over the local ring at the generic point of the special fiber by properness, and then on a neighborhood by finite presentation. The composites there are identities by separatedness and density. Thus the special graph has a unique component dominating each side. It suffices to show that these two components coincide, a condition on the special graph with its projections.

Record the families and graph using fixed embeddings and three Hilbert schemes. Over the reduced closure of the image of the generic point, the universal graph lies in the product of the universal families by flatness. On a dense open the two fibers are smooth geometrically integral with trivial canonical bundles, and the graph is geometrically integral with birational projections. Here one spreads out generating top forms and inverse maps on dense opens. Take an integral curve through the given special point meeting this open by general hypersurface sections, and normalize at a point above it. If the point is already in the open the assertion is immediate. The pulled-back graph is flat and hence still the generic graph closure. The curve argument gives a component dominating both sides, as required.

For the last assertion, the map is small on the generic fiber by terminality and comparison of top forms. Thus it is small on total spaces by the first assertion. Equal numerical polarizations agree after taking a common power since $H^1(\OO)=0$ on the geometric generic fibers. The agreement holds over the field of definition by base change for sections. On the common open the bundles therefore differ only by a multiple of the principal special fiber. Normality identifies their relative section algebras, and relative Proj gives the isomorphism.
\end{proof}

\begin{proposition}[Bounded polarizations]\label{R:pol}
For each $C>0$ only finitely many polarized isomorphism classes $(X',[A])$ occur, where $X'$ is as above and $A$ is an ample Cartier divisor with $A^3\le C$. Here an isomorphism must preserve the indicated numerical class.
\end{proposition}
\begin{proof}
For each pair use Lemma~\ref{R:liftall} and denote the induced polarization on the geometric generic fiber by $A_\eta$. Its cube is the same by flatness. The fixed smooth projective $Y$ has trivial canonical class and $H^1(\mathcal O)=H^2(\mathcal O)=0$ by the triviality of the relative dualizing sheaf and semicontinuity. So does each $Y'$. View them all over $\C$ via the same field identification. All $Y'$ are smooth projective minimal models of $Y$. By \cite[Theorem~4.2 and Corollaries~4.4--4.5]{Sz}, the polarized geometric generic fibers $(Y',A_\eta)$ therefore have just finitely many isomorphism classes. In this application the primitive third cohomology is all of the third cohomology and the integral polarized Hodge structure modulo torsion is unchanged by the flops.

By Lemma~\ref{R:opens} any isomorphism between two of these polarized generic fibers specializes to an isomorphism preserving the numerical polarizations. Finite extension leaves the special fibers unchanged.
\end{proof}

\subsection{The effective degree criterion}\label{R:smooth:sec:degree}\label{R:smooth:S2}

Continue with the hypotheses of Section~\ref{R:sec:pol}. We retain $n=3$ as a symbol to display the homogeneous powers. Write $V=N^1(X)_\R$, $\Gamma$ for the numerical pseudo-automorphism group, $C=\Psef(X)$ and $\DD_{\rm eff}$ for the classes of nonzero effective integral Weil divisors. These classes are in a lattice. For a fixed very ample \(A\) and a Cartier basis \(B_j\) of \(V\) the functionals \(A^{n-2}B_j\) take integer values on Weil divisors and separate numerical classes by the index theorem. Moreover \(A^{n-1}\) is strictly positive on \(C\setminus0\), by testing \(A^{n-2}(A\pm\delta B_j)\) for small \(\delta>0\).

We use two versions of the minimum. Let \(\DD\) be a \(\Gamma\)-invariant additive set of nonzero numerical classes of integral Weil divisors, satisfying
\[
          \DD_{\rm eff}\ \subset\ \DD\ \subset\ \Eff(X)\setminus\{0\}.
\]
Transport $\DD$ by strict transform between marked models. This operation is well defined numerically on the $\Q$-factorial models \cite[\S2.2]{arXiv-2406.07307}. For specialization take $\DD=\DD_{\rm eff}$. One can take all the nonzero integral pseudo-effective classes only if each is already known to lie in the effective cone. That stronger input will play no role here.

Put
\[
 g=\vol^{1/n},\qquad
 \MM=\{P\in\Mov(X)\mid g(P)=1\},\qquad
 y_P=dg_P,\qquad b(P)=\inf_{D\in\DD}y_P(D).
\]
On the big cone the derivative is continuous \cite{BFJ}, as one can also see on a resolution by pullback. Homogeneity and concavity give \(y_P(P)=1\) and \(y_P\ge g\) on \(C\). The derivative is \(P^{n-1}\) on an ample model. Write \(\BB_{\DD}(X)\) for the supremum of \(b(P)\) on ample rational rays on the marked projective \(\Q\)-factorial small modifications, normalized by \(g(P)=1\). For \(\DD_{\rm eff}\) this recovers \eqref{R:smooth:bound}. The infimum for this choice is unchanged upon testing only prime divisors, by additivity and nonnegativity.

\begin{lemma}[Moving parts of bounded volume]\label{R:smooth:movorb}
Fix \(T>0\). Let \(L\) range over integral Weil divisors on \(X\) with \(|L|\) birational and without fixed prime components, and with \(\vol(L)\le T\). Their numerical classes form finitely many \(\Gamma\)-orbits.
\end{lemma}
\begin{proof}
Choose a general member \(M\in|L|\). It is reduced, by Bertini on the locus of generation, whose complement has codimension at least two. For each \(M\), choose a sufficiently small rational \(t>0\) making \((X,tM)\) klt. Run its minimal model program with scaling to a \(\Q\)-factorial minimal model \(Y\) by \cite{BCHM}. No step can be divisorial. Before a first such step the transformed system has no fixed component, and a curve moving to cover a contracted prime would have negative intersection with its general member. All steps are small and crepant for \(K_X\), by the rational linear triviality. Write \(M_Y\) for the transform. Then \(M_Y\) is nef and big, integral, reduced and effective, with volume at most \(T\).

By \cite[Corollary~1.6]{arXiv-2006.11238}, the pairs $(Y,\operatorname{Supp} M_Y)$ are bounded. This use includes the support of the additional divisor, which is effective, nef, big and integral. Boundedness supplies very ample Cartier divisors $A_Y$ with
\[
                 A_Y^3\le C_T,\qquad A_Y^2 M_Y\le C_T .
\]
Indeed stratify the bounded family and its marked supports into flat families with relatively very ample bundles and take the finitely many degrees. Reducedness of $M_Y$ is used here.

By Proposition~\ref{R:pol}, the pairs $(Y,[A_Y])$ form a finite list up to isomorphism. On each fixed polarized model the integral Weil classes of effective divisors with bounded $A_Y^2$-degree form a finite set, by the lattice and positivity observations above. Thus the triples $(Y,[A_Y],[M_Y])$ have only finitely many possibilities. Two identifications with one such triple differ, on composing with the markings, by a pseudo-automorphism of $X$. This proves the lemma.
\end{proof}

\begin{proposition}\label{R:smooth:T3}\label{R:smooth:criterion}
Finiteness of \(\BB_{\DD}(X)\) implies the effective cone assertion. Conversely that assertion implies \(\sup_{P\in\MM} b(P)<\infty\).

Independently of either condition, for each \(T<\infty\) the points \(P\in\MM\) admitting a big integral Weil divisor \(D\) with \(y_P(D)\le T\) lie in a compact subset of \(\MM\) modulo \(\Gamma\).

\end{proposition}
\begin{proof}
For the converse take a covering cone with nonzero effective integral generators \(G_i\), clearing denominators by rational linear algebra. Up to \(\Gamma\) write \(P=\sum a_iG_i\) with \(a_i\ge0\). Then
\[
  1\le (\max a_i)g\Big(\sum G_i\Big),\qquad
  1=\sum a_i y_P(G_i)\ge(\max a_i)b(P).
\]
Both the derivative pairing and \(b\) respect the markings.

Now take \(\BB_{\DD}(X)\le B<\infty\). For \(z\in\operatorname{int} C^\vee\) the minimum
\[
             m(z)=\min_{R\text{ big}}\frac{z(R)}{g(R)}
\]
is positive and attained at a \(P\in\MM\). Maximize \(g\) on the compact slice \(z=1\). The maximum occurs in the big cone. We justify movability on this possibly singular model.

For any $R\in C\setminus\Mov(X)$ choose a rational divisor $L$ outside $\Mov(X)$ with $L-R$ ample. Some prime $E$ occurs in every effective $\Q$-divisor $\Q$-linearly equivalent to $L$. Otherwise start with one such representative and take others avoiding its finitely many primes one at a time. Clearing denominators would give a movable multiple of $L$. Choose rational $\delta>0$ with $L-R'+aE$ ample for $R'$ near $R$ and $0\le a\le\delta$. Every effective rational divisor $M$ with class $R'$ contains $\delta E$. Indeed if its coefficient $a$ along $E$ were smaller, add to $M-aE$ an effective rational representative of $L-M+aE$ avoiding $E$. Here $\Q$-factoriality allows us to clear all Cartier indices. It follows by approximation that $R-\delta E\in C$. For big $R$, sufficiently divisible multiples of nearby big rational divisors have the same sections after subtraction of the corresponding multiple of $\delta E$, via the fixed section. By continuity $\vol(R-\delta E)=\vol(R)$.

Subtraction would lower $z$ at equal positive volume, so the maximizer is movable. Normalize to \(g=1\). Differentiating gives
\begin{equation}\label{R:smooth:eq:dual}
                    z=m(z)y_P,\qquad b(P)\le B.
\end{equation}
For the bound, strict positivity of \(y_P\) means that locally only a fixed finite subset of \(\DD\) is needed for the minimum, by discreteness. Approximate first by normalized rational rays in the movable interior. Each such ray has a nef model which is a small modification, by running a program for a klt perturbation of \(X\) by a small effective multiple of the big class \cite{BCHM}. A first divisorial step would have negative intersection with curves sweeping out the contracted prime, impossible for a limit of movable classes. Small transforms preserve movability since the absence of fixed primes is tested in codimension one. Approximate in turn by ample rational rays there. Sections, numerical Weil classes and volume are preserved by strict transform.

For \(U\in\Mov(X)\) and \(v>0\) we have
\begin{equation}\label{R:smooth:eq:lower}
                 \vol(U+vA)\ge n v^{n-1}A^{n-1}U.
\end{equation}
Resolve the base ideal of a movable linear system. Keep its free part and the pullback of \(vA\). The term with one free factor has the stated value, since the fixed part on the resolution is exceptional. Use convexity of the movable systems under addition, then pass to real classes by continuity.

Every \(y\in C^\vee\) with \(y(D)\ge1\) on \(\DD\) is strictly positive on \(C\setminus0\). Otherwise take \(R\ne0\) in \(C\cap\ker y\). If $R$ were outside $\Mov(X)$, the preceding subtraction would imply $0=y(R)\ge\delta y(E)\ge\delta$. Thus \(R\in\Mov(X)\). For \(y_\epsilon=y+\epsilon z\) with \(z\) as in \eqref{R:smooth:eq:dual},
\[
     1\le m(y_\epsilon)b(P_\epsilon)\le Bm(y_\epsilon)
     \le B\frac{y_\epsilon(R+\epsilon A)}
         {(n\epsilon^{n-1}A^{n-1}R)^{1/n}}\longrightarrow0 ,
\]
by \eqref{R:smooth:eq:lower}, a contradiction.

We next prove the independent compactness assertion. The \(P\in\MM\) with \(y_P(D)\le T\) for some big integral Weil \(D\) lie in a fixed compact subset of \(\MM\) modulo \(\Gamma\). By \cite[Corollary~1.4]{arXiv-2006.11238} there is a fixed integer \(m\) for which \(|mD|\) is birational. Thus \(g(D)\ge1/m\). Removing fixed primes of \(|mD|\) gives an integral Weil divisor with birational system and no fixed components, denoted by \(L\) with
\[
                         g(L)\le y_P(L)\le mT .
\]
By Lemma~\ref{R:smooth:movorb} only finitely many \(L\) occur numerically up to \(\Gamma\). For each representative choose \(v>0\) with \(L-vA\) big. Then
\[
       n v^{n-1} A^{n-1}P
        \le\vol(P+vA)\le\vol(P+L)\le (1+mT)^n .
\]
This gives the compact subsets by strict positivity of \(A^{n-1}\) and closedness of \(\MM\).

Let \(K\) be the closed convex hull of \(\DD\). Its recession cone is \(C\) by additivity and closure, and \(0\notin K\) by integral ample degree. Every big ray meets \(K\), since one can translate a fixed point of \(K\) by \(C\). At the first point \(x\) on that ray choose a supporting functional \(y\) minimized there. It is nonnegative on \(C\), hence positive at the big class \(x\). Scale to \(y(x)=1\). By the strict positivity proved above, the contact list \(\{D\in\DD\mid y(D)=1\}\) is finite and \(x\) is in its convex hull. Indeed nonminimal heights are separated from one, so in convex combinations tending to \(x\) the total height of the nonminimal terms tends to zero, bounding their norms as well.

Write \(y=m(y)y_P\). Express \(x\) by \(k\le\dim V\) contacts \(D_i\) by Carathéodory in the hyperplane. Then \(D=\sum_i D_i\) is big since \(D-x\in C\), and
\[
              \frac1m\le g(D)\le y_P(D)=k b(P)\le kB.
\]
Translate \(P\) into the compact sets just obtained. Every limit \(P_\infty\) there of these translates satisfies \(y_{P_\infty}(D')\ge1/(m\dim V)\) for every \(D'\in\DD\). Therefore all these limiting derivatives are strictly positive by the same argument. Compactness gives a uniform lower bound \(y_P\ge c\|\cdot\|\) on \(C\), \(c>0\), for the translated points. All translated contacts have norm at most \(B/c\), giving a fixed finite list. Its conical hull is rational polyhedral in \(\Eff(X)\) and its translates cover the big cone. The open-cone criterion of Looijenga \cite[Propositions~3.1 and 3.3]{arXiv-2406.07307} gives a fundamental domain on the rational hull of \(C\), which those translates also cover. This hull thus equals \(\Eff(X)\).
\end{proof}

\subsection{Specializing the degree}\label{R:smooth:S4}

\begin{proof}[Proof of Theorem~\ref{R:smooth:special}]
For each marked model $X'$ use Lemma~\ref{R:liftall} to obtain a family over the same $T$, with geometric generic fiber $Y'$ a small modification of $Y$.

Let \(P=L/(L^3)^{1/3}\) for \(L\) ample Cartier on \(X'\). Extend \(L\) as a relatively ample bundle. Its restriction \(L_\eta\) to \(Y'\) has the same cube by flatness. Write \(P_\eta=L_\eta/(L^3)^{1/3}\). For any prime \(E_\eta\) on \(Y'\), choose a finite extension of the fraction field over which the prime is defined, and make the corresponding finite base change of complete discrete valuation rings. Its closure is projective and flat over that ring, by torsion freeness. Its special fiber has an effective nonzero two-cycle \(\sum m_i E_i\). The quadratic coefficient of the Hilbert polynomial for the extended line bundle gives
\[
                     P_\eta^2 E_\eta=\sum_i m_i P^2 E_i .
\]
Here the \(E_i\) are primes on \(X'\) and the positive \(m_i\) are integral. In particular the minimum on \(X'\) is no larger than this generic degree. Taking the infimum over \(E_\eta\) and then the supremum over the original choices proves the inequality. The final implication follows from Proposition~\ref{R:smooth:criterion} and \cite[Theorem~1.4]{arXiv-2406.07307}.
\end{proof}

\subsection{Descent under a finite quotient}

The next descent argument imposes no condition on the smoothability or irregularity of the quotient.

\begin{proposition}\label{R:smooth:finite}
Suppose $p:W\to V$ factors as a projective small birational morphism onto a normal variety $Z$ followed by a finite Galois quotient of group $H$ onto $V$. Let $W,V$ be projective $\Q$-factorial klt varieties with numerically trivial canonical classes. The effective assertion for $W$ implies that for $V$.
\end{proposition}
\begin{proof}
Use the induced embedding $H\subset G=\PsAut(W)$ and write $\rho$ for the action on numerical divisor classes by pushforward. It preserves the lattice generated by integral Weil classes. Pullback by $p$ is injective since curves downstairs are dominated by curves upstairs. No prime divisor is contracted by $p$, so for every integral divisor $D$ on $W$ one has
\[
          p^*p_*D=\sum_{h\in H}h_*D .
\]
This also shows that pushforward is well defined numerically. Thus pullback identifies the space downstairs with $F=N^1(W)_\R^H$ and the effective cone with $\Eff(W)\cap F$. The big cone downstairs corresponds to the intersection of the big cone with $F$ by the volume formula for generically finite pullback.

The subgroup $A=\Aut^0(W)(\C)$ is divisible abelian with finite torsion of each fixed order by \cite[Lemma~2.15]{Druel}. Also $A$ has finite index in $\ker\rho$. Indeed if $g_*[H_0]=[H_0]$ for an ample Cartier divisor $H_0$, choose $m>0$ making $mg_*H_0$ Cartier, hence ample by numerical equivalence. Strict transform and normality identify the section rings of $mH_0$ and $mg_*H_0$ degree by degree. Taking $\operatorname{Proj}$ extends $g$ regularly. No linear equivalence between the two polarizations is required. The regular stabilizer has finite type since its graphs have fixed Hilbert polynomial for the product polarization. The connected component acts trivially on the lattice. Conjugation by $G$ preserves $A$ since every conjugate is divisible, is contained in the kernel and hence has trivial image in its finite component group.

Let $\Pi\subset\Eff(W)$ be the given polyhedral domain, and let $C^\circ$ denote the big cone. For $x\in F\cap C^\circ$ choose $\gamma\in G$ with $\gamma^{-1}x\in\Pi$. The elements $\rho(\gamma^{-1}h\gamma)$ for $h\in H$ belong to a fixed finite set by the Siegel property \cite[Theorem~3.8]{Loo}. In detail, their translates of $\Pi$ meet $\Pi$ in $C^\circ$. Apply the theorem to relative interiors of the finitely many faces meeting $C^\circ$, whose smallest containing face in the rational hull is the full cone. Its pointwise stabilizer in the numerical image is trivial. Only finitely many marked homomorphisms $h\mapsto\gamma^{-1}h\gamma$ modulo $A$ can therefore occur.

Fix one such homomorphism modulo $A$ and one lift $r_0$. Every other lift has the form $r(h)=a_h r_0(h)$ with $a_h\in A$ satisfying $a_{hk}=a_h+h a_k$, using additive notation for $A$ and the action through $r_0$. Set $m=|H|$ and choose $t\in A$ with $mt=\sum_k a_k$. Summation gives $m(a_h-t+ht)=0$. Conjugating by $t^{-1}$ reduces the differences to the finite group $A[m]$. Hence the marked homomorphisms have only finitely many $A$-conjugacy classes.

Choose representatives coming from $\gamma_1,\ldots,\gamma_s$. For some $a\in A$ and some $i$, one has $\gamma a\gamma_i^{-1}\in Z_G(H)$, the centralizer. As $A$ acts trivially on classes, translates under this centralizer of
\[
                  \sum_{i=1}^s(\gamma_i\Pi\cap F)
\]
cover $F\cap C^\circ$. A centralizing map descends to a pseudo-automorphism of $V$. On $Z$ it is a birational map that is an isomorphism in codimension one. Intersect the open sets of definition of it and its inverse with their finitely many $H$-translates and take the quotient. The complements still have codimension at least two. The descended action agrees through $p^*$ with the numerical action on $F$. The displayed cone is rational polyhedral and effective. Transport the displayed cone through $(p^*)^{-1}$. Its translates by the numerical pseudo-automorphism group of $V$ cover the big cone. This group preserves the Weil lattice downstairs. By \cite[Propositions~3.1 and~3.3]{arXiv-2406.07307}, the translates cover the rational hull of $\Psef(V)$, which therefore equals $\Eff(V)$, and the action has a rational polyhedral fundamental domain there.
\end{proof}

\subsection{Returning to pairs}

We isolate the exact implication about smoothings used in this last step.

\begin{proposition}\label{R:smooth:transfer}
Suppose the movable assertion holds for every smooth simply connected projective threefold with trivial canonical bundle. Assume also that for every smoothing as in Theorem~\ref{R:smooth:special}, the movable assertion on its geometric generic fiber implies the movable assertion on its special fiber. Then the three cone assertions hold for all projective $\Q$-factorial klt Calabi--Yau threefold pairs.
\end{proposition}
\begin{proof}
First let \(Y\) be smooth with \(K_Y\sim0\). If it has positive augmented irregularity, apply \cite[Corollary~1.5(a)]{arXiv-2501.10239}. Otherwise its fundamental group is finite by the Beauville--Bogomolov decomposition \cite{Bea}. The universal cover is finite étale with trivial canonical class. The hypothesis, the equivalence of the effective and movable assertions, and Proposition~\ref{R:smooth:finite} give the conclusion for \(Y\).

Next let \(X\) be terminal with \(K_X\sim0\). Positive irregularity is covered by the same result of Xu. Otherwise a projective smoothing as in Theorem~\ref{R:smooth:special} exists by the smoothing and algebraization argument following its statement. We are using it here for projective $\Q$-factorial $X$. By the relative dualizing calculation at the start of Section~\ref{R:smooth:S3}, the smooth geometric generic fiber also has trivial canonical bundle. The smooth case just proved and the assumed specialization implication now apply.

For a klt \(V\) with \(K_V\equiv0\), take its cyclic index-one cover \(Z\to V\), using \cite[Theorem~1.2]{Gongyo}. It is \'etale in codimension one, so $Z$ is klt with trivial canonical class and hence canonical by integrality of discrepancies. Take a projective small \(\Q\)-factorialization \(W\to Z\) followed by a projective crepant \(\Q\)-factorial terminalization \(X\to W\) \cite{BCHM}. Each projective $\Q$-factorial small modification of $W$ is a $\Q$-factorial birational contraction target of $X$ by composition, since no divisors are extracted. These targets form a finite list up to isomorphism by \cite[Theorem~6.1]{arXiv-2406.07307}. Factor each contraction through a small $\Q$-factorial modification of $X$. Theorem~6.1 gives the nef assertion on that modification, which descends along the remaining morphism to the $\Q$-factorial target by \cite[Lemma~4.10 and Proposition~5.3]{arXiv-2406.07307}. Apply the same Theorem~6.1 on $W$ to obtain its movable and effective assertions. For a related descent result with the hypotheses of the Morrison--Kawamata dream space framework, compare \cite[Theorems~1.6--1.7]{arXiv-2512.01516}. Now apply Proposition~\ref{R:smooth:finite} to \(W\to Z\to V\).

Finally let \((V,\Delta)\) have nonzero boundary. Replace the boundary by a rational one with the same support, preserving klt and numerical triviality by rational linear algebra. The two groups have a common finite-index subgroup fixing each component, which suffices for the covering criterion by taking finitely many coset translates. For the replacement $K_V+\Delta\sim_\Q0$ by \cite[Theorem~1.2]{Gongyo}. For \(\kappa(-K_V)\ge1\) use \cite[Theorem~1.9]{arXiv-2405.20899}. Otherwise run a program for \(K_V+(1+\delta)\Delta\sim_\Q\delta\Delta\) with a sufficiently small rational \(\delta>0\), to a good minimal model. The steps are crepant for the original Calabi--Yau relation. Every divisorial step contracts a component of the current boundary by negativity on covering curves. At each such step the source still satisfies $-K\sim_\Q\Delta_{\rm current}$ with effective boundary, hence $\kappa(-K)\ge0=3-3$. Hence Assumption~2.10 holds by Proposition~2.11, and the movable assertion transfers in both directions by Theorem~1.3 of the same paper \cite[Proposition~2.11 and Theorem~1.3]{arXiv-2405.20899}. At a flip, strict transform identifies the closed movable cones, the effective cones and the pseudo-automorphism actions. The final transformed boundary is effective and semiample of Iitaka dimension zero, so is zero. The remaining case was just proved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:smooth:main}]
Theorem~\ref{R:smooth:special} supplies the specialization hypothesis of Proposition~\ref{R:smooth:transfer}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:theorem}]
Let $(X,\Delta)$ satisfy the hypotheses of Theorem~\ref{main:theorem}. For every smooth simply connected projective threefold $Y$ over $\C$ with $K_Y\sim0$, Theorem~\ref{dominant:th:threefold} gives a rational polyhedral fundamental domain for the action of $\PsAut(Y)$ on $\Mov(Y)\cap\Eff(Y)$. This is the movable assertion in Theorem~\ref{R:smooth:main}. Applying that theorem to $(X,\Delta)$ gives the three stated fundamental domains.
\end{proof}
\par\endgroup

\bookmarksetup{startatroot}
\markboth{\shorttitle}{References}
\begingroup
\newcommand{\Ang}{\mathcal A}
\newcommand{\C}{\mathbb C}
\newcommand{\cR}{\mathcal R}
\newcommand{\db}{\bar\partial}
\newcommand{\dd}{\mathrm d}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\dm}{\dd\mathfrak m}
\newcommand{\dstar}{\mathrm d^*}
\newcommand{\dvol}{\dd\mathrm{vol}}
\newcommand{\EE}{\mathcal E}
\newcommand{\Ent}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\fint}{\mathop{\rlap{\raise.20ex\hbox{\scriptsize$-$}}\!\int}\nolimits}
\newcommand{\grad}{\nabla}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\HHH}{\mathcal H}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\LL}{\mathcal L}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\m}{\mathfrak m}
\newcommand{\M}{\mathcal M}
\newcommand{\mm}{\mathcal W}
\newcommand{\OO}{\mathcal O}
\newcommand{\ov}{\overline}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\RCD}{\mathrm{RCD}}
\newcommand{\RR}{\mathcal R}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\U}{\mathcal U}
\newcommand{\Ver}{\mathcal V}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\VV}{\mathcal V}
\newcommand{\WW}{\mathcal W}
\newcommand{\Z}{\mathbb Z}

\endgroup
\end{document}